\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,hyperfootnotes=false,bookmarksnumbered=true,pdftitle={The Dimension Limit for the Number of Nash Equilibria in Gaussian Bimatrix Games},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\newcommand{\paperversion}{1.0}
\newcommand{\paperdate}{18 December 2026}
\newcommand{\repourl}{https://github.com/tatashbar/dimension-limit-nash-equilibria-gaussian-games}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,#1}}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\renewcommand*{\l@section}[2]{\vskip4pt\@dottedtocline{1}{0pt}{2.15em}{#1}{#2}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[1]
\title{The Dimension Limit for the Number of Nash Equilibria\\ in Gaussian Bimatrix Games}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version \paperversion, \paperdate}
\begin{document}
\maketitle
\begin{abstract}
We study the number $N_n(r)$ of pure and mixed Nash equilibria of an
$n$ by $n$ game with independent Gaussian payoff pairs of within-cell
correlation $r$, and the means $a_n(r)$ of $L_n=n^{-1}\log N_n$. The
normalized logarithm $L_n$ is known to concentrate about $a_n$ on the
whole interval $[-1,1]$, and the means are equicontinuous; whether
$a_n(r)$ converges is open except near zero sum, near $r=0$ under a
computer-assisted hypothesis, and, with computer assistance, on an open interval about $-9/20$.
This text proves conditions that
any failure of convergence must satisfy. The set of subsequential
limits of $a_n$ is compact and connected, so a failure gives a gap
on an open interval of correlations. Such a gap passes to a smoothed
power moment and then to a fixed block repeated a growing
number of times. In the fixed block a failure forces an interval of
critical values of a one-block variational problem; at an affine probe, paths with a
continuous stationary prefix give only a null set of values; at an
affine or analytic probe every stationary path has finitely many
jumps; the area defect of a jump of size $h$ is at most a constant
times $h^4$; and at an interior scale maximum a jump of nonzero area must move,
subject to a determinant inequality. Later sections show that a
failure forces a unit eigenvalue of a normalized response matrix,
detected by one fixed polynomial test; reduce the question to finite
orbits, where an angular condition gives convergence of the orbit
pressures and a gap forces a statistic that stays predictable under
Gaussian noise; restrict, under named hypotheses, the strategy means
and the one-site responses; compare matrix laws through negatively
correlated copies and strongly log-concave interpolation; and
separate two sources of the response, one of which must be positive. Inputs not proved here are stated as
named hypotheses. No statement is
computer assisted. Existence of the limit of $a_n(r)$ at every
correlation remains open.
The text belongs to a series with our texts ``The Typical Number of
Nash Equilibria in Gaussian Bimatrix Games'' (version 1.4,
doi:10.5281/zenodo.25341317), ``Finite-Variance Universality for the
Typical Number of Nash Equilibria'' (version 1.2,
doi:10.5281/zenodo.25362771), ``Payoff Correlation and the Typical
Number of Nash Equilibria'' (version 1.3,
doi:10.5281/zenodo.25363143), ``Concentration of the Number of Nash
Equilibria in Gaussian Bimatrix Games Across the Full Correlation
Range'' (version 1.1, doi:10.5281/zenodo.25365353) and ``The Typical
Number of Nash Equilibria in Gaussian Bimatrix Games at Correlation
$-9/20$'' (version 1.0, doi:10.5281/zenodo.25370097). The paper has
not yet been peer reviewed.
\end{abstract}

\clearpage
\tableofcontents
\clearpage
\section{Introduction and results}\label{sec:intro}

\subsection{The question}
Consider an $n$ by $n$ bimatrix game whose cells are independent and
whose two payoffs in each cell are standard Gaussian with correlation
$r\in[-1,1]$. Let $N_n(r)$ be the number of its pure and mixed Nash
equilibria, $L_n(r)=n^{-1}\log N_n(r)$ and $a_n(r)=\mathbb EL_n(r)$.
Our concentration text \cite{concentration} proves that $L_n(r_n)-a_n(r_n)\to0$
almost surely along every deterministic sequence of correlations, with
tails uniform on $[-1,1]$, and that the means $a_n$ are equicontinuous on
the closed interval. Hence $L_n(r)$ has a deterministic limit at every
correlation if and only if the means converge, and convergence on a
dense set of correlations already gives uniform convergence on
$[-1,1]$ \cite[Corollary~8.1]{concentration}. The limit is known near
zero sum \cite[Theorem~2]{payoff}, on an open interval about $-9/20$
\cite[Theorem~117 and Corollary~118]{payoff}, \cite{exact}, where the
identification is computer assisted and rests on the arithmetic hypotheses of its
certificates \cite[Theorem~1.1]{exact}, and near $r=0$ under the
hypothesis (H) of \cite[Theorem~3]{payoff}, which consists of
computer-assisted results of \cite{gaussian}. Whether $a_n(r)$ converges at every
correlation is open. We call this the question of the dimension limit.

This text does not answer the question. It proves conditions that any
failure of convergence must satisfy, and it reduces the question to
statements about a fixed block of sites. All statements are proved for
the fixed parameters stated in them; nothing in this text is computer
assisted.

\subsection{The results}
\paragraph{The set of possible rates.}
Corollary~\ref{rev:cluster} shows that the set of subsequential uniform
limits of $a_n$ is compact and connected. At each $r$ the subsequential
limits of $L_n(r_n)$ fill an interval $[s_-(r),s_+(r)]$ almost surely,
and if $s_-\ne s_+$ anywhere, then the two differ by a fixed amount on an
open interval of correlations. Corollary~\ref{rev:power} bounds small
fractional moments uniformly on compact subsets of $(-1,1]$. Both
corollaries follow from the public concentration and payoff texts.

\paragraph{From the count to a fixed block.}
Section~\ref{bal9:sec} transfers a gap of the means to the smoothed power
moment $B_D(\theta,s,r)$ of Section~\ref{in:notation}, at a fixed power
$0<\theta<1$ and a fixed smoothing $s$, and then to a game made of $m$
blocks of $n$ sites. Theorem~\ref{bal9:th} compares $B_{mn}$ with the
pressures $G_m(n,k,u)$ of balanced supports with an error $Cn^{-1/4}$,
uniform in $m$, at fixed $\theta,s,r$ and small fixed cutoffs; by
Corollary~\ref{bal9:osc} a gap persists for one fixed block size $n$ as
$m\to\infty$. Lemma~\ref{bal9:grid}, the grid formula of the payoff text,
is used there outside the high-noise condition of that text, and we
check that its proof does not need that condition.

\paragraph{Stationary equations at a fixed block size.}
Sections~\ref{mx8:model}--\ref{reg9:sec} study the block model as the
number $m$ of blocks grows. Theorem~\ref{mx8:cavity} shows, along
sequences with $n,m,L\to\infty$ and at fields where the limiting pressure has all
atom derivatives, that every limiting block gradient profile satisfies the
lower quadratic support inequality \eqref{mx8:sub} for the one-block pressure,
so that the profiles concentrate at points where that pressure is
differentiable. From
Section~\ref{mx8:fixed} on the block size $n$ is fixed.
Theorem~\ref{mx8:fixedth} gives the one-block
increment of the pressure and the stationary equation $p=\nabla
f_n(y+\lambda Ap)$ of a one-block variational problem, and it places
both the upper and the lower limit of $G_m$ between the extreme values
of that problem. If $G_m$ fails to converge, Theorem~\ref{bl9:main}
gives an interval of critical values at almost every probe in small
boxes. Theorem~\ref{reg9:th} shows that for almost every probe only
countably many admissible stationary solutions are regular and jump
only inside a countable set fixed in advance, and
Proposition~\ref{reg9:speed} shows that a singular response forces an
unbounded speed of the solution. Lemma~\ref{bl9:weights} bounds
derivatives of the pressure in the cumulative coordinates without loss
as the depth grows.

\paragraph{Stationary paths and their jumps.}
Section~\ref{trace:sec} studies the stationary paths of the isolated
block at an affine probe $y(v)=y_0+\epsilon v\mathbf I$, under the
hypotheses listed in Theorem~\ref{trace:thm}: $0<\theta,s<1$, a signal
correlation $0<|r|<1$, $1\le k<n$, slacks restricted to a bounded
interval and a block with no signal. Theorem~\ref{trace:thm} shows that
the solutions whose prefix is continuous have a null set of values;
Propositions~\ref{rev:smoothprop} and~\ref{rev:ident} supply the smooth
dependence on the path coordinates and the identification of the
pressure that the Morse--Sard argument needs. A gap therefore needs
paths with jumps, and Corollary~\ref{trace:mobile} shows that it needs
a jump whose area defect is nonzero. Theorem~\ref{small:fourth} bounds
that defect by a constant, depending on the path, times the fourth power of the size of the
jump and gives a tangency condition at points where jumps accumulate.
Theorem~\ref{st18:main} shows that every admissible stationary path has
finitely many jumps, at affine probes and, by
Corollary~\ref{st18:analytic}, at analytic probes;
Corollary~\ref{st18:count} combines these facts. Theorem~\ref{mo:main}
shows that at an interior scale maximum with penalty $L\ge0$, at almost
every point of its experiment, some jump of nonzero area moves
with the slope, subject to the determinant inequality
\eqref{mo:motion}, and Corollary~\ref{mo:curv} bounds the curvature of
the scale limits.

\paragraph{The response at the jumps.}
Section~\ref{dr:sec} shows that a failure forces a unit eigenvalue of a
normalized response matrix in the direction given by the jump areas
(Theorem~\ref{dr:unit}), both for interior scale maxima and for slow
drift across dimensions (Theorem~\ref{dr:slow}), and
Theorem~\ref{rev:single} reduces this to one fixed polynomial test that
is positive on a set of positive measure.

\paragraph{Other comparisons.}
Section~\ref{rev:secondary} reduces a failure to finite orbits of pairs
of strategies and targets with capped slacks (Theorem~\ref{rev:orbits},
with the capped-slack estimate of Lemma~\ref{os:cap}). Section~\ref{mi18:sec}
proves a signed covariance estimate (Theorem~\ref{mi18:ord}) for every
comparison datum that satisfies the conditions (A1)--(A4) stated there; that
a failure of convergence produces such data, for every small price and with
constants and margin independent of the price, is Hypothesis~(CD), which we
do not prove. The joint corner of Corollary~\ref{mi18:corner} needs in
addition condition (A5), which follows from the uniform-convergence
condition (A5$'$); (A3), and (A4) from a first-order condition, are derived
there under the concentration Hypothesis~(Rep). Section~\ref{ge18:sec} proves that Hypothesis~(OS)
(existence of capped one-site systems with bounds uniform in the caps, and
continuity of their responses in the field path) yields one-site solutions
with no loss of radial mass (Theorem~\ref{ge18:main}) whose responses vary
within each solution (Theorem~\ref{ge18:spread}); (OS) is what a reduction of
a failure of convergence to a single site would give, and that reduction is
not proved here.
Section~\ref{no18:sec} needs no further hypothesis, for finite orbits with
bounded targets: an angular curvature condition makes the orbit pressures at
two multiplicities differ by at most a constant times $\min(D,D')^{-1/3}$,
and $\min(D,D')^{-1/4}$ at equality (Theorem~\ref{no18:angle}); the condition
is sharp for the pointwise curvature argument
(Proposition~\ref{no18:sharp}); and a gap between the pressures of one orbit
pair at two multiplicities (or of two orbit pairs whose zero-signal pressures
agree asymptotically) forces a statistic of the inputs, with conditional variance
bounded below at every word, that the matrices observed with independent
Gaussian noise of small fixed variance predict to mean square error $O(D^{-1})$
(Theorems~\ref{cfl:separate} and~\ref{no18:noisy}). Hypothesis~(TC) of Section~\ref{rev:secondary}, the
tensor comparison, is needed only to apply Lemma~\ref{rev:tensorbound} to
the count problem.
Theorem~\ref{fi18:main} compares the matrix laws through negatively
correlated copies, and Theorem~\ref{pd18:bridge} through strongly
log-concave matrix laws: convergence
of the integrated prediction errors almost everywhere would give the
dimension limit.

\paragraph{Where the response must persist.}
Section~\ref{upd:field} selects one sequence of dimensions for slow
drift and bounds the contribution of the Gaussian fields
(Theorem~\ref{upd:basic}); Theorem~\ref{upd:main} shows that a failure
of convergence forces one of two sources of response to be positive.
Section~\ref{upd:matrix} gives a local test on the orbits
(Proposition~\ref{upd:local}). Section~\ref{sec:outlook} discusses what
remains open.

\subsection{Relation to the public texts and to earlier work}
This is the sixth text of a series with our texts \cite{gaussian},
\cite{univ}, \cite{payoff}, \cite{concentration} and \cite{exact}. It uses
only results of the public versions cited, listed in
Section~\ref{sec:inputs}, and it proves no new statement about the
typical rate at any particular correlation. Berg and Weigt \cite{bw} and Berg \cite{berg} treated this model by
non-rigorous methods, and McLennan and Berg \cite{mb} computed the
expected number of equilibria of games with independent payoffs.
Section~\ref{sec:howdone} classifies every numbered statement of this
text.
\section{Results used from the public texts}\label{sec:inputs}

\subsection{Notation}\label{in:notation}
In an $n$ by $n$ bimatrix game the cells are independent, and the two
payoffs in each cell are standard Gaussian with correlation
$r\in[-1,1]$; $r=-1$ is a zero-sum game and $r=1$ a game of identical
payoffs. We write $N_n(r)$ for the number of all pure and mixed Nash
equilibria, which is at least one, and
\[
 L_n(r)=\frac1n\log N_n(r),\qquad a_n(r)=\mathbb E L_n(r),\qquad
 b_n(\tau,r)=\frac1{n\tau}\log\mathbb E N_n(r)^\tau\quad(\tau>0),
\]
and $\beta(r)=\lim_n n^{-1}\log\mathbb E N_n(r)$, which exists for every
$r\in[-1,1]$ \cite[Theorem~6]{payoff}. By Jensen's inequality
$a_n(r)\le b_n(\tau,r)$, and $0\le L_n\le\log4$.

For the smoothed game fix $0<s<1$, $t=\sqrt{1-s^2}$ and a signal
correlation $|r|<1$. Let $(A,B)$ be the payoff matrices of the game at
correlation $r$ and $G,H$ independent standard Gaussian matrices,
independent of $(A,B)$. As in \cite[Section~15]{payoff} put
\[
 Y_n(s,r)=\mathbb E\big[N(tA+sG,tB+sH)\mid A,B\big],\qquad
 B_n(\theta,s,r)=\frac1{n\theta}\log\mathbb E\,Y_n(s,r)^\theta
 \quad(0<\theta\le1).
\]
The game $(tA+sG,tB+sH)$ has the total correlation $t^2r$. For a support
size $k$ on each side and ties $u=(u_1,u_2)$ let $W_{n,k,u}$ be the
integral of \cite[equation~(50)]{payoff}, a sum over supports of size $k$ of
integrals over positive spherical strategies of the Gaussian score
likelihoods, and for a nonnegative random variable $Z$ in dimension $n$
write $\mathcal P_n(Z)=(n\theta)^{-1}\log\mathbb E Z^\theta$.

In this section $n$ is the size of the game, as in the public texts.
From Section~\ref{bal9:sec} on, $D$ is the size of the game, $n$ the
number of sites of a block on one side and $m$ the number of blocks, so
that $D=mn$.

\subsection{Statements of the public texts used here}\label{in:table}
We cite version~1.3 of our payoff-correlation text \cite{payoff}, whose
statements are numbered on one counter, version~1.1 of our concentration
text \cite{concentration}, whose numbers are those of its version~1.0,
and version~1.0 of our text on the rate at correlation $-9/20$
\cite{exact}. Table~\ref{in:tab} lists every statement of these texts
used in a proof below; Section~\ref{sec:outlook} also refers, in its
discussion, to further results of \cite{payoff}, which no proof uses.
None of the listed statements is computer assisted, and none rests on a
hypothesis: the corollary of \cite{concentration} that is stated under
its input (37) is used only together with the two statements of
\cite{payoff} that supply that input.

\begin{table}[ht]
\centering\small
\caption{Public statements used in the proofs.}\label{in:tab}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.53\linewidth}>{\raggedright\arraybackslash}p{.17\linewidth}@{}}
\toprule
Statement & Content used & Used in\\
\midrule
\cite[Theorem~1]{payoff} & For each $-1<r\le1$ there are $b(r),c(r)>0$ with
$\Pr\{b(r)\le L_n(r)\le\beta(r)-c(r)\}\to1$. & Lemma~\ref{bal9:grid}, Corollary~\ref{rev:power}, Lemma~\ref{pd18:zero}\\
\cite[Theorem~6]{payoff} & The exponent $\beta(r)$ of $\mathbb EN_n(r)$ on $[-1,1]$. & Corollary~\ref{rev:power}\\
\cite[Theorem~22, equation~(44)]{payoff} & $0\le b_n(\tau,r)-a_n(r)\le C_{K,M}[\log(e+1/\tau)]^{-M}$, uniformly for $r$ in a compact set $K$ as there and $0<\tau\le1$. & Section~\ref{rev:powertransfer}\\
\cite[equation~(50)]{payoff} & The integrals $W_{n,k,u}$ with their binomial multipliers. & Sections~\ref{in:notation}, \ref{bal9:sec}\\
\cite[Proposition~25]{payoff}, \cite[Proposition~27]{payoff} & The determinant comparison; the support and tie cutoffs and the mesh comparison in its proof. & Lemma~\ref{bal9:grid}\\
\cite[equations~(67), (69), (71)]{payoff} & The high-noise condition (67) of Theorem~33 there, which is not used; the smoothing bound (69); the grid formula (71), displayed in the proof of Theorem~33 there before (67) is used. & Lemma~\ref{bal9:grid}, Section~\ref{rev:powertransfer}, Lemma~\ref{pd18:zero}\\
\cite[Theorem~1.1]{concentration} & Exponential upper and stretched exponential lower tails of $L_n-a_n$, uniform on $[-1,1]$; $L_n(r_n)-a_n(r_n)\to0$ almost surely under any coupling. & Corollary~\ref{rev:cluster}\\
\cite[Theorem~1.2]{concentration} & Equicontinuity of $\{a_n\}$ and $\{b_n\}$ on $[-1,1]$. & Corollaries~\ref{rev:power}, \ref{rev:cluster}\\
\cite[Corollary~5.2]{concentration} & For $b_*>0$, uniformly where $a_n(r)\ge b_*$ and $0<\tau\le\tau_0(b_*)$, $0\le b_n(\tau,r)-a_n(r)\le C_{b_*}\tau$. & Corollary~\ref{rev:power}, Lemma~\ref{pd18:zero}\\
\cite[Proposition~6.1]{concentration} & $\sup_r|a_n(r)-a_m(r)|\to0$ when $m/n\to1$ (proved without (26) there). & Corollary~\ref{rev:cluster}\\
\cite[Corollary~7.8]{concentration} & On each compact $K\subset(-1,1]$, $\inf_Ka_n\ge a>0$ for large $n$, and a uniform gap from the mean count; stated under its input (37), which \cite[Theorems~1 and~6]{payoff} supply. & Corollary~\ref{rev:power}\\
\cite[Corollary~8.1]{concentration} & Convergence of $a_n$ on a dense subset of $(-1,1)$ gives uniform convergence on $[-1,1]$, and conversely. & Sections~\ref{rev:powertransfer} and~\ref{trace:sec}, Theorem~\ref{rev:single}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The grid form of the smoothed power moment}\label{in:grid}
Formula (71) of \cite{payoff} is displayed inside the proof of
\cite[Theorem~33]{payoff}, after the sentence that fixes the parameters
in the high-noise condition \cite[equation~(67)]{payoff}. Section~\ref{bal9:sec}
uses it at small smoothing, where (67) fails. Its
derivation does not use (67), and we state it here as a lemma, in the
dimension $D$ used from Section~\ref{bal9:sec} on.

\begin{lemma}[Grid form of the smoothed power pressure]\label{bal9:grid}
Fix $0<\theta\le1$, $0<s<1$, $t=\sqrt{1-s^2}$ and a signal correlation $r$ with
$|r|<1$. There is $d_0>0$, depending only on $s$ and $r$, such that for every support
cutoff $0<d\le d_0$ and every sufficiently large tie cutoff $T=T(d)$,
\[
 B_D(\theta,s,r)=\max_{K\ge dD,\ |u_i|\le T}\mathcal P_D(W_{D,K,u})
   +O(D^{-1/2}\log(2D)),
\]
with $W_{D,K,u}$ as in \cite[equation~(50)]{payoff},
$\mathcal P_D(Z)=(D\theta)^{-1}\log\mathbb E Z^\theta$ and a constant depending
only on $\theta,s,r,d,T$. The maximum may be restricted to ties on any grid of
mesh at most $1/D$. No condition of the form \cite[equation~(67)]{payoff} is assumed.
\end{lemma}
\begin{proof}
This is \cite[equation~(71)]{payoff}, with the dimension written $D$. Its derivation in
the proof of \cite[Theorem~33]{payoff} uses only \cite[Theorem~1]{payoff} at the
total correlation $t^2r\in(-1,1)$, the support and tie cutoffs and the mesh
comparison in the proof of \cite[Proposition~27]{payoff}, and
\cite[Proposition~25]{payoff};
here $d_0\in(0,1/2]$ is chosen, as in that proof, so that $2h(d_0)<c/2$, where $h$ is the
binary entropy and $cD$ is the lower bound for the expected logarithm of the count at
total correlation $t^2r$ given by \cite[Theorem~1]{payoff}, so that the supports of
size below $dD$, at most $(D+1)e^{2Dh(d)}$ of them, are negligible; condition \cite[equation~(67)]{payoff} enters that proof
only afterwards, in the curvature bound, so the derivation applies verbatim to
the parameters above.
\end{proof}

\subsection{Small fractional powers and the set of possible rates}\label{in:cor}
The next two corollaries are consequences of the public concentration
results; they are not stated in the public texts.

\begin{corollary}[Small fractional powers on compact sets]\label{rev:power}
For any compact $K\subset(-1,1]$ there are $C_K,\tau_K>0$ with
\[
 0\le b_n(\tau,r)-a_n(r)\le C_K\tau
       \qquad(n\ge1,\ r\in K,\ 0<\tau\le\tau_K).
\]
\end{corollary}
\begin{proof}
By \cite[Theorem~1]{payoff} (proved there without computer assistance),
$\liminf_n a_n(r)\ge b(r)>0$ at every $r\in K$, since $L_n(r)\ge0$.
By the equicontinuity of $\{a_n\}$ on $[-1,1]$ \cite[Theorem~1.2]{concentration}
and a finite cover of $K$ there are $a_K>0$ and $n_K$ with
$\inf_{r\in K}a_n(r)\ge a_K$ for all $n\ge n_K$; this is the bound (26) of
\cite{concentration} on $K$, supplied there through the input (37), which
\cite[Theorems~1 and~6]{payoff} provide (see the remark after
\cite[Corollary~7.8]{concentration}). For $n\ge n_K$ apply
\cite[Corollary~5.2]{concentration} with $b_*=a_K$; this gives the claim with
$\tau_K\le\tau_0(a_K)$ and $C_K\ge C_{a_K}$. For $n<n_K$, the second derivative in
$\tau$ of $\log\mathbb E e^{\tau nL_n(r)}$ is the variance of $nL_n(r)\in[0,n\log4]$
under a tilted law, hence at most $(n\log4)^2/4$, and Taylor's formula at $\tau=0$
gives $0\le b_n(\tau,r)-a_n(r)\le n_K(\log4)^2\tau/8$. Enlarge $C_K$.
\end{proof}

The sequence $a_n$ has a uniformly convergent subsequence along every
sequence of dimensions, by boundedness and equicontinuity. Every such
limit is continuous, vanishes at $-1$, and governs the log count along
its subsequence. Whether the limit depends on the subsequence is the
question of this text.

\begin{corollary}[An interval at each correlation]\label{rev:cluster}
Let $\mathcal A$ be the set of subsequential uniform limits of
$a_n$ on $[-1,1]$. It is a nonempty compact connected subset of
$C([-1,1])$. Define
\[
 s_-(r)=\min_{f\in\mathcal A} f(r),\qquad
 s_+(r)=\max_{f\in\mathcal A} f(r).
\]
Both functions are continuous. For each fixed deterministic
sequence $r_n\to r$, almost surely under any coupling across
dimensions, the set of subsequential limits of $L_n(r_n)$ is exactly
$[s_-(r),s_+(r)]$. Equivalently $s_-(r)=\liminf_n a_n(r)$ and
$s_+(r)=\limsup_n a_n(r)$. If the two functions differ at any point,
they differ by a fixed positive amount on a nonempty open interval
inside $(-1,1)$, with the same two subsequences witnessing a gap
throughout that interval.
\end{corollary}
\begin{proof}
Use the uniform norm. The bounded sequence is equicontinuous
\cite[Theorem~1.2]{concentration}, so it has compact closure by the
Arzel\`a--Ascoli theorem. Its cluster set is the intersection of nested
compact tail closures. By \cite[Proposition~6.1]{concentration},
$\|a_{n+1}-a_n\|_\infty\to0$. If the cluster set were the
union of two disjoint nonempty closed pieces, choose disjoint
open neighborhoods of the pieces with positive distance between
them. Eventually the whole sequence is in their union by
compactness. Its successive steps are then too small to switch
between them, although it must visit both infinitely often.

Evaluation at $r$ maps this compact connected set to a closed
interval. Its extrema share the common modulus of continuity.
The difference $a_n(r_n)-a_n(r)$ tends to zero by
\cite[Theorem~1.2]{concentration}, and
$L_n(r_n)-a_n(r_n)\to0$ almost surely by \cite[Theorem~1.1]{concentration}.
For the final assertion take two extremizing functions at the
given point. Their difference retains at least half of its
positive value nearby. Choose the two subsequences converging
uniformly to those functions and, if necessary, restrict to a
smaller interval avoiding the endpoints.
\end{proof}
\section{From unrestricted directions to fixed inner size}\label{bal9:sec}

\label{rev:dim}
Here $D$ denotes the size of a game, $n$ the number of sites in
a block on one side, and $m$ the number of blocks on each side.
The order of limits matters. We first choose a sufficiently large
$n$, then hold $n$ fixed as $m$ tends to infinity. The resulting
problem concerns one block with a continuum of Gaussian fields.
We give the transfer from the original logarithmic count before
introducing those fields.

\subsection{Preserving a gap under smoothing}\label{rev:powertransfer}
By \cite[Corollary~8.1]{concentration} and Corollary~\ref{rev:cluster}, if convergence of the means fails
anywhere, it fails at some $r_0\in(-1,1)$ with $r_0\ne0$.
Write $a_D(r_0)=D^{-1}\mathbb E\log N_D(r_0)$.
Fix a power $0<\theta<1$ and choose $0<s<1$ with $t^2=1-s^2>|r_0|$.
Start with standard Gaussian payoff pairs $(A,B)$ at signal
correlation $r=r_0/t^2$. With independent fresh standard Gaussian
matrices $G,H$, independent also of the signal, put
\[
   Y_D=\mathbb E[N(tA+sG,tB+sH)\mid A,B],\qquad
   B_D=(D\theta)^{-1}\log\mathbb E Y_D^\theta .
\]
Each new payoff pair has the prescribed correlation $r_0$.
Let $z=s/\sqrt{1-|r_0|}$ and suppose $z<1$. The independent
fresh covariance $s^2I_2$ lies between zero and $z^2 C_{r_0}$
in matrix order, where $C_{r_0}$ is the two by two correlation
matrix. Decompose the Gaussian input into independent terms
of covariance $(1-z^2)C_{r_0}$, $z^2C_{r_0}-s^2I_2$ and $s^2I_2$.
Condition first on all terms, then on the first two, then on the
first. Conditional Jensen for the concave power gives
\[
 b_D(\theta,r_0)\le B_D\le
       (D\theta)^{-1}\log\mathbb E N_z^\theta ,
\]
where $N_z$ is the matched conditional count $N_s$ of
\cite[equation~(69)]{payoff} at $s=z$ and correlation $r_0$. Consequently
\[
 \lim_{\theta\downarrow0}\limsup_{s\downarrow0}
     \limsup_{D\to\infty}|B_D-a_D(r_0)|=0
\]
by \cite[Theorem~22, equation~(44)]{payoff} and \cite[equation~(69)]{payoff}. In particular a positive
oscillation of the means persists in $B_D$ for every sufficiently
small fixed power followed by every sufficiently small fixed
smoothing. The high-noise condition \cite[equation~(67)]{payoff} is not
used in this deduction.

\subsection{Rotation and fixed blocks}
For these fixed parameters use Lemma~\ref{bal9:grid} with cutoffs
$d,T$ and also $d/2,T$, where $d\le d_0$ is a small support cutoff as in
that lemma, decreasing $d$ and increasing $T$ as necessary.

Write $D=mn$. Let $M_1=A/\sqrt D$, $M_2=B^\top/\sqrt D$,
so the entries have variance $1/D$ and opposite transposed
correlation $r$. The one-block integral $Z_D(K,u)$ sums over
supports of size $K$ on each side and uses independent uniform
positive spherical directions of radius $\sqrt D$ there.
The common multiplier is $c_K=K(\pi/2)^{K-1}$. After slack integration
the factors at $z_i=tM_i x_{3-i}$ are
\[
  \varphi_s(u_i-z_{ia})\quad\text{on activity},\qquad
  \Phi((u_i-z_{ia})/s)\quad\text{elsewhere},
\]
where $\varphi_s$ is the centered density of standard deviation $s$.
Let $G_m(n,k,u)$ be the pressure $(D\theta)^{-1}\log\mathbb E Z^\theta$
with $k$ active per side per block, independent block directions
of radius $\sqrt n$ and factor $c_k^m$. The supports are summed with counting measure, so the
binomial multiplicities of \cite[equation~(50)]{payoff} are already included.
Below we also write $G_m(y)$ for the version with additional
fields when the block parameters are understood.

\begin{theorem}[Two-sided balancing]\label{bal9:th}
Fix $0<\theta<1$, $0<s<1$, a signal correlation $|r|<1$, and cutoffs $d,T$ for
which Lemma~\ref{bal9:grid} holds with cutoffs $d,T$ and $d/2,T$ (so $d\le d_0$). There are $C$ and
$n_0$, depending only on $\theta,s,r,d,T$, such that for all $n\ge n_0$ and all
$m\ge1$,
\[
 \Bigl|B_{mn}-\max_{dn/2\le k\le n,\ |u_i|\le T}G_m(n,k,u)\Bigr|\le Cn^{-1/4},
\]
where $B_D=B_D(\theta,s,r)$ is the smoothed power pressure of
\cite[Section~15]{payoff}. The same holds with the ties restricted to any grid of
mesh at most $1/n$ in $[-T,T]^2$.
\end{theorem}
\begin{proof}
On the event $\mathcal E$ of a sufficiently large fixed bound on
both signal operator norms, the log likelihood product is $O(D)$.
Its change for fixed supports is $O(\xi D)$ under strategy displacement
of joint norm $\xi\sqrt D$ and tie change $\xi$, $0\le\xi\le2$,
by Cauchy--Schwarz and the derivative bound $C(1+|z|)$ for each
log factor. The unrestricted integrals are at most $e^{C_1D}$
everywhere and at least $e^{-C_2D}$ on a fixed typical norm event.
A $1/4$-net with at most $9^D$ points on each sphere
bounds the probability that either norm exceeds $R$ by
$4\cdot 9^{2D}e^{-DR^2/8}$. Taking $R$ large makes the complement of
$\mathcal E$ negligible in their power expectations. Keep
$\mathcal E$ throughout the restricted comparisons below.

The upper bound on $G_m$ follows by merging into
one coarse block. Balanced supports are a subset of all supports.
In the large sphere the squared block radii have law $D V_j/\sum V_b$
for independent chi-squares of $k$ degrees of freedom. Requiring all
$V_j\in[k,k+1]$ costs $O(m\log(2n))$ in negative log probability
and changes relative radii by $O(1/k)$. The absolute log ratio of
$c_{mk}$ to $c_k^m$ is $O(m\log(2n))$. Use Lemma~\ref{bal9:grid}, whose
error is $O(D^{-1/2}\log(2D))$.

Conversely start with $K\ge dD$ and put $K'=m\lfloor K/m\rfloor$.
Remove the $K-K'<m$ smallest active coordinates on each side.
Their total squared norm per side is at most $D(K-K')/K=O(D/n)$.
Rescaling the rest then costs $O(D/\sqrt n)$ in log likelihood
(the removed part has squared norm at most $Dm/K\le m/d$).
Switching the removed sites to inactivity costs at most this much
as well, by the density-to-tail bound $C(1+|z|)$ and Cauchy--Schwarz.
Sum over removed sets and drop the smallest-coordinate condition
after comparison. For each fixed set the remaining normalized
direction is uniform on the positive sphere. Multiplicity is at
most $\binom D{K-K'}^2$, and changing the multiplier costs $O(m)$
in log. Use $K'$ as $K$ below and put $k=K/m$.
\paragraph{Rotation.}
Set $\delta=n^{-1/2}$, $\epsilon=n^{-1/4}$, $h=\lceil\delta D\rceil<K$.
Mark the largest $h$ entries on each side. For every marked set
choose an $\epsilon$-net of its positive unit sphere with at most
$(1+2/\epsilon)^h$ centers there. For each center choose an
orthogonal transformation taking it to the constant positive
unit vector, extended by the identity outside the marks.
For fixed such $O_1,O_2$, the pair
\[
 M'_1=O_1 M_1 O_2^\top,\qquad M'_2=O_2 M_2 O_1^\top
\]
has the original joint law, since $M_1$ and $M_2^\top$ undergo
the same orthogonal change. The event $\mathcal E$ is invariant.

Choose the nearest center for the direction of the marked part,
rotate each strategy, then fold its negative entries to positive
ones. Before folding the marked part is within $\epsilon\sqrt D$
of a constant vector of entries at most $\delta^{-1/2}$.
Folding moves it by at most $2\epsilon\sqrt D$. Unmarked entries
already obey this coordinate bound. The new strategies satisfy
\[
       \sum_a ((x'_{ia}-\delta^{-1/2})_+)^2\le\epsilon^2 D .
\]
Before folding, scores transform by $O_i$. All affected output
sites are active, so their log likelihood depends only on squared
distance to the tie vector. Rotating that vector moves it by at
most $2T\sqrt h$. Including folding the log cost is therefore
$O(D(\epsilon+\sqrt\delta))$.

Each folding has at most $2^h$ preimages and is an isometry on
each piece. Thus the restricted spherical measure is dominated
after the map by $2^h$ times positive spherical measure on its
support. Write $Z^{\rm cut}$ for the integral with the displayed
tail restriction. Summing the pieces before taking expectations
and using subadditivity of the power yields
\[
 \mathbb E[{\bf1}_{\mathcal E}Z_D(K,u)^\theta]
 \le e^{C\theta D(\epsilon+\sqrt\delta)}2^{2h\theta}
 \binom Dh^2(1+2/\epsilon)^{2h}
 \mathbb E[{\bf1}_{\mathcal E}(Z^{\rm cut})^\theta].
\]
The normalized loss is $O(n^{-1/4})$. This summation accounts
for the dependence of the chosen rotations on the configuration.
\paragraph{Balancing.}
Permute the sites independently on each side. For each retained
configuration, the chance of balanced supports is
$(\binom nk^m/\binom DK)^2\ge e^{-C m\log(2n)}$
by the binomial type bounds. Given this, the active amplitudes
are divided uniformly into groups of $k$. Clip them at
$\delta^{-1/2}$ and denote the clipped block norms by $R'_b$,
the actual ones by $R_b$. Then
$\sum_b (R_b-R'_b)^2\le\epsilon^2 D$ per side. The clipped
squared entries have population mean at most $D/K$, second moment
at most $\delta^{-1}D/K$ and total at least $(1-\epsilon)^2D$.
Sampling without replacement gives, with
$c^2=\mathbb E(R'_b)^2/n\in[(1-\epsilon)^2,1]$,
\[
 \mathbb E(R'_b/\sqrt n-c)^2
 \le c^{-2}\operatorname{Var}((R'_b)^2/n)\le C/(n\delta).
\]
Thus with conditional probability at least one half the sum on
both sides of $(R_b-\sqrt n)^2$ is at most
$CD(\epsilon^2+1/(n\delta))$.

Write $Z^{\rm good}$ for the additional balanced-support and radius
restriction in a fixed partition. For each signal its average over
partitions is at least $e^{-Cm\log(2n)}Z^{\rm cut}$. Use
$v^\theta\ge v w^{\theta-1}$ for $0\le v\le w$, $w>0$, with
$w=Z^{\rm cut}$. By permutation invariance of the signal and
$\mathcal E$, the power expectation on $\mathcal E$ of $Z^{\rm good}$
is at least $e^{-Cm\log(2n)}$ times that of $Z^{\rm cut}$.
Change each good radius to $\sqrt n$ at log cost $O(Dn^{-1/4})$,
drop the restrictions and integrate out the original radii.
The normalized directions have independent uniform laws, leaving
exactly the balanced integral up to the ratio of multipliers
already bounded. The grid assertion follows from the likelihood
bound on $\mathcal E$.
\end{proof}

\begin{corollary}\label{bal9:osc}
If $B_D$ has oscillation $\Delta>0$, then for every sufficiently
large fixed $n$ some fixed $k,u$ have
$\operatorname{osc}_{m\to\infty}G_m(n,k,u)\ge\Delta/2$.
\end{corollary}
\begin{proof}
We first prove $B_{D+j}\ge B_D-o_D(1)$ uniformly for
$0\le j\le n$ at fixed $n$. Choose maximizing $K,u$ in
Lemma~\ref{bal9:grid} at size $D$ and restrict the size-$D+j$ integral
to supports inside the old coordinates. Use cutoff $d/2$ in
the larger game, so $K$ is allowed for large $D$.
Rescale the strategies by $\sqrt{(D+j)/D}$ to preserve the old
scores under the new signal normalization. The spherical laws
transform exactly, and the sum over supports keeps the same
multiplier. Write $V$ for the restricted integral and $W$
for its old version, so $0\le V\le W$.
Given the old entries, for each fixed configuration the $2j$
additional inactivity tests use disjoint matched cells because
the strategies vanish on every new coordinate. Each test has
conditional mean at least $\Phi(-T)$, since the total score
variance after including the fresh noise is one. Thus
$\mathbb E[V\mid\text{old entries}]\ge\Phi(-T)^{2j}W$ and
$\mathbb E V^\theta\ge\Phi(-T)^{2j}\mathbb E W^\theta$
by $V^\theta\ge V W^{\theta-1}$ on $W>0$. Apply the grid
formula again, using boundedness to change the normalization.
This proves the claim. It preserves high subsequences on rounding
up and low subsequences on rounding down to multiples of $n$. Theorem~\ref{bal9:th} transfers both comparisons
to the finite maximum to within $C n^{-1/4}$. Select one
maximizing grid point along a high subsequence. Its values on
the low subsequence are bounded above by that maximum.
\end{proof}
\section{Separating a small fraction of the blocks}\label{mx8:model}

We use the positive powers of Section~\ref{bal9:sec} and introduce score fields. A Gaussian shift acts inside the score likelihood.
Its quadratic term makes the covariance derivative an exact
bilinear function of the site responses even when the row sums
of the signal variance change. This permits cutting interactions
between a small set and its complement.

\subsection{Field coordinates}
Fix $0<\theta<1$, $0<s<1$, $t=\sqrt{1-s^2}$ and $|r|<1$.
Use $m$ blocks of $n$ sites on each side, $D=mn$, common support
size $k\ge dn/2$, ties $|u_i|\le T$ and the product measure $\mu$
defined as follows. Sum over supports of size $k$ on each side
in each block. Use independent uniform positive spherical laws,
Lebesgue measure on the inactive slacks and the common factor
$[k(\pi/2)^{k-1}]^m$. The positive strategies $x_{i,j}$ on the chosen
supports have norm $\sqrt n$. In each block restrict the nonnegative
slack $a_{i,j}$, zero on the support, to a ball of radius $C_0\sqrt n$
or to the product interval $[0,H_0]$ on its inactive
coordinates. Throughout the bounds the cutoff is fixed and positive.
Section~\ref{bal9:slack} treats the corresponding full half-lines.

Write $J={\bf1}{\bf1}^\top/m$. The basic signal covariance profile is
$C=(1-\lambda)I+\lambda J$, $0\le\lambda\le1$. We also allow
\[
 C_{jk}=(1-\lambda){\bf1}_{j=k}+\lambda d_{jk}/m,\qquad
 0\le d_{jk}\le1 .
\]
For sites $a,b$ in blocks $j,k$ on sides 1 and 2, the pair
$(M_{1,ab},M_{2,ba})$ has centered Gaussian law with both variances
$C_{jk}/n$ and covariance $rC_{jk}/n$. Distinct pairs are independent.
Set $z_i=tM_i x_{3-i}$.

For each side and block take cumulative positive semidefinite
two-by-two matrices $y_l$, increasing in matrix order, $y_0=0$.
Here $y_0=0$ means the field before the first draw. A positive
right limit at the start of a continuum path enters the first
positive mesh point. Use dyadic depth $L$ and independent site
increments of covariance
$2\Delta y_l=2(y_l-y_{l-1})$. Their sums $Y_l$ have coordinates
indexed by $x,w$. The matrices apply to all sites of a given side
and block, with a uniform bound on $\|y_L\|$. Take
\begin{align*}
 w_i&=(u_i{\bf1}-a_i-z_i-Y_{L,w_i})/s^2,\qquad p_i=(x_i,w_i),\\
 H&=\sum_i\left(-s^2\|w_i\|^2/2+Y_{L,x_i}\cdot x_i\right)
             -D\log(2\pi s^2),\\
 F_L&=\log\int e^H\,d\mu,\qquad
 F_{l-1}=b_l^{-1}\log\mathbb E_l e^{b_l F_l},\\
 b_l&=\theta+(1-\theta)l/L,\qquad \omega=(1-\theta)/L,\qquad
 \Psi=(D\theta)^{-1}\log\mathbb E_g e^{\theta F_0}.
\end{align*}
Here $\mathbb E_l$ integrates a fresh increment before tilting and
$g$ is the signal randomness. Tilt the initial density by
$\exp(\theta F_0-D\theta\Psi)$, each increment by
$\exp(b_l(F_l-F_{l-1}))$ and finally the reference measure by
$\exp(H-F_L)$. The combined log density is
\begin{equation}\label{mx8:density}
 H-\omega\sum_{l=0}^{L-1}F_l-D\theta\Psi.
\end{equation}
Let $\mathcal F_l$ contain $g$ and the increments through level $l$,
and put $m_l=\mathbb E[p\mid\mathcal F_l]$ under this law.

Use $E_{22}=\operatorname{diag}(0,1)$. In side $i$, block $j$ write
\[
 Q_{i,l,j}=n^{-1}\sum_{a\in j}m_{l,i,a}m_{l,i,a}^\top
       \quad(0\le l<L),\qquad
 Q_{i,L,j}=n^{-1}\sum_{a\in j}p_{i,a}p_{i,a}^\top-s^{-2}E_{22}.
\]
Interpret $Q_{i,j}(v)$ on $0\le v<1$ by taking $l=\lfloor Lv\rfloor$
and write $Q_{i,j,*}=Q_{i,L,j}$. Apply the same convention to $y$.
Set $a(v)=-(1-\theta)$, $a_*=1$. The signed gradient profiles are
\[
 P_{i,j}=a\,\mathbb E Q_{i,j},\qquad \bar P=m^{-1}\sum_j P_j.
\]
For pairs of matrix paths integrate the trace pairing, add the
terminal trace pairing at $*$ and sum over the two sides.
Define the self-adjoint map
\begin{equation}\label{mx8:A}
 (AP)_i=\frac{t^2}{2a}\mathcal L(P_{3-i}),\qquad
 \mathcal L(R)=
 \begin{pmatrix}R_{22}&rR_{12}\\rR_{12}&R_{11}\end{pmatrix}.
\end{equation}
The letter $a$ in this formula represents the signed weight only.

\paragraph{Differentiation.}
For changes of cumulative field covariances,
\begin{equation}\label{mx8:y}
 d_y\Psi=\frac1m\sum_j\langle P_j,dy_j\rangle .
\end{equation}
Indeed Gaussian differentiation at an increment $k$ gives
the expected terminal matrix less $\omega$ times the sum of the
expected matrices at levels $k,\ldots,L-1$, with block and side
held fixed. This follows by integrating \eqref{mx8:density} by
parts in that increment. Cumulative coordinates give
\eqref{mx8:y}, since $y_0=0$. For the signal profile,
\begin{align}
 d_C\Psi=\frac{t^2}{2m}\sum_{jk}dC_{jk}
 \bigg(&\mathbb E\operatorname{tr}(Q_{1,L,j}\mathcal L(Q_{2,L,k}))
       -\omega\sum_{l=0}^{L-1}R_{l,jk}\bigg),\label{mx8:C}\\
 R_{l,jk}={}&\mathbb E\left(\|D_{1,l}\|_{\rm F}^2+\|D_{2,l}\|_{\rm F}^2+
               2r D_{1,l}:D_{2,l}\right),\notag\\
 D_{1,l}={}&n^{-1}\mathbb E[w_{1,j}\otimes x_{2,k}\mid\mathcal F_l],
 \qquad
 D_{2,l}=n^{-1}\mathbb E[x_{1,j}\otimes w_{2,k}\mid\mathcal F_l].
 \notag
\end{align}
Here $D_{1,l},D_{2,l}$ depend on $j,k$. The two derivatives of
$H$ in a matched pair are $t$ times the corresponding products
of score and strategy. The pure second derivatives subtract the
two $s^{-2}$ terms in the terminal trace, and the mixed second
derivative vanishes. The earlier normalizers in
\eqref{mx8:density} give exactly the prefix contributions.
The integrations by parts apply at each finite depth and dimension.
The terminal exponent is bounded above by a linear growth term
and below on the compact configuration set by a negative quadratic
in all Gaussian inputs. Jensen bounds each conditional log normalizer
below by a negative quadratic in the prefix, and increasing the
remaining powers to one bounds it above by a constant plus a
linear growth term. For each tilted transition this gives a
Gaussian tail beyond a sufficiently large multiple of one plus
the prefix norm. Iteration gives polynomial conditional moment
bounds, justifying the differentiations by cutoff and passage
to the limit. At zero signal variances use one-sided derivatives.

\subsection{Energy bounds uniform over blocks}
\begin{lemma}\label{mx8:energy}
For each fixed $q\ge1$, uniformly in the indicated parameters,
$\mathbb E(\|w_{i,j}\|^2/n)^q\le C_q$ for every block and side.
Here $C_q$ depends only on $q,\theta,s,T$, the slack cutoff, a bound
on $\|y_L\|$ and the compact variance interval; it is uniform in
$n,m,L$, $\lambda\in[0,1]$, $d_{jk}\in[0,1]$, $|r|\le1$ and the block.
This persists if the terminal noise variance changes separately
on each side and block in a fixed compact subinterval of
$(0,\infty)$, including the corresponding change to the score.
\end{lemma}
\begin{proof}
Write $\sigma_{ij}^2$ for the variance and
$E_{ij}=\mathbb E\|w_{i,j}\|^2/n$. On square-integrable arrays put
\[
 B_l(U,V)=\mathbb E U:V-\omega\sum_{h=l}^{L-1}
      \mathbb E\big(\mathbb E[U\mid\mathcal F_h]:
                    \mathbb E[V\mid\mathcal F_h]\big).
\]
These forms lie between $\theta I$ and $I$. Let $A,B,R$ locally
on an edge $jk$ be the two squares and cross product under $B_0$ of
$n^{-1}w_{1,j}\otimes x_{2,k}$ and $n^{-1}x_{1,j}\otimes w_{2,k}$.
Thus $0\le A\le E_{1j}$, $0\le B\le E_{2k}$ and $|R|\le\sqrt{AB}$.
Gaussian integration by parts yields
\[
 n^{-1}\mathbb E z_{1,j}\cdot w_{1,j}
 = -t^2\sigma_{1j}^{-2}\sum_k C_{jk}
            +t^2\sum_k C_{jk}(A+rR).
\]
The reverse formula uses $B+rR$. Likewise in each block,
suppressing its indices, the field contribution is
\[
 n^{-1}\mathbb E Y_{L,w}\cdot w
 =-2\sigma^{-2}y_L^{ww}
  +\frac2n\sum_{l=1}^L
       [\Delta y_l^{ww}B_l(w,w)+\Delta y_l^{wx}B_l(w,x)].
\]
These identities follow by differentiating $w$ and
\eqref{mx8:density}. Since total variation of each matrix entry
is bounded and the $ww$ terms in the sum are nonnegative, this
contribution is at least $-C(1+\sqrt{E_{ij}})$. The equation
defining $w$ and the slack bound give
\[
 \sigma_{1j}^2 E_{1j}+t^2\sum_k C_{jk}(A+rR)
             \le C(1+\sqrt{E_{1j}}),
\]
and the analogous inequality with the sides interchanged.
The sum of all signal terms is nonnegative, so $\sum_{ij}E_{ij}\le Cm$.
Next add just the two inequalities at the same block $j$.
The diagonal signal term is nonnegative. Bound the off-diagonal
terms using $A+rR\ge-r^2 B/4$ and $B+rR\ge-r^2 A/4$.
Each off-diagonal weight is at most $1/m$, giving $E_{ij}\le C$
separately.

To pass to higher moments add $\delta\|w_{i,j}\|^2$ to $H$ at
fixed original score, for a small fixed $\delta>0$.
This changes one variance within an enlarged compact interval
and adds a constant of size $O(n)$ from normalization.
Differentiating in $\delta$ and using the first-moment estimate
bounds the change of $D\Psi$ by $Cn$. At each stage the change
before normalization is the logarithmic moment of the next change
under the original tilt, at exponent at least $\theta$.
Replacing all these exponents by $\theta$ gives a lower bound, so
$\mathbb E\exp(\theta\delta\|w_{i,j}\|^2)\le e^{Cn}$.
Integration of this tail proves the assertion.
\end{proof}

Consequently \eqref{mx8:C} has bounded coefficients inside the sum.
The gradient profiles in \eqref{mx8:y}, after division by the sign
weight on $[0,1)$, are increasing and bounded by conditional Jensen
and martingale orthogonality. They are precompact in every finite
integral norm by scalar monotone compactness and polarization.
The pressures are uniformly Lipschitz in the average over blocks of
the integral norm of cumulative field changes, including the separate
terminal value. In particular, a change on a fraction $\delta$ of
the blocks with bounded fields, or in all signal edges touching that
fraction in the $J$ part, costs at most $C\delta$.

\paragraph{Regularity in fixed probes.}
Take a bounded increasing positive semidefinite base path with
strictly positive atoms at all positive dyadics, including the terminal
level. Discretize by evaluating at $l/L$ for $1\le l<L$, with the
terminal value at $L$. Vary a fixed finite list of those atoms in both
signs in any symmetric direction, on small boxes retaining their lower
eigenvalue bounds. The pressure is uniformly semiconvex on those
boxes, with the semiconvexity cost multiplied by the affected fraction
of blocks for a shared change on a subset. Indeed for the exact
covariance segment at one increment choose the smooth square root
used in Lemma~\ref{sg8:path}. The second derivative of $H$ along it
is bounded below by $-C$ times the squared norms of the selected
normals and scores. Their expectations are $O(n)$ per selected
block, by Lemma~\ref{mx8:energy} and the integration by parts
estimate for the normals below. The remaining second derivatives in
the recursions are nonnegative variances. This applies to any fixed
finite set of increments by Cauchy--Schwarz, and also on a system
with one block and signal weight $1-\lambda$.

\subsection{Recovering the entire bulk path from dyadic probes}
\label{sg8:sec}

We give a concentration argument that requires differentiability in
only countably many directions. It is useful when a vanishing fraction
of blocks has a different variance profile, and those blocks can
have order-one changes to their probes. Only the bulk average will
concentrate by this argument.

Write $D=mn$, fix $0<\theta<1$, take dyadic $L\to\infty$,
$b_k=\theta+(1-\theta)k/L$ and $\omega=(1-\theta)/L$.
The terminal exponent contains the field-dependent terms
\[
 -\frac1{2s^2}\sum_i\|u_i{\bf1}-a_i-z_i-Y_{L,w_i}\|^2
          +\sum_i Y_{L,x_i}\cdot x_i .
\]
Write $w_i=(u_i{\bf1}-a_i-z_i-Y_{L,w_i})/s^2$, $p_i=(x_i,w_i)$.
Here $p_i$ has two coordinates at every site. Use the normalized
log moment $\Psi=(D\theta)^{-1}\log\mathbb E_g e^{\theta F_0}$, where
the Gaussian game is integrated at the root and a step-$k$ Gaussian
increment is integrated at exponent $b_k$. The prefix
$\mathcal F_l$ includes the game and the first $l$ increments, and
expectations include all the power tilts and the final Gibbs draw.
Put $m_l=\nabla_YF_l=\mathbb E[p\mid\mathcal F_l]$,
$K_l=\nabla_Y^2F_l$. The terminal field Hessian of a fixed
configuration is $-s^{-2}E_{22}$ at every site with
$E_{22}=\operatorname{diag}(0,1)$.

Fix one side and a deterministic set of bulk blocks $\mathcal J$.
For a matrix $B$ on all site coordinates, let $[B]$ be the sum of
its diagonal two-by-two blocks over sites on that side in
$\mathcal J$, divided by $D$. For this lemma put
\[
 Q_l=[m_l m_l^\top]\quad(0\le l<L),\qquad
 Q_L=[pp^\top]-s^{-2}(|\mathcal J|/m)E_{22}.
\]
In particular $Q_L$ uses the terminal configuration itself.
Use $Q^{(L)}(v)=Q_{\lfloor Lv\rfloor}$ for $0\le v<1$.

\begin{lemma}[Concentration at a common differentiability point]
\label{sg8:path}
Suppose $D,L\to\infty$ with $\mathbb E\|p\|^8\le C D^4$.
At each fixed positive dyadic $v\le1$ let $k=vL$ when this is an
integer. Suppose the bulk site increments at this step are independent
Gaussian vectors of covariance $2\Delta y_{k,j}$ in block $j$,
with a common strictly positive lower eigenvalue bound and a
finite upper bound for these covariances, allowed to depend on $v$.
For every fixed symmetric two-by-two matrix $T$ in a basis of the
symmetric matrices assume that the limiting pressure as a function
of the common change $\Delta y_{k,j}\mapsto \Delta y_{k,j}+zT$
on the selected bulk sites exists for $z$ near zero and is
differentiable at zero. Write its derivative as $T:\alpha(v)$
using the trace pairing. Additive constants independent of $z$
may be subtracted before taking this limit.

Then there is a bounded increasing positive semidefinite path
$q$ on $[0,1)$, unique up to null sets, with
\begin{align}
 \alpha(v)&=\alpha(1)-(1-\theta)\int_v^1 q(u)\,du,
                                                   \label{sg8:id}\\
 \mathbb E\|Q_L-\alpha(1)\|_{\rm F}^2
  +\int_0^1\mathbb E\|Q^{(L)}(v)-q(v)\|_{\rm F}^2\,dv
  &\longrightarrow0.                               \label{sg8:conc}
\end{align}
The first identity is asserted at positive dyadics. The same path
works for any changes to the model preserving these limiting
directional pressures and moment bounds. In particular, a uniform
$o(1)$ discrepancy of the normalized pressures on every fixed probe
segment suffices. No derivative convergence assumption is required.
\end{lemma}

\begin{proof}
Fix one dyadic and direction. At $k$ write the selected increments
as $B_j Z$ with independent standard normals at each selected site
and $B_j=(2\Delta y_{k,j})^{1/2}$. For the moment replace these
amplitudes by $B_j+zT B_j^{-\top}$, using common $z$.
The new covariance is
$2\Delta y_{k,j}+2zT+z^2T(2\Delta y_{k,j})^{-1}T$.
Under the base path law denote the terminal first derivative by
\[
 V=\sum_{\rm selected\ sites}p_{\rm site}^{\top}T B_j^{-\top}Z .
\]
The terminal exponent changes by at least
$zV-C_v z^2\|Z_k\|^2$, using the vector of all selected normals
at this step.

We explain directly why one can use the exact covariance segment.
Its square root can be chosen as a smooth matrix function of $z$
having derivative $TB_j^{-\top}$ at zero. For example, use
\[
 B_j(I+2zB_j^{-1}T B_j^{-\top})^{1/2}.
\]
The second derivatives are uniformly bounded for fixed $v$ and $T$
on a small interval, by the power series of the square root.
Thus the exact displacement has the lower bound
$zV-C_v z^2(\|Z_k\|^2+\|p\|^2)$.

The normalized squared norm of $Z_k$ has bounded fourth moment
under the base path law. Indeed the derivative of the log density
relative to the product Gaussian and terminal reference measures
in these normals is the selected part of
\[
 B^\top\left(p-\omega\sum_{l=k}^{L-1}m_l\right),
\]
where $B$ acts sitewise by $B_j$. This follows by multiplying
the path weights, whose logarithm, up to a constant, is the
terminal exponent minus $\omega\sum_{l=0}^{L-1}F_l$.
Conditional Jensen and the bound on $p$ yield eighth norm moment
at most $C_vD^4$ for the displayed derivative. Gaussian integration
by parts against $Z_k\|Z_k\|^6$ and H\"older give, with
$M=(\mathbb E\|Z_k\|^8)^{1/8}$,
\[
 M^8\le(2D+6)M^6+C_v\sqrt D M^7.
\]
One may first use a radial decreasing cutoff on the polynomial
test, since the cutoff derivative is nonpositive in this identity.
This proves the bound and also $\mathbb E|V/D|^4\le C_v$.

At each integration step the change of the pressure before
normalization is the logarithmic moment of the next change under
the old tilted law, with the corresponding power. These powers
are all at least $\theta$, including power one at the terminal
draw. Replacing them by $\theta$ gives a lower bound by Jensen.
Thus for the exact segment,
\[
 \Psi(z)-\Psi(0)\ge
 \frac1{D\theta}\log\mathbb E\exp\!
  \left\{\theta\big(zV-C_vz^2(\|Z_k\|^2+\|p\|^2)\big)\right\}.
\]
It follows that $V/D\to T:\alpha(v)$ in probability. For example,
a fixed excess on events of nonvanishing probability would persist
after imposing $\|Z_k\|^2+\|p\|^2\le C'D$ for a sufficiently
large fixed $C'$. Take $z>0$ fixed small enough to make the
quadratic error less than half the linear excess. Pass to the
limit and then let $z\downarrow0$, contradicting the prescribed
derivative. A negative $z$ handles a deficit. The fourth moment
bound upgrades this to mean square convergence.

Set $A_{k-1}=[K_{k-1}+b_km_{k-1}m_{k-1}^\top]$.
Differentiating the Gaussian integration of $e^{b_k F_k}$
at the fixed old prefix in covariance direction $2T$ gives
\[
 T:A_{k-1}=D^{-1}\mathbb E[V\mid\mathcal F_{k-1}] .
\]
Here the Gaussian Hessian identity is local to the selected sites.
The same identity follows by integration by parts in $Z_k$ and
the recursion for $K_{k-1}$. We obtain
$A_{vL-1}\to\alpha(v)$ in mean square at every positive dyadic.

To see why the terminal value itself concentrates, fix $k=L$.
Condition on all randomness except the selected final normals,
including the terminal configuration in the conditioning. Since
$b_L=1$, the last log normalizer cancels in the joint density.
The remaining law is Gaussian with covariance bounded above by
the identity, by the negative quadratic terminal exponent.
Conditional integration by parts against the original Gaussian
density gives
\[
 \mathbb E[V/D\mid\text{conditioning}]
       =\mathbb E[T:Q_L\mid\text{conditioning}].
\]
In fact differentiation of the likelihood brings down the outer
product of $p$ and the additional Hessian $-s^{-2}E_{22}$.
The squared gradients in the remaining normals of $V/D$ and
$T:Q_L$ are at most $C_v(\|Z_L\|^2+\|p\|^2)/D^2$.
The conditional Gaussian Poincar\'e bound therefore gives
$\mathbb E|V/D-T:Q_L|^2=O_v(D^{-1})$. This proves the terminal
part of \eqref{sg8:conc}.

For $k<L$, the second derivative recursion gives
\[
 \mathbb E[A_k\mid\mathcal F_{k-1}]-A_{k-1}
       =\omega\mathbb E[Q_k\mid\mathcal F_{k-1}].
\]
Taking ordinary expectations and summing from $vL$ to $wL-1$
for any positive dyadics $v<w$ identifies the limit of
$\int_v^w\mathbb E Q^{(L)}(u)\,du$ as
$(\alpha(w)-\alpha(v))/(1-\theta)$.
The paths $\mathbb E Q^{(L)}$ are increasing in matrix order
by the martingale property, and uniformly bounded by the moment
assumption. Scalar monotone compactness applied to a finite spanning
set of quadratic forms yields an increasing subsequential limit
almost everywhere. The dyadic integrals determine this limit
uniquely. This proves \eqref{sg8:id} and convergence of the
mean paths in every finite integral norm.

Finally partition $[0,1)$ into $K$ equal dyadic intervals with $K$
fixed. Discard the first at cost $O(1/K)$ in integrated mean
absolute norm. For each other interval $[v,w)$ put $a=vL,b=wL$.
By conditioning the preceding telescoping relation at $a-1$,
\[
 \frac1{b-a}\sum_{l=a}^{b-1}\mathbb E[Q_l\mid\mathcal F_{a-1}]
   =\frac{\mathbb E[A_{b-1}\mid\mathcal F_{a-1}]-A_{a-1}}
          {(1-\theta)(w-v)}.
\]
This converges in mean square to the average of $q$ on that interval.
The integrated cost of replacing $Q_l$ by the left side is
$O(K^{-1/2})$ in mean absolute norm. Indeed compare both to
$Q_{a-1}$. Factor the difference of two matrix squares, use
Cauchy--Schwarz and $\mathbb E\|m_l\|^2\le CD$. For the other
factor, martingale orthogonality gives
\[
 \frac1{LD}\sum_{[v,w)}\sum_{l=a}^{b-1}
    \mathbb E\|m_l-m_{a-1}\|^2
 \le\frac1{KD}\sum_{[v,w)}
       \mathbb E(\|m_{b-1}\|^2-\|m_{a-1}\|^2)\le C/K .
\]
Let $K$ increase through powers of two. The interval averages of
$q$ converge to it in integral norm. This proves integrated first
moment convergence, hence also \eqref{sg8:conc} by the uniform
integrated fourth moment bound.
\end{proof}

\noindent\emph{Remark} (not used later). The same proof works with
any uniformly bounded moment of $\|p\|/\sqrt D$ of order strictly
greater than four by interpolation.

The order of limits in Lemma~\ref{sg8:path} is significant. Each tested
atom has a fixed positive mass before taking $D,L\to\infty$,
and no lower bound uniform over the dense set of atoms is used.

\subsection{Replacing conditional tensor products}
\label{mx8:replace}

The following estimate also applies when different blocks have
different cumulative probes. Assume the smallest eigenvalues
of the covariance increments at each fixed positive dyadic
are bounded below by positive numbers independent of the block.
Then, as $n,L\to\infty$, uniformly in $m,j,k$,
\begin{equation}\label{mx8:pairs}
 \frac1L\sum_{l=0}^{L-1}
 \left|R_{l,jk}-\mathbb E\operatorname{tr}
       (Q_{1,l,j}\mathcal L(Q_{2,l,k}))\right|\longrightarrow0.
\end{equation}

To prove this, write $V_l=\operatorname{Cov}(p\mid\mathcal F_l)$
and $K_l=\nabla^2_Y F_l$. By the Hessian recursion,
$K_l\succeq\theta V_l-s^{-2}I$. Indeed, all conditional gradient
covariances in the recursion have coefficients at least $\theta$,
and the only negative term is the fixed terminal Hessian.
For projection $\Pi$ to one side in one block let
$r_l=n^{-1}\|\Pi V_l\Pi\|_{\rm op}$.
At a fixed dyadic step $k$ (temporarily using $k$ for its depth
index), use regression of the projected $m_k$ against the
standard normals of that step in the same block. With $B$ the
square root of the increment covariance there, the conditional
cross covariance is $\Pi K_{k-1}\Pi B$, and the conditional
covariance of the standard normals under the tilt is
$I+b_kB^\top\Pi K_{k-1}\Pi B$. Both identities follow by Gaussian
integration by parts. For $H=\Pi K_{k-1}\Pi$ on that subspace,
the conditional second moment of $\Pi(m_k-m_{k-1})$ therefore
dominates
\[
 \operatorname{tr}\big[H((BB^\top)^{-1}+b_kH)^{-1}H\big].
\]
The inverse exists by strict positivity of the conditional density.
For an eigenvector of $H$ of eigenvalue $h>0$ the corresponding
diagonal entry here is at least $h^2/(C_k+h)$ by Cauchy--Schwarz,
where $C_k$ bounds the inverse increment covariance at the dyadic
in question. Hence
\[
 \mathbb E r_{k-1}\le C_\theta n^{-1}
       (\mathbb E\|\Pi(m_k-m_{k-1})\|^2+C_k+s^{-2}).
\]
Partition into $K$ equal intervals for a fixed dyadic $K$, and
use the right endpoint of each for $k/L$. For $l$ in the interval
the covariance decomposition costs at most an additional
$n^{-1}\mathbb E\|\Pi(m_{k-1}-m_l)\|^2$ in bounding
$\mathbb E r_l$. Summing and using the martingale identity and
Lemma~\ref{mx8:energy} bounds $L^{-1}\sum_l\mathbb E r_l$ by
$C/K+O_K(n^{-1})$. First let $n,L\to\infty$, then $K\to\infty$.
In $D_{1,l}$ the squared Frobenius norm of the error in replacing
the conditional tensor by the tensor of conditional means is at
most $r_l$ for the first block. This follows by bounding the
score covariance by $nr_l I$ and the strategy covariance trace
by $n$, then dividing by $n^2$. The other tensor has the
interchanged bound. Cauchy--Schwarz now gives \eqref{mx8:pairs}.

Consequently, for symmetric signal variations the derivative in
\eqref{mx8:C} can be written
\begin{equation}\label{mx8:der}
 d_C\Psi=
 \frac1{2m}\sum_{jk}dC_{jk}\,
      \mathbb E\langle aQ_j,A(aQ_k)\rangle
     +o(1)\,\frac1m\sum_{jk}|dC_{jk}|.
\end{equation}
The $o(1)$ here is uniform subject to the stated bounds. Neither
a small-field expansion nor concentration within one block has
been used.

\subsection{The isolated block and its effective fields}

A terminal covariance correction will be needed. At $b_L=1$
integrate the last increment conditional on the previous fields
and configuration. The result is the Gaussian likelihood with
variance $s^2+2\Delta y_L^{ww}$ at score
$z+Y_{L-1,w}+2\Delta y_L^{xw}x$, multiplied by
$\exp(\Delta y_L^{xx}\|x\|^2)$ per block and side, in addition to
the earlier $x$ fields. This is Gaussian translation under
$\exp(Y_x\cdot x)$. In particular one can increase the terminal
$xx$ coefficient by any constant per side and subtract the same
constant per site from the pressure. We use this convention to
extend the terminal parameter when its last increment has a
strictly positive $ww$ entry and its other entries are bounded.
Choose a sufficiently large fixed $xx$ addition for the whole
parameter neighborhood. Equations \eqref{mx8:y}--\eqref{mx8:der}
apply after this correction. In particular $P$ is unchanged,
since the original and corrected pressures differ by a known
constant on the open set of common admissibility. At boundary
points one can use continuity or the integrated formula.

Along any sequence $n,m,L\to\infty$ pass to subsequential limits of
the following two pressures for common cumulative fields.
\begin{itemize}
\item $\Psi(\lambda,y)$ of the full model $(1-\lambda)I+\lambda J$,
\item $f(\lambda,y)$ of a single block with signal weight $1-\lambda$,
the same $n,L,k,u_i$ and the same restrictions.
\end{itemize}
Here and below we distinguish finite pressures by subscripts when
necessary. These limits exist along one subsequence for all bounded
increasing paths and on compact families of the extended terminal
parameters, uniformly in $\lambda$. Indeed the estimates following
Lemma~\ref{mx8:energy} give the required modulus in field and
signal parameters, and the pressures are bounded by Jensen and
the bound using all powers one. The log mass divided by $D$ is
bounded by Stirling and elementary volume estimates. The bounded
monotone paths are totally bounded in integral norm. For the
discretization, a right-continuous representative can be used.
Sampling at the mesh has uniform integral error $O(1/L)$ by
bounded variation, including omission of the first interval.
Apply a diagonal argument over finite nets and increasing bounds.

Use a common field $y$ with the stated dyadic lower bounds and
fix a $\lambda$ at which the limiting pressure is differentiable
in each common dyadic atom coordinate. This means differentiation
in the amplitude of an atom of the cumulative \emph{covariance}
path, with all other entries fixed. Such points have full measure
under product distributions with densities in small boxes of positive
definite atoms and summable diameters, by Lipschitz continuity
and Fubini. We permit additional deterministic changes in the
individual block probes tending uniformly to zero and retaining
the fixed-atom lower bounds. Then $\bar P$ has the same limit,
denoted by $P^0$, by Lemma~\ref{sg8:path}. In particular
$\langle P^0,h\rangle$ gives the common derivative on every
finite list of dyadic atoms, by semiconvexity.
Set
\begin{equation}\label{mx8:q}
 q=y+\lambda A P^0 .
\end{equation}
This is an allowed effective path with the terminal convention
above. Indeed $\mathcal L$ preserves the positive semidefinite
order by $|r|\le1$. The path below the terminal step adds an
increasing positive semidefinite path. The terminal $ww$ change
of the added increment is nonnegative because the terminal $xx$
entry of $P^0$ is one, at least the earlier squared norms of
conditional means of the strategies. More explicitly,
$A P^0$ is increasing up to the terminal step after adding
$t^2/(2s^2)$ to its terminal $xx$ coordinate on each side, by
the conditional covariance decomposition.

\begin{theorem}[Support of the block gradients]\label{mx8:cavity}
Fix $0<\theta<1$, $0<s<1$, $|r|<1$, $0\le\lambda\le1$, the cutoffs $d,T$ and the
slack restriction of Section~\ref{mx8:model}. Let $n,m,L\to\infty$ ($L$ dyadic)
along a sequence on which the pressures $\Psi(\lambda,\cdot)$ and
$f(\lambda,\cdot)$ converge as described above. Let $y$ be a bounded increasing
positive semidefinite field path with strictly positive atoms at all positive
dyadics, including the terminal level, at which the limit of $\Psi(\lambda,\cdot)$
has partial derivatives in every coordinate of every common dyadic atom (such $y$
form a set of full measure for the product laws described above). Let $P^0$ be the
limit of $\bar P$ and $q=y+\lambda AP^0$ as in \eqref{mx8:q}, and let $\pi$ be any
weak limit, along a further subsequence, of the empirical measures
$m^{-1}\sum_j\delta_{P_j}$ in the path Hilbert space. Then the mean of $\pi$ is
$P^0$. For every finite set of dyadic atom directions there are $C,h_0>0$ such
that for every $P$ in the support of $\pi$ and every change $h$ on these atoms with
$\|h\|\le h_0$,
\begin{equation}\label{mx8:sub}
 f(\lambda,q+h)-f(\lambda,q)\ \ge\ \langle P,h\rangle-C\|h\|^2 .
\end{equation}
Here the norm is any fixed Euclidean norm on the finite-dimensional space of such
$h$. In particular, if $f(\lambda,\cdot)$ has partial derivatives at $q$ in every
individual atom coordinate, then $\pi$ is a point mass.
\end{theorem}

\begin{proof}
The mean identity follows by compactness of the gradient profiles.
For any $P$ in the support choose a nonempty deterministic subset
$\mathcal R$ of block indices with fraction $\rho=|\mathcal R|/m\to0$
such that its average gradient converges to $P$. This is possible
along a subsequence by taking shrinking balls about $P$ and
selecting indices within them. Since $\pi(B(P,\varepsilon))>0$ for every
$\varepsilon>0$, for large $N$ some block lies in $B(P,2\varepsilon)$, so one
index suffices and $\rho=1/m\to0$. Write
$\mathcal J$ for its complement. Shift the cumulative probe on
$\mathcal R$ by $h$ as above and denote the finite pressure by
$\Psi_N(h)$ with $N$ indexing the sequence of dimensions.
The scaled semiconvexity estimate gives
\begin{equation}\label{mx8:lower}
 \rho^{-1}(\Psi_N(h)-\Psi_N(0))
 \ \ge\ \left\langle |\mathcal R|^{-1}\sum_{j\in\mathcal R}P_j,h\right\rangle
          -C\|h\|^2 .
\end{equation}

For each of the two pressures in this difference perform the
following interpolation, with parameter $b$ running from zero to one.
On all edges with at least one endpoint in $\mathcal R$, replace
the $J$ part $\lambda/m$ by $(1-b)\lambda/m$, leaving
$(1-\lambda)I$ fixed. On blocks of $\mathcal R$ add
$b\lambda AP^0$ to the cumulative field, discretized as above.
For the terminal component make the indicated $xx$ addition
to the shift and subtract its exact contribution.
This keeps every required dyadic lower bound uniformly positive,
including the terminal one.

The average signed random profile $m^{-1}\sum_{j\in\mathcal J}aQ_j$
converges to $P^0$ in mean square in the path Hilbert norm along
this interpolation, uniformly in $b$.
In fact for any sequence of $b$ values, changing a fixed common
probe atom on the bulk changes the same limiting pressure segment
as in the original model with a common change on all blocks.
The discrepancy is bounded by $O(\rho)$ plus the vanishing
individual field errors by \eqref{mx8:y}--\eqref{mx8:C} and
Lemma~\ref{mx8:energy}. Lemma~\ref{sg8:path} applies even to
the perturbed pressures on $\mathcal R$. This proves the assertion
by the sequential criterion for uniformity.

Now the field derivative, divided by $\rho$, is
\[
 \lambda\left\langle |\mathcal R|^{-1}
        \sum_{j\in\mathcal R}\mathbb E[aQ_j],AP^0\right\rangle+o(1),
\]
using bounded variation for discretization and cancellation of the
extra terminal constant. By \eqref{mx8:der} the signal variation
divided by $\rho$ contributes
\[
 -\lambda\mathbb E\left\langle |\mathcal R|^{-1}
       \sum_{j\in\mathcal R}aQ_j,\,
          A\left(m^{-1}\sum_{k\in\mathcal J}aQ_k\right)
       \right\rangle+O(\rho)+o(1).
\]
Here edges within $\mathcal R$ cost $O(\rho)$ after scaling.
The sum of absolute signal variations is at most $2m\rho$,
so \eqref{mx8:der} makes the scaled error $o(1)$ even for
a single selected block. The average rare profile has bounded
second moment by Lemma~\ref{mx8:energy}. Thus bulk concentration
and Cauchy--Schwarz cancel the two leading terms. This step does
not require concentration of a selected block.

At the end of the interpolation the blocks in $\mathcal R$
factor from all others and from each other through every tilted
integration. The bulk pressures in the difference cancel exactly.
The averaged remaining pressure difference converges to
$f(\lambda,q+h)-f(\lambda,q)$, by uniform convergence on the
field family and smallness of the individual perturbations.
Integrating the preceding derivative estimate therefore identifies
the limit on the left of \eqref{mx8:lower} and proves
\eqref{mx8:sub}. Finally the terminal and the tests incrementing
each positive dyadic span a dense subspace of the Hilbert space.
Differentiability in those tests fixes all coordinates of every
$P$ in the support.
\end{proof}

The estimates \eqref{mx8:pairs} and \eqref{mx8:der}, and hence
Theorem~\ref{mx8:cavity}, need $n\to\infty$. At a fixed block size
Section~\ref{mx8:fixed} replaces \eqref{mx8:pairs} by its form
averaged over the bulk blocks.

\subsection{Why unrestricted slacks cause no change}\label{bal9:slack}

The full half-lines in Section~\ref{bal9:sec} require a
minor change to the energy argument. Use covariance increments
$2\Delta y_l$, root power $\theta$ and later powers
$b_l=\theta+(1-\theta)l/L$. The vector entering spatial derivatives
is $(x,w)$ with $w=(u{\bf1}-a-z-Y_{L,w})/\sigma^2$ on each side
and block, where $a$ is the slack and $\sigma^2$ can range over
a compact subinterval of $(0,\infty)$. Conditional on all fields
and the strategy, integration of $\partial_a(a e^H)$ on each
inactive ray gives $\mathbb E[a w]=-1$ there. It is zero on active
sites. Thus $-n^{-1}\mathbb E a\cdot w$ in the block energy
identity of Lemma~\ref{mx8:energy} is between zero and one. This replaces the original
Cauchy--Schwarz bound. All other terms are unchanged. For fixed
finite systems these integrations are legitimate by first integrating
the slacks, which gives the likelihood factors above with shifted
scores. Truncated normal moments are bounded by polynomials in those
scores. The exponent after slack integration still has an upper
bound linear and lower bound negative quadratic in the Gaussian
inputs as before. For an upper pressure bound use the integrated
density and tail factors and for a lower bound use the unit slack cube.

The variance change used in Lemma~\ref{mx8:energy} still integrates the
same half-lines and proves its higher moment bounds. The shift
of the last field increment is valid by positive integration.
The concentration, averaged tensor replacement, one-block
insertion and derivative arguments use only those bounds, the
strategy norm and differentiation of the same quadratic exponent.
They therefore apply to the unrestricted version as well.
\section{An exact equation when the number of blocks grows first}
\label{mx8:fixed}

Keep $n,k,u_1,u_2$ fixed, with $0\le\lambda\le1$ and signal
$(1-\lambda)I+\lambda J$. Let $G_m(y)$ be the dyadic depth limit
of the common-field pressure and $f_n(q)$ the corresponding limit
for one block with signal weight $1-\lambda$ alone. Write
$\nabla f_n$ for the Hilbert profile of dyadic directional derivatives,
and set
\[
 V(y,p)=f_n(y+\lambda Ap)-\tfrac\lambda2\langle p,Ap\rangle .
\]
Use the terminal correction as before.

\begin{theorem}[One-block increment and upper limit]\label{mx8:fixedth}
The depth limits exist. Suppose along a sequence $m\to\infty$
the functions $G_m$ converge on bounded field families to $G$.
Let $y$ be a bounded increasing positive semidefinite cumulative
field whose atoms at every positive dyadic, including the terminal
value, are positive definite. If $G$ has all the dyadic coordinate
derivatives at $y$, its gradient profile $p$ satisfies
\begin{align}
 p&=\nabla f_n(y+\lambda Ap),\label{mx8:stationary}\\
 (m+1)G_{m+1}(y)-mG_m(y)&\longrightarrow V(y,p).
 \label{mx8:add}
\end{align}
The backward increment $mG_m-(m-1)G_{m-1}$ has the same limit.

At every such differentiability point of
$G^+(y)=\limsup_m G_m(y)$ its gradient profile $p$ satisfies
\eqref{mx8:stationary} and
\begin{equation}\label{mx8:uppervalue}
 G^+(y)=V(y,p).
\end{equation}
At every $y$ with the stated atoms, the lower and upper limits
both lie between the smallest and largest values of $V(y,p)$
on the compact set of admissible solutions of \eqref{mx8:stationary}
described below.
\end{theorem}

\begin{proof}
If a cumulative path is constant between finitely many dyadic
steps, every finer dyadic depth gives the same pressure.
All additional increments vanish and the powers
at the retained steps are unchanged. Approximation in integral
norm with terminal value held fixed, using \eqref{mx8:y}
and Lemma~\ref{mx8:energy}, gives the limits, with $O(1/L)$
error on bounded monotone families independent of $m$.
Sample any mass at zero at $1/L$. We can work throughout
at finite depths tending sufficiently fast to infinity to make
all errors $o(1/m)$.

The second derivative of the one-block finite-depth pressure on
a fixed atom segment is bounded absolutely by
\[
 n^{-1}\left(\mathbb E|H''|+\mathbb E|H'|^2\right)\le C_{n,v}
\]
for an atom at $v$ with fixed positive lower bound.
Indeed the variance terms are bounded by the full variance of
$H'$ by total variance, since their coefficients are at most one.
Use the moments in Lemmas~\ref{mx8:energy} and~\ref{sg8:path}.
Uniform $C^{1,1}$ bounds along each atom segment pass to the
limit, so the finite-depth first derivatives converge and $f_n$ has
continuous first derivatives in these tests. Compactness of the bounded
monotone profiles after removal of the sign weight identifies a
unique $\nabla f_n$ by density. The same argument gives continuity
of the profile under integral convergence with separate terminal
convergence when each fixed atom retains its positive lower bound.

Take as admissible profiles the closure in the path Hilbert space
of those obeying the following constraints on each side.
The prefix $p/a$ is positive semidefinite and increasing,
dominated by $p_*+s^{-2}E_{22}$, and $(p_*)_{11}=1$.
Bound the terminal matrix by a constant from
Lemma~\ref{mx8:energy} large enough for the common-field systems
in a bounded neighborhood of $y$. This compact set contains every
subsequential gradient there. The constraints permit the same
terminal correction in $y+\lambda Ap$ throughout. Continuity
makes the solution set closed therein.

\paragraph{Averaged tensor error at fixed block size.}
For a selected block and all the others as bulk, the replacement
in \eqref{mx8:pairs} holds after averaging over the bulk index
in either orientation. Repeat the regression proof in
Section~\ref{mx8:replace} with projection onto an entire side
of the bulk and normalization $N=n(m-1)$. The trace bound,
inverse covariance bound and martingale telescoping give
\[
 \frac1L\sum_{l<L} \mathbb E
 \frac{\|\Pi V_l\Pi\|_{\rm op}}{N}\longrightarrow0.
\]
For one tensor concatenate the bulk coordinates and divide by
$\sqrt{nN}$. The squared conditional covariance error is at most
the product of the displayed normalized operator norm and the
normalized conditional covariance trace on the selected block.
Both have bounded higher moments by the trace and energy bounds.
Thus the product vanishes in integrated expectation by interpolation
and Cauchy--Schwarz. The concatenated square is the average
of the separate squares of the errors. Apply this to both tensors
and use Cauchy--Schwarz for the quadratic expressions. The same
proof with two whole sides gives the replacement averaged over
all ordered block pairs, including the diagonal.

\paragraph{Insertion and rescaling.}
Uniformly on bounded families,
$|G_{m+1}-G_m|\le C/m$. Indeed cut all $J$ edges at the extra
block and then rescale the remaining $J$ weight from
$\lambda m/(m+1)$ to $\lambda$. Both steps cost $O(1/m)$
by \eqref{mx8:C} and the energy bound, and the extra isolated
pressure is bounded. Consequently all these intermediate bulk
systems have the same limiting common probe segments even under
bounded field changes on the extra block alone.
Lemma~\ref{sg8:path} identifies the same profile $p$ and gives
bulk concentration. The adjacent sequences $m\pm1$ also have
the same limits.

Interpolate from the full $(m+1)$ system to the cut system as
in Theorem~\ref{mx8:cavity}, with the extra block alone selected.
The averaged replacement supplies exactly the required tensor
estimate. The self edge in the $J$ part has weight
$\lambda/(m+1)$ and is negligible even after multiplying the
pressure change by $m+1$.
With $G_m^{[c]}$ the bulk pressure at signal $(1-\lambda)I+cJ$,
integration of the cancellation gives
\[
 (m+1)G_{m+1}(y)
   = mG_m^{[\lambda m/(m+1)]}(y)
         + f_n(y+\lambda Ap)+o(1).
\]
The same cancellation holds for an extra-block probe $h$,
changing the last term to $f_n(y+\lambda Ap+h)$.
At $h=0$ exchangeability identifies the extra-block expected
profile with the common pressure gradient before cutting,
which tends to $p$. Applying \eqref{mx8:lower} (one sign suffices:
a quadratic lower support at a point where $f_n$ is differentiable
fixes the gradient) and using differentiability of $f_n$ proves
\eqref{mx8:stationary}.

Over $c\in[\lambda m/(m+1),\lambda]$, the averaged tensor estimate
and bulk concentration give the finite-depth derivative in $c$
equal to $\langle p,Ap\rangle/2+o(1)$ uniformly by \eqref{mx8:C}.
Indeed each sequence of such $c$ has the same limiting probe segments.
Integration and multiplication by $m$ give the correction
$-\lambda\langle p,Ap\rangle/2$ in \eqref{mx8:add}.
Shifting $m$ down by one gives the backward formula.

\paragraph{Selecting an upper limit.}
Choose centers $M\to\infty$ with $G_M(y)\to G^+(y)$ and maximize
$G_m(y)-\epsilon|\log(m/M)|$ over positive integers $m$, where
$\epsilon\downarrow0$ with $\epsilon\log M\to\infty$.
Any maximizers tend to infinity by boundedness, and their values
$G_m(y)$ tend to $G^+(y)$. Extract a locally uniform limit $G$
using the field modulus. It touches $G^+$ from below at $y$.
On each coordinate segment semiconvexity of $G$ orders its left
and right derivatives, so both equal the derivative of $G^+$
whenever the latter exists. Thus \eqref{mx8:stationary} holds.
Maximality gives $m(G_{m+1}-G_m)\le O(\epsilon)$ and
$m(G_m-G_{m-1})\ge-O(\epsilon)$ at $y$.
The two increment limits force \eqref{mx8:uppervalue}.

\paragraph{Bounds on both limits.}
Use product laws in arbitrarily small boxes about $y$ retaining
at least half of each positive dyadic atom, as in
Section~\ref{mx8:model}. Almost every point of each box is a
coordinate differentiability point of $G^+$, by its Lipschitz
bound. Thus solutions exist there and, by the stated compactness
and continuity as the boxes shrink, at $y$. For any $\eta>0$
take a box so small that all admissible solution values there
lie in the closed interval from the minimum at $y$ minus $\eta$
to the maximum at $y$ plus $\eta$. Otherwise compactness again
gives a violating solution at $y$.

On this box the integral of the distance of the forward
increment to that interval tends to zero under the product law.
Indeed every subsequence has a further subsequence with a
limiting pressure on the field family. Apply \eqref{mx8:add}
at almost every point and dominated convergence, using the
uniform increment bound. By averaging the increments from size
one to size $m-1$, the same integral assertion holds for $G_m$
by convexity of distance to the interval and boundedness of $G_1$.
The field modulus bounds the difference from $G_m(y)$ uniformly
by a quantity tending to zero as the box shrinks. Letting the
box shrink and then $\eta\downarrow0$ proves the bounds.
\end{proof}

These are critical value constraints. The estimates give neither
uniqueness of the stationary profile nor a rule selecting one value
when different stationary profiles yield different pressures.
\section{An interval of critical values is necessary}\label{bl9:sec}

We work first with a fixed inner block size $n$. The distinction
between oscillation over a bounded multiplier and an arbitrarily
slow descent matters here. A descent of the second kind can be
invisible in every limit obtained by rescaling dimension by a fixed
factor.

Use the forward and backward increment formulas of Theorem~\ref{mx8:fixedth}. Fix the data of
that theorem, including $0<\theta<1$ and $0\le\lambda\le1$.
Denote the depth limit at $m$ blocks by $G_m(y)$ and the isolated
pressure by $f_n$. Use the signed profiles and the operator $A$
of \eqref{mx8:A}. With the terminal convention there, write
\[
 q=y+\lambda A p,\qquad
 V(y,p)=f_n(q)-\tfrac\lambda2\langle p,Ap\rangle,\qquad
 \mathcal C(y)=\{V(y,p):p=\nabla f_n(q),\ p\text{ admissible}\}.
\]
Admissibility uses the compact bounds of Theorem~\ref{mx8:fixedth},
chosen on the entire bounded family in use. In particular
$\mathcal C(y)$ is compact for fields with positive definite
atoms at all positive dyadics, by the continuity in that theorem.

In any small neighborhood of a bounded common field we may
add independent positive definite atoms at each positive dyadic
and on each side. At generation $j$ (odd multiples of $2^{-j}$,
with $1$ at generation zero) take boxes of side comparable to
\[
                    d_j=c\,2^{-j}(1+j)^{-2}
\]
in the three matrix coordinates, with smallest eigenvalue
at least $d_j$. Take the uniform product law. The sum of all
the sizes is $O(c)$.

\begin{theorem}\label{bl9:main}
With $n,k,u_1,u_2,\theta,\lambda$ fixed as in Theorem~\ref{mx8:fixedth},
if $G_m$ fails to converge at some bounded field, then on
arbitrarily small product boxes of this kind nearby,
$\mathcal C(y)$ contains a common interval of positive length
for almost every $y$. 
\end{theorem}

\begin{proof}
The bounds in Sections~\ref{mx8:model} and~\ref{mx8:fixed} give uniform boundedness, uniform field continuity
and $|G_{m+1}-G_m|\le C/m$. Limits of
\[
 U_j(\tau,y)=\tau G_{\lfloor m_j\tau\rfloor}(y)
\]
therefore exist on subsequences, locally uniformly for
$\tau>0$ and uniformly on bounded monotone field families in
the integral metric with separate terminal value. For this
assertion interpolate linearly between mesh points, changing
the functions by $o(1)$ on compact positive intervals. Each
limit $U$ has $|U(\tau,y)|\le C\tau$.

Suppose first that a limit fails convexity in $\tau$ at some
field. Then there exist $0<a<b$, a bounded open interval $I$
of slopes and a neighborhood in the fields on which
\begin{equation}\label{bl9:envelope}
 M(z,y)=\max_{a\le\tau\le b}\{U(\tau,y)-z\tau\},\qquad z\in I,
\end{equation}
strictly exceeds both endpoint values. Indeed choose the slope
of a chord lying strictly below the graph at an interior point,
then use continuity. We localize this argument as follows.
If we require the boxes near a specified field with a bounded
multiplier drop, use a scale limit retaining that drop.
Convexity would make $U(\tau,y)/\tau$ nondecreasing because
$U(0,y)=0$. Thus this case applies right at that field.

Choose the small product boxes in this neighborhood.
At almost every $(z,y)$, $M$ has all dyadic coordinate derivatives
and a slope derivative by uniform Lipschitz bounds in each
variable. Choose a maximizing integer $k_j$ for
$k(G_k(y)-z)$ over $a m_j\le k\le b m_j$.
On a subsequence $k_j/m_j\to\tau$ with $\tau$ an interior
maximizer. The function $U(\tau,\cdot)-z\tau$ touches $M$
from below. Its semiconvexity along each field coordinate
implies differentiability there, with matching derivatives.
The field limit of $G_{k_j}$ thus has profile
$p=M_y/\tau$ in the sense of dyadic directional tests.
By Theorem~\ref{mx8:fixedth} the profile solves the stationary equation, and both
adjacent increments of $kG_k$ tend to $V(y,p)$. At a maximizing
integer the forward increment is at most $z$ and the backward
increment is at least $z$. Consequently
\begin{equation}\label{bl9:slope}
                     V(y,p)=z .
\end{equation}
Fubini and compactness of $\mathcal C(y)$ give the interval.

For the remaining case fix a field of nonconvergence.
If some scale limit there is nonconvex use the first argument.
We can also apply it at any nonconvexity point arbitrarily
close to that field. Otherwise take a neighborhood where all
scale limits are convex in $\tau$. Choose $m_j\to\infty$,
$N_j>m_j$ and constants $l<h$ so that $G_{m_j}>h$ and
$G_{N_j}<l$ uniformly on a smaller product box. On this compact
box form the tail maxima
\[
       g_{j,k}(y)=\max_{k\le i\le N_j}G_i(y),\qquad
                     m_j\le k\le N_j .
\]
At a fixed central field in the box these values drop in steps of
size at most $C/m_j$. Alternatively, to retain all their values
at all fields, take a subsequential Hausdorff limit of the finite
sets of functions in the uniform norm. Such a limit exists
since the functions belong to a common compact set by
equicontinuity. It is connected, because the successive
uniform distances are at most $C/m_j$ and two disjoint compact
pieces would have positive separation.

Choose a countable dense family of members $g$ of this limit.
Almost surely in $y$ they all have every dyadic coordinate
derivative. For any of them with $g(y)>l$, take a defining
sequence of tail maxima and an attaining index $i_j$ at $y$.
It is strictly below $N_j$ for large $j$. Extract a scale limit
with centers $i_j$. Its section $U(1,\cdot)$ touches $g$
from below, so the dyadic derivatives agree as before. The
forward increment limit gives $V(y,p)\le g(y)$.
For every fixed $\tau>1$ sufficiently close to one we also have
$\lfloor\tau i_j\rfloor\le N_j$ eventually, by the gap above
$l$ and the consecutive difference bound. Hence
$U(\tau,y)/\tau\le g(y)$. Convexity gives the reverse inequality
and forces $U(\tau,y)=\tau g(y)$ locally to the right.
In fact convexity and $U(0,y)=0$ then force this equality on
$[0,1]$ as well.

To identify the adjacent increment on this linear stretch,
observe that $U(\tau,\cdot)/\tau$ also touches $g$ from below
for every such fixed $\tau>1$. Hence it has the same profile
$p$ at $y$. This works along every sequence of indices
with ratio to $i_j$ tending to any point of a closed subinterval
of the stretch to the right of one. By Theorem~\ref{mx8:fixedth} the increments
converge uniformly there to $V(y,p)$, by the sequential
criterion. Summing and dividing by the number of increments
gives $V(y,p)=g(y)$. The values of the countable family are
dense in a connected set containing $[l,h]$ at every $y$.
Closure gives $[l,h]\subseteq\mathcal C(y)$ almost surely.
\end{proof}

\subsection{A cubic estimate at fixed inner size}

Use the $L^p$ norms of the matrix paths with Lebesgue measure
below the terminal level and a unit atom there, summing over
both sides. Constants in this subsection can depend on $n$.

\begin{lemma}\label{bl9:cubic}
For two admissible stationary profiles $p,p'$ at the same
positive-atom field,
\[
             |V(y,p')-V(y,p)|\le C_n\|p'-p\|_3^3 .
\]
\end{lemma}
The proof rests on the following bound on derivatives in the
cumulative coordinates; it is also used in Section~\ref{reg9:sec}.

\begin{lemma}[Weights of cumulative derivatives]\label{bl9:weights}
Take the isolated block of $n$ sites with signal weight $1-\lambda$ at dyadic
depth $L$, with the powers $b_l=\theta+(1-\theta)l/L$, $0\le l\le L$, and
$\omega=(1-\theta)/L$. Regard its normalized pressure $f=f_{n,L}$ as a function
of the cumulative matrices $y_1,\dots,y_L$ (repeated on the sites of each side,
$y_0=0$) on the open set where all increments $y_l-y_{l-1}$ are positive
definite and $\|y_L\|\le Y$. Write $\partial_i$ for the derivative in $y_i$ in a
symmetric direction of norm at most one. For a list of indices in
$\{1,\dots,L\}$ let $\varpi$ be $\omega^d$, where $d$ is the number of distinct
entries of the list that lie in $\{1,\dots,L-1\}$. Then
\begin{equation}\label{bl9:weightbound}
 |\partial_i f|\le C\varpi(i),\qquad
 |\partial_i\partial_j f|\le C\varpi(i,j),\qquad
 |\partial_i\partial_j\partial_k f|\le C\varpi(i,j,k),
\end{equation}
where $C$ depends only on $n,\theta,s,r,\lambda$, the tie and slack bounds and
$Y$; it depends neither on $L$ nor on the indices nor on any lower bound of the
increments.
\end{lemma}

\begin{proof}
\emph{Path law.} Write $X_l$ for the field vector of the block after $l$
increments ($X_0=0$), $\xi_l=(g,X_l)$ with $g$ the signal of the block,
$\sigma$ for the terminal configuration, $F_l$ for the conditional log
integrals of Section~\ref{mx8:model}, $m_l=\nabla F_l(\xi_l)$,
$K_l=\nabla^2F_l(\xi_l)$, and $p=\nabla_{X_L}H$, the terminal vector
$(x,w)$. The derivative of $p$ in the terminal field is a constant matrix,
denoted $Dp$ ($-s^{-2}$ on the score coordinates, zero otherwise). Put
$\omega_l=b_{l+1}-b_l=\omega$ for $0\le l<L$. By \eqref{mx8:density} with one
block, the law of $(g,X_1,\dots,X_L,\sigma)$ has the density
\begin{equation}\label{bl9:rho}
 \rho=\exp\Big(H-\theta nf-\sum_{l=0}^{L-1}\omega_lF_l(\xi_l)\Big)
\end{equation}
relative to the law of $g$, the Gaussian path with
$\operatorname{Cov}(X_a,X_b)=2[y_{a\wedge b}]$, and $\mu$. Let $\mathcal F_l$
be generated by $\xi_0,\dots,\xi_l$. Given $\mathcal F_l$ the future depends on
$\xi_l$ only, with density
$\exp(H-b_{l+1}F_l(\xi_l)-\sum_{r=l+1}^{L-1}\omega_rF_r(\xi_r))$ relative to
the Gaussian increments after level $l$ and $\mu$; in particular
$m_l=\mathbb E[p\mid\mathcal F_l]$ and $\sum_{r=l+1}^{L-1}\omega_r=1-b_{l+1}$.
For $l<L$ the function $F_l$ depends on $y$ only through $y_l,\dots,y_L$. All
differentiations under the integral below are justified as in
Section~\ref{mx8:model} (paragraph following \eqref{mx8:C}): at fixed depth
every function involved is smooth with polynomial growth and every variable
has Gaussian tails given the prefix.

\emph{(T1) Translation rule.} For $0\le l\le L$ let $D_{\ge l}$ be the
derivative along a common translation of $X_l,\dots,X_L$. For a smooth variable
$Z$ of polynomial growth,
\[
 D_{\ge l}\,\mathbb E[Z\mid\mathcal F_l]
 =\mathbb E[D_{\ge l}Z\mid\mathcal F_l]
 +\operatorname{Cov}\Big(Z,\;p-\sum_{r=l+1}^{L-1}\omega_rm_r\ \Big|\ \mathcal F_l\Big).
\]
Indeed translate $X_l$ and the whole future by a vector $e$; the Gaussian
increments after $l$ do not change, and the logarithm of the conditional
density changes by the derivative of
$H-b_{l+1}F_l(\xi_l)-\sum_{r>l}\omega_rF_r(\xi_r)$. The term
$-b_{l+1}m_l$ equals minus the conditional mean of $p-\sum_{r>l}\omega_rm_r$,
which gives the covariance. In particular
$K_l=\mathbb E[Dp\mid\mathcal F_l]
+\operatorname{Cov}(p,p-\sum_{r>l}\omega_rm_r\mid\mathcal F_l)$.
For $l'<l$ a derivative in $X_{l'}$ alone of $\mathbb E[Z\mid\mathcal F_l]$
is $\mathbb E[\nabla_{X_{l'}}Z\mid\mathcal F_l]$.

\emph{(T2) Covariance rule.} Fix $1\le j\le L-1$ and a direction $\Xi$, and put
$\mu_j=m_j^{\top}[\Xi]m_j$, $\nu_l=\mathbb E[\mu_j\mid\mathcal F_l]$ ($l\le j$),
\[
 \Lambda_j=\theta\,\mathbb E\mu_j+\sum_{l=0}^{j-1}\omega_l\nu_l
 +(2b_{j+1}-b_j)\mu_j
 -2m_j^{\top}[\Xi]\Big(p-\sum_{r=j+1}^{L-1}\omega_rm_r\Big).
\]
Then $\mathbb E\Lambda_j=0$, and for every smooth variable $Z$ of polynomial
growth that is a function of $(\xi_l)_{l\ne j}$ and $\sigma$ of a form not
depending on $y$,
\begin{equation}\label{bl9:covrule}
 \partial_j\,\mathbb E Z=\omega\,
 \mathbb E\big[Z\Lambda_j-2m_j^{\top}[\Xi]D_{\ge j+1}Z\big].
\end{equation}
First the functions. Since $F_j=b_{j+1}^{-1}\log$ of the Gaussian convolution
of $e^{b_{j+1}F_{j+1}}$ with covariance $2[y_{j+1}-y_j]$, and the derivative of
a Gaussian convolution in its covariance $2[\Xi]$ is $[\Xi]:\nabla^2$,
$\partial_jF_j=-([\Xi]:\nabla^2F_j+b_{j+1}\nabla F_j^{\top}[\Xi]\nabla F_j)$.
In the same way, with the covariance $2[y_j-y_{j-1}]$ of the previous step,
$\partial_jF_{j-1}=\mathbb E[[\Xi]:K_j+b_j\mu_j+\partial_jF_j\mid\xi_{j-1}]
=-\omega\nu_{j-1}$, and, through the log moments, $\partial_jF_l=-\omega\nu_l$
for all $l<j$ and $n\partial_jf=-\omega\mathbb E\mu_j$ (this is
\eqref{mx8:y}); $F_l$ for $l>j$ does not depend on $y_j$. Hence the functions
in \eqref{bl9:rho} change the logarithm of $\rho$ by
$\omega(\theta\mathbb E\mu_j+\sum_{l<j}\omega_l\nu_l+[\Xi]:K_j+b_{j+1}\mu_j)$.
Next the Gaussian reference law: only the covariances
$\operatorname{Cov}(X_a,X_b)$ with $a\wedge b=j$ change, so by the Gaussian
covariance rule the change of $\mathbb E Z$ is the reference expectation of
$\nabla_j^{\top}[\Xi]\nabla_j(Z\rho)+2\nabla_j^{\top}[\Xi]D_{\ge j+1}(Z\rho)$,
$\nabla_j$ the gradient in $X_j$. Since $Z$ does not depend on $X_j$ and $X_j$
enters $\log\rho$ only through $-\omega F_j(\xi_j)$,
$\nabla_j(Z\rho)=-\omega m_jZ\rho$, and with
$D_{\ge j+1}\log\rho=p-\sum_{r>j}\omega_rm_r$ this part equals
$-\omega\mathbb E[([\Xi]:K_j-\omega\mu_j)Z+2m_j^{\top}[\Xi]D_{\ge j+1}Z
+2Zm_j^{\top}[\Xi](p-\sum_{r>j}\omega_rm_r)]$. Adding the two parts, the terms in
$K_j$ cancel and \eqref{bl9:covrule} follows, since
$b_{j+1}+\omega=2b_{j+1}-b_j$. Taking $Z=1$ gives $\mathbb E\Lambda_j=0$; this
is also direct, because $\mathbb E[m_j^{\top}[\Xi]m_r]=\mathbb E\mu_j$ for
$r\ge j$ and $\theta+\sum_{l<j}\omega_l=b_j$.
The same proof, with the conditional density given $\mathcal F_l$ and
$\operatorname{Cov}(X_a-X_l,X_b-X_l)=2[y_{a\wedge b}-y_l]$, gives for $l<j$
and $Z$ as above
\begin{equation}\label{bl9:covrulecond}
 \partial_j\,\mathbb E[Z\mid\mathcal F_l]=\omega\,
 \mathbb E\big[Z\Lambda^{(l)}_j-2m_j^{\top}[\Xi]D_{\ge j+1}Z\mid\mathcal F_l\big],
\end{equation}
where $\Lambda_j^{(l)}$ is $\Lambda_j$ with
$\theta\mathbb E\mu_j+\sum_{l'<j}\omega_{l'}\nu_{l'}$ replaced by
$b_{l+1}\nu_l+\sum_{l<l'<j}\omega_{l'}\nu_{l'}$; it has conditional mean zero.
For $l>j$ the conditional law of the future given $\mathcal F_l$ does not
depend on $y_j$.

\emph{(T3) Anchored derivatives.} For any $j\in\{1,\dots,L\}$ and any smooth
$Z$ of polynomial growth, the same two computations without the assumption
that $Z$ avoids $X_j$ express $\partial_j\mathbb E Z$ as $\mathbb E Z^\sharp$,
where $Z^\sharp$ is a polynomial, with universal coefficients, in
$Z,\nabla_jZ,\nabla_j^2Z,D_{\ge j+1}\nabla_jZ$ and in
$m_j,K_j,p,Dp,\mu_j,\nu_l$ and $\sum_{r>j}\omega_rm_r$, with no factor
$\omega$ required; more precisely $Z^\sharp$ is a sum of products of terms in the sense below, of
bounded size, together with the constants $\mathbb E\mu_j$; constants of this kind
are differentiated by the product rule, each factor by the derivative rule below;
for $j=L$, $\nabla_L\log\rho=p$ and $D_{\ge L+1}=0$.
The conditional version for $\mathbb E[Z\mid\mathcal F_j]$, whose future law
depends on $y_j$ through the covariance $2[y_{a\wedge b}-y_j]$, is the same.

\emph{Terms.} Call \emph{term} every variable obtained from the atoms $1$,
the coordinates of $p$ and the entries of $Dp$ by finitely many of the
following operations: sums and products; $Z\mapsto\mathbb E[Z\mid\mathcal F_l]$;
and $\omega$-sums $\sum_{r\in I}\omega_rZ^{(r)}$ over a set
$I\subset\{0,\dots,L-1\}$ of a family of terms built by one common scheme. The
\emph{size} of a term is the number of operations in its scheme; its
\emph{anchors} are the levels $l\notin\{0,L\}$ of its conditional expectations
that are not summation indices. By (T1), $m_l$, $K_l$ and every spatial
derivative of $F_l$ at $\xi_l$ are terms anchored at $l$, and translations
$D_{\ge l}$, $\nabla_l$ of a term of size $N$ are sums of at most $c(N)$ terms
of size at most $c(N)$. By the Markov property, a term none of whose anchors
or summation indices equals $j$ is a function of $(\xi_l)_{l\ne j}$ and
$\sigma$.

\emph{Moments.} For every $N$ and $q$ there is $C(N,q)$ with
$\mathbb E|Z|^q\le C(N,q)$ for all terms of size at most $N$. Indeed
$\mathbb E|p|^q\le C_q$ by Lemma~\ref{mx8:energy} with one block (at fixed
$n$, $\|x\|=\sqrt n$ on each side), products are handled by H\"older's
inequality, conditional expectations by Jensen's inequality, and
$\|\sum_{r\in I}\omega_rZ^{(r)}\|_q\le\sup_r\|Z^{(r)}\|_q$ because
$\omega_r\ge0$ and $\sum_r\omega_r\le1$.

\emph{Derivative rule.} Let $Z$ be a term of size $N$ with anchors $S$, and
$1\le j\le L$. Then $\partial_j\mathbb EZ=\kappa_j\mathbb EZ'$, where $Z'$ is a
sum of at most $c(N)$ terms of size at most $c(N)$ with anchors in
$S\cup\{j\}$, and $\kappa_j=\omega$ if $j<L$ and $j\notin S$, $\kappa_j=1$
otherwise. To see this expand all products of $\omega$-sums, so that
$\mathbb E Z$ is a sum over tuples of summation indices of products of
weights $\omega_r$ and expectations of terms with fixed indices. Tuples
containing $j$ already carry a weight $\omega$, and their derivative is
covered by (T3). For the other tuples, if $j<L$ and $j\notin S$, the variable
does not depend on $X_j$; differentiate $\mathbb E[\,\cdot\,]$ by
\eqref{bl9:covrule} for the law with all conditional expectations frozen as
functions, plus, by the chain rule, the derivatives of the functions
$\mathbb E[Z_a\mid\mathcal F_{l_a}]$ appearing in it. For $l_a<j$ that
derivative is \eqref{bl9:covrulecond} plus, recursively, the derivatives of the
inner conditional expectations, each with a factor $\omega$; for $l_a>j$ only
the inner ones contribute. Every piece carries $\omega$ and is a term with the
stated bounds. If $j\in S$ or $j=L$, use (T3) and its conditional version
instead. Reassembling the sums over the indices gives $\omega$-sums again.

\emph{Conclusion.} By \eqref{mx8:y}, $n\partial_kf=-\omega\mathbb E\mu_k$ for
$k<L$ and $n\partial_Lf=\mathbb E[p^{\top}[\Xi]p+[\Xi]:Dp]$; these are
expectations of terms of bounded size with anchors $\{k\}$, respectively none.
Two applications of the derivative rule give \eqref{bl9:weightbound}: a new
factor $\omega$ appears exactly for each prefix index not already among the
anchors, and the moment bound controls the expectations.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{bl9:cubic}]
It suffices to prove a uniform bound on the third derivative of
the isolated pressure on a cumulative covariance segment $q+t h$
at finite depth $L$, namely
\begin{equation}\label{bl9:third}
      |\partial_t^3 f_{n,L}|\le C_n
              \left(|h_L|^3+\sum_{i=1}^{L-1}\omega |h_i|^3\right),
                  \qquad \omega=(1-\theta)/L .
\end{equation}
Use the same terminal extension throughout. Write
$\partial_t^3f_{n,L}=\sum_{i,j,k=1}^{L}h_ih_jh_k\,T_{ijk}$ with
$T_{ijk}$ the third derivatives in the cumulative coordinates, so that
$|T_{ijk}|\le C\varpi(i,j,k)$ by Lemma~\ref{bl9:weights}. Put
$A=|h_L|^3+\sum_{i<L}\omega|h_i|^3$ and use $\omega L\le1$, so that
$\sum_{i<L}\omega|h_i|\le A^{1/3}$ and $\sum_{i<L}\omega|h_i|^2\le A^{2/3}$ by
H\"older's inequality. Sort the triples by the pattern of coincidences and
by how many entries equal $L$. All three equal to $L$ give $|h_L|^3$.
Two equal to $L$ give at most
$3|h_L|^2\sum_i\omega|h_i|\le3|h_L|^2A^{1/3}\le3A$. One equal to $L$ gives at
most $3|h_L|(\sum_i\omega|h_i|^2+(\sum_i\omega|h_i|)^2)\le6|h_L|A^{2/3}\le6A$.
None equal to $L$ gives
$\sum_i\omega|h_i|^3+3\sum_i\omega|h_i|^2\sum_j\omega|h_j|
+(\sum_i\omega|h_i|)^3\le5A$. Hence \eqref{bl9:third} holds with
$C_n=27C$. At finite depth the derivatives exist because the sampled
increments are positive definite; for singular segments use approximation
with strictly positive increments and continuity.

Apply the trapezoid estimate to the first derivative on the
segment between $y+\lambda Ap$ and $y+\lambda Ap'$.
Pass to the dyadic limit by Theorem~\ref{mx8:fixedth}, using convergence
of the isolated gradients at both endpoints and bounded
variation of the sampled paths. The averaged endpoint term
is $\lambda\langle p+p',A(p'-p)\rangle/2$, exactly the
difference of the quadratic corrections. The operator $A$
is bounded on $L^3$, proving the claim.
\end{proof}

\paragraph{Derivatives at fixed depth.}\label{bl9:fixeddepth}
We record two facts about the isolated block at finite depth that
are used in Sections~\ref{reg9:sec} and~\ref{trace:sec}.
Write $F_i$ for the unnormalized conditional log pressure
at the game and cumulative field $Y_i$, $m_i=\nabla F_i$,
$K_i=\nabla^2 F_i$, where these gradients are in the current
field. Contract a site matrix with the corresponding repeated
block matrix on all its sites. Use $R_i=m_i m_i^\top$ for
$i<L$, and $R_L=p_{\rm site}p_{\rm site}^\top-s^{-2}E_{22}$
with the repeated Hessian convention, where $p_{\rm site}$
is the full terminal vector before taking any conditional
mean. For a direction $h=(h_1,\dots,h_L)$ in the cumulative
coordinates, $h_0=0$, and $i<L$, direct Gaussian differentiation gives
\[
 \dot F_i=-(K_i+b_{i+1}m_i m_i^\top):h_i
       +E_i\left[R_L:h_L-\omega\sum_{j=i+1}^{L-1}R_j:h_j\right].
\]
Here a dot holds the current cumulative field fixed and $E_i$
uses the future tilted path. Indeed the coefficient of the
increment $h_j-h_{j-1}$ is the conditional mean of
$K_{j-1}+b_j m_{j-1}m_{j-1}^\top$. The Hessian recursion
telescopes these terms using $b_{j+1}-b_j=\omega$ and
$b_L=1$. At the root before drawing the game the normalized
derivative is $n^{-1}$ times the unconditional mean of the
bracket with $i=0$. This is also the computation of step (T2) in the proof of
Lemma~\ref{bl9:weights}.

Every fixed positive order of spatial derivative of $F_i$ has
bounded moments of all fixed orders under the tilted path,
uniformly in $i,L$. For order one use conditional Jensen and
Lemma~\ref{mx8:energy}. For the induction, shift the current
field and all later fields by the same vector. The conditional
log density relative to future increments and the terminal
measure is
\[
 H-b_{i+1}F_i-\omega\sum_{j=i+1}^{L-1}F_j .
\]
Differentiate $m_i=E_i p_{\rm site}$ repeatedly. A derivative
of order $a$ uses only derivatives through order $a$ of the
displayed log density, and hence gives the bound at order
$a+1$ for $F_i$ by conditional Jensen, H\"older and the bounded
sum of coefficients. The terminal $F_L$ follows by ordinary
log integration.
\section{Where a critical interval can occur}\label{reg9:sec}

We next rule out an interval made entirely of regular solutions.
The test only concerns a finite-size isolated system. The Hessian
of its pressure on paths has two parts. A matrix at each time
measures the immediate response to that level's field. All
remaining terms form a compact operator. We will need invertibility
only for the immediate part. Degeneracy in finitely many global
directions is allowed.

Use the real Hilbert space $\mathcal H$ of square-integrable pairs
of symmetric two-by-two paths, including the terminal values as
separate atoms. Its norm uses the trace pairing. In the notation of
\eqref{mx8:A} put $a=-(1-\theta)$ on the prefix, $a_*=1$ and
\[
   (Ap)_i=\frac{t^2}{2a}\mathcal L(p_{3-i}),\qquad
   \mathcal L(B)=
     \begin{pmatrix}B_{22}&r B_{12}\\r B_{12}&B_{11}\end{pmatrix}.
\]
Here $\mathcal L$ is applied to a single matrix at one time.
For $q$ as in the preceding section, put $P(q)=\nabla f_n(q)$
and $\mathcal D(q)=q-\lambda A P(q)$. A stationary solution
is specified by $\mathcal D(q)=y$ with the admissibility conditions
of Theorem~\ref{mx8:fixedth}. We allow the fixed terminal correction
of Section~\ref{mx8:model}. All estimates are on bounded sets at fixed $n,s,\theta$.

For a pair of site matrices $h$ use $[h]$ for their repetition on
the corresponding $n$ sites per side. For a matrix on these sites
define $[K]_{\rm av}$ by
$\langle [K]_{\rm av},h\rangle=n^{-1}\operatorname{tr}(K[h])$.
In the isolated tilted system at dyadic depth $L$ write $K_l$
for the spatial Hessian of $F_l$ used in the paragraph \emph{Derivatives at fixed depth} of Section~\ref{bl9:fixeddepth}.
For $0<l<L$ define the six-dimensional linear map
\[
     B_{q,L}(l) h=2a\,\mathbb E [K_l[h]K_l]_{\rm av}.
\]
Sample the cumulative path as before and make this function
constant on each depth cell, zero on the first. Denote the weak
star limit in $L^\infty$ by $B_q$. The proof below verifies its
existence and independence of subsequences.

\begin{theorem}[A necessary singularity]\label{reg9:th}
Fix any countable set $\mathsf J\subset(0,1)$ including the interior
dyadics. For almost every probe in the product boxes of
Theorem~\ref{bl9:main}, at most countably many admissible stationary
solutions (Theorem~\ref{mx8:fixedth}) have both of the following properties.
\begin{enumerate}
\item All interior jumps of $q$ are in $\mathsf J$.
\item With $A$ acting pointwise on the prefix,
\begin{equation}\label{reg9:gap}
 \mathop{\rm ess\,inf}_{0<v<1}
       s_{\min}\big(I-\lambda A B_q(v)\big)>0 .
\end{equation}
\end{enumerate}
Here $s_{\min}$ is the least singular value. In particular a
dimension gap in Corollary~\ref{bal9:osc} requires an interval
of critical values for which, except for a countable subset,
\emph{every} realizing solution either jumps outside $\mathsf J$ or fails
\eqref{reg9:gap}. The countable set must be chosen before the
generic probe. No simultaneous assertion over all such sets is
intended.
\end{theorem}

\subsection{The isolated Hessian}
We give details since the finite-dimensionality of the site vector
alone would not justify differentiating an infinite path equation.

\begin{lemma}\label{reg9:hess}
At paths with the specified positive atoms there is a bounded
self-adjoint operator $D_q$ on $\mathcal H$ such that
\[
  D_q=B_q+\mathcal K_q,\qquad \mathcal K_q\ \text{compact},
\]
where the multiplication part is zero at the terminal coordinate.
For any three such paths $q_0,q_1,q_2$ in a common bounded family,
\begin{align}
 &\|P(q_2)-P(q_1)-D_{q_0}(q_2-q_1)\|_2 \notag\\
 &\hspace{12mm}\le C\max_{i=1,2}\|q_i-q_0\|_\infty
                  \|q_2-q_1\|_2 .\label{reg9:diff}
\end{align}
The infinity norm includes the terminal entry.
\end{lemma}

\begin{proof}
First work at finite depth with the normalized discrete Hilbert
pairing, prefix weight $1/L$ and terminal weight one. We identify
explicitly the terms proportional to the change $h_l$ at the
point of observation. Denote
$W(h)=|h_L|+\sum_{j=1}^{L-1}\omega |h_j|$.
At $0<l<L$, differentiate $\mathbb E m_lm_l^\top$ using the
joint density \eqref{bl9:rho}. Here $m_l$ is the full
spatial gradient. Write $H=[h_l]$ temporarily.

The explicit derivative of $m_l$ with the field held fixed is
\[
 -\nabla(K_l:H)-2 b_{l+1} K_l H m_l+\mathcal R_l,
 \qquad \|\mathcal R_l\|_{L^p}\le C_p W(h).
\]
This follows by differentiating the conditional bracket of
the paragraph \emph{Derivatives at fixed depth} of Section~\ref{bl9:fixeddepth}. When the Gaussian covariance derivative hits only the
two factors of $m_l m_l^\top$, it gives
\[
 \nabla(K_l:H)m_l^\top+
 m_l\nabla(K_l:H)^\top+2K_l H K_l .
\]
For the two cross derivatives with the log density use
\[
 \sum_{j\ge l}\nabla_{Y_j}\log(\text{tilted density})
   =p_{\rm site}-\omega\sum_{j=l}^{L-1}m_j .
\]
The density here is relative to the untilted Gaussian and
reference measures, with the terminal configuration retained.
Conditionally at $l$ this sum has expectation $b_l m_l$.
Terms $j<l$ cost $O(W(h))$ after expectation, since they carry
$\omega h_j$. Thus the cross derivatives contribute
$2b_l(K_l H m_lm_l^\top+m_lm_l^\top H K_l)$ up to that error.
The difference $b_{l+1}-b_l=\omega$ is absorbed into the error.
All terms hitting only the density cost $O(W(h))$ as well.
Indeed an explicit derivative of $F_j$ carries its density
weight and is bounded in every fixed moment norm by
$C(|h_j|+W(h))$. In the Gaussian second derivative on the
density, two different indices carry the product of their weights,
and a repeated index carries at least one weight. The smaller
index supplies the covariance change. Summing proves the bound.

It follows after normalization that the prefix derivative is
$B_{q,L}(l)h_l$ plus an error bounded by $CW(h)$. At the terminal
atom the whole derivative is bounded by $CW(h)$ by the same rules,
since the terminal weight is one. All the derivative assertions
are linear in the directions. Thus the discrete Hessian is the
displayed multiplication plus an integral operator with uniformly
bounded matrix kernel. Indeed, test the error on one coordinate at one
index divided by its integration weight. The multiplication is
uniformly bounded by the fixed-$n$ spatial moment estimates.

We also need the following mixed version of \eqref{bl9:third}, in the
normalized pairing with prefix weight $1/L$ and terminal weight one:
\[
 |D^3f_{n,L}(h,k,l)|\le C\|h\|_\infty\|k\|_2\|l\|_2 .
\]
By Lemma~\ref{bl9:weights},
$|D^3f_{n,L}(h,k,l)|\le C\sum_{a,b,c}\varpi(a,b,c)|h_a||k_b||l_c|$.
Bound every $|h_a|$ by $\|h\|_\infty$ and use
$\omega\sum_{b<L}|k_b|\le(1-\theta)(L^{-1}\sum_{b<L}|k_b|^2)^{1/2}$ and
$\omega\sum_{b<L}|k_b||l_b|\le(1-\theta)L^{-1}\sum_{b<L}|k_b||l_b|$.
When $a,b,c$ are distinct prefix indices the sum is at most
$(1-\theta)\|h\|_\infty(\omega\sum|k_b|)(\omega\sum|l_c|)$; when $b=c\ne a$
it is at most $(1-\theta)\|h\|_\infty\,\omega\sum_b|k_b||l_b|$; the patterns
$a=b\ne c$, $a=c\ne b$, $a=b=c$ and those containing the terminal index are
bounded in the same way. Cauchy--Schwarz gives the claim, uniformly in
depth. At each finite depth we can differentiate in arbitrary symmetric
directions locally because the sampled increments are positive definite. At
the terminal step fix the same enlarged $xx$ variance throughout.

Embed the operators as step kernels and multiplication maps.
When testing on continuous functions or fixed dyadic step functions,
the distinction between step projection and identity in the
multiplication term vanishes in the limit. Take weak star
subsequences of the bounded multiplication coefficients and
bounded kernels. The latter give a Hilbert--Schmidt operator,
including the terminal blocks. The limiting operator is uniquely
determined. In fact for each fixed dyadic direction one can
perturb $q$ by both signs of a sufficiently small multiple of
that direction. The mixed estimate bounds the discrepancy between
a Hessian pairing and the corresponding gradient difference
quotient by $O(|h|)$ for scalar step $h$ in that direction,
uniformly in large depths. Pass to the gradient limit by Theorem~\ref{mx8:fixedth} and let the scalar step vanish. Density identifies
the operator, and a multiplication on the atomless interval is
compact only when it vanishes almost everywhere. For the last
fact test on normalized indicators of disjoint sets in a region
where some column has norm bounded away from zero. Hence $B_q$
is unique as well.

Finally integrate the mixed estimate along the segments from
$q_0$ to points between $q_1$ and $q_2$ at finite depth.
The sampled paths converge in $L^2$ with the same supremum
bounds by monotonicity and right continuity. The first cell may
be set to zero throughout. The bounded Hessians thus permit
passage to the limit against each fixed dyadic test, giving
\eqref{reg9:diff} by duality.
\end{proof}

\subsection{Counting regular solutions at generic probes}

\begin{proof}[Proof of Theorem~\ref{reg9:th}]
At any center $q_0$ satisfying the two conditions, put
$L_0=I-\lambda A D_{q_0}$. It is an invertible multiplication
plus a compact operator by Lemma~\ref{reg9:hess} and
\eqref{reg9:gap}. Thus it has closed range and equal finite
kernel and cokernel dimensions $d$ by the Fredholm alternative.
Write $\Pi$ for orthogonal projection on its kernel.
Select $d$ individual dyadic coordinate directions whose images
span the cokernel. This is possible by density. With $E$ the
map from $\mathbb R^d$ assigning these probe variations,
\[
     \|x\|_2+|v|\le C_0\big(\|L_0x-Ev\|_2+|\Pi x|\big).
\]
Indeed projection on the cokernel bounds $v$, and the inverse
on the kernel complement bounds $(I-\Pi)x$.

Work on a sufficiently small closed supremum ball about $q_0$.
By \eqref{reg9:diff} the linearization error in $\mathcal D$
between any two paths in the ball can be absorbed on the left.
Freeze all probe coordinates except the chosen $d$. For any
solutions at probe vectors $v_1,v_2$ in this slice, we have
\[
  \|q_1-q_2\|_2+|v_1-v_2|\le 2C_0|\Pi(q_1-q_2)|.
\]
If $d=0$ there is at most one solution on this ball. Otherwise
the kernel coordinate of a solution determines both the path
and the vector of probe coordinates, with a Lipschitz map from
a bounded subset of $\mathbb R^d$ to $\mathbb R^d$ giving that
vector. Almost every vector has a finite fiber. Indeed cover a
bounded kernel cube by $O(h^{-d})$ cubes of side $h$. Each
nonempty image fits in a ball of volume $O(h^d)$. The integral
of the number of covering balls containing the vector is
uniformly bounded. Any finite list of distinct preimages must
lie in distinct cubes for all sufficiently small $h$. Fatou's
lemma along $h\downarrow0$ proves the assertion.

For measurability, include all admissible solutions in the
closed ball, without imposing either regularity test on them.
The probe product is compact, its map to paths continuous in the
uniform norm by summability. The admissible profiles are compact
in the integral metric and the equation is closed by Theorem~\ref{mx8:fixedth}.
A closed supremum ball is closed under this convergence by
almost everywhere subsequence convergence, using the atom
separately. Having at least $l$ distinct solutions is a countable
union of compact projections, by requiring pairwise $L^2$
separation at least $1/j$ for some integer $j$. Fubini thus
applies to the exceptional vectors in each slice.

Finally the paths with jumps confined to $\mathsf J$ form a separable
class in supremum norm on the bounded monotone families here.
For each scalar monotone coordinate, subtract the uniformly
summable jump series to leave a continuous part with endpoint
limits. Approximate the latter by rational polygonal functions
and the series by finite sums with rational coefficients at
points of $\mathsf J$. Use polarization for matrix entries. Cover the
regular set by the open interiors of the preceding balls and take
a countable subcover. The fiber conclusion now holds
simultaneously in this cover. The last assertion follows from
Corollary~\ref{bal9:osc} and Theorem~\ref{bl9:main}.
\end{proof}

\subsection{A rate of change forced by a singular response}

There is a way to detect the failure of \eqref{reg9:gap} in the paths
themselves. Use a base probe with
$y(v)-y(u)\succeq\epsilon(v-u)I$ for $0<u<v<1$ on both sides.
To achieve this at arbitrarily small cost, add $\epsilon v I$ before taking
the small atom boxes near zero, adding $\epsilon I$ also to
the terminal cumulative value. The oscillation persists by
uniform field continuity.

\begin{proposition}\label{reg9:speed}
On such probes every stationary solution satisfies
\[
     q'(v)=y'(v)+\lambda A B_q(v)q'(v)
                   \quad\text{at almost every }v\in(0,1).
\]
For almost every $v$, the spectral radius of $\lambda A B_q(v)$
is strictly less than one. If \eqref{reg9:gap} fails, the
ordinary almost-everywhere derivative $q'$ is essentially
unbounded. More precisely there is an interior or one-sided
endpoint location $v_0$ with a choice of side such that for all
small $h>0$, the variation of $q$ on that side within distance
$h$ of $v_0$ is at least $c\sqrt h$, excluding a possible jump
at $v_0$ itself. Here variation can be measured by the increase
of the sum of the two traces. The constant may depend on the
fixed block and on the probe.
\end{proposition}
\begin{proof}
We first justify the local differentiation. Write $R(v)$ for
the sum of traces of $q(v)$, a bounded increasing function.
At the dyadic approximation extend $B_{q,L}$ at level zero
by the same Hessian formula. Between any two prefix levels $i<j$
one has, with $b=R(j/L)-R(i/L)$ for $i>0$,
\begin{align}
 \|B_{q,L}(j)-B_{q,L}(i)\|&\le Cb,\notag\\
 |p_{j,L}-p_{i,L}-B_{q,L}(i)(q_j-q_i)|&\le C b^2 .
 \label{reg9:increment}
\end{align}
Here $p_{j,L}=a\,\mathbb E[m_jm_j^\top]_{\rm av}$ is the
isolated derivative profile. To verify the bounds split each
Gaussian increment continuously at its \emph{unchanged} power
$\beta=b_l$. This is exact by Gaussian convolution of $e^{\beta F}$.
With $D$ the repeated positive semidefinite covariance increment
divided by two, evolve on $0\le t\le1$ from before to after that
increment. At a current field $x$ the remaining log integral
$F(t,x)$ satisfies
\[
 \partial_t F=-D:\nabla^2 F-\beta(\nabla F)^\top D\nabla F .
\]
Under the tilted transition the generator on test functions is
$\partial_t+D:\nabla^2+2\beta(D\nabla F)\cdot\nabla$.
Indeed the Gaussian transition to the next point is multiplied
by the ratio of $e^{\beta F}$ there and here. Differentiate the
convolution, or apply the product rule to that ratio.
Thus the generator applied to $m=\nabla F$ vanishes and applied
to $K=\nabla^2 F$ gives $-2\beta K D K$. The expected derivative
of $m m^\top$ is consequently $2\mathbb E K D K$.
On $K[H]K$ for unit site matrix $H$, the drift terms and the
product term containing two third derivatives have expectation
bounded by $C\operatorname{tr}D$ in norm, by the spatial moment
estimates of the paragraph \emph{Derivatives at fixed depth} of Section~\ref{bl9:fixeddepth}. Those estimates apply to a
split step because the new intermediate weight difference is
zero. Differentiation can first be made with strictly positive
increments and bounded field cutoffs, then extended by the
same moment bounds. Integrating the first estimate over the
steps and substituting it in the formula for $m m^\top$ proves
\eqref{reg9:increment}. The factor $n$ from repetition is allowed
in $C$.

The first bound gives bounded variation on the prefix, so by
entrywise compactness $B_q$ has a representative with one-sided
limits, and the same variation bound on continuity intervals
in the sense $\|B_q(v)-B_q(u)\|\le C(R(v)-R(u))$ at continuity
points of $q$. To see this directly, extract pointwise limits
on a countable dense set of continuity points, then use the
bound to extend them to all such points. The weak star limit
identifies the representative. The isolated gradients converge
there as well, using their monotonicity after division by $a$,
their integral convergence and \eqref{reg9:increment}.
Pass to the limit in the second inequality at these points.
Ordinary differentiation where $q$ and $p$ are differentiable
gives $p'=B_q q'$, proving the assertion using $q=y+\lambda Ap$.

Put $T(v)=\lambda A B_q(v)$. This map preserves the positive
semidefinite cone on pairs because the two negative prefix
weights cancel and congruence and $\mathcal L$ preserve positivity.
At differentiability points $U=q'(v)\succeq\epsilon I$ and
$TU\preceq U-\epsilon I$. In the norm with unit ball
$[-U,U]$ in matrix order this bounds the operator by
$1-\epsilon/\|U\|_{\rm op}$, taking the larger operator norm
of the two matrices. This proves strict pointwise stability.
If $U$ were essentially bounded, these norms would be uniformly
equivalent to the Euclidean norm, giving \eqref{reg9:gap}.

If the essential infimum vanishes, take distinct continuity and
differentiability points approaching a limiting location $v_0$
from a single side with least singular value tending to zero.
The one-sided limit $T_0$ has spectral radius one by continuity
of the eigenvalues and the preceding bound. Choose a nonzero
positive semidefinite pair $D_0$ fixed by $T_0^*$, normalized
to total trace one. For completeness this is the elementary
positive-map eigenvector assertion. To see it, add $\delta$ times total
trace times the identity pair to the adjoint, normalize on
the trace-one slice and apply Brouwer. The fixed vector is
interior, so its eigenvalue equals the spectral radius by the
same order norm argument. Let $\delta\downarrow0$.

Write $b(h)$ for the indicated trace variation in the open
one-sided interval. For almost all $v$ there,
$\|T(v)-T_0\|\le C b(h)$. Pairing the differentiated equation
with $D_0$ yields
\[
   \epsilon\le D_0:y'(v)= D_0:(T_0-T(v))q'(v)
                  \le C b(h)R'(v).
\]
Integration gives $\epsilon h\le C b(h)^2$, as asserted.
\end{proof}
\section{Continuous stationary paths, including marginal stability}\label{trace:sec}

We now study the isolated block itself. We parametrize a stationary
path by the trace of its effective field (Section~\ref{rev:cone})
and use the response formulas obtained in the proof of
Proposition~\ref{reg9:speed}; that jumps cannot accumulate is proved
in Section~\ref{st18:sec}. The proof in this part uses the fixed inner
size criterion of Sections~\ref{bal9:sec}--\ref{reg9:sec}. A
\emph{continuous prefix} means continuous between the initial and
terminal jumps, with arbitrary initial and terminal jumps allowed.
We impose no absolute continuity on the original path. Changing
the time parameter removes a possible singularity in its response.

\subsection{Compact amplitudes}

We use $D=mn$ for the game dimension, $n$ for the fixed block size
and $m$ for the number of blocks. The signal correlation $r$
is the correlation before independent Gaussian smoothing, so
the original game has correlation $r_0=(1-s^2)r$. The role of
the interval cutoff is to obtain a compact one-block prior
without erasing a putative oscillation.

Fix $0<\theta,s<1$, $t^2=1-s^2$ and signal correlation
$0<|r|<1$. By \cite[Corollary~8.1]{concentration} and
Corollary~\ref{rev:cluster}, as used in Section~\ref{bal9:sec}, a
failure of convergence occurs at some $r_0\ne0$, so we may take
$r=r_0/t^2\ne0$.
Take the homogeneous pressure with $m$ blocks of size $n$,
$k$ active sites per block and side and ties $u_i$ in a fixed
bounded set, as in Section~\ref{bal9:sec}. We can impose $1\le k<n$ and
restrict each inactive slack to a fixed interval $[0,H]$ when
testing for a positive oscillation.

Indeed in the reverse comparison of Theorem~\ref{bal9:th} choose
$K'=\min(m\lfloor K/m\rfloor,m(n-1))$. This removes at most
$m$ of the smallest coordinates, so the same cost estimate holds.
For the slack restriction put $D=mn$ and work on the fixed
operator norm event used there. For every pair of strategies,
at most $CD/H^2$ inactive sites on both sides together can have
signal score $z<-H/2$. The bound follows from the two strategy
norms and the operator norm cut. Sum over sets $S$ of that size
or smaller. For each set require inactivity there and drop the
tests there. On the remaining inactive sites the restriction to
$[0,H]$ costs at most $\exp(CD e^{-cH^2})$ as a factor for large
$H$. In fact the slack is a Gaussian of mean $u_i-z$ and variance
$s^2$ conditioned to be positive. Its upper tail is increasing in
that mean by the monotone density ratio.

After this comparison drop the restrictions on scores and the
operator norm event. Write $W$ for the integral with the tests on
$S$ omitted and $V$ for the same integral with $[0,H]$ tests
reinstated on $S$. All surviving strategies vanish on $S$, so
$W$ is independent of the matched cells incident on these sites.
Conditional on the other cells, the new tests for any fixed
configuration are independent because the intersections of their
rows and columns have zero strategy coefficients. Each passes
with integrated probability at least a constant $c_0>0$ by the
unit total variance and bounded ties, using just $[0,1]$.
Consequently $\mathbb E[V\mid\mathrm{other\ cells}]\ge c_0^{|S|}W$
and $\mathbb E V^\theta\ge c_0^{|S|}\mathbb E W^\theta$ by
$V^\theta\ge V W^{\theta-1}$ on $W>0$. Subadditivity of the
power and the binomial bound give a total normalized cost
$O_\theta(H^{-2}\log H+e^{-cH^2})$, apart from the negligible
tail estimated in Section~\ref{bal9:sec}. Choose $H$ large after the putative
gap and before choosing $n$. Thus the gap persists for some fixed
parameters with compact amplitudes. The proofs of the fixed-size
transfer in Sections~\ref{mx8:model}--\ref{mx8:fixed} apply to this product cutoff since they require
bounded slack norms and differentiation in the fields and signal.

\subsection{The field at which to test stationary values}

Use external cumulative probes
\[
 y(v)=y_0+\epsilon v\,\mathbf I,\qquad 0\le v\le1,
\]
with $y_0$ strictly positive definite on both sides,
$\mathbf I=(I_2,I_2)$ and $\epsilon>0$, together with a separate
terminal value $y_*$ above $y(1)$ by a strictly positive
increment. They may all be arbitrarily small. Write
\[
 (\mathcal T M)_i=\frac{t^2}{2}
 \begin{pmatrix}M_{3-i,22}&rM_{3-i,12}\\
                 rM_{3-i,12}&M_{3-i,11}\end{pmatrix}.
\]
This operator is self-adjoint for the sum of trace pairings
and invertible here. Take the homogeneous endpoint, with no
signal in the isolated block. Use the fixed terminal correction
of Section~\ref{mx8:model}, absorbing it into $y_*$ and subtracting the associated
constant from the pressure throughout. The terminal increment
of the corrected effective covariance is strictly positive
definite, since the added effective path with the correction
is increasing through the terminal step and the external probe
has a strict terminal increment.

Let $f$ be the isolated pressure per site at cumulative
covariance $2q$, with terminal value $2q_*$. At prefix power
$\beta=\theta+(1-\theta)v$, write $M$ for the pair of expected
site averages of $mm^\top$, where $m$ here denotes the spatial
gradient of the conditional log integral. At the terminal atom
take $M_*$ to be the expected site average of the raw outer
product of $(x,w)$ less $s^{-2}E_{22}$. The stationary equations
and value in this notation are
\begin{align}
 q(v)&=y(v)+\mathcal T M(v),\qquad
 q_*=y_*+\mathcal T M_*,\label{trace:eq}\\
 \mathcal V&=f-\tfrac12(q_*-y_*):\mathcal T^{-1}(q_*-y_*)
 +\tfrac12\int (q-y):\mathcal T^{-1}(q-y)\,d\beta .
 \label{trace:val}
\end{align}
These are the equations of Section~\ref{bl9:sec} with the negative prefix weight
absorbed into the integration convention.

\begin{lemma}\label{trace:probe}
Under the hypotheses of Theorem~\ref{trace:thm}, if the homogeneous
pressures oscillate at this fixed probe,
the set of all admissible stationary values at this very probe
contains an interval of positive length.
\end{lemma}
\begin{proof}
First, fixed-$n$ continuity extends from dyadic probes to
these data. The uniform $L^2$ operator bound on finite-depth
Hessians in Lemma~\ref{reg9:hess} (bounded multiplication
and bounded kernel), depends on the moment bounds alone. It
is uniform on bounded monotone paths, including singular
increments by approximation. Thus the finite-depth gradients
are uniformly Lipschitz in $L^2$ with a separate terminal
coordinate. Approximate a given path by adding an arbitrarily
small summable family of positive definite dyadic atoms. At
the approximants the gradients converge by Theorem~\ref{mx8:fixedth}.
The Lipschitz bound and convergence of dyadic samples in $L^2$
extend this convergence and its continuity to the original
path. Hence admissible solution values pass to the limit under
shrinking probe boxes by compactness.

Use the scale limits $U(\tau,x)$ of $\tau G_{\lfloor M\tau\rfloor}(x)$
from Section~\ref{bl9:sec}, with $x$ the external probe. If any such limit is
nonconvex in $\tau$ at the fixed $y$, choose a violating chord
there. Its smaller open interval of slopes works on all sufficiently
small boxes. The interior maximum argument of Section~\ref{bl9:sec} and the preceding
continuity give the assertion.

Otherwise take any $g$ strictly between the two extreme limiting
values at $y$. Between high and subsequent low indices take a
tail maximum at $y$ tending to $g$, using the $O(1/m)$ bound on
successive differences. Center a scale limit at attaining indices.
The low endpoint stays a positive relative distance away by that
same bound. Thus $U(1,y)=g$ and $U(\tau,y)\le\tau g$ just to the
right of one. Convexity and $U(0,y)=0$ imply $U(\tau,y)=\tau g$
on $[0,1]$. For each $\delta>0$ maximize
\[
       U(\tau,x)-\tau g-\delta(\tau-3/4)^2
                \quad (1/2\le\tau\le1).
\]
On all sufficiently small dyadic boxes about $y$ this maximum
is interior. At almost every probe in the box all coordinate
derivatives of this envelope exist by the Lipschitz bounds.
The touching and adjacent increment argument of Section~\ref{bl9:sec} applies
unchanged to the smooth penalty. Indeed take the maximizing mesh
indices, pass to a limiting scale $\tau$ and use semiconvexity
to identify the common probe derivatives. The forward and
backward increments of $mG_m$ then both converge to the same
stationary value by Theorem~\ref{mx8:fixedth}, and they lie on opposite sides of the
corresponding penalty increments. The value is
$g+2\delta(\tau-3/4)$. Let $\delta$ and the widths and total
sizes of the added atoms go to zero. Compactness gives the
value $g$ at $y$ itself.
\end{proof}

\begin{theorem}\label{trace:thm}
Fix $0<\theta,s<1$, $t^2=1-s^2$, a signal correlation $0<|r|<1$,
integers $1\le k<n$, ties $u_1,u_2$ and a slack bound $H>0$, and take
$\lambda=1$, so that the isolated block carries no signal. Let
$y(v)=y_0+\epsilon v\mathbf I$ $(0\le v\le 1)$ with $y_0\succ0$ on both
sides and $\epsilon>0$, and let the terminal value satisfy
$y_*-y(1)\succ0$. Then the set of values \eqref{trace:val} of the
solutions of \eqref{trace:eq} whose prefix is continuous on $(0,1)$
has Lebesgue measure zero. This includes paths at which the essential
infimum of the least singular value in the original time parameter is
zero.
\end{theorem}
\subsection{Trace time and positivity of the spatial response}\label{rev:cone}

Write $E$ for the six-dimensional space of pairs of symmetric
two-by-two matrices. Use $[D]$ for repeating $D\in E$ on the
corresponding $n$ sites per side, $[K]_{\rm av}$ for the pair of
averages of the diagonal site blocks, and $\operatorname{Tr}$
for the sum of both traces on $E$. For a continuous-prefix solution,
put
\[
 R=\operatorname{Tr}(q(1)-q(0)),\qquad
 z=\operatorname{Tr}(q(v)-q(0))/R.
\]
Here $q(1)$ denotes the left limit, distinct from $q_*$.
Stationarity and monotonicity of $M$ imply that this map is strictly
increasing with Lipschitz inverse $v(z)$, since the probe has
slope $\epsilon\mathbf I$. The path $Q(z)=q(v(z))$ is Lipschitz
by matrix monotonicity. Denote the almost-everywhere derivatives
by $U=Q'$ and $d=v'$, so $U\succeq0$, $d\ge0$ and
$\operatorname{Tr}U=R>0$. Put $\beta(z)=\theta+(1-\theta)v(z)$.

Let $K$ be the spatial Hessian of the conditional log integral.
Use the responses
\[
      B(z)H=2\mathbb E[K(z)[H]K(z)]_{\rm av},
      \qquad T(z)=\mathcal T B(z).
\]
These expectations refer to the tilted field at that level.
The formula is understood by continuous extension from the dyadic
recursion. In particular $B$ is continuous in $z$. To verify this
without assuming uniform ellipticity, split the finite Gaussian
steps at their original powers as in the proof of the speed
estimate of Proposition~\ref{reg9:speed}. The spatial gradient is a martingale,
its expected outer product has differential
$2\mathbb E[K[dQ]K]_{\rm av}$, and the change of $B$ is bounded
by a constant times the trace change, by the spatial derivative
moment bounds there. The estimates apply between interior
prefix points, excluding the initial and terminal increments.
Taking a uniformly convergent subsequence in trace time gives
a continuous $B$ and
\[
 M(v(z_2))-M(v(z_1))=\int_{z_1}^{z_2} B(z)U(z)\,dz .
\]
Indeed the polygonal interpolants in trace time converge uniformly
and their velocities converge weakly against continuous tests.
The same bounds identify the continuous representative of $M$
by its integral-norm limit, including one-sided limits. The
omitted original first cell collapses to the initial endpoint.
Differentiation gives
\begin{equation}
      (I-T(z))U(z)=\epsilon\mathbf I\,d(z),\qquad
      \operatorname{Tr}U(z)=R.                     \label{trace:aug}
\end{equation}

We show that $T$ preserves the cone of nonnegative pairs and
has a simple positive Perron eigenvalue at every point. The
sides factor in the isolated system, so each output depends
only on the other side. We need three nonvanishing Hessian
blocks for each side, namely $K_{xx},K_{ww},K_{xw}$, and no
common null input direction of the form of a fixed two-vector
on each individual site. We justify these properties even
before ellipticity has been established.

At a given prefix, the conditional log integral on one side,
as a function of the current field $h=(h_x,h_w)$, has the form
\begin{equation}
 -\tfrac12 D|h_w|^2+c+G(h_x+C h_w,E_0h_w), \quad
                D,E_0>0 .                         \label{trace:shape}
\end{equation}
Here the coefficients are scalars, $G$ has bounded gradient and,
up to a uniformly bounded error, is the log Laplace transform
of the original finite measure on
$(x,(u\mathbf1-a)/s^2)$ with the deterministic quadratic
likelihood factor included. For the terminal integrand this
follows by expansion. Each Gaussian step with covariance $2A$
and power $b$ integrates the quadratic by completing the square.
It changes $D$ to $D/(1+2bD A_{ww})$ and composes the linear
argument with $(I+2b[A]D[E_{22}])^{-1}$. The remaining
log Laplace term undergoes a Gaussian log moment at that power
with the resulting centered transformed covariance. The total
traces of these transformed covariances are uniformly bounded,
since the accumulated matrix products and inverses are bounded
by an exponential of the original total trace. The remaining
term is convex and uniformly Lipschitz. Its change in one
such step at a fixed argument lies between zero and a constant
times the covariance trace by Jensen and the Gaussian Lipschitz
moment bound. This proves the stated bounded error. Both
positive coefficients are bounded away from zero.

These properties pass to every needed subsequential limit of
the conditional functions, with local convergence through two
spatial derivatives. For detail, all spatial derivatives of
the transformed log moment of positive order are uniformly
bounded at fixed $n$. The first derivative is a mean of bounded
terminal slopes. Higher derivatives follow inductively by
differentiating this mean against the joint tilted density,
whose log derivatives are the derivative of the terminal
exponent less a weighted sum of log-integral derivatives with
nonnegative weights of total one. This is the argument of
the paragraph \emph{Derivatives at fixed depth} of Section~\ref{bl9:fixeddepth}, now with bounded slopes after the quadratic
change. The tilted fields at the chosen prefixes have limiting
laws with full support. Indeed in the transformed variables
they are cumulative centered Gaussian increments before
tilting. The initial covariance has a uniform positive lower
bound from $y_0$, and the total trace is bounded. For each
fixed open ball the Gaussian probability of being in that ball
at the chosen time is bounded below uniformly, and restricting
the entire prefix to a sufficiently large ball retains half
this lower bound by the martingale maximal inequality.
The transition density ratios telescope to a log tilt bounded
on this event by the uniform Lipschitz bounds, the bounded
constants in \eqref{trace:shape} and the bounded sum of power
differences. The argument applies to closed balls contained
in the desired open sets as well. Thus a Hessian identity
holding almost surely in the limiting law holds everywhere.

In \eqref{trace:shape}, the bounded gradient of $G$ and
$D>0$ exclude $K_{ww}\equiv0$ and exclude any common null
input with a nonzero $w$ coordinate. Also $K_{xx}\not\equiv0$
because the leading linear growth of $G$ in the $x$ directions
is the support function of the possible strategies, which is
not linear. To see $K_{xw}\not\equiv0$, suppose the function
separated additively between the two fields. Remove its explicit
quadratic and take the recession function by scaling the
arguments and dividing by the scale. The result is the support
function of the closed convex hull of
\[
       (x,\ C x+E_0(u\mathbf1-a)/s^2).
\]
The bounded error in the log Laplace transform disappears by
the elementary Laplace principle on a compact support.
Separation would make this convex hull a Cartesian product of
its projections. Choose an $x$ with exactly $k$ positive entries.
It is exposed by itself since all strategies have the same
norm. Over that exposed point, the second component at any
of its active sites is fixed, since the slack there is zero.
But that component can vary in the second projection because
$k<n$ and an inactive slack varies on $[0,H]$. This contradicts
the product property.

Consequently the map from one side to the other in $T$ sends
every nonzero positive semidefinite matrix to a nonzero
positive semidefinite matrix. On a pure coordinate projector
or a positive definite input, both diagonal entries before
applying $\mathcal T$ are strictly positive by the three
nonvanishing blocks. The result is then positive definite by
$|r|<1$. Any other nonzero input gives, after applying
$\mathcal T$, either a positive definite output or a nonzero
coordinate projector up to scale. Hence the fourth power of $T$
(and already its square) is strictly positive on each separate
side. By the finite-dimensional Perron theorem
for a strongly positive map on a proper cone, applied to the
two-step product, $T$ has a simple eigenvalue at its spectral
radius with interior right and left eigenvectors. Equivalently
one can apply that theorem directly to $(I+T)^5$, which is
strongly positive on the product cone, and use the order
norm defined by its positive eigenvector.

At almost every $z$ with $d>0$, \eqref{trace:aug} gives spectral
radius strictly less than one by testing against this left
eigenvector. For $d=0$, it gives radius exactly one. Thus at
all $z$ the radius is at most one by continuity. The augmented
linear map
\begin{equation}\label{trace:augmap}
 (W,e)\longmapsto
      \big((I-T)W-\epsilon\mathbf I e,\ \operatorname{Tr}W\big)
\end{equation}
is invertible everywhere. Below radius one the resolvent applied
to $\mathbf I$ has positive trace. At radius one the left Perron
vector forces $e=0$ in the kernel, and the trace condition then
kills the right Perron vector. Continuity gives a uniform
inverse. Thus $U,d$ have continuous representatives by
\eqref{trace:aug}. Each $U$ is positive definite on both sides,
by that equation when $d>0$ and by the Perron assertion when
$d=0$. Compactness now gives uniform ellipticity in trace time.

\subsection{Smooth dependence and reduction to finitely many variables}\label{rev:smooth}

We give the analytic details because pointwise stability in
the old time coordinate would not suffice for this step.
Use as Banach coordinates
\[
 (Q_0,q_*,U,d)\in E^2\times C([0,1],E)\times C([0,1],\mathbb R),
 \qquad \int_0^1 d=1 .
\]
Set $Q(z)=Q_0+\int_0^z U$, $v(z)=\int_0^z d$.
Work in a neighborhood with positive definite initial and final
increments and uniformly positive definite $U$. Allow $d$ to
be slightly negative, keeping $\beta$ positive. We extend
the isolated pressure by the following backward equation in
the field $h$ on all sites, with $F$ unnormalized:
\[
 \partial_z F=-[U]:\nabla^2 F
                   -\beta\,(\nabla F)^\top[U]\nabla F .
\]
At $z=1$ integrate the terminal increment at power one. At
$z=0$ integrate the initial Gaussian with covariance $2[Q_0]$
at power $\theta$, dividing the resulting log pressure by $n$.
The tilted transition in between has diffusion covariance
$2[U]\,dz$ and drift $2\beta[U]\nabla F\,dz$.
For continuous paths this construction agrees with the dyadic isolated
pressure, its moments and its responses (Proposition~\ref{rev:ident}).

\begin{proposition}\label{rev:smoothprop}
Under the hypotheses of Theorem~\ref{trace:thm}, let $\mathcal U$ be the open
set of coordinates $\pi=(Q_0,q_*,U,d)$ with $Q_0\succ0$ and
$q_*-Q(1)\succ0$ on both sides, $U(z)\succ0$ for all $z$, and
$\beta=\theta+(1-\theta)v>0$ on $[0,1]$. Then $f:\mathcal U\to\mathbb R$ and
$B:\mathcal U\to C([0,1],\mathcal L(E))$ are $C^\infty$ in the Fr\'echet
sense, and $DB(\pi)$ is a compact operator at every $\pi\in\mathcal U$.
The constants below depend on $n$, $\theta$, $s$, $r$, the slack bound $H$,
and on a closed neighbourhood of $\pi$ in which $U$, $Q_0$, $q_*-Q(1)$ and
$\beta$ have fixed positive lower bounds and all coordinates fixed upper
bounds.
\end{proposition}

\begin{proof}
\emph{(a) Terminal data and quadratic reduction.} Write
$\Delta=q_*-Q(1)$. With $\lambda=1$ the two sides factor and there is no
signal in the block. Integrating the terminal increment of covariance
$2[\Delta]$ at power one is a Gaussian integral of the exponential of a
quadratic polynomial in the increment; completing the square gives, site by
site,
\begin{equation}\label{trace:B1}
 F(1,h)=-\tfrac12\delta_1|h_w|^2+c_1+G_1(h),\qquad
 G_1(X)=\log\int e^{X\cdot\zeta(\varsigma)+\phi(\varsigma)}\,d\mu(\varsigma),
\end{equation}
with $\delta_1=(s^2+2\Delta_{ww})^{-1}$, where $\varsigma$ is the
configuration (supports, strategies, slacks), and $\zeta,\phi$ are bounded
continuous functions of $\varsigma$ whose coefficients are rational in the
entries of $\Delta$ and $s$, with no pole on $\Delta\succ0$. The strategies
lie on spheres and the slacks in $[0,H]$, so $|\zeta|\le C$. Hence $G_1$ is
convex, $\nabla^kG_1$ is a cumulant of order $k$ of the bounded vector
$\zeta$ under a probability measure and is bounded with bounded derivatives
for every $k\ge1$, and the map $\pi\mapsto\nabla G_1$ is $C^\infty$ into
$BUC^k$ (bounded uniformly continuous derivatives through order $k$) for
every $k$: its parameter derivatives are joint cumulants of $\zeta$ and of
derivatives of $\zeta,\phi$. For $z<1$ write
$F(z,h)=-\tfrac12h^{\top}D(z)h+c(z)+G(z,S(z)h)$ with
$D'=2\beta D[U]D$, $S'=2\beta S[U]D$, $c'=\operatorname{tr}([U]D)$,
$D(1)=\delta_1 I_n\otimes E_{22}$, $S(1)=I$, $c(1)=c_1$. Substitution in
$\partial_zF=-[U]:\nabla^2F-\beta\nabla F^{\top}[U]\nabla F$ shows that $G$
solves
\begin{equation}\label{trace:B2}
 \partial_zG=-A:\nabla^2G-\beta\,g^{\top}Ag,\qquad g=\nabla G,\qquad
 A=S[U]S^{\top},\qquad G(1)=G_1 .
\end{equation}
The matrix $D$ stays $\delta(z)I_n\otimes E_{22}$ with
$\delta(z)^{-1}=\delta_1^{-1}+2\int_z^1\beta U_{ww}$, and $S$ solves a linear
equation, so $S(z)$ is invertible, $A$ is uniformly positive definite and
continuous, and $\pi\mapsto(D,S,c,A)$ is $C^\infty$ into $C^1([0,1])$ (the
first three) and $C([0,1])$ (the last), with first derivatives in $z$ whose
$\pi$-derivatives are bounded by $C\|\delta\pi\|$.

\emph{(b) Kernel estimates.} Let $P_{z,u}$ be convolution with the Gaussian
of covariance $\Sigma_{z,u}=2\int_z^uA$, so $c_0(u-z)I\preceq\Sigma_{z,u}
\preceq c_1(u-z)I$. For $\varphi\in BUC^k$,
$\|P_{z,u}\varphi\|_k\le\|\varphi\|_k$ and
$\|\nabla P_{z,u}\varphi\|_k\le C(u-z)^{-1/2}\|\varphi\|_k$. Moreover the map
$A\mapsto\nabla P_{z,u}$ is $C^\infty$ from $C([0,1])$ to the bounded
operators on $BUC^k$ with $j$-th derivative of norm at most
$C_j(u-z)^{-1/2}\prod_i\|\delta A_i\|_\infty$: write
$\Sigma_{z,u}=(u-z)\tilde\Sigma$, note that a direction $\delta A$ changes
$\tilde\Sigma$ by at most $2\|\delta A\|_\infty$, and differentiate the
normal density in $\tilde\Sigma$ on a compact elliptic set; the $L^1$ norms of
the resulting kernels and of their gradient, rescaled by $\sqrt{u-z}$, are
bounded. The same holds without the gradient, with $(u-z)^{-1/2}$ replaced by
one. Spatial derivatives commute with these convolutions.

\emph{(c) Existence, bounds of every order, smooth dependence.} The gradient
$g$ of a solution of \eqref{trace:B2} satisfies the mild equation
\begin{equation}\label{trace:B3}
 g(z)=P_{z,1}g_1+\int_z^1\nabla P_{z,u}\big[\beta(u)\,g^{\top}Ag(u)\big]du .
\end{equation}
For each $k$ it has a unique solution in $C([z_0,1],BUC^k)$ on a short
interval, by contraction, since $BUC^k$ is a Banach algebra and the kernel is
integrable. A priori bounds continue it to $[0,1]$. At order zero each
component $g_i$ solves the linear equation
$\partial_zg_i+A:\nabla^2g_i+2\beta Ag\cdot\nabla g_i=0$ (use
$\partial_ig_j=\partial_jg_i$), so by the maximum principle for bounded classical solutions with bounded coefficients
$\sup|g(z)|\le\sup|g_1|$. At order $k\ge1$ differentiate \eqref{trace:B3}
$k$ times: $\nabla^k(g^{\top}Ag)=2(\nabla^kg)^{\top}Ag+R_k$ with $R_k$ a
polynomial in $\nabla g,\dots,\nabla^{k-1}g$; with the lower orders bounded,
$\phi(z)=\sup|\nabla^kg(z)|$ satisfies
$\phi(z)\le a+b\int_z^1(u-z)^{-1/2}\phi(u)\,du$, hence $\phi\le C(a,b)$ by
the Gronwall inequality for weakly singular kernels
(Henry~\cite{henry}, Lemma~7.1.1). Thus every positive-order spatial
derivative of $G$ is bounded on $[0,1]$ by a constant depending only on its
order. Smooth dependence: the map
$\mathfrak F(g,\pi)(z)=g(z)-P^{\pi}_{z,1}g^{\pi}_1
-\int_z^1\nabla P^{\pi}_{z,u}[\beta^{\pi}g^{\top}A^{\pi}g]\,du$ is $C^\infty$
on $C([0,1],BUC^k)\times\mathcal U$ by (a) and (b), and
$D_g\mathfrak F=I-\mathcal W$ with $\mathcal W$ a Volterra operator of kernel
norm at most $C(u-z)^{-1/2}$, whose spectral radius is zero. The implicit
function theorem (e.g.\ Zeidler~\cite{zeidler}, Theorem~4.B) shows that
$\pi\mapsto g^\pi$ is $C^\infty$ into $C([0,1],BUC^k)$ for every $k$. The
value $G(0,0)$ is obtained from the mild equation for $G$ itself evaluated at
the origin; its terminal part $\mathbb E\,G_1(\Sigma_{0,1}^{1/2}N)$, $N$
standard normal, is $C^\infty$ in $\pi$ because $G_1$ is Lipschitz and the
Gaussian density is smooth in a covariance on a compact elliptic set. Hence
$F(0,\cdot)=-\tfrac12h^{\top}D(0)h+c(0)+G(0,0)
+\int_0^1g(0,tS(0)h)\cdot S(0)h\,dt$ depends smoothly on $\pi$, with
parameter derivatives of at most linear growth in $h$. The same arguments
apply to any bounded measurable power profile with values in a compact
subinterval of $(0,\infty)$, since $\beta$ enters only as a bounded
multiplier, and the solution map is then Lipschitz in $\beta$ for the
supremum norm, by Gronwall's inequality applied to the difference of two
mild solutions.

\emph{(d) The tilted field, smoothness of $f$ and $B$, and compactness.}
In the coordinates $X=S(z)h$ the tilted field solves
\begin{equation}\label{trace:B4}
 X_z=X_0+N_z+\int_0^z2\beta(u)A(u)g(u,X_u)\,du,\qquad
 N_z=\int_0^zS(u)(2[U(u)])^{1/2}dW_u,
\end{equation}
with $W$ a standard Brownian motion, $X_0=S(0)(2[Q_0])^{1/2}N_0$, and the law of
the standard normal vector $N_0$ tilted by
$w^\pi(N_0)=\exp\{\theta F(0,(2[Q_0])^{1/2}N_0)-\theta nf\}$; here
$e^{\theta nf}=\mathbb E\exp\{\theta F(0,(2[Q_0])^{1/2}N_0)\}$, which is
$C^\infty$ in $\pi$ by (c) and dominated convergence ($\theta F(0,h)\le
C(1+|h|)$ since $D(0)\succeq0$). The map $U\mapsto S(2[U])^{1/2}$ is
$C^\infty$ into $C([0,1])$, and $\sigma\mapsto\int\sigma\,dW$ is bounded
linear from $C([0,1])$ into $L^q(\Omega;C([0,1]))$ for every $q$
(Burkholder--Davis--Gundy), so $\pi\mapsto N^\pi$ is $C^\infty$ into these
spaces. For each continuous path $N$, \eqref{trace:B4} is an ordinary
integral equation whose drift has bounded derivatives of every order in $X$;
the implicit function theorem in $C([0,1],\mathbb R^{4n})$ (the derivative in
$X$ is the identity minus a Volterra operator) shows that its solution
$\Gamma(X_0,N,\pi)$ is $C^\infty$, with $j$-th derivatives bounded by
$C_j\prod_i(|\delta X_{0,i}|+\|\delta N_i\|_\infty+\|\delta\pi_i\|)$.
Finally
\[
 B(z)=\mathbb E\big[w^\pi(N_0)\,\psi^\pi(z,\Gamma_z)\big],\qquad
 \psi^\pi(z,X)H=2\big[\mathcal K[H]\mathcal K\big]_{\rm av},\quad
 \mathcal K=-D(z)+S(z)^{\top}\nabla g(z,X)S(z),
\]
and all ingredients are $C^\infty$ in $\pi$ with derivatives bounded by
polynomials in $|N_0|$ and $\|\delta N\|_\infty$ times
$w^\pi(N_0)\le e^{C(1+|N_0|)}$. Differentiation under the expectation, uniformly
in $z$, proves that $B$ is $C^\infty$ into $C([0,1],\mathcal L(E))$.

For compactness, fix $\pi$ and a direction $\delta\pi$ with
$\|\delta\pi\|\le1$. The derivative $DB(\pi)[\delta\pi](z)$ is the
expectation of $\delta w\,\psi+w\,\delta\psi(z,\Gamma_z)
+w\,\nabla_X\psi(z,\Gamma_z)\,\delta\Gamma_z$. The functions
$\psi^\pi$ and $\delta\psi^\pi$ are $\tfrac12$-H\"older in $z$, uniformly in
$X$, with constants $C$: $D,S$ and their variations are Lipschitz in $z$ by
(a), and $\nabla g$ and its variation $\delta\nabla g$ are mild solutions
with terminal data in every $BUC^k$ and bounded forcing, so
$\|(P_{z,z'}-I)\varphi\|_k\le C|z'-z|\,\|\varphi\|_{k+2}$ and the integral
over $[z,z']$ of the kernel bound give
$\|\delta\nabla g(z)-\delta\nabla g(z')\|_1\le C|z-z'|^{1/2}$. The field
satisfies $\mathbb E|\Gamma_{z'}-\Gamma_z|^q\le C|z'-z|^{q/2}$, and its
variation $\delta\Gamma$ solves the linearized equation, driven by
$\delta N=\int\delta\sigma\,dW$ with $\|\delta\sigma\|_\infty\le C$, so
$\mathbb E|\delta\Gamma_{z'}-\delta\Gamma_z|^q\le C|z'-z|^{q/2}$ as well.
Hence $\|DB(\pi)[\delta\pi](z')-DB(\pi)[\delta\pi](z)\|\le C|z'-z|^{1/2}$ and
$\sup_z\|DB(\pi)[\delta\pi](z)\|\le C$. By the Arzel\`a--Ascoli theorem the
image of the unit ball is relatively compact in $C([0,1],\mathcal L(E))$.
The reason is that $B(z)$ depends on $U$ and $d$ only through integrals over
$[0,z]$ and $[z,1]$, never through their values at $z$.
\end{proof}

\begin{proposition}\label{rev:ident}
Under the hypotheses of Theorem~\ref{trace:thm}, let $q$ be a continuous-prefix path with coordinates $\pi\in\mathcal U$,
$d\ge0$ and $\int_0^1d=1$. For a bounded measurable power profile
$\hat\beta$ on $[0,1]$ and an initial power $\hat\theta_0$, both with values
in $[\theta,1]$, let $f[\hat\beta,\hat\theta_0]$, $M[\hat\beta,\hat\theta_0](z)$
and $B[\hat\beta,\hat\theta_0](z)$ be the pressure, the expected site moment
and the response defined by the construction of
Proposition~\ref{rev:smoothprop} with $\beta$ replaced by $\hat\beta$ and the
initial power $\theta$ by $\hat\theta_0$. Then
\[
 |f_{n,L}(q)-f(\pi)|\le C/L,\qquad
 \max_{1\le l<L}\big|\mathbb E[m_lm_l^{\top}]_{\rm av}-M(z_l)\big|
 +\max_{1\le l<L}\big|B_{q,L}(l)-a\,B(z_l)\big|\le C/L,
\]
where $f_{n,L}(q)$, $m_l$ and $B_{q,L}$ refer to the dyadic recursion at the
sampled path $q(l/L)$, $z_l$ is the trace time with $v(z_l)=l/L$, and the
terminal moments obey the same bound. Consequently $f(\pi)=f_n(q)$, the
gradient profile is $\nabla f_n(q)(v)=a\,M(z(v))$ on the prefix with terminal
value $M_*$, and $B_q(v)=a\,B(z(v))$ for almost every $v$.
\end{proposition}

\begin{proof}
Since the prefix of $q$ is continuous, $v$ is strictly increasing, so $z_l$ is
well defined and $q(l/L)=Q(z_l)$. On an interval where the power is a
constant $b$, the function $e^{bF}$ solves
$\partial_ze^{bF}=-[U]:\nabla^2e^{bF}$, so over $[z_{l-1},z_l]$ the
construction is the Gaussian convolution of $e^{bF}$ with covariance
$2\int_{z_{l-1}}^{z_l}[U]=2[q(l/L)-q((l-1)/L)]$, followed by $b^{-1}\log$;
the mild solution of part (c) coincides with it by uniqueness. With the
convention of Section~\ref{mx8:model} that the initial jump enters the first
mesh point, the dyadic recursion at depth $L$ is therefore exactly the
construction with the upper profile $\hat\beta_L=b_l$ on $(z_{l-1},z_l]$ and
$\hat\theta_0=b_1$; the field at level $l$ is the field at trace time $z_l$,
so $\mathbb E[m_lm_l^{\top}]_{\rm av}=M[\hat\beta_L,b_1](z_l)$ and
$B_{q,L}(l)=a\,B[\hat\beta_L,b_1](z_l)$. Since
$\beta(z)=\theta+(1-\theta)v(z)\in[b_{l-1},b_l]$ on that interval,
$\|\hat\beta_L-\beta\|_\infty\le\omega$ and $|b_1-\theta|=\omega$. By part (c)
of Proposition~\ref{rev:smoothprop} the functions $D,S,c$, the solution $g$ in
$C([0,1],BUC^2)$, $F(0,\cdot)$ on bounded sets, and the drift in
\eqref{trace:B4} are Lipschitz in $(\hat\beta,\hat\theta_0)$ for the supremum
norm; by Gronwall's inequality for \eqref{trace:B4} and the Gaussian tails of
the initial law, so are $f$, $M(z)$ and $B(z)$, uniformly in $z$. This proves
the bounds. The depth limit $f_n(q)=\lim_Lf_{n,L}(q)$ exists by
Theorem~\ref{mx8:fixedth}, so it equals $f(\pi)$. The finite-depth gradient
profiles $a\,\mathbb E[m_lm_l^{\top}]_{\rm av}$ converge to $\nabla f_n(q)$ in
the path Hilbert space (Theorem~\ref{mx8:fixedth} and the first paragraph of
the proof of Lemma~\ref{trace:probe}), and by the bound they converge
uniformly on the prefix to $a\,M(z(v))$, which is continuous; the same
argument applies to the terminal atom and, with the weak star limit of
Lemma~\ref{reg9:hess}, to $B_q$.
\end{proof}

\paragraph{Stationarity under changes of time.}
Let $\mathcal J(z)=\mathbb E[K+\beta mm^\top]_{\rm av}$. Along the
tilted evolution the gradient has zero drift and the Hessian
has drift $-2\beta K[U]K$. Therefore $\mathcal J'=\beta'M$.
The initial and final changes of covariance at fixed powers
give the terms $\mathcal J(0):\delta Q_0$ and
$M_*:(\delta q_*-\delta Q(1))$ by Gaussian differentiation,
with $\mathcal J(1)=M_*$ by the final power-one convolution. Linearizing
the backward equation and integrating its forcing along the
tilted evolution gives the remaining terms
$\int \mathcal J:\delta U+\int M:U\,\delta\beta$. In particular
\[
 \delta f=M_*:\delta q_*
      -\int_0^1 \beta'M:\delta Q\,dz
      +\int_0^1 M:U\,\delta\beta\,dz .
\]
All identities involve at most polynomial growth in the
fields, so the preceding moment bounds justify the integrations.
In the extension of \eqref{trace:val} use $y=y_0+\epsilon v\mathbf I$
and $d\beta=\beta'\,dz$. At a solution, differentiating the last
term gives
\[
 \int_0^1 \beta'M:(\delta Q-\epsilon\mathbf I\,\delta v)\,dz
      -\int_0^1 M:(U-\epsilon\mathbf I\,d)\,\delta\beta\,dz .
\]
Here the term in $\delta\beta'$ was integrated by parts with
zero endpoint variations. Since
$\delta\beta=(1-\theta)\delta v$ and $\beta'=(1-\theta)d$,
the two probe terms cancel. The terminal term in
\eqref{trace:val} cancels $M_*:\delta q_*$. Thus
$D\mathcal V=0$ in all the extended coordinates, including
variations through zeros of $d$.

\begin{proof}[Completion of the proof of Theorem~\ref{trace:thm}]
Every solution in these coordinates is a zero of the $C^\infty$ map
(Proposition~\ref{rev:smoothprop})
\[
 (Q_0,q_*,U,d)\longmapsto
 \left((I-\mathcal T B)U-\epsilon\mathbf I d,\
          \operatorname{Tr}U-\int_0^1\operatorname{Tr}U\right)
\]
into $C([0,1],E\times\mathbb R)$. Its derivative is Fredholm.
In fact the pointwise part \eqref{trace:augmap} is invertible on the continuous
function spaces. Restricting the domain by $\int\delta d=0$,
adding finitely many endpoint coordinates and modifying the
range by the constant trace term preserve the Fredholm property.
The only other term is compact by Proposition~\ref{rev:smoothprop}.

Project onto the closed range of the derivative at a solution,
along a finite-dimensional complement. The projected equation
has surjective derivative with finite-dimensional kernel.
The implicit function theorem puts all nearby zeros in a
smooth finite-dimensional manifold. On that manifold every
actual stationary solution is a critical point of the
restriction of $\mathcal V$, by the preceding calculation.
Since $\mathcal V$ is $C^\infty$ on this finite-dimensional manifold,
the Morse--Sard theorem \cite{morse,sard} gives a null set of critical
values there. These neighborhoods have a countable
subcover because the continuous function space is separable.
This proves the theorem.
\end{proof}

By Lemma~\ref{trace:probe}, a dimension gap would therefore
require a positive-measure set of values from paths with
interior jumps. A singular derivative of a continuous path
alone can no longer account for the interval. The argument
uses the augmented derivative \eqref{trace:augmap} only along the continuously
traversed portions of the path. Across a jump the response
equation holds at the two ends and need not hold along a
Gaussian subdivision at constant power. Hence the argument
does not establish stationarity under motion of that jump.

\subsection{A necessary defect at a mobile jump}

For an interior jump at $v_j$, put
$b_j=\theta+(1-\theta)v_j$, $D_j=q(v_j+)-q(v_j-)$.
Split this jump by Gaussian convolution at the unchanged power
$b_j$ along the segment $q(v_j-)+\rho D_j$, $0\le\rho\le1$.
Write $M_j(\rho)$ for the resulting expected site moment,
with the same prefix convention as in \eqref{trace:eq}. Define
\[
 \mathfrak a_j
   =D_j:\left(\int_0^1 M_j(\rho)\,d\rho
                 -\frac{M_j(0)+M_j(1)}2\right).
\]

\begin{corollary}\label{trace:mobile}
Under the hypotheses of Theorem~\ref{trace:thm}, let $\mathsf J$ be any
prescribed countable set of interior times.
Among solutions with finitely many interior jumps, those
satisfying $\mathfrak a_j=0$ for every jump outside $\mathsf J$
give a null set of stationary values. Thus an interval of
values requires, for almost all values in it, either infinitely
many jumps or a jump outside $\mathsf J$ with nonzero $\mathfrak a_j$.
\end{corollary}
\begin{proof}
Fix the number of jumps and any sublist at prescribed locations.
Allow the other jump times to vary. Use a separate trace time
for each of the finitely many continuous segments. In each
segment use the coordinates of the preceding proof, with
$\int d$ now equal to the difference of its endpoint times.
This is a finite system of affine constraints. The matrix
$D_j$ at every genuine jump is positive definite on both
sides. In fact
\[
 D_j=\mathcal T(M_j(1)-M_j(0))
     =\int_0^1\mathcal T B_j(\rho)D_j\,d\rho ,
\]
where $B_j(\rho)$ is the spatial response along the split step.
The nonvanishing argument in \eqref{trace:shape} applies there
as well. Each nonzero side gives nonzero output on the other
side, so both sides are nonzero. If any output were singular
it would be a coordinate projector up to scale. Its image on
the other side would be positive definite, and the next
image would also be positive definite, a contradiction.
Equivalently, $D_j=\overline TD_j$ with
$\overline T=\int_0^1\mathcal TB_j(\rho)\,d\rho$, and $\overline T^2$ is
strongly positive on each side, so $D_j=\overline T^2D_j\succ0$ on both
sides.

Include a fixed unit interval for each jump carrying
$U=D_j$ and constant power $b_j$. The smoothness proof above
applies on this finite concatenation of intervals. The end
values of the fields on the continuous segments and the powers
$b_j$ are finite-dimensional parameters. The response equation
in velocities is imposed only on the continuous segments. Its
derivative remains Fredholm by the same argument, using the
direct sum of \eqref{trace:augmap} for the segments and the compact response
derivative on the concatenation. A solution belongs locally
to a smooth finite-dimensional manifold as before.

In the value derivative, the term $-\int\beta'M:\delta Q$
vanishes inside each jump interval. The term
$\int M:U\,\delta\beta$ there is
$\delta b_j\,D_j:\int_0^1M_j(\rho)d\rho$. Integrating by
parts on the adjacent continuous pieces gives the additional
endpoint contribution
\[
 \tfrac12\delta b_j
 \big(M_j(0):\mathcal T M_j(0)-M_j(1):\mathcal T M_j(1)\big)
 =-\tfrac12\delta b_j\,D_j:(M_j(0)+M_j(1)).
\]
All remaining terms cancel as before. Thus the entire first
variation is $\sum_j\mathfrak a_j\,\delta b_j$. It vanishes
on the specified solutions since prescribed times have
$\delta b_j=0$. Morse--Sard \cite{morse,sard} on the containing
$C^\infty$ manifolds and
a countable union over the prescribed data give the result.
\end{proof}

The equality $\mathfrak a_j=0$ is an additional scalar condition.
Neither equality of the response equation at the two endpoints
nor constancy of the power across the Gaussian subdivision
alone gives this condition.

\section{The area of a small jump}\label{small:sec}
Even when a jump is free to move, its two ends obey a stability
inequality. This gives an extra order of smallness for the discrepancy
of Corollary~\ref{trace:mobile}. Use the affine probe of
Section~\ref{trace:sec}.

For a velocity $U\in E$ write $\mathcal B_z[U]$ for the derivative at $z$ of the response
$B(z)H=2\mathbb E[(K[H]K)_{\rm av}]$ along the tilted evolution with velocity $U$ at the power
$\beta(z)$. It is linear in $U$, and its coefficients are expectations, under the tilted field
law at $z$, of polynomials in the spatial derivatives of order at least two of the conditional
log integral.

\begin{theorem}\label{small:fourth}
Fix an admissible stationary path at the affine probe of Section~\ref{trace:sec} and complete
every interior jump by its straight Gaussian subdivision at constant power, in unnormalized
trace time $z$. Put $h_j=\operatorname{Tr}D_j$ and let $\mathfrak a_j$ be the area of
Corollary~\ref{trace:mobile}. There is a finite constant $C$, depending on the path, such that
for every interior jump and every $0<\delta\le1$
\[
 |\mathfrak a_j|\le C h_j^4,\qquad
 \sum_{h_j\le\delta}|\mathfrak a_j|
 \le C\delta^3\operatorname{Tr}(q(1)-q(0)).
\]
Let $z_0$ be an accumulation point of distinct jump intervals. Then the positive eigenvalue of
$T(z_0)=\mathcal TB(z_0)$ of largest modulus equals one and is simple. If $P$ is its right
eigenvector with $\operatorname{Tr}P=1$, then $P$ is positive definite on both sides and
\[
 P:\mathcal B_{z_0}[P]\,P=0 ,
\]
equivalently, the derivative of that eigenvalue in the direction $\mathcal T\mathcal B_{z_0}[P]$
vanishes.
\end{theorem}

\begin{proof}
Use unnormalized trace time $z$ so the velocity has trace one.
The inverse time $v$ is Lipschitz and constant on each inserted
interval. Write $B,T$ as in Section~\ref{trace:sec}. The finite
Gaussian approximation applies also on this completed path.
Indeed refine the original dyadic power grids by subdividing
each increment at unchanged power. In trace time the polygonal
covariance paths and the step powers converge uniformly, since
for any fixed tolerance one can first single out finitely many
large jumps. On intervals containing one of these jumps the
additional trace change tends to zero. On all remaining intervals
the maximum trace change has upper limit no larger than the
largest omitted jump. The step velocities are bounded and converge
weakly against continuous tests.

For the tilted field process a spatial derivative tensor
$K_d=\nabla^d F$ of order $d\ge1$ has martingale coefficient
$K_{d+1}\sqrt{2[U]}$ and drift obtained by differentiating
$-\beta\,\nabla F^\top[U]\nabla F$ and deleting the two terms
with an undifferentiated gradient. For instance the Hessian has
drift $-2\beta K_2[U]K_2$. These formulas follow by the chain
rule for the backward equation and It\^o's formula. Thus the
derivative of the expectation of any fixed polynomial in
$K_2,K_3,\ldots$ is a sum of such expectations with coefficients
linear in $U$ and polynomial in $\beta$. All required orders
are bounded by the compact-amplitude argument following
\eqref{trace:shape}. In particular these expectations are
uniformly Lipschitz and pass to subsequences simultaneously.
This gives Lipschitz coefficients with
\[
 B'(z)=\mathcal B_z[U(z)]\quad\text{a.e.},\qquad
 M'(z)=B(z)U(z).
\]
Here $M$ is read in completed time. On a jump the coefficients
are those of its constant-power convolution.

Let $S$ be the complement of the open jump intervals, including
their endpoints. On $S$ we have $Q=y(v)+\mathcal T M$.
Indeed convergence at continuity points in original time follows
from monotonicity and isolated gradient convergence. Endpoints
follow by one-sided limits. The two Lipschitz sides have equal
derivatives almost everywhere on $S$ by the density theorem.
At almost every point of $S$ at which both sides are differentiable,
testing \eqref{trace:aug} against the left Perron vector gives
$\rho(T)\le1$. On a jump interval $I_j$ the velocity $P_j=D_j/h_j$ is
constant, and
\[
 \overline T_j P_j=P_j,\qquad
 \overline T_j=h_j^{-1}\int_{I_j}T(z)\,dz .
\]
The positivity argument for the side products in
Section~\ref{trace:sec} works for these averages as well.
Consequently $\rho(\overline T_j)=1$. Every accumulation of
distinct jump intervals has $h_j\to0$, hence has $\rho(T)=1$.
In particular $\rho(T)\le1$ at both ends of every jump. To see
this, approach each end from outside that jump. Either smaller
jumps accumulate there or a one-sided interval belongs to $S$.
Two distinct jumps cannot be adjacent in trace time since their
original times differ.

Write $z_j$ for the midpoint of $I_j$. Throughout this interval,
\[
 T(z)=\overline T_j+(z-z_j)\mathcal T\mathcal B_{z_j}[P_j]
                                      +O(h_j^2).
\]
The Perron eigenvalue is simple, so its first two derivatives as
a function of the matrix are bounded on small neighborhoods of
the compact set of accumulation matrices. Here we differentiate
the positive eigenvalue branch, which agrees with the spectral
radius on the cone-preserving operators in use. This follows by
applying the implicit function theorem to the eigenvector equation
with unit trace. All sufficiently short jumps lie in such
neighborhoods. Applying the two endpoint bounds gives
\[
 \left|D\rho_{\overline T_j}
             (\mathcal T\mathcal B_{z_j}[P_j])\right|\le C h_j .
\]
This proves the asserted tangency by continuity. For the area,
write $\overline B_j$ for the corresponding average. Since
$B$ and $\mathcal T$ are self-adjoint,
$\overline B_j P_j=\mathcal T^{-1}P_j$ is a left eigenvector.
The simple-eigenvalue derivative formula gives
\[
 D\rho_{\overline T_j}(\mathcal T\mathcal B_{z_j}[P_j])
 =\frac{P_j:\mathcal B_{z_j}[P_j]P_j}
        {P_j:\overline B_j P_j}.
\]
The denominator is positive by the cone argument and bounded above.
Consequently on $I_j$ the second derivative of $P_j:M(z)$ has
absolute value at most $Ch_j$. The integral error of the trapezoid
rule on an interval of length $h_j$ is at most $h_j^3/12$ times
this bound. That error is precisely $\mathfrak a_j$ with the
integral-minus-trapezoid sign. Enlarge the constant for the
finitely many longer intervals. Summing gives the second inequality.
\end{proof}

If no such tangency occurs, there are only finitely many jumps.
Even fourth-order decay is insufficient to conclude that the
sum of the errors vanishes. A single jump can carry a nonzero error
in the following scalar version of the endpoint equations.

\subsection{A scalar test of the endpoint conditions}

This example is not derived from the game. It is an abstract local
functional, and its response does not come from the Gaussian game.
Let $0<\kappa\le1$, $y_0=1/2$, and define, with $\xi=q-1$,
\[
 g(\xi)=\xi(\xi-\tfrac13)(\xi-1),\qquad
 M(q)=q-y_0-\kappa g(q-1),\qquad
 \mathcal F(q,y)=\tfrac12(q-y)^2-\int_1^q M(w)\,dw.
\]
At $y=y_0$, both $q=1$ and $q=2$ solve $q=y+M(q)$, and the
response derivatives there are $1-\kappa/3$ and $1-2\kappa/3$.
Both are strictly between zero and one. The response is increasing
on the whole segment, yet
\[
 \int_1^2 M(w)\,dw-\tfrac12(M(1)+M(2))=\kappa/36 .
\]
By the implicit function theorem the two stable solutions continue
as increasing functions $q_-(y),q_+(y)$ near $y_0$. Choose an
increasing affine $y(v)$ with image sufficiently close to $y_0$.
For any $c\in(0,1)$ take the lower branch up to $c$ and the upper
branch afterwards. Each resulting increasing path satisfies the
pointwise first-order equation for $\int_0^1\mathcal F(q(v),y(v))\,dv$.
The derivative of this integral with respect to $c$ equals
$\mathcal F(q_-,y(c))-\mathcal F(q_+,y(c))$, positive by the displayed
area and continuity. Thus these pointwise stationary paths cover a
genuine interval of values. Any argument ruling out a mobile jump
for the game must use more than this local equation and the two
stability inequalities.
\section{Finitely many jumps at an affine probe}\label{st18:sec}

The last section bounded the areas of small jumps. We now show
that the jumps cannot accumulate, including at either end of the
power interval. In trace time the power is constant on each jump,
but the covariance need not move along the straight segment. We
choose a traversal that continues the velocity equation across
each short jump. A local estimate for two heat equations then
rules out a sequence of such intervals.

\subsection{Statement and notation}

Use the compact block and strict endpoint margins of
Section~\ref{trace:sec}. In particular $1\le k<n$, the inactive
slack interval has positive length, $0<\theta,s<1$,
$t^2=1-s^2$ and $0<|r|<1$. Recall the stationary equations
\eqref{trace:eq} with $y(v)=y_0+\epsilon v\mathbf I$,
$\epsilon>0$, $y_0\succ0$ and $\beta=\theta+(1-\theta)v$.
All covariance arguments use the half-covariance convention.
We keep the sum of traces $\operatorname{Tr}$ on pairs of
symmetric two by two matrices, the site repetition $[A]$
and the site average $(\cdot)_{\rm av}$ of Section~\ref{rev:cone}.

\begin{theorem}\label{st18:main}
Assume the compact-slack model of Section~\ref{trace:sec}: fixed $n$, $1\le k<n$, inactive slacks
restricted to an interval of positive length, $0<\theta,s<1$ and $0<|r|<1$. Let
$y(v)=y_0+\epsilon v\mathbf I$ with $y_0\succ0$ on both sides and $\epsilon>0$, and let the
terminal value $y_*$ exceed $y(1)$ by a positive definite increment. Then every admissible
solution of \eqref{trace:eq} has only finitely many interior jumps; in particular no sequence
of jumps accumulates at the initial or the final end of the prefix. The number of jumps may
depend on the solution.
\end{theorem}

\begin{corollary}\label{st18:count}
Under the reduction of Sections~\ref{rev:dim}--\ref{trace:sec}, failure of the
dimension limit forces an interval of stationary values at a fixed
affine probe for which the following holds. For any given countable
set of interior powers, at almost every value in that interval
every realizing path has a jump at a power outside the set with
nonzero area
\[
 D:\left(\int_0^1 M_D(u)\,du-\frac{M_D(0)+M_D(1)}2\right).
\]
Here $D$ is the jump of $q$ and $M_D$ uses the straight subdivision
at the common power. All these paths have finitely many jumps.
\end{corollary}
\begin{proof}
Combine Theorem~\ref{st18:main} with Lemma~\ref{trace:probe} and Corollary~\ref{trace:mobile}. In applying the count reduction the affine probe
can be chosen sufficiently small that the original oscillation
persists by the field modulus.
\end{proof}

\subsection{A different traversal inside each short jump}

Start with the straight subdivisions of Theorem~\ref{small:fourth}, in
unnormalized trace time $z=\operatorname{Tr}(q-q(0))$. Write $Q$
for the resulting covariance parameter, $U=Q'$ and $v$ for the
inverse of the time change, held constant during each inserted
interval. Its Lipschitz bound follows from the positive slope of
the probe. Let $S$ be the complement of the open inserted
intervals, including endpoints. For spatial Hessian $K$ of the
conditional log integral put
\[
 B(z)W=2\mathbb E\big[(K(z)[W]K(z))_{\rm av}\big].
\]
The tilted process of Section~\ref{rev:cone} gives $M'=B U$. We use the continuity,
moment bounds and cone properties in Sections~\ref{rev:cone} and~\ref{small:sec}.
In particular at an accumulation point $z_0$ of distinct
inserted intervals the operator $\mathcal T B(z_0)$ has simple
Perron eigenvalue one with positive definite right and left
eigenvectors. Hence for $B$ near $B(z_0)$ the equations
\begin{equation}\label{st18:aug}
  (I-\mathcal T B)U=\epsilon\mathbf I d,\qquad
                    \operatorname{Tr} U=1
\end{equation}
define a real analytic pair $(U,d)=(\Phi(B),\Psi(B))$ by matrix
inversion. Indeed testing the homogeneous system by the left
eigenvector gives $d=0$ and then the trace condition kills the
right eigenvector. The velocity at the center is positive definite,
and this persists uniformly in a neighborhood.

Suppose there is such an accumulation. Work locally about $z_0$,
on just the accumulating side if $z_0$ is an endpoint or touches
a different, fixed jump on the other side. In the latter case
the fixed jump is at precisely the power at $z_0$. On $S$ almost
everywhere, differentiation of the stationary equation gives
\eqref{st18:aug} with $d=v'$.

For each nearby short interval of length $l$ and jump $D_j$, let
$B_{D_j}(\Gamma)$ denote the response operator after an intermediate
covariance increase $\Gamma$, $0\preceq\Gamma\preceq D_j$. All powers in the
step are identical. Gaussian convolution therefore makes this a
function only of $\Gamma$ and the two endpoint data. It is uniformly
Lipschitz in $\Gamma$ in this range. To see the bound, conditional on
the entering field $x$, the intermediate conditional log integral
$F_\Gamma$ convolves the end data at the remaining covariance
$2[D_j-\Gamma]$. The intermediate law acts on a test $g$ by Gaussian
convolution of $g e^{\beta F_\Gamma}$ at covariance $2[\Gamma]$, evaluated
at $x$ and divided by the fixed $e^{\beta F_0(x)}$. Differentiate
along a segment of $\Gamma$ by the Gaussian heat identity. In the
backward derivative use
$\partial_\Gamma F_\Gamma[\Xi]=-[\Xi]:\nabla^2 F_\Gamma-
\beta\nabla F_\Gamma^\top [\Xi]\nabla F_\Gamma$. For the defining Hessian
products of $B_{D_j}$, the derivatives are bounded by the tilted
expectations of polynomials in spatial derivatives through order
four times $\|\Xi\|$. The uniform bounds in Section~\ref{rev:cone}
apply to every split, including by continuity at singular
increments. The same calculation for $M$ yields differential
$B_{D_j}(\Gamma)\,d\Gamma$.

We can enforce \eqref{st18:aug} throughout this interval while
holding $v$ fixed, allowing $d$ to differ from $v'$. Here are
details of the endpoint constraint. Write $P=D_j/l$. Then
\[
 (I-\mathcal T\overline B)P=0,\qquad
 \overline B=\int_0^1 B_{D_j}(uD_j)\,du .
\]
Thus $P=\Phi(\overline B)$, uniformly positive definite close to
the accumulation point. For continuous trial velocities $V$
of trace one, integral $D_j$ and small fixed uniform distance
from $P$, use $\Gamma(z)=\int_0^z V$ in local time. These velocities
are positive definite and $\Gamma$ stays in the allowed order interval.
Write $\mathcal L_B$ for the invertible map with output
$((I-\mathcal T B)U-\epsilon\mathbf I d,\operatorname{Tr}U)$.
Set
\[
 (U(z),d(z))=\mathcal L_{B_{D_j}(\Gamma(z))}^{-1}(C,1),
\]
where the constant $C\in E$ is chosen so
that $\int_0^l(U,d)=(D_j,0)$. In fact the average of the inverse
matrices is close to the inverse at the accumulation point
and invertible. Apply its inverse to $(P,0)$ to determine
$(C,1)$, whose last component must be one by the trace equation.
The update $V\mapsto U$ differs uniformly from $P$ by $O(l)$,
since replacing all $B_{D_j}$ by $\overline B$ gives $C=0$, $U=P$.
Its Lipschitz constant is $O(l)$ by the integral defining $\Gamma$.
For sufficiently short intervals contraction gives a fixed
point. Integrating the equation there gives
$l C=D_j-\mathcal T(M_{\rm right}-M_{\rm left})=0$.

Use these interpolations throughout a sufficiently small
neighborhood. They leave all endpoint laws unchanged.
The spatial data are continuous across the modified intervals
by the uniform small-step estimates, so $U=\Phi(B)$ gives a
continuous velocity, equal almost everywhere to $Q'$.
Consequently on the new traversal
\begin{equation}\label{st18:clip}
 U=\Phi(B),\qquad d=\Psi(B),\qquad
 \beta'=(1-\theta)\mathbf1_S d,\qquad
 \int_J d=0\ \text{on each completed jump }J.
\end{equation}
In particular $d$ has a sequence of zeros approaching $z_0$.
For simplicity translate $z_0$ to zero from now on.

\subsection{The two heat equations at a fixed reference power}

Use the quadratic reduction of Section~\ref{rev:smooth}. In the notation
\[
 F(z,x)=-\tfrac12 x^\top D_0(z)x+c(z)+G(z,S(z)x),
 \quad D_0'=2\beta D_0[U]D_0,\quad S'=2\beta S[U]D_0,
 \quad A=S[U]S^\top ,
\]
$A$ is uniformly positive definite locally and $G$ solves the
backward equation with diffusion $A$ and quadratic gradient
coefficient $\beta A$. In the transformed variable the tilted
density $p$ solves the forward equation with diffusion $A$ and
drift $2\beta A\nabla G$. All changes of variables have bounded
coefficients and inverses where needed. Put $b=\beta(0)$,
$u=e^{bG}$ and $w=p/u$. Direct differentiation gives
\begin{align}
 \partial_z u&=-A:\nabla^2u-(\beta-b)b u|\nabla G|_A^2,\notag\\
 \partial_z w&= A:\nabla^2w+(\beta-b)
   \left\{b w|\nabla G|_A^2-2u^{-1}\operatorname{div}
                                      (u w A\nabla G)\right\}.
 \label{st18:heat}
\end{align}
In particular the right sides apart from heat flow have the
factor $\beta-b$, without any derivative of $\beta$.
The operator $B$ has integrand $2K[H]K$ averaged against
$p=u w$, where
\[
           K=-D_0+b^{-1}S^\top\nabla^2\log u\,S.
\]
The spatial argument in the last expression is the transformed
variable. This formula will give analytic dependence without
analyticity assumptions on the time coefficients.

For the spatial dimension $m_0$ use weights
\[
 \rho_u(x)=u(0,x),\qquad
 \rho_w(x)=\rho_u(x)^{-1}(1+|x|)^{-m_0-2}.
\]
For either weight let the order-$j$ norm be the supremum of all
spatial derivatives through order $j$ divided by the weight.
Both weights have Lipschitz logarithm. Uniformly in a local time
interval, $u,w$ and the expressions multiplying $\beta-b$ in
\eqref{st18:heat} have bounded norms of every fixed spatial
order. Also $u/\rho_u$ is bounded away from zero. Indeed
the positive spatial derivatives of $G$ are bounded and
$\partial_z G$ is bounded. The density $p$ and each fixed
spatial derivative have exponential decay at every fixed rate.
The initial tilted density has this property by the strict initial
covariance and the quadratic reduction. To transport it, run the
diffusion with a common additive noise path at every initial
state. Its spatial flow and inverse have bounded derivatives of
each positive order by the bounded smooth drift and the
variational equations. Displacement is bounded by a constant
plus the Gaussian displacement at the given time. Changing
variables in the initial density at each noise path and averaging
proves the assertion. These arguments allow the rest of the
traversal outside the neighborhood to have measurable positive
semidefinite velocities with bounded norm.

Let $Z=(u,w,S,D_0)$ with the two order-two weighted norms and
the usual finite-dimensional norms. Then $B,U,d,A$ are real
analytic functions of $Z$ near $Z(0)$. This follows by the
convergent geometric series for the derivatives of $\log u$
in terms of $u$ and its first two derivatives, integrability of
$\rho_u\rho_w$, and \eqref{st18:aug}. In particular these maps
extend to analytic maps on a complex ball. The right sides for
$S,D_0$ at the fixed power $b$ have the same property.

\paragraph{Infinite order vanishing.}
In every fixed higher spatial norm the state is Lipschitz by
\eqref{st18:heat} and the bounds just proved. Beginning with
$d(0)=0$, we claim $d$ vanishes to arbitrary order at zero.
In detail, a Taylor polynomial with a remainder bound here means
an expansion along the real interval with no assumption of
classical higher time derivatives. If $Z$ has a polynomial of
degree $k$ with remainder $O(|z|^{k+1})$ in every fixed spatial
norm, so does $d$. Its polynomial must be zero by the accumulating
zeros. By \eqref{st18:clip}, $\beta-b=O(|z|^{k+2})$. Substitution
in the equations, using two extra spatial derivatives for the
heat terms, and integration give the next order expansion of
$Z$. This proves the claim inductively from $k=0$. The expansions
are one-sided at an endpoint. Infinite order by itself does not
suffice, so we give the convergence argument next.

\subsection{An estimate for the heat kernel near the center}

Write $P_J$ for convolution with covariance $2J$. We need
estimates uniform in the order of a time expansion. We supply
the details because smooth data alone would allow divergent
series at an endpoint of a heat evolution.

\begin{lemma}\label{st18:kernel}
Let $I\subseteq[-1,1]$ be an interval containing $0$ and let $H:I\to\mathbb R^{m_0\times m_0}_{\rm sym}$
satisfy $H(0)=0$, with derivative positive definite on $I$. Put $\varpi_j=(1+j)^{-3}$. Suppose
that for some $n\ge2$, with $G_n(\tau)=\sum_{j=1}^{n-1}H_j\tau^j$,
\[
 H_1\succ0,\qquad \|H_j\|\le\eta(1+j)^{-4}\ (2\le j<n),\qquad
 \|H(\tau)-G_n(\tau)\|\le\eta(1+n)^{-4}|\tau|^n\ (\tau\in I),
\]
where $\eta>0$ is small enough depending only on $H_1$.
For $0<\Lambda\le1$ and $\sigma\ne0$ in $I$, consider
\[
 K_\sigma(\tau)=P_{\Lambda\operatorname{sgn}(\sigma)(H(\sigma)-H(\tau))} f
\]
for real $\tau\in I$ with $|\tau|\le|\sigma|$. Let $K_{\sigma,j}$ be the coefficients through
$j<n$ at zero computed with $G_n$ in place of $H(\tau)$, retaining
the actual $H(\sigma)$. In either weighted order-two norm, for
$f$ bounded by one in the weighted norm of integer order greater than $m_0/2+11$,
\begin{align}
 \|K_{\sigma,0}\|&\le C,\qquad
 \|K_{\sigma,j}\|\le C\Lambda|\sigma|(1+j)^{-4}|\sigma|^{-j}
                                             \quad(1\le j<n),\notag\\
 \left\|K_\sigma(\tau)-\sum_{j<n}K_{\sigma,j}\tau^j\right\|
      &\le C\Lambda|\sigma|\varpi_n|\tau/\sigma|^n.                 \label{st18:kr}
\end{align}
The constants depend only on $H_1$, $m_0$ and the Lipschitz constant of the logarithm of the
weight; they are independent of $\Lambda,\sigma,n$ and $f$.
\end{lemma}

\begin{proof}
Use $\zeta=\tau/\sigma$ and the complex polynomial
\[
 J(\zeta)=\Lambda\operatorname{sgn}(\sigma)(H(\sigma)-G_n(\sigma\zeta)).
\]
On $|\zeta|\le r_n=1-(1+n)^{-4}$ we have
\begin{equation}\label{st18:parabolic}
 \operatorname{Re}J\succeq c\Lambda|\sigma|(1-\operatorname{Re}\zeta)I,
 \qquad \|J\|\le C\Lambda|\sigma|\sqrt{1-\operatorname{Re}\zeta}.
\end{equation}
Indeed $1-\operatorname{Re}\zeta^j\le
j^2(1-\operatorname{Re}\zeta)$ on the unit disk, by the
boundary trigonometric inequality and harmonic extension, and
$|1-\zeta^j|\le j|1-\zeta|$. The error at $H(\sigma)$ is absorbed by
the loss in radius. This gives both bounds by summation.

Uniformly in this disk, $P_J f$ and its first four derivatives
in $J$ have bounded order-two norm. Here is a weighted
justification. The complex Gaussian multiplier is
$\exp(-\xi^\top J\xi)$. Conjugation of the convolution by
$e^{\lambda\cdot x}$ for any fixed real vector $\lambda$ shifts
$\xi$ by $i\lambda$ up to sign. The modulus of the shifted
multiplier is bounded by $\exp(C|\lambda|^2)$ by completing the
square and using \eqref{st18:parabolic}, including the bound
$\|\operatorname{Im}J\|^2/\lambda_{\min}(\operatorname{Re}J)\le C$.
The shift is justified by the integrable complex Gaussian kernel
for strictly positive real part. Thus the conjugated operator is
bounded in each $L^2$ Sobolev norm by Fourier transformation.
Derivatives in $J$ can be placed on the input, two spatial
derivatives each. To pass to the weighted supremum norm, take a
smooth partition into unit lattice cubes with bounded overlap.
For the contribution from a cube about $k$ to the cube about $l$,
take $\lambda$ in the direction $l-k$ of length exceeding the
logarithmic Lipschitz constant of the weight by two, using zero
for $k=l$. Sobolev embedding with order greater than $m_0/2+2$
bounds the resulting order-two contribution by
$C e^{-|l-k|}$ times the high input norm after division by the
target weight. A fixed integer input order greater than $m_0/2+11$
suffices. This proves the bound. The same argument on compact
subsets with strictly positive real part gives analytic
dependence, since there the shifted multipliers and their
difference quotients converge in operator norm.

Let $Y(\zeta)=P_{J(\zeta)} f$. On the circle of radius $r_n$,
$J'$ and $J''$ have norms at most $C\Lambda|\sigma|$. The coefficients
of $J'''$ are bounded by $C\Lambda|\sigma|/(1+j)$ at index $j$, so its
circle $L^2$ norm is also at most $C\Lambda|\sigma|$. We detail a
one-power improvement over the direct estimate on $Y'''$.
For $i=1,2,3$ write $P^{(i)}$ for the $i$th covariance
derivative applied to $f$ and evaluated at $J(\zeta)$.
The normalized coefficients (coefficients multiplied by
$r_n^j$) of $P^{(1)}$ are $O((1+j)^{-2})$ by its bounded second
circle derivative. In
\[
 Y'''=P^{(1)}J'''+3P^{(2)}[J',J'']
                         +P^{(3)}[J',J',J']
\]
the first product has normalized coefficient $O(\Lambda|\sigma|/(1+j))$
by convolving $(1+j)^{-2}$ with $(1+j)^{-1}$. The other terms
have first circle derivatives bounded in $L^1$ by $C\Lambda|\sigma|$,
using also the fourth covariance derivative.
This gives the same coefficient bound for those terms by
integration by parts. Hence the normalized coefficients of $Y$
for $j\ge1$ are bounded by $C\Lambda|\sigma|(1+j)^{-4}$, including the first
two by direct differentiation.

Since $r_n^{-n}$ is uniformly bounded, the coefficient estimate
and the series tail yield \eqref{st18:kr} for $Y$ on
$|\zeta|\le r_n$. On the remaining real strip up to
$|\zeta|=1$, replace $\zeta$ by $\pm r_n$ with the same sign
in $Y$ and its truncated polynomial. The polynomial changes
by at most $C\Lambda|\sigma|(1+n)^{-4}$. To compare the real kernel to
$Y$ at that inner point, the covariance difference costs at
most $C\Lambda|\sigma|(1+n)^{-4}$ by the hypothesis and the first derivative
bound on $G_n$. On the inner real interval it costs at most
$C\Lambda|\sigma|(1+n)^{-4}|\zeta|^n$. These comparisons use ordinary
nonnegative real covariance segments and the bounded covariance
derivative up to zero by differentiation on the input. Since
$r_n^n$ is bounded below, this proves the lemma.
\end{proof}

\subsection{Convergence at the putative accumulation point}

\begin{proof}[Proof of Theorem~\ref{st18:main}]
Rescale time by $z=\Lambda\tau$, with $\Lambda>0$ small. Use $[-1,1]$, or
$[0,1]$ or $[-1,0]$ at a one-sided boundary. Below, time arguments
are in these rescaled units. Put
\[
     H(\tau)=\int_0^\tau A(\sigma)\,d\sigma,\qquad
     E_n=\sup_{\tau\ne0}\frac{1}{|\tau|^n}
             \left\| Z(\tau)-\sum_{j<n} Z_j \tau^j\right\| ,
\]
with the coefficients from the infinite order expansions and
with the order-two norms. Every $E_n$ is finite, but no initial
growth bound on these numbers is assumed. We will prove
\begin{equation}\label{st18:maj}
                 E_n\le \delta\varpi_n\qquad(n\ge1)
\end{equation}
for fixed small $\delta>0$ and all sufficiently small fixed $\Lambda$.
The first estimate follows from the real Lipschitz bound.

We record a composition rule. If \eqref{st18:maj} holds through
$n-1$, then for any of our fixed analytic maps of $Z$ the
corresponding remainder bounds through $n-1$ are $C\delta\varpi_j$,
and at $n$ the bound is $C(E_n+\delta\varpi_n)$. Indeed for
$\mathcal R_j f=f-\sum_{l<j} f_l \tau^l$, use
\[
 \mathcal R_j(fg)=(\mathcal R_j f)g+\sum_{l<j} f_l \tau^l\mathcal R_{j-l}g .
\]
The formula applies to bounded bilinear products. The coefficient
at order $l$ is bounded by the corresponding remainder constant.
For the variable $Z-Z(0)$ the sup norm costs $O(\delta)$ and
the constant coefficient is zero. As
$\sum_{l=0}^j \varpi_l\varpi_{j-l}\le C_0 \varpi_j$ by splitting at $j/2$,
a product of $k$ such variables under a norm-one multilinear
form has remainder constant at $n$ bounded by
$k C_1^k\delta^{k-1}(E_n+\delta\varpi_n)$ and at $j<n$ by
$C_1^k\delta^k \varpi_j$, enlarging $C_1$ if necessary. This follows
also by applying the formula to the first slot and continuing
through the remaining slots. Summation of the analytic expansion
for small $\delta$ proves the rule.

Apply the rule to $A$ and integrate. The coefficients of $H$
of order $2\le j<n$ have size at most $C\delta (1+j)^{-4}$
and its degree $n-1$ remainder is at most
$C\delta(1+n)^{-4}|\tau|^n$. Thus Lemma~\ref{st18:kernel} applies,
taking $\delta$ small independently of $n$. Apply the rule also
to $d$, whose coefficients all vanish. Equation~\eqref{st18:clip}
then gives
\begin{equation}\label{st18:small}
 |\beta(\tau)-b|\le C\Lambda (E_n+\delta\varpi_n)|\tau|^{n+1}.
\end{equation}
The parts $S,D_0$ have order-$n$ remainder constants bounded by
$C\Lambda\delta\varpi_n+C\Lambda^2(E_n+\delta\varpi_n)$, by integrating the
analytic right sides at fixed $b$ and bounding the difference
using \eqref{st18:small}. Here $\varpi_{n-1}/n\le C\varpi_n$.

For the backward equation of $u$, write $g(\sigma)$ for the term
multiplying $\beta-b$ in \eqref{st18:heat}, including its sign.
The heat representation has boundary term
$P_{\Lambda(H(1)-H(\tau))}u(1)$ and, up to sign, the integral
\begin{equation}\label{st18:duh}
       \Lambda\int_\tau^1 (\beta(\sigma)-b) P_{\Lambda(H(\sigma)-H(\tau))}g(\sigma)\,d\sigma .
\end{equation}
For $w$ the boundary is at $-1$ and the two differences of
covariance parameters are reversed, with integral from $-1$ to
$\tau$. The real heat formulas follow from the differential
equations by differentiation of the convolution. They hold in
the weighted spaces by the uniform higher spatial bounds.

For now suppose both time directions are available. Each boundary
term has remainder at order $n$ bounded by $C\Lambda \varpi_n |\tau|^n$
by Lemma~\ref{st18:kernel}. For the integral \eqref{st18:duh}
use the polynomial obtained by integrating the kernel coefficients
of that lemma from $0$ to $1$, retaining the actual $g(\sigma)$ and
$\beta(\sigma)-b$. These coefficients are integrable by
\eqref{st18:small}. For $\sigma\ge |\tau|$ the remainder estimate of the
lemma applies directly. For $0<\sigma<|\tau|$ the polynomial at that
$\sigma$ is bounded by $C|\tau/\sigma|^n$ using the coefficient estimates.
Whenever it occurs, the actual kernel on the part $|\sigma|<|\tau|$
is bounded by $C$ by real Gaussian convolution. It follows
that the total remainder is at most
\[
 C\Lambda^2(E_n+\delta\varpi_n)
  \left(\int_0^{|\tau|}\sigma^{n+1}(1+|\tau/\sigma|^n)\,d\sigma+
            \int_{|\tau|}^1 \sigma^{n+1}|\tau/\sigma|^n\,d\sigma\right)
 \le C'\Lambda^2(E_n+\delta\varpi_n)|\tau|^n .
\]
The forward integral is treated by reflection. These are
the true expansion polynomials by uniqueness of a polynomial
modulo $O(|\tau|^n)$.

\paragraph{One-sided boundaries.}
If the center is an endpoint the integral on the truncated
side has length $|\tau|$ and is bounded directly by
\eqref{st18:small}. Its polynomial is zero. It remains to justify
the boundary term based at zero, which now has no separating
heat interval within the rescaled domain.

In transformed spatial coordinates, at the original left endpoint $b=\theta$ and $w(0)$ is a Gaussian
density times a constant. Indeed division by $e^{\theta G}$
removes the entire nonquadratic part of the initial tilt.
At the original right endpoint $b=1$ and $u(0)=e^{G(0)}$
is a Laplace transform of a finite positive compactly supported
measure by the terminal completion of Section~\ref{rev:smooth}. In the
first case Gaussian convolution of $w(0)$ is analytic in the
covariance parameter near zero in the weighted order-two norm,
by the positive definite initial covariance and Gaussian decay.
In the second case convolution multiplies the integrand at slope
$\xi$ by $e^{\xi^\top J\xi}$ for covariance $2J$. Its power series
converges in the weighted norm by bounded slopes and the weight
$\rho_u=u(0)$. If instead zero adjoins a fixed jump, the function
on that side, $w(0)$ on the left or $u(0)$ on the right, has
already passed through an interval of power $b$ and strictly
positive definite total transformed diffusion. This uses the
positive definite jump matrices in Corollary~\ref{trace:mobile}, and we
may retain the straight traversal in that fixed jump. Thus by
\eqref{st18:heat} it is a positive-time heat convolution, analytic
under an additional small covariance change by the same weighted
Gaussian bounds. In every case the composition rule applied to
the analytic boundary map at $\pm\Lambda H(\tau)$ gives a remainder
constant $C\Lambda\varpi_n$, since the bound on $H$ at order $n$ uses
only $E_{n-1}$. All constants may depend on this fixed boundary.

\paragraph{Closing the estimates.}
We have shown, independently of $n\ge2$,
\[
 E_n\le C\Lambda\varpi_n+C\Lambda^2(E_n+\delta\varpi_n).
\]
Choose $\delta$ first as required for composition and the kernel
lemma, then $\Lambda$ small enough to absorb the last terms and prove
\eqref{st18:maj} by induction. In particular $Z$ is represented
by its power series on the interior of this interval, with
one-sided representation if appropriate. The analytic function
$d=\Psi(B)$ of that state has zero series. Hence $d$ vanishes on
a neighborhood on the side of accumulation.
Equation~\eqref{st18:clip} makes $v$ constant there, impossible
since distinct jumps occur at distinct original times. This
rules out all accumulations on the compact trace interval and
proves Theorem~\ref{st18:main}.
\end{proof}

\subsection{Analytic probes}

\begin{corollary}\label{st18:analytic}
The finiteness conclusion holds for any probe $y(v)$ real analytic
on a neighborhood of $[0,1]$, with $y'(v)$ strictly positive
definite on both sides and with the same strict endpoint margins.
For this probe and any prescribed countable set $\mathsf J$ of interior powers, the set of values
\eqref{trace:val} of admissible solutions all of whose jumps of nonzero area occur at powers
in $\mathsf J$ has Lebesgue measure zero.
\end{corollary}
\begin{proof}
Replace $\epsilon\mathbf I$ in \eqref{st18:aug} by $y'(v)$,
using the fixed value of $v$ throughout each jump. The left
Perron test still gives the inverse. Adjoin $v$ to $Z$, so
$\Phi,\Psi$ depend analytically on this enlarged state. The
extra equation is $v'=\mathbf1_S d$ in the original trace
units. Its expansion beyond the constant is zero at the
putative accumulation point by the same induction, and
its order-$n$ remainder constant in rescaled time is at most
$C\Lambda(E_n+\delta\varpi_n)$ by the argument of \eqref{st18:small}.
This term is also absorbed after shrinking $\Lambda$. All the other
arguments are unchanged.

The assertion on values uses the analytic-probe forms of
Theorem~\ref{trace:thm} and Corollary~\ref{trace:mobile}, whose proofs
change only as follows. For the assertion on values,
Section~\ref{rev:cone} uses $y'(v)$
in the same bordered equation and the positive lower bound on
$y'$ to parametrize by trace. The smooth Fredholm argument of
Section~\ref{rev:smooth} adds only the compact term involving
$y''(v)\delta v$ since $\delta v$ is a primitive of the scalar
velocity variation, up to endpoint data. In the first variation
the probe terms cancel by $\delta y=y'(v)\delta v$ and
$\beta'=(1-\theta)v'$. At each jump the probe is continuous,
so Corollary~\ref{trace:mobile} gives the same area term. Finiteness
now permits its countable finite-dimensional Morse--Sard
argument.
\end{proof}

\section{How a jump must move at a scale maximum}\label{mo:sec}

A stationary value can vary with the power of a jump. The next
test uses the fact that the value must occur as a dimension
increment, while the profile must be a derivative of the
\emph{same} limiting pressure. Below we write $V$ for $\mathcal V$ in
\eqref{trace:val}, and $a_i$ for the areas $\mathfrak a_i$
of Corollary~\ref{trace:mobile}. We use a second time coordinate
$x\in[0,1]$ to separate changes in covariance from changes in
power. Write
\[
        \beta=b(x),\qquad y((b(x)-\theta)/(1-\theta))=Y(x).
\]
Here $Y,b$ are analytic on a neighborhood of the closed interval,
$Y'\succ0$, $b'>0$, $b(0)=\theta$, $b(1)=1$, with strict initial
and terminal margins as above. The terminal parameter is $y_*$.
In this section the symbol $Y$ denotes a deterministic path.
Fix a scale limit as in Section~\ref{bl9:sec} on the compact-slack model,
\[
 U(c,y)=\lim_{\nu\to\infty}c\,G_{\lfloor c m_\nu\rfloor}(y),
             \qquad c>0,\quad U(0,y)=0.
\]
Use local uniform convergence, with extraction on a countable
dense set and extension by the moduli in Sections~\ref{mx8:model}--\ref{bl9:sec}. Include the
terminal coordinate in $y$. Fix $0<A<B$, $L\in\mathbb R$ and set
\[
  E(z,Y,b,y_*)=\max_{A\le c\le B}
                \{U(c,y)-zc+Lc^2/2\}.
\]
Work on the open set where this exceeds both endpoint values.
Use Lebesgue measure in $z$ and independent absolutely continuous
coefficients for small perturbations of $Y,b,y_*$. Specifically use all monomials $x^j$ in each matrix coordinate of $Y$ and all polynomials
$x^{j+1}(1-x)$ in $b$, with independent uniform coefficients on $[-\eta4^{-j},\eta4^{-j}]$, and
each terminal coordinate with an independent uniform coefficient on $[-\eta,\eta]$. Choose $\eta>0$ small enough to preserve
the strict inequalities. Such experiments can be centered at any
allowed analytic parameters.

\begin{theorem}\label{mo:main}
Use Lebesgue measure in $z$ times the law of the coefficients of the experiment. At almost every
point of the indicated open set the following hold. The function $E$ is twice differentiable in
every finite coordinate slice; the maximizing $c$ is unique and $c=-E_z$; put $c_z=-E_{zz}$.
The maximizing scale has a stationary profile $M$ with finitely many interior jumps at $x_i$, of
powers $s_i=b(x_i)$ and areas $a_i$ (Corollary~\ref{trace:mobile}), and
\[
 g_i=\frac{\Delta M_i:Y'(x_i)}{b'(x_i)}>0,\qquad
 \mathcal A=\sum_i\frac{a_i^2}{g_i}.
\]
Partition the parameters by the number of jumps and the orders of contact at the ends of the
continuous segments (Section~\ref{mo:sec}, second subsection). At almost every point the jump
powers are differentiable in $z$ relative to the piece containing the point, with derivatives
$s_{i,z}$, and, with $V$ the stationary value,
\begin{equation}\label{mo:motion}
 V=z-Lc,\qquad \sum_i a_i s_{i,z}=1-Lc_z,\qquad
               (-c_z)(\mathcal A-Lc)\ge c .
\end{equation}
In particular $c_z<0$ and $\mathcal A>Lc$. If $L\ge0$, then $\mathcal A>0$ and
$\sum_i a_is_{i,z}\ge1$, so at least one jump of nonzero area moves with $z$.
\end{theorem}

The sign in the last inequality is important. A bound on the
available areas limits the negative curvature in the scale variable.
The theorem does not assume an isolated stationary solution or an
invertible linearization of its fixed point equation.

\subsection{Regular probes and supporting profiles}

Here and below perturbations $h$ of $Y$ have an optional terminal
part $h_*$, while $\psi$ denotes a perturbation of $b$ vanishing
at both endpoints. In finite coefficient slices $E$ is locally
semiconvex, meaning that addition of a fixed positive quadratic
form makes it locally convex. More precisely its Hessian, at
points of second differentiability, satisfies
\begin{equation}\label{mo:hess}
 D^2 E[(w,h,\psi)]^2\ge
 -C\left(\|h\|_{C^1}^2+\|h_*\|^2+\int_0^1\psi^2\,dx\right).
\end{equation}
The $C^1$ norm here is only on the prefix, and $w$ varies $z$.
The constant is independent of the polynomial degrees. The
neighborhood for taking a variation may shrink with its degree.

To prove this, first use finite grids in $x$ with initial and
terminal draws and the powers $b(x_l)$ on successive increments.
These grids give the same limit by subdivision and the field
modulus. Represent each Gaussian increment by a positive square
root loading on a standard normal. In a direction of unit field
norm the first two loading derivatives on an interval of length
$\ell$ are bounded by $C\sqrt\ell$, by factoring out
$\sqrt\ell$ and using the strict margins. The initial and terminal
bounds are $C$. Use the entropy representation of each log
integral, obtained from the nonnegative relative entropy against
its normalized exponential tilt. Hold the maximizing joint
law of standard normals, signal and configuration fixed while
changing the parameters. This gives a touching lower bound in
which the exponent is averaged and each conditional entropy is
subtracted with coefficient the reciprocal power. Normalize
the base configuration measure once to a probability, retaining
its constant.

The relative entropy of the full maximizing law against the
base product is at most $CD$. Indeed the pressure has a uniform
lower bound by the base-law trial, and the exponent is bounded
above by $CD$ plus a small fixed multiple of the squared norm of
the Gaussian strategy field. The entropy inequality and its
Gaussian exponential moment absorb half the entropy. In
particular each of the first two differentiated cumulative
fields has expected squared norm at most $CD$ by its bounded
base covariance. The same bound holds for the residual by the
energy estimate (or by the preceding lower bound retaining the
negative square). Cauchy--Schwarz bounds the negative part of
the averaged second derivative of the exponent by $CD$.

For an interval of length $\ell$ the mean conditional entropy
is at most $CD\ell$. Indeed, divided by the squared power it
is the power derivative of the corresponding conditional log
moment averaged over the preceding tilt. Subdivide the Gaussian
increment at unchanged power. Differentiating its heat
convolution in the power gives the integral of the squared
conditional gradient contracted with the half-covariance
increment, with the tilted law at the subdivision point. This
is the single-step identity used in Section~\ref{rev:smooth}. Conditional
Jensen and the terminal energy bound give the assertion.
The two endpoint powers are fixed. Thus the reciprocal-power
cost in the second derivative, after normalization, is at most
$C\sum_l\ell_l\psi(x_l)^2$. This touching argument gives the
semiconvex bound by second differences. Pass to the grid limit,
then to scale limits and maxima, proving \eqref{mo:hess}.
The field part of the proof still works with extra fixed
independent covariance layers, of bounded total trace, by
varying only the original loadings.

By finite-dimensional Alexandrov differentiability and Fubini,
almost every parameter is twice differentiable in every finite
coordinate slice at once. Here and below use the nested countable
family of initial slices containing $z$. At such a point $E_z=-c$
determines the maximizing scale. Gradients within each slice at
nearby differentiability points have the corresponding first
order expansion. Indeed subtract the quadratic Taylor polynomial
and bound each supporting slope by secants of length $\delta$
times the distance to the center. After division by that
distance the errors are $O(\delta)+o(1)/\delta$ by semiconvexity.

At these points we have a stationary solution with
\begin{align}
 V&=z-Lc,\qquad
 E_h=c\left(M_*:h_*-\int_0^1 M:h\, b'\,dx\right),\notag\\
 E_\psi&=c\int_0^1\psi\,M:Y'\,dx .                 \label{mo:obs}
\end{align}
We detail the use of Lemma~\ref{trace:probe}, because a stationary value
alone would be insufficient. Add independent positive dyadic
layers in the original power coordinate, as in that lemma, with
total size tending to zero. On each such box the maximum stays
interior. At a point of coordinate differentiability in the box
take maximizing mesh indices and the adjacent increments of Theorem~\ref{mx8:fixedth} and Section~\ref{bl9:sec}. These give the stationary value equal to the derivative
of the penalty $zc-Lc^2/2$. The prefix and terminal moments in
that argument are the limits of the field derivatives of the
maximizing terms, with the prefix measured against minus
Lebesgue measure in power. In fact the dyadic layer tests
determine the tails of these measures and the terminal atom,
hence all continuous tests by approximation. Let the boxes
shrink. The compactness and isolated-block continuity in Lemma~\ref{trace:probe} give stationarity at the desired probe, and uniqueness
of the maximizing scale fixes $c$. For each polynomial field
direction the supporting slopes of the maximizing mesh terms
converge to $E_h$ by the two secant bounds at the limiting
probe, using the uniform field semiconvexity just proved.
The same slopes identify a unique response up to null sets by
polynomial density. This specifies all one-sided values by
monotonicity. Finally a power perturbation at fixed $Y$ changes
the field at fixed power by $-Y'\psi/b'$ to first order.
Approximate this smooth tangent by polynomials and use the
uniform field modulus (Lipschitz in sup norm by the energy
bound) to get the last formula in \eqref{mo:obs}. The jumps
are finite by Corollary~\ref{st18:analytic}. Their $g_i$ are
strictly positive by monotonicity and stationarity.

\subsection{Recovering the motion from weak observations}

We give details to handle singular stationary solutions. Complete
each profile from \eqref{mo:obs} by straight subdivisions of jumps.
Use a separate unit interval of time $u$ on each continuous
segment and each jump. Parametrize continuous segments by
normalized trace, so $\operatorname{Tr}Q$ is affine with positive
slope $R$ on each. Write $x=x(u)$ for the original probe
coordinate, constant on a jump. In this subsection primes on
$Q,M,x$ denote $u$ derivatives, while $Y',b'$ are evaluated in
the original coordinate. On each continuous segment
\begin{equation}\label{mo:aug}
 (I-\mathcal T B_0)Q'=Y'(x)x',\qquad
 \operatorname{Tr}Q'=R,\qquad M'=B_0 Q'.
\end{equation}
Here $B_0$ denotes the operator called $B$ in
Section~\ref{st18:sec}, to distinguish it from the scale endpoint.

The first two equations are invertible for $(Q',x')$ all the
way to the two ends of each segment. This is the bordered
inversion of Section~\ref{rev:cone}. In the stable case the positive
inverse of $I-\mathcal T B_0$ takes $Y'$ to a positive definite
matrix, and at Perron eigenvalue one the left eigenvector pairs
strictly positively with $Y'$. In particular $Q'$ is positive
definite. The equations give smoothness on the closed segments
using one-sided derivatives. Indeed the derivatives of expectations
of products of spatial derivatives of the conditional function
are again sums of such expectations with coefficients polynomial
in $Q'$ and $b(x)$, by the backward and forward equations.
The initial continuity and moment bounds are those of Sections~\ref{trace:sec}--\ref{small:sec}. This bootstraps \eqref{mo:aug} to every fixed
order.

At either end of each continuous segment there is a least
$k\ge1$ with $x^{(k)}\ne0$. Otherwise apply the one-sided
argument of Section~\ref{st18:sec}, with actual speed given by
the bordered equation on this segment and no short jumps inside.
The hypothesis of infinite order vanishing there now holds by
assumption, since the change to $v=(b(x)-\theta)/(1-\theta)$
has positive derivative. The opposite side is an initial or
terminal boundary or a fixed genuine jump. The same estimates
force constant $x$ locally, contrary to strict increase.

Partition the good parameters by jump count and this finite list
of orders. Within each part take countably many measurable
pieces covering up to a null set on which the completed profiles
are continuous in the product of the piecewise $C^1$ norms of
$Q,x$ and the Euclidean norm of $q_*$. This is Lusin's theorem
on bounded parameter sets. For measurability, derivatives in
\eqref{mo:obs} are limits of difference quotients. The moments
recover the one-sided values by approximation of interval tests.
The jumps of a monotone trace are enumerated by the rational
levels strictly between their endpoint traces, removing duplicates
and sorting. Trace inverses, derivatives and endpoint orders
follow by countable limits. It suffices to work at points of
density of their pieces on every line in a finite rational
coordinate direction, by Fubini. In particular nearby points
can be taken in the same piece.

Here are the needed secant estimates. Vary $z$ or $b$ in a
fixed rational polynomial direction, keeping $Y,y_*$ fixed.
Take differences on the piece, and normalize by the sum of
the profile distance just specified and the absolute size
of the parameter step. The normalized differences of
$Q,x$ are precompact in piecewise $C^1$. To check this, the
fixed-block smooth dependence in Section~\ref{rev:smooth} bounds
differences of $B_0,M$ and of each of the above finitely
differentiated spatial expectations in the uniform norm by a
constant times
\[
  \|\delta q_*\|+\|\delta Q\|_{C^1}
                          +\|\delta(b\circ x)\|_\infty .
\]
Only values of the power enter this bound. One can use the
mild equations on the finite concatenation, where all diffusions
are strictly positive, including on jumps. The time derivative
formulas for the expectations give the same bound for their
first derivatives. Thus the normalized $B_0$ differences are
equicontinuous on each segment. Equation \eqref{mo:aug} and
the affine jump parametrizations give the claimed compactness.
Repeated differentiation of the equations gives convergence of
the required one-sided endpoint jets along further subsequences.
More explicitly, for any finite jet order take all spatial
products obtained by successively differentiating the defining
expectations to that order. Their normalized differences are
bounded and equicontinuous by the preceding estimates, and the
remaining endpoint formulas use only $R$, the jets of $Y,b$
and lower-order jets already obtained.

Suppose now that the profile distance divided by the step size
were unbounded. On a subsequence the normalized parameter change
tends to zero. Denote the limits of normalized differences with
dots. The derivative observations in \eqref{mo:obs} have zero
normalized change, by second differentiability in each finite
slice. Thus $\dot c=0$, $\dot M_*=0$ and for every smooth
matrix test $H$,
\begin{equation}\label{mo:weak}
 0=\sum_{\rm cont}\int_0^1 H(x):(\dot M x'-M'\dot x)\,du
             -\sum_i H(x_i):\Delta M_i\,\dot x_i .
\end{equation}
Indeed differentiate the observations on the continuous segments
and integrate by parts, retaining their boundary terms. First
take $H=b'h$, then use density. All variations here are between
the displayed solutions, so no continuation through a singular
linearization is presumed.

The continuous integrals induce nonatomic measures because $x$
is strictly increasing there. Thus every $\dot x_i=0$.
Stationarity on the continuous pieces gives
$\dot Q x'-Q'\dot x=0$, since the nonatomic densities vanish
on each disjoint open segment and extend continuously to its
ends. Consequently
\[
       \dot x=x'\gamma,\qquad \dot Q=Q'\gamma,\qquad
       \gamma=\operatorname{Tr}(\dot Q)/R .
\]
The second identity uses density of the set where $x'>0$.
The function $\gamma$ is affine on the segment. At an end of
order one $\dot x=0$ gives $\gamma=0$. At an end of order $k>1$
we have $\dot x^{(k-1)}=0$ by the common order on the piece.
Differentiating $x'\gamma$ gives $x^{(k)}\gamma=0$ there as well.
Thus $\gamma$ vanishes identically. All jump endpoints are now
fixed to first order, so the straight jump segments also have
zero variation. The terminal equation gives $\dot q_*=0$.
This contradicts normalization.

We have proved a bound by the step size in every such direction.
Divide by the signed step. The limit exists since the difference
of two subsequential limits satisfies the same homogeneous
argument \eqref{mo:weak}. In that argument one uses the linearized
stationarity identities and matching endpoint constraints, which
are linear in the secants in the limit. The same reasoning gives
linearity in rational directions. Extend linearly on each finite
slice to real directions. The derivatives so obtained satisfy
all differentiated identities and estimates by continuity.

\paragraph{A uniform estimate for localized variations.}
For any sequence of polynomial power tests with uniformly
bounded sup norms and uniformly bounded jets at the segment
endpoints through the largest order just used, denote the
resulting profile variations by $\partial_\psi$. At the fixed
good point,
\begin{equation}\label{mo:bound}
 \|\partial_\psi Q\|_{C^1}+\|\partial_\psi x\|_{C^1}
 +\|\partial_\psi q_*\|+|c_\psi|
       \le C_0(1+\sqrt{(E_{\psi\psi})_+}) .
\end{equation}
The constant may depend on the point and the uniform bounds.
Indeed the mixed derivatives $E_{z\psi}$ and $E_{h\psi}$ for
each fixed field direction are bounded by the right hand side
with a direction-dependent constant. Apply Cauchy--Schwarz
to the Hessian on the plane of that direction and $\psi$ after
adding the diagonal defect in \eqref{mo:hess}. This controls
$c_\psi$ directly. The explicit $b'$ variation in $E_h$ involves
$\int M:h\,\psi'\,dx$, bounded by integration by parts against
the fixed bounded-variation function $M:h$.

If \eqref{mo:bound} failed, divide the linearized profiles by
the left side along a violating sequence. The power forcing
then tends uniformly to zero, with the needed jets tending
to zero at each endpoint. The compactness proof above uses
only the uniform norm of this forcing for $C^1$ compactness,
because $b$ enters the spatial expectation equations without
derivatives and is absent from the first two equations of
\eqref{mo:aug}. For clarity, pass simultaneously to uniform
limits of normalized variations of all fixed spatial products
by a diagonal subsequence. Their first-order evolution equations
pass to the limit with zero forcing. These equations and
\eqref{mo:aug} give smooth limiting variations on each segment.
At each endpoint the differentiated equations give convergence
of the jets there, inductively using only endpoint jets of the
forcing. No uniform bound for its derivatives away from the
endpoints is required. The mixed derivative bounds now give
\eqref{mo:weak} again, contradicting unit norm. This proves
\eqref{mo:bound}.

\subsection{The determinant inequality}

For a variation of $z,b$ with derivatives $w,\psi$ and with
$Y,y_*$ fixed, the first variation is
\begin{equation}\label{mo:variation}
 w-L\dot c=\dot V=\int_0^1\psi M:Y'\,dx+
           \sum_i a_i\dot s_i,\qquad
 \dot s_i=\psi(x_i)+b'(x_i)\dot x_i .
\end{equation}
Indeed use the formula of Corollary~\ref{trace:mobile}, on the completed
segments. On continuous pieces the isolated-block terms are
$-M:\dot Q\,d\beta+M:dQ\,\dot\beta$. The quadratic correction
cancels the $\dot Q$ term and subtracts
$M:\dot Y\,d\beta+M:d(Q-Y)\,\dot\beta$ after integration by
parts, with $\dot Y=Y'(x)\dot x$ here. The surviving term is
$M:Y'\psi\,dx$. The endpoint terms of this integration and
the integral on each jump give exactly $a_i\dot s_i$.
These first variations hold for the secants just constructed
by smooth dependence on the finite concatenation. Setting
$w=1,\psi=0$ gives the middle identity of \eqref{mo:motion}.

Choose polynomials $\psi$ with values $p_i=a_i/g_i$ at the
jumps, zero at $0,1$, and all positive-order derivatives up
to the required order zero at these finitely many points.
Use a sequence bounded in sup norm tending to zero pointwise
off the jumps. Such polynomials follow by approximating smooth
shrinking bumps in the fixed finite differentiability norm
and correcting the finitely many jets by Hermite interpolation.
In the jump-free case take the zero test.

Differentiate the last observation in \eqref{mo:obs} with the
test held fixed, using integration by parts as in
\eqref{mo:weak}. The continuous contributions tend to zero
after division by the bound in \eqref{mo:bound} for a varying
direction, by dominated convergence on each strictly increasing
segment. In the $z$ direction the bound is fixed. Thus
\begin{align*}
 E_{z\psi}&=-c\sum_i g_i p_i s_{i,z}+o(1)
              =-c(1-Lc_z)+o(1),\\
 E_{\psi\psi}&=c\sum_i g_i p_i(p_i-s_{i,\psi})
                     +o(1)(1+\sqrt{(E_{\psi\psi})_+}).
\end{align*}
By symmetry $c_\psi=-E_{z\psi}$, and by
\eqref{mo:variation} we have
$\sum_i a_i s_{i,\psi}=-L c_\psi+o(1)$.
The second line therefore bounds $E_{\psi\psi}$ and yields
\[
 E_{\psi\psi}\longrightarrow c\mathcal A+Lc^2(1-Lc_z).
\]
The defect in \eqref{mo:hess} on the $(z,\psi)$ plane tends
to zero. Nonnegativity of the limiting determinant gives
\[
 (-c_z)\{c\mathcal A+Lc^2(1-Lc_z)\}
                       \ge c^2(1-Lc_z)^2 .
\]
Canceling terms proves \eqref{mo:motion} and completes the
proof of Theorem~\ref{mo:main}.

\begin{corollary}\label{mo:curv}
For each allowed analytic probe, locally uniformly in probes
with common strict margins and upper and lower slope bounds,
there is a finite $K$, depending only on these margins and slope
bounds, such that every scale limit satisfies
\[
                    c\longmapsto U(c,y)+Kc\log c
                       \quad\text{is convex on }(0,\infty).
\]
For $L=0$ and almost every probe in the experiment,
$\int_I c/\mathcal A\,dz\le B-A$ for every open interval $I$ of
slopes on which the maximum is interior.
\end{corollary}
\begin{proof}
Write $d_i=\operatorname{Tr}\Delta M_i$. The split response
lies between its endpoints in positive semidefinite order
by the conditional gradient martingale. Hence $|a_i|\le C d_i^2$
by $D_i=\mathcal T\Delta M_i$, and $g_i\ge c_0 d_i$. The
energy bound controls $\sum_i d_i$ uniformly for the realized
profiles, so $\mathcal A\le K$ for a common finite $K$.
For $L>K/A$, a strict chord violation of convexity of
$U+Lc^2/2$ on any subinterval of $[A,B]$ persists over an
open set of slopes and perturbations with the maximum interior
to that subinterval. This contradicts Theorem~\ref{mo:main}
applied there. Let $L$ decrease to $K/A$. Thus the distributional
second derivative of $U$ is locally a measure bounded below
on each such interval by $-(K/A)\,dc$. Subdivision gives the
bound $-(K/c)\,dc$ and the first claim. For the last assertion
integrate \eqref{mo:motion}, using monotonicity of the maximizing
scale in $z$ and its total variation bound.
\end{proof}

\section{When a decrease needs unbounded size ratios}\label{dr:sec}

Convexity of every scale limit would still allow slow downward
drift. We show that this scenario forces a continuous ordered
family of functions on a common probe neighborhood. The
stationary equations hold at the derivatives of these functions.
They also satisfy a further identity involving their second
derivatives. First we give a way of tracking areas through
changes in the number of jumps.

\subsection{An area test continuous under coalescence}

For the stationary solution of Section~\ref{mo:sec} put
$\mu=\sum_i a_i\delta_{x_i}$. We use tests $\chi$ smooth
and zero at $0,1$. Subscripts on a derivative of the isolated
pressure $f$ indicate here that the entire covariance path
including $q_*$ is held fixed in $x$ coordinates. Then
\begin{equation}\label{dr:area}
 \int\chi\,d\mu
  =\partial_{b,\chi}f(q;b)
       +\frac12\int_0^1 M:\mathcal T M\,\chi'\,dx
       -\int_0^1 \chi\,M:Y'\,dx .
\end{equation}
To see this, vary only the powers in the right side of the
value formula \eqref{trace:val}. The derivative of
$f$ integrates $M:dQ$ against $\chi$ on the completed path,
including the jump traversals. Integrating the middle term
by parts cancels the continuous $M:\mathcal T\,dM$ and supplies
the endpoint averages on jumps. This is the calculation of
\eqref{mo:variation} with fixed positions in $x$.

\begin{lemma}\label{dr:continuity}
Let $(q^{(k)},q^{(k)}_*)$ be stationary solutions at analytic probes
$(Y^{(k)},b^{(k)},y^{(k)}_*)$ with a common energy bound and common strict
margins, and let $(q,q_*)$ be a stationary solution at an analytic probe
$(Y,b,y_*)$. Suppose $q^{(k)}\to q$ in $L^1(0,1)$, $q^{(k)}_*\to q_*$,
$y^{(k)}_*\to y_*$ and $Y^{(k)}\to Y$, $b^{(k)}\to b$ in $C^1[0,1]$. Then
$\int\chi\,d\mu^{(k)}\to\int\chi\,d\mu$ for the area measures of these
solutions and every smooth $\chi$ vanishing at $0$ and $1$. No uniform bound
on the numbers of jumps is assumed.
\end{lemma}
\begin{proof}
The last two terms of \eqref{dr:area} are continuous by
stationarity and boundedness: by \eqref{trace:eq},
$M=\mathcal T^{-1}(q-y)$, so $M^{(k)}\to M$ in $L^1$. The isolated pressure at fixed
$b+\xi\chi$ is continuous for each small $\xi$ by the
fixed-block field modulus and the change of variable to power.
Indeed monotone bounded paths converge at continuity points of
their limit also along converging arguments at those points,
and the power inverses converge uniformly.

We justify differentiation of this convergence. At fixed inner
size the second power derivative in this one smooth direction
is uniformly bounded, first on all finite grids. To check this
let the successive powers be $\beta_l$ and their perturbations
$\chi_l$, putting $w_l=\chi_l/\beta_l$, with zero perturbations
at the extreme draws. Use unnormalized conditional log integrals
$F_l$ here. Differentiating each conditional recursion gives
\[
 \dot F_{l-1}=\mathbb E_{l-1}
          [\dot F_l+w_l(F_l-F_{l-1})]
\]
under the tilted continuation, with zero terminal derivative.
The same notation includes the initial field draw with its
fixed power. Iteration expresses the derivative at the root
as the tilted expectation of $\sum_l w_l(F_l-F_{l-1})$.
Summation by parts gives coefficients of bounded total absolute
sum since $w$ has uniformly bounded variation. All $F_l$
have bounded fixed moments under the tilt by quadratic growth
and the fixed-block estimates. The same iteration starting at
any prefix and conditional Jensen give uniform second moments
of $\dot F_l$. The derivative of the log joint density of the
fields is
\[
       \sum_l\{\chi_l(F_l-F_{l-1})
                   +\beta_l(\dot F_l-\dot F_{l-1})\}.
\]
Another summation by parts bounds its second moment uniformly.
Differentiating the root expectation now gives the asserted
second derivative bound, including the derivative of $w_l$
whose variation is also bounded. All bounds persist in a fixed
small interval of $\xi$. Step approximation and two-sided
secants therefore give convergence of the derivatives as well.
This proves the lemma.
\end{proof}

\begin{corollary}\label{dr:uniform}
If oscillation occurs at an allowed analytic probe, there are
an open interval $J$ strictly between its limiting extremes,
a probe neighborhood and $\eta>0$ with the following property.
At every sufficiently close analytic probe, every stationary
solution in the common compact bounds with $V\in J$ has
\[
                \max_i |a_i|\ge\eta,\qquad
                   \mathcal A\ge\eta
\]
after decreasing $\eta$ if needed. One can require a jump of
this size away from both ends, and even away from any given
finite set of interior powers, choosing $J$ and the neighborhood
after that set.
\end{corollary}
\begin{proof}
At the initial probe choose a value strictly between the two
extremes outside the null set of Corollary~\ref{st18:analytic}
for the prescribed finite set. Use the closed energy and
monotonicity bounds of the count reduction. If the asserted
separation failed along shrinking neighborhoods and intervals,
take a convergent subsequence as in Lemma~\ref{trace:probe}. At the
limiting value there is a nonzero area away from the forbidden
points. Choose a smooth test supported near that jump missing
the other finitely many limiting jumps and forbidden points.
By Lemma~\ref{dr:continuity} its pairing remains bounded away
from zero. On this support
$\sum |a_i|\le C\sum d_i^2$ with $d_i$ as in
Corollary~\ref{mo:curv}. Jumps with $d_i<\epsilon$ contribute
at most $C'\epsilon$, and the rest have bounded number for
fixed $\epsilon$. Thus an individual area is bounded away
from zero there. The $g_i$ have a uniform upper bound.
This gives both assertions, using the same contradiction with
the allowed distance from forbidden points tending to zero.
\end{proof}

\subsection{A common family for slow drift}

Use the product experiment of Section~\ref{mo:sec} without $z$,
including its compact parameter box, with its product topology.
Call this box $\mathcal P$. The series converge uniformly with
their first derivatives. All functions below are viewed on
this same box. We may reduce its radii but keep all positive.
A scale limit is called convex here and below if $c\mapsto U(c,y)$
is convex on $[0,\infty)$; recall that $U(0,y)=0$ by the convention
of Section~\ref{mo:sec}.

\begin{theorem}\label{dr:slow}
Suppose oscillation occurs at the center. If every scale limit
is convex in $c$ throughout some such neighborhood, there is
a smaller box and a jointly continuous family $H_t(y)$,
$0\le t\le1$, nonincreasing in $t$, such that
\[
      H_0(y)>\sup J>\inf J>H_1(y)
                           \qquad(y\in\mathcal P)
\]
for an interval as in Corollary~\ref{dr:uniform}. Each $H_t$
is a uniform limit of maxima of $G_m$ over intervals of indices
going to infinity and obeys the semiconvex bound
\eqref{mo:hess} without $z$.

For each fixed $t$, at almost every probe, there is a stationary
solution with $V=H_t$ whose responses give the derivatives in
\eqref{mo:obs} with factor $c=1$. For this solution
\begin{equation}\label{dr:pin}
 \sum_i a_i s_{i,\psi}=0,\qquad
 \lim_j D^2_{bb}H_t[\psi_j,\psi]=\sum_i a_i\psi(x_i),
 \qquad
 \lim_j D^2_{bb}H_t[\psi_j,\psi_j]=\mathcal A .
\end{equation}
Here $\psi$ is any fixed polynomial power direction and
$\psi_j$ are the localized tests used in Section~\ref{mo:sec},
with $\psi_j(x_i)=a_i/g_i$. In particular, on a single
full-measure set of probes the values in $J$ obtained at
rational $t$ are dense in $J$ and each such value has the
last limit bounded below by the same positive constant.
\end{theorem}

\begin{proof}
Choose high indices $l_j\to\infty$ and later low indices
$r_j$ with values at the center converging to the upper and
lower limits. Shrink the box so that the strict separations
from $\overline J$ persist uniformly. We can also keep a
common positive distance between every limiting value at the
low indices and $\inf J$. Convexity and $U(0,y)=0$ make
$U(c,y)/c$ nondecreasing. Consequently a fixed positive
decrease at any sequence of probes in this compact box
requires size ratios tending to infinity. Otherwise take
convergent subsequences of the probes and ratios and use
a scale limit. In particular $r_j/l_j\to\infty$.

Consider the ordered list of continuous functions
\[
        H_{j,k}(y)=\max_{k\le m\le r_j}G_m(y),
                              \qquad l_j\le k\le r_j .
\]
The functions are uniformly bounded and equicontinuous.
Consecutive differences are $O(1/l_j)$ in sup norm by
the adjacent bound. Take a probability $\pi$ of full support
on $\mathcal P$. Parametrize this list by the decrease in
$\int H_{j,k}\,d\pi$, divided by the total decrease, and
interpolate linearly. The denominator is bounded below by
the fixed separation. Repeated parameter values give identical
functions by order and full support. This parametrization is
equicontinuous in sup norm. Indeed two ordered functions
separated by $\epsilon$ at one probe are separated by
$\epsilon/2$ on a ball of a common radius there. By compactness
and full support these balls have a common positive lower
mass. Thus their integral difference cannot tend to zero.
By the Arzel\`a--Ascoli theorem, take a uniformly converging
subsequence on the product to get $H_t$. The vanishing mesh in function norm lets us use actual
list entries at any fixed $t$. The touching proof of
\eqref{mo:hess} transfers directly to the maxima.

For the statement on stationarity it is convenient to end
the family a little before the low endpoint. At the center
stop at a value strictly below $\inf J$ but strictly above the
low limit. Rescale this initial portion to $[0,1]$ and shrink
the box again if necessary. This retains the uniform strict
separations and puts every retained value a positive distance
above the low-index values on the entire box.

Fix $t$ and a probe of differentiability on all finite slices.
Choose the list entries converging to $H_t$ and maximizing
indices $m_j$ at this probe. Then $r_j/m_j\to\infty$ by the
fixed separation. Extract a scale limit centered at $m_j$.
For $1\le c\le 2$ we have
\[
   U(c,\tilde y)/c\le H_t(\tilde y)\quad(\tilde y\in\mathcal P),
                 \qquad U(c,y)/c=H_t(y).
\]
The equality follows from equality at one and monotonicity
of this ratio. Use the maximum over $[1,2]$ with penalty
$cH_t(y)+(c-3/2)^2$, with the scalar $H_t(y)$ fixed.
At $y$ the unique contact is $3/2$. The selection argument
for \eqref{mo:obs} applies. Indeed at the base probe the
envelope is bounded above on the box by
\[
       \max_{1\le c\le 2}
          \{c(H_t(\tilde y)-H_t(y))-(c-3/2)^2\},
\]
with equality there. This bound has derivative $3/2$ times
that of $H_t$. The two supporting secants in each direction
therefore identify the limiting moment against that derivative
after division by $3/2$. The box permits both secants in
each finite coordinate direction almost everywhere. The
penalty derivative gives $V=H_t(y)$.

We may now apply the measurable-piece and secant proof of
Section~\ref{mo:sec} directly to $H_t$, with normalization one
and no $z$ coordinate. All it used for the profile estimates
was stationarity, the gradient observations and the Hessian
lower bound. Since $\dot V=\partial_\psi H_t$ here,
\eqref{mo:variation} gives $\sum_i a_i s_{i,\psi}=0$.
The localized second derivative formula now gives
\[
 D^2_{bb}H_t[\psi_j,\psi_j]
 =\mathcal A+o(1)\left(1+
              \sqrt{(D^2_{bb}H_t[\psi_j,\psi_j])_+}\right),
\]
which proves boundedness and the last limit. For the mixed
derivative differentiate the $\psi_j$ observation in the
fixed direction $\psi$. Its continuous contributions vanish
and the jump terms give
$\sum_i a_i(\psi(x_i)-s_{i,\psi})=\sum_i a_i\psi(x_i)$.
Finally intersect the full-measure sets for rational $t$
and use continuity in $t$ and Corollary~\ref{dr:uniform}.
\end{proof}

\subsection{A single sufficient condition covering both scales}

For a pressure envelope $P$ consider the property
\begin{equation}\label{dr:test}
 \lim_{\delta\downarrow0}
 \sup_{\substack{\psi\ {\rm polynomial},\ \psi(0)=\psi(1)=0\\
          \|\psi\|_\infty\le1,\ \int_0^1\psi^2\,dx\le\delta}}
                    D^2_{bb}P[\psi,\psi]=0 .
\end{equation}
The supremum uses derivatives on finite coordinate slices, at
a common point of second differentiability. The zero polynomial
is included. The limit asks whether a uniformly bounded power
perturbation concentrated near a set of vanishing length can
have an order-one second derivative.

\begin{corollary}\label{dr:testthm}
In the compact-block count reduction it suffices to verify
\eqref{dr:test} almost everywhere on the analytic experiments
for the following two kinds of maxima.
\begin{enumerate}
\item Interior scale envelopes $E$ with $L=0$, including almost
every slope in the interior contact set.
\item Uniform limits of maxima of $G_m$ over integer intervals
whose left endpoints tend to infinity.
\end{enumerate}
Failure of the dimension limit forces a violation in at least
one of these experiments on a set of positive measure. In both
cases the exceptional tests can be chosen concentrated near
finitely many interior points.
\end{corollary}
\begin{proof}
Suppose failure and retain oscillation at a small strict affine
probe and on a neighborhood. If some scale limit violates a
convexity chord at an analytic probe there, the chord can be
chosen with positive endpoints by continuity at zero. Take
a still smaller experiment about this probe. An open interval
of slopes then gives interior contact throughout. The determinant
argument at $L=0$ gives $\mathcal A>0$ and
$E_{\psi_j\psi_j}\to c\mathcal A$ with the localized tests.
Dividing the tests by a common finite sup bound gives the first
violation. Otherwise Theorem~\ref{dr:slow} applies. For some
rational $t$, $H_t$ lies strictly in $J$ on an open subset
of positive probability by continuity. Its last limit in
\eqref{dr:pin} gives the second violation by the same
normalization.
\end{proof}

The order of limits in \eqref{dr:test} matters. Bounded first
derivatives against integrable tests and even convexity do not
imply it. For an elementary example take a fixed $s\in(\theta,1)$
and
\[
                  P(b)=\int_0^1 (b(x)-s)_+\,dx .
\]
On strictly increasing paths $P_\psi=\int_{b^{-1}(s)}^1\psi$
and $P_{\psi\psi}=\psi(b^{-1}(s))^2/b'(b^{-1}(s))$.
It is convex with a bounded gradient density and violates
\eqref{dr:test} even at an affine $b$. This scalar example
shows why a pressure-specific estimate is needed.

\subsection{An exact eigenvalue of the response at the jumps}

One can make the preceding test more selective. In both
alternatives there must be a particular eigenvalue, with a
prescribed eigenvector. Use either $P=E$ at $L=0$ with
$\rho=c$, or $P=H_t$ with $\rho=1$ at a good point of
Theorem~\ref{dr:slow}. In the latter case take $H_t\in J$.
Write $a=(a_i)$ for the area vector, $G=\operatorname{diag}(g_i)$
and $\ell$ for the number of interior jumps in this subsection.
In these applications $a\ne0$. For $v\in\mathbb R^\ell$ let
$\psi^v_j$ be bounded polynomial tests equal to $v_i$ at the
jumps, tending to zero off them, with the endpoint and jet
conditions of Section~\ref{mo:sec}. The tests may be taken
linear in $v$. To distinguish the two experiments put
$\iota=1$ for the interior scale maximum $E$ and $\iota=0$
for the fixed limit $H_t$. Write
\[
 I_\psi=\int_0^1\psi(x)\,M(x):Y'(x)\,dx .
\]

\begin{theorem}\label{dr:unit}
Let $P$ be either the interior scale envelope $E$ of Section~\ref{mo:sec} with $L=0$,
and $\rho=c$ (then $\iota=1$), or a function $H_t$ of Theorem~\ref{dr:slow} at a
probe where $H_t\in J$, or the function $H$ of Lemma~\ref{upd:last}, and $\rho=1$
(then $\iota=0$). At almost every point of the corresponding experiment the
selected stationary solution has $a\neq0$, and there is a symmetric positive
semidefinite matrix $K$ such that
\[
 \lim_{j,k\to\infty} D^2_{bb}P[\psi^v_j,\psi^w_k]=v^\top K w,
 \qquad K G^{-1}a=\rho a .
\]
The limit is independent of the chosen localizing sequences.
In particular $\rho^{-1}G^{-1/2}K G^{-1/2}$ has eigenvalue
one with eigenvector $G^{-1/2}a$. For each fixed polynomial
direction $\psi$, $D^2_{bb}P[\psi,\cdot]$ is represented on the
open interval by a finite signed measure $\nu_\psi$ and
\begin{equation}\label{dr:proj}
 \sum_i\frac{a_i}{g_i}\nu_\psi(\{x_i\})
          =\rho\left(\sum_i a_i\psi(x_i)+\iota I_\psi\right).
\end{equation}
Thus even the weaker requirement that these mixed derivatives
have no interior atoms, for the countably many polynomial
directions $x^{j+1}(1-x)$, suffices in place of \eqref{dr:test}.
\end{theorem}
\begin{proof}
Differentiate the observation
$P_\varphi=\rho\int\varphi M:Y'\,dx$ in a fixed direction
$\psi$ as in \eqref{mo:weak}. This gives the measure
\begin{align*}
 \nu_\psi={}&\rho_\psi\,M:Y'\,dx+
 \rho\sum_{\rm cont}x_\#\big(
      (\partial_\psi M\, x'-M'\partial_\psi x):Y'(x)\,du\big)\\
 &+\rho\sum_i g_i(\psi(x_i)-s_{i,\psi})\,\delta_{x_i}.
\end{align*}
Here $x_\#$ denotes pushforward from the indicated segment.
Its term has no atoms. Let $k(\psi)$ be the column of atomic
coefficients. For $E$ the slope $z$ is fixed in a power
variation. Since $V=z$ at $L=0$, \eqref{mo:variation} gives
$0=I_\psi+\sum_i a_i s_{i,\psi}$. For $H_t$ the derivative
of $V=H_t$ is $I_\psi$ itself, so $\sum_i a_i s_{i,\psi}=0$
by \eqref{dr:pin}. For the function $H$ of Lemma~\ref{upd:last},
\eqref{dr:pin} holds by the paragraph following that lemma. Pairing $k(\psi)$ with $G^{-1}a$ now
gives \eqref{dr:proj}.

If all the stated directions had atomless mixed derivatives,
the measure $\mu+\iota(M:Y')\,dx$, with
$\mu=\sum_i a_i\delta_{x_i}$, would annihilate every
$x^{j+1}(1-x)$. Multiplying the measure by $x(1-x)$ and
using polynomial density on $[0,1]$ (uniqueness in the Hausdorff
moment problem) would force it to vanish
in the interior. Its atoms there have masses $a_i$, which
contradicts $a\ne0$.

For $\psi=\psi^v_j$ the total variation is bounded by
$C(1+\sqrt{(P_{\psi\psi})_+})$ by \eqref{mo:bound} and the
fixed-block estimates. Pairing with $\psi$ itself bounds
$P_{\psi\psi}$ and hence this total variation uniformly.
More precisely the nonatomic part is bounded in absolute
measure by a common multiple of
\[
               dx+\sum_{\rm cont}x_\#(du),
\]
a fixed nonatomic finite measure. For any fixed polynomial
$\varphi$ vanishing at the ends, symmetry gives
\[
   \int\varphi\,d\nu_{\psi^v_j}
       =\int\psi^v_j\,d\nu_\varphi\longrightarrow v^\top k(\varphi).
\]
Hence all weak subsequential limits agree in the interior by
density. The common domination of the nonatomic parts ensures
that no new atom can appear there and that the vectors
$k(\psi^v_j)$ converge to the same vector, denoted $Kv$.
This vector depends linearly on $v$ and is independent of the
sequence. Testing against $\psi^w_k$ now gives the joint limit
by the same domination. Symmetry gives $K=K^\top$, and
\eqref{mo:hess} gives positive semidefiniteness as the defect
vanishes. Finally $I_{\psi^v_j}\to0$ by bounded convergence
off the finitely many jumps. Thus \eqref{dr:proj} gives
$(G^{-1}a)^\top K v=\rho a^\top v$ for every $v$.
\end{proof}

The density term $\iota I_\psi$ in \eqref{dr:proj} does not enter the
relation $KG^{-1}a=\rho a$ because $I_{\psi^v_j}\to0$ along the
localizing tests.

For the scalar example above, with one unit jump and $\rho=1$,
both $G$ and $K$ are the scalar $1/b'(b^{-1}(s))$. The unit
eigenvalue is therefore compatible with the general shape
constraints on a pressure. The example supplies no stationary
solution of the Gaussian block equations.

\section{Detection by a fixed change of power}\label{rev:localized}

The eigenvector in Theorem~\ref{dr:unit} uses the locations,
sizes and signed areas of the jumps. It is useful to remove
those unknowns from the choice of the probing direction. We do
this for both scale regimes using the continuity of the area test.
The proof also relates the earlier results on the count to the
power response without assuming a convergent stationary branch.

For $j\ge0$ write $\chi_j(x)=x^{j+1}(1-x)$. At a good point
of either experiment in Theorem~\ref{dr:unit}, define
\[
 \Theta_j(P)=\sup_{0<u<1}\big|\nu_{\chi_j}(\{u\})\big|,
 \qquad
 \int\varphi\,d\nu_{\chi_j}=D^2_{bb}P[\chi_j,\varphi]
\]
for polynomial $\varphi$ zero at the ends. This definition
does not require knowing a jump location. For example, one
can take the supremum of the absolute values of the measure
of closed intervals of length at most $\delta$ inside
$[\epsilon,1-\epsilon]$, let $\delta\downarrow0$, and then
let $\epsilon\downarrow0$. Compactness and continuity of the
total variation measure on decreasing neighborhoods justify
the first limit. One can equivalently use intervals with rational
endpoints in the open interval, taking the limit in $\epsilon$
afterwards. Approximating the interval indicators by continuous
tests and then polynomials also verifies measurability in the
experiment.

\begin{theorem}[A fixed polynomial test]\label{rev:single}
Suppose the expected normalized logarithms fail to converge
at some correlation. Then there are a compact-block problem
obtained by the reduction of
Sections~\ref{rev:dim}--\ref{trace:sec}, an integer $j\ge0$ and
$\delta>0$ for which
\[
                             \Theta_j(P)\ge\delta
\]
on a set of positive measure in one of the following experiments.
\begin{enumerate}
\item $P$ is the interior scale maximum of
Section~\ref{mo:sec} at $L=0$. The experiment includes the
slope $z$ on a bounded open interval.
\item $P$ is one fixed uniform limit of maxima over integer
intervals as in Theorem~\ref{dr:slow}. The experiment varies
only the analytic probes, on a neighborhood where $H_t\in J$.
\end{enumerate}
Moreover, before selecting $j$, one can choose a finite list of
the $\chi_j$ and a common positive lower bound for the largest
$\Theta_j$ on a whole smaller open parameter set, up to a null set.
There is no claimed bound here on the length of the list
independent of the problem.
\end{theorem}

\begin{proof}
The concentration and continuity criterion
\cite[Corollary~8.1]{concentration} permits the choice of a nonzero
interior correlation of failure. Sections~\ref{rev:dim}--\ref{trace:sec}
give a fixed block, strict margins and an affine center at which
a positive oscillation persists. We work within its analytic
neighborhood. The two alternatives below refer to that same
block.

If a scale limit violates a convexity chord at an analytic probe
in the neighborhood, choose a bounded interval of slopes with
strict interior contact there, as in
Corollary~\ref{dr:testthm}. At $L=0$ the selected stationary
value equals $z$. Choose a slope $z_0$ in this interval outside
the null set of Corollary~\ref{st18:analytic} for the empty
prescribed set. Every stationary solution at that value and
probe has a nonzero area measure. If there is no such violation,
use the ordered family of Theorem~\ref{dr:slow} and choose a
rational $t$ for which the center value of $H_t$ is strictly
inside the common interval $J$. Every solution in the indicated
bounds at this value has nonzero area by
Corollary~\ref{dr:uniform}. In either case denote the chosen
center value by $v_0$. We consider only the closed bounds of
the reduction, which are uniform in a small probe neighborhood.

For the chosen experiment use the measure
\[
       \widehat\mu=\sum_i a_i\delta_{x_i}+\iota(M:Y')\,dx
\]
from \eqref{dr:proj}. The density is included for the scale
maximum, where $\iota=1$, and omitted for $H_t$, where $\iota=0$.
There exist $q<\infty$ and $\gamma>0$ such that for every
solution within these bounds at sufficiently close analytic
parameters and stationary values close to $v_0$,
\begin{equation}\label{rev:finitewitness}
       \max_{0\le j\le q}\left|\int\chi_j\,d\widehat\mu\right|
                              \ge\gamma .
\end{equation}
Indeed, otherwise take the first $k$ tests with errors less
than $1/k$ at parameters and values within $1/k$ of the
center. Compactness as in Lemma~\ref{trace:probe} gives a
limiting solution at $v_0$. Its area pairings are the limits
of the corresponding pairings by Lemma~\ref{dr:continuity}.
The density term also converges in $L^1$, since $M$ converges
in $L^1$ and $Y'$ converges uniformly. Thus the limiting
$\widehat\mu$ annihilates every $\chi_j$. By polynomial
density (uniqueness in the Hausdorff moment problem on $[0,1]$)
the finite signed measure $x(1-x)\widehat\mu$ is zero.
Its mass at each interior jump is $x_i(1-x_i)a_i$, since
the density contributes no atom. Hence every area would
vanish, a contradiction.
The same compactness argument supplies a solution at the
chosen center by approaching it through regular parameters
if necessary.

At the regular points under consideration, the estimates of
Corollary~\ref{mo:curv} give
\[
    \sum_i |a_i|/g_i\le C\sum_i\operatorname{Tr}\Delta M_i
                    \le C_1 .
\]
The factor $\rho$ in Theorem~\ref{dr:unit} is bounded below by a
positive $\rho_0$ for both experiments. Therefore
\eqref{dr:proj} and \eqref{rev:finitewitness} imply
\[
                 \max_{j\le q} \Theta_j(P)\ \ge\ \rho_0\gamma/C_1 .
\]
Shrink the open slope interval and the probe box in the first
case or use continuity of the fixed $H_t$ in the second.
This gives the finite list on an open set of positive measure.
At least one index works on a set of positive measure.
\end{proof}

\paragraph{What would suffice.}
For these maxima it would suffice to prove that,
for each fixed $j$ separately, the derivative of the scalar
response $P_{\chi_j}$ with respect to the power path has no
interior atom almost everywhere in the experiments of
Theorem~\ref{rev:single}. The
derivative in this assertion is that of the limiting maximum.
The absence of atoms in each finite problem does not by itself
survive the limit. The scalar example in Section~\ref{dr:sec}
explains why a bound on the first derivatives alone leaves
this issue unresolved.

\subsection*{A test using squared cell masses}
Fix a direction $\chi_j$ and a compact interval
$J_0=[d,e]\subset(0,1)$ with $d<e$. Write
$\nu=\nu_{\chi_j}$ and let $d=t_0<\cdots<t_q=e$
be a partition. Use $C_i=[t_{i-1},t_i)$ for $i<q$ and
$C_q=[t_{q-1},e]$ so that both endpoints are counted exactly
once. Along any sequence of partitions with mesh tending to
zero,
\[
 \sum_{i=1}^q\nu(C_i)^2
  =\int_{J_0^2}\sum_{i=1}^q
     \mathbf 1_{C_i}(u)\mathbf 1_{C_i}(v)\,
                         d(\nu\otimes\nu)(u,v)
  \ \longrightarrow\ \sum_{u\in J_0}\nu(\{u\})^2 .
\]
Indeed the integrand is bounded by one and converges pointwise
to the indicator of the diagonal, including at $(e,e)$.
Use dominated convergence against $|\nu|\otimes|\nu|$ and
then Fubini on the diagonal. Only the countably many atoms
contribute.

Let $\pi$ denote the product probability of the experiment,
including normalized Lebesgue measure on the slope interval
for $E$ and only the analytic probes for the fixed $H_t$.
The cell evaluations are measurable by continuous approximation.
The same holds for $|\nu|(J_0)$, since
$|\nu|(J_0)=\lim_{i\to\infty}\sup\{\int f\,d\nu\}$, the supremum
taken over a countable dense subset of the unit ball of
$C_c(U_i)$, for open sets $U_1\supset U_2\supset\cdots$ with
intersection $J_0$ (continuity from above of the finite
measure $|\nu|$). On the parameter set $\{|\nu|(J_0)\le \Lambda\}$ the
sum of squares is bounded by $\Lambda^2$. We may therefore integrate
the limit over this set. The limiting integral is zero exactly
when there are no atoms in $J_0$ almost everywhere on that set.
Taking positive integers $\Lambda$ and $J_0=[1/k,1-1/k]$, $k\ge3$,
exhausts the interior up to a null set of parameters. This
test concerns the derivative of the limiting maximum, with
the dimension limit taken before the partition is refined.

The square must be taken before averaging over parameters.
For instance, let $\nu=\delta_U$ with $U$ uniform on $J_0$.
The sum is one for every realization. The mean measure is
uniform on $J_0$, and the sum for that measure is bounded by
the mesh divided by $e-d$, which tends to zero. Thus a moving
atom can disappear under averaging even when its mass is
constant.
\section{From compact blocks to finite orbits}\label{rev:secondary}

The argument using the powers of stationary jumps is one way to
study the dimension limit. There is also a direct question about
finite systems. Can repeating the same two finite sets of
strategies and targets change a normalized log integral by a
fixed amount at arbitrarily large sizes? The next reduction
makes this question sufficient for the count problem.

In this part $D$ denotes the number of actions on each side,
$n$ a block size and $m=D/n$ its multiplicity. The signal
correlation $r$ and the payoff correlation $r_0=t^2r$ are
distinct parameters. We fix $s,t>0$ with $s^2+t^2=1$ and
root power $0<\theta<1$. A block orbit on side $i$ is the
uniform law of the pairs $(x_i,b_i)$ obtained from one pair
by a subgroup of simultaneous coordinate permutations. Thus
$\|x_i\|^2=n$, $x_i\ge0$ and $b_i=u_i\mathbf1-a_i$, with a
constant tie $u_i$ and nonnegative slack $a_i$ vanishing
wherever $x_i>0$. The two subgroups and orbits may differ.

\paragraph{Capped slacks.}
In the notation of Section~\ref{bal9:sec}, let $G^H_m(n,k,u)$ be defined as
$G_m(n,k,u)$, except that the inactive factor $\Phi((u_i-z_{ia})/s)
=\int_0^\infty\varphi_s(u_i-a-z_{ia})\,da$ is replaced by
$\int_0^H\varphi_s(u_i-a-z_{ia})\,da$.

\begin{lemma}[Capped slacks]\label{os:cap}
Fix $0<\theta<1$, $0<s<1$, $t^2=1-s^2$, $|r|<1$ and $T<\infty$. There are
$C,c,H_0>0$, depending only on $\theta,s,r,T$, such that for all
$n\ge2$, $1\le k<n$, $|u_1|,|u_2|\le T$, $H\ge H_0$ and $m\ge1$, with $D=mn$,
\[
 0\le G_m(n,k,u)-G^H_m(n,k,u)\le C\big(H^{-2}\log H+e^{-cH^2}\big)+e^{-D}.
\]
\end{lemma}

\begin{proof}
Write $Z$ and $Z_H$ for the two integrals (Gaussian normalizations included,
so every factor is at most $(2\pi s^2)^{-1/2}$ or at most one), and
$\mathcal P_D(Z)=(D\theta)^{-1}\log\mathbb EZ^\theta$. The lower bound is
$Z_H\le Z$. Let $\mathcal E_R$ be the event that both operator norms are at
most $R$. A $\tfrac14$-net argument (the Gaussian tail bound on a net of each
unit sphere) gives
$\Pr(\mathcal E_R^c)\le 4\cdot9^{2D}e^{-DR^2/8}$. Always $Z\le e^{C_1D}$
(at most $4^D$ supports, $c_k^m\le e^{C_1D}$, bounded factors); on
$\mathcal E_{R_0}$ with fixed $R_0$, an event of probability at least $1/2$,
restricting slacks to $[0,1]$ gives $Z_H\ge e^{-C_2D}$, since each factor is
at least $e^{-C(1+z^2)}$ and $\sum_a z_{ia}^2\le t^2R_0^2D$. Choosing $R$ with
$R^2/8\ge\theta(C_1+C_2)+2+2\log 9+\log(8/\theta)$ makes
$\mathbb E[Z^\theta\mathbf 1_{\mathcal E_R^c}]\le\theta e^{-2D}\,\mathbb EZ_H^\theta$.
Indeed the left side is at most $4\cdot9^{2D}e^{-DR^2/8}e^{\theta C_1D}$ and
$\mathbb EZ_H^\theta\ge\frac12e^{-\theta C_2D}$, so the ratio is at most
$8e^{-2D}(\theta/8)^D\le\theta e^{-2D}$.

On $\mathcal E_R$, $\|z_i\|^2\le t^2R^2D$, so for every pair of strategies
the set $S$ of inactive sites (both sides) with $z_{ia}<-H/2$ has
$|S|\le\sigma D$, $\sigma=8t^2R^2/H^2$. At an inactive site outside $S$ the
slack law $\propto\varphi_s(u_i-a-z_{ia})$ on $a\ge0$ is a normal law of mean
$\mu=u_i-z_{ia}\le T+H/2$ conditioned on $a\ge0$; this family is
stochastically increasing in $\mu$, so the mass above $H$ is at most
$2e^{-(H/2-T)^2/(2s^2)}\le e^{-c'H^2}$ for $H\ge H_0$. Hence, for each
configuration, the product of the inactive factors outside $S$ is at most
$\exp(4De^{-c'H^2})$ times the product of the capped factors, since the
ratio of the full to the capped factor at one site is $1/(1-p)\le e^{2p}$ when
the mass $p$ above $H$ is at most $1/2$, and there are at most $2D$ inactive
sites. Let $W_S$ be
the integral over strategies that vanish on $S$, with the factors on $S$
omitted and capped factors elsewhere, and $V_S$ the same with the capped
factors on $S$ restored. Then
\[
 Z\mathbf 1_{\mathcal E_R}\le e^{4De^{-c'H^2}}\sum_{|S|\le\sigma D}W_S,
 \qquad V_S\le Z_H .
\]
Call a matched cell $(a,b)$ incident on $S$ if $a\in S$ on side one or
$b\in S$ on side two. Because the strategies in $W_S$ vanish on $S$, $W_S$ is
a function of the non-incident cells. Given these, for each fixed
configuration the scores $z_{1a}$ $(a\in S)$ and $z_{2b}$ $(b\in S)$ are
built from disjoint sets of incident cells, hence independent, each normal
with variance $t^2\|x_j\|^2/D=t^2$. A restored factor therefore has
conditional mean $\Pr(u_i-H\le N\le u_i)\ge\Pr(u_i-1\le N\le u_i)
\ge c_0:=\Pr(T\le N\le T+1)$, $N\sim\mathcal N(0,1)$, for $H\ge1$ (since
$s^2+t^2=1$; the minimum over $|u_i|\le T$ is at $u_i=-T$). So
$\mathbb E[V_S\mid\text{non-incident cells}]\ge c_0^{|S|}W_S$, and
$V_S^\theta\ge V_SW_S^{\theta-1}$ gives
$\mathbb EV_S^\theta\ge c_0^{|S|}\mathbb EW_S^\theta$. With subadditivity of
$v\mapsto v^\theta$ and $\#\{S:|S|\le\sigma D\}\le e^{2D h_2(\sigma/2)}$
($h_2$ the binary entropy),
\[
 \mathbb E[Z^\theta\mathbf 1_{\mathcal E_R}]
 \le e^{X}\,\mathbb EZ_H^\theta,\qquad
 X=4\theta De^{-c'H^2}+2Dh_2(\sigma/2)+\sigma D\log(1/c_0).
\]
Since $h_2(\sigma/2)\le C\sigma\log(1/\sigma)\le CH^{-2}\log H$, adding the two bounds gives
$\mathbb EZ^\theta\le(e^{X}+\theta e^{-2D})\,\mathbb EZ_H^\theta\le e^{X}(1+\theta e^{-2D})\,\mathbb EZ_H^\theta$,
because $X\ge0$, and
$G_m-G^H_m\le X/(D\theta)+(D\theta)^{-1}\log(1+\theta e^{-2D})\le X/(D\theta)+e^{-2D}/D\le X/(D\theta)+e^{-D}$.
Here $X/(D\theta)=4e^{-c'H^2}+\theta^{-1}(2h_2(\sigma/2)+\sigma\log(1/c_0))
\le C(H^{-2}\log H+e^{-c'H^2})$, which proves the lemma.
\end{proof}

The constants do not depend on $m$, $n$ or $k$. The same argument applies to
the paired block measure of Section~\ref{ge18:sec} and to any product of
one-block strategy laws with the norm $\|x_i\|^2=D$, with the bounds
$Z\le e^{C_1D}$ and $Z_H\ge e^{-C_2D}$ checked for that measure.

\begin{theorem}[Finite-orbit reduction]\label{rev:orbits}
Suppose the homogeneous zero-field pressure of
Section~\ref{bal9:sec} at fixed block size, support size
and ties has positive oscillation in $m$. There is
a fixed larger block size and one orbit per side such that the
zero-field pressure under independent draws from these orbits
also has positive oscillation. The signal correlation, smoothing,
ties and power are unchanged. The orbits consist of pairs $(x_i,b_i)$ with
slacks in $[0,H]$ for a fixed $H$, so that $\|b_i\|\le(|u_i|+H)\sqrt{n'}$
for the new block size $n'$.
\end{theorem}

\begin{proof}
By Lemma~\ref{os:cap}, fix a slack cap $H$ so large that
$C(H^{-2}\log H+e^{-cH^2})$ is smaller than a quarter of the original
oscillation. Since $e^{-D}\to0$, the capped pressure $G^H_m(n,k,u)$ still
has positive oscillation in $m$. For a full support there are no slacks.
Retain the cap for the rest of the proof: every inactive slack lies in
$[0,H]$, with the normalized Lebesgue law there. Let $M_1,M_2$ have
entry variance $1/D$, with correlation $r$ between transposed
entries across the two matrices and with independent matched pairs.
Use concatenated vectors in
\[
 H_M(x,b)=-\frac{1}{2s^2}\sum_{i=1}^2
      \|b_i-tM_i x_{3-i}\|^2,\qquad
 {\cal P}_D(Z)=\frac1{D\theta}\log\mathbb E_M Z^\theta.
\]
Write $\mathcal E_R$ for the event that both matrix operator norms
are at most $R$. Its complement has probability at most
$\exp(-cR^2D)$ for large $R$, by applying the Gaussian tail
bound on a fixed-radius net of each unit sphere.

\paragraph{A finite alphabet.}
Normalize the compact product prior to a probability measure
per side and block, absorbing all removed factors into a fixed
additive pressure constant. In the rest of the proof all
integrals use $e^{H_M}$ without Gaussian normalizations.
Every raw spin satisfies $\|x\|=\sqrt n$ and, since the slacks lie
in $[0,H]$, $\|b_i\|\le(|u_i|+H)\sqrt n$ on each side and block.
On $\mathcal E_R$, Cauchy--Schwarz gives
\begin{equation}\label{rev:orbitmove}
 |H_M(x,b)-H_M(\widetilde x,\widetilde b)|
 \le C_R\sqrt D\sum_i
  \big(\|x_i-\widetilde x_i\|+\|b_i-\widetilde b_i\|\big).
\end{equation}
Indeed, write $e_i=b_i-tM_ix_{3-i}$ for concatenated spins and
$\widetilde e_i$ likewise. On $\mathcal E_R$,
$\|e_i\|,\|\widetilde e_i\|\le(|u_i|+H+tR)\sqrt D$ and
$\|e_i-\widetilde e_i\|\le\|b_i-\widetilde b_i\|
+tR\|x_{3-i}-\widetilde x_{3-i}\|$, so
$\big|\|e_i\|^2-\|\widetilde e_i\|^2\big|
\le(\|e_i\|+\|\widetilde e_i\|)\|e_i-\widetilde e_i\|$ gives
\eqref{rev:orbitmove} with
$C_R=s^{-2}(\max_i|u_i|+H+tR)(1+tR)$.
For every probability measure on such spins one may discard
$\mathcal E_R^c$ from the power expectation with uniform $o_m(1)$
pressure cost, increasing $R$ if needed. Indeed the integral is
bounded by one and bounded below by $e^{-C D}$ on a fixed typical
norm event uniformly over these measures.

Partition each one-block side law into finitely many measurable
cells of diameter at most $\eta\sqrt n$, retaining a representative
of each positive-mass cell with its original mass. Representatives
can be chosen in the original support, with the same norm constraint.
Replacing every block by its representative has total norm cost
at most $C\eta\sqrt D$. Thus \eqref{rev:orbitmove} changes the pressure
by at most $C_R\eta+o_m(1)$. Fix $\eta$ small enough to retain a
positive oscillation for these finite alphabets. Denote their
sizes by $d_i$ and their probability vectors by $p_i$, whose entries
are strictly positive. Let $Z^{\rm fin}_m$ be the resulting integral.

\paragraph{Frequency vectors.}
For a pair of empirical frequency vectors $v=(v_1,v_2)$ with
denominator $m$, let $I_m(v)$ be the integral under the independent
uniform laws on words of each specified frequency, with one letter
per original block. The summand of the original probability integral
is $Z_m(v)=p_m(v) I_m(v)$, where
\[
 p_m(v)=\prod_i\left(
 \frac{m!}{\prod_a(mv_{ia})!}\prod_a p_{ia}^{mv_{ia}}\right).
\]
There are at most $(m+1)^{d_1+d_2}$ pairs. By inclusion and
subadditivity of the power,
\begin{equation}\label{rev:orbittypes}
 0\le{\cal P}_D(Z^{\rm fin}_m)
     -\max_v{\cal P}_D(Z_m(v))
 \le\frac{(d_1+d_2)\log(m+1)}{D\theta}.
\end{equation}

Fix a large integer $\ell$ and restrict $m$ to multiples $m=\ell b$.
The oscillation of the finite-alphabet pressure is unchanged
by this restriction. In fact successive pressures differ by
$O(1/m)$ by the insertion estimate of Theorem~\ref{mx8:fixedth}. To recall
the argument, delete all common signal edges touching the last
block, then rescale the surviving common variance from
$m/(m+1)$ to one. By the signal variance derivative and Lemma~\ref{mx8:energy} the cost per site of
each change is $O(1/m)$, since the removed or changed block weights
sum to $O(1)$ and the derivative has a factor $1/(m+1)$. The cut
block contributes a bounded isolated pressure with weight $1/(m+1)$.
These estimates use only fixed bounded spins and the fixed strategy
norm, and apply to the finite product law before conditioning on
frequencies. Every $m$ lies within $\ell-1$ of a multiple.

Replace each $v_i$ by a frequency vector $q_i$ with denominator
$\ell$ and $\|v_i-q_i\|_1\le 2d_i/\ell$, by rounding down and
distributing the remaining counts. This is still a possible pair
of frequencies for $m$ letters. Couple two uniform words on each
side by first matching all shared counts in deterministic lists
and then applying the same uniform random permutation to both
lists. The number of changed letters per side is at most
$md_i/\ell$. Therefore the cost in \eqref{rev:orbitmove} is at most
$C_R D/\sqrt\ell$ uniformly in this coupling. Integration over
the coupling and then the signal shows
\[
 |{\cal P}_D(I_m(v))-{\cal P}_D(I_m(q))|
 \le C_R/\sqrt\ell+o_m(1).
\]
The multinomial (Stirling) estimate gives
\[
 \frac1m\log p_m(v)=
  -\sum_{i,a}v_{ia}\log(v_{ia}/p_{ia})
       +O\big(\log(m+1)/m\big)
\]
uniformly, with $0\log0=0$. By the modulus of $x\log x$ on
$[0,1]$, its change on rounding is bounded by
$C\log(2\ell)/\ell+O(\log(m+1)/m)$. Thus restricting the maximum
in \eqref{rev:orbittypes} to the finite list of $q$ changes it by at
most $C/\sqrt\ell+C\log(2\ell)/\ell+o_m(1)$.

\paragraph{Repeating a single orbit.}
Partition the $m$ letter positions into $b$ groups of size $\ell$.
Let $Z_m^{\rm bal}(q)$ be the summand $Z_m(q)$ further restricted
to words of frequency $q_i$ within every group on both sides,
with no renormalization. Under independent random permutations
of the positions on the two sides, the probability of this event
for any global pair of words of the prescribed frequencies is
\[
 \pi=\prod_i
 \frac{\left[\ell!/\prod_a(\ell q_{ia})!\right]^b}
      {m!/\prod_a(mq_{ia})!}
 \ \ge\ \exp\big(-C b\log(2\ell)\big)
\]
by the multinomial bounds. For a particular grouping $\Pi$ write
$Z_{m,\Pi}^{\rm bal}(q)$ for its restricted integral. For fixed
signal it is at most $Z_m(q)$ and its permutation average is
$\pi Z_m(q)$. Hence
\[
 \mathbb E_\Pi [Z_{m,\Pi}^{\rm bal}(q)^\theta]
 \ge \pi Z_m(q)^\theta.
\]
One applies $v^\theta\ge v w^{\theta-1}$ with $w=Z_m(q)$.
The signal law is invariant under independent permutations of the
two sides, acting on both matched matrices together. Averaging
over signals thus gives for the original fixed grouping
\[
 0\le {\cal P}_D(Z_m(q))-{\cal P}_D(Z_m^{\rm bal}(q))
      \le C\log(2\ell)/(n\ell\theta).
\]

Within each group and side the allowed words are a single
permutation orbit, all carrying the same weight. Permuting
$\ell$ slots of length $n$ is a subgroup of the coordinate
permutations of the block of size $n'=\ell n$. It acts simultaneously
on $x$ and $b$, preserves the norm $\|x\|=\sqrt{n'}$, and commutes
with every common site covariance used for probes. The balanced
summand is exactly the product integral over $b$ such orbit blocks,
multiplied by $p_\ell(q)^b$. The corresponding pressure shift
$\log p_\ell(q)/(n\ell)$ is independent of $b$.

Combining the comparisons, the finite-alphabet pressure along
multiples of $\ell$ differs from the maximum over a finite list
of these shifted orbit pressures by at most
$C/\sqrt\ell+C\log(2\ell)/\ell+o_m(1)$, where $C$ is independent
of $\ell$. Take $\ell$ sufficiently large that twice the limiting
error bound is smaller than the retained oscillation. The maximum
must oscillate, so at least one fixed pair of orbits has positive
oscillation. This proves the reduction.
\end{proof}

The constant $C$ in the last bound depends on the alphabet sizes $d_i$,
hence on $\eta$ and $n$, which are fixed before $\ell$; the retained
oscillation is only positive, with no explicit size. In the proof the
slacks are capped at the fixed level $H$, so the orbits of
Theorem~\ref{rev:orbits} consist of pairs $(x_i,b_i)$ with bounded slacks,
and their targets satisfy $\|b_i\|\le(|u_i|+H)\sqrt{n'}$ for the block
size $n'$ of the theorem.
\subsection{Common notation and the role of the score}

For the finite orbits in Theorem~\ref{rev:orbits}, again write
$n$ for the block size. In Sections~\ref{mi18:sec}--\ref{no18:sec}
the score is the derivative of the log likelihood with respect to
a shift of the payoff. At signal weight $\lambda$ the basic
experiment has
\[
 \omega_i=s^{-2}(b_i-t\sqrt\lambda M_i x_j-Y_{i,w}),\qquad
 H=\sum_i\big(Y_{i,x}\cdot x_i-\tfrac12s^2\|\omega_i\|^2\big),
 \qquad j=3-i .
\]
The two Gaussian field coordinates at each site have cumulative
covariance $2y_i$, with independent increments. A physical field
starts at zero before the initial increment and has positive
semidefinite increments. With $\beta_l$ increasing from $\theta$
to one and $\nu$ the product probability law on the words, use
\[
 F_L=\log\int e^H\,d\nu,\quad
 F_{l-1}=\beta_l^{-1}\log\mathbb E_l e^{\beta_lF_l},\quad
 \bar G_m(\lambda,y)=\frac{\log\mathbb E_M e^{\theta F_0}}{D\theta}
                +s^{-2}\Big(\sum_i y_{i,*}^{ww}+\lambda t^2\Big).
\]
Here $\mathbb E_l$ integrates a fresh increment, and the last
two corrections are deterministic. Their sum is independent of
size for fixed parameters. In particular the correction at
$(1,0)$ has no effect on oscillation. General paths are obtained
by refinement. At $\lambda=0$ the pressure $\bar f(y)$ is that
of one isolated block by factorization.

Use the \emph{raw} response convention throughout these
comparisons. At each prefix $v\in[\theta,1)$ let
$P_i(v)=\left(\begin{smallmatrix}X_i&U_i\\U_i&W_i\end{smallmatrix}\right)$
be the expected Gram matrix per site of the conditional means
of $(x_i,\omega_i)$ under the successive normalized tilts.
At the terminal atom $*$ take the draw itself, so $X_{i,*}=1$.
The $ww$ entry here includes the $s^{-2}$ removed in the
corrected terminal response of the compact block. The shift
in $\bar G_m$ has precisely the field derivative compensating
that subtraction. The raw Gram matrices have positive
semidefinite increments. For scalar paths and matrix pairs put
\begin{align*}
 B(f,g)&=f_*g_*-\int_\theta^1 f(v)g(v)\,dv,\quad
 [P,Z]=\sum_{i,a,b} B(P_i^{ab},Z_i^{ab}),\\
 (\mathcal T P)_i&=\kappa
 \begin{pmatrix}W_j&rU_j\\rU_j&X_j\end{pmatrix},
 \qquad \kappa=t^2/2,\qquad
 \mathcal H(P)=\tfrac12[P,\mathcal T P].
\end{align*}
The field derivative is $[P,\cdot]$. At zero baseline a stationary
response solves $P=\bar f'(\mathcal T P)$ in this pairing and its
value is $\bar f(\mathcal T P)-\mathcal H(P)$.
A change of the strategy mean in Section~\ref{mi18:sec} changes
its squared length as specified there. The separate one-site
experiment in Section~\ref{ge18:sec} uses the same pairing but
takes scalar random draws in place of the block vectors.

\paragraph{Regions where the orbit pressure converges.}
This text proves no convergence of the orbit pressure in any parameter region,
except for the sufficient condition of Theorem~\ref{no18:angle}, an angular
condition for orbits with bounded targets.

\subsection{Moment inequalities and the law of lower profiles}

At a maximum of a limiting pressure difference the lower
pressure can have several supporting slopes. We denote one
regular upper response by $P^+$ and a random lower response
by $P^-$. In an enlarged Gram matrix the conditional means of
all letter indicators are also included. A letter is a possible
pair of coordinate values on one side. Write $Q_i(v)$ for
its indicator block and $Q=Q_1\oplus Q_2$.
Suppose that for fixed orbits with a finite set of letters on each side, a
signal weight $0<\lambda\le1$ and some $\delta>0$ there are an upper profile
$(P^+,Q^+)$ and a probability law of lower profiles $(P^-,Q^-)$ with the
following properties. Each is the restriction of an enlarged Gram profile of
the letter indicators and the score: on each side $v\mapsto Q_i(v)$ and
$v\mapsto P_i(v)$ have positive semidefinite increments on $[\theta,1)$ and
at the terminal atom, $Q_{i,*}=G_i$ is the diagonal matrix of letter
frequencies, $X_i=x_i^\top Q_ix_i$ with $x_i$ written in the letter basis,
and $X_{i,*}=1$. Moreover
\begin{align}
 \mathcal H(P^+)-\mathbb E\mathcal H(P^-)&\ge\delta,\notag\\
 \int_a^1\mathbb E[Q^-(v)^{\otimes p}]\,dv
 &\preceq \int_a^1 Q^+(v)^{\otimes p}\,dv
 \quad(p\ge1,\ \theta\le a\le1).
 \label{rev:tensor}
\end{align}
We call this a \emph{tensor comparison}; \emph{Hypothesis~(TC)} is the
assertion that a failure of the count limit produces one. Hypothesis~(TC)
is a statement about the existence of a maximizing comparison between two
size sequences; this text does not prove it, and applications of
Lemma~\ref{rev:tensorbound} to the count problem are conditional on it. In the intended application, a field with
covariance proportional to the quadratic form of the
$p$th tensor power tests one direction of the order. Its
terminal contribution cancels because both terminal indicator
frequencies are fixed. The same lower law works after exhaustion
of finite lists of those directions.

\begin{lemma}\label{rev:tensorbound}
Let $(P^\pm,Q^\pm)$ be a tensor comparison and put
$e_i(a)=\int_a^1(X_i^+-\mathbb E X_i^-)\,dv$ for $\theta\le a\le1$. Then
$e_i\ge0$ and
\[
  \int_\theta^1\mathbb E(X_i^--X_i^+)^2\,dv
    \le 2\int_\theta^1 X_i^+(X_i^+-\mathbb E X_i^-)\,dv
    \le 2\sup_a e_i(a).
\]
\end{lemma}

\begin{proof}
Test \eqref{rev:tensor} with $p=1$ against the vector $x_i$ in the letter
basis of side $i$ (and zero on the other side). Since $X_i=x_i^\top Q_ix_i$,
this gives $\int_a^1\mathbb EX_i^-\le\int_a^1X_i^+$, that is $e_i(a)\ge0$.
Test it with $p=2$ against $x_i\otimes x_i$: since
$(x_i\otimes x_i)^\top(Q_i\otimes Q_i)(x_i\otimes x_i)=X_i^2$, at $a=\theta$
it gives $\int_\theta^1\mathbb E(X_i^-)^2\le\int_\theta^1(X_i^+)^2$. Expanding
the square,
\[
 \int_\theta^1\mathbb E(X_i^--X_i^+)^2
 =\int_\theta^1\big(\mathbb E(X_i^-)^2-2X_i^+\mathbb EX_i^-+(X_i^+)^2\big)
 \le2\int_\theta^1X_i^+(X_i^+-\mathbb EX_i^-).
\]
For the second inequality, $X_i^+$ is nondecreasing on $[\theta,1)$, with
$X_i^+(\theta+)\ge0$ (a Gram entry) and $X_i^+(1-)\le X_{i,*}^+=1$, by the
positive semidefinite increments including the terminal one. Since
$e_i'=-(X_i^+-\mathbb EX_i^-)$ almost everywhere and $e_i(1)=0$,
integration by parts against the nonnegative Stieltjes measure $dX_i^+$ gives
\[
 \int_\theta^1X_i^+(X_i^+-\mathbb EX_i^-)\,dv
 =X_i^+(\theta+)e_i(\theta)+\int_{(\theta,1)}e_i\,dX_i^+
 \le\sup_ae_i(a)\,X_i^+(1-)\le\sup_ae_i(a),
\]
using $e_i\ge0$.
\end{proof}

Lemma~\ref{rev:tensorbound} controls one entry of the response. It does not
replace $\mathbb E B(U_1^-,U_2^-)$ by the product pairing of its means.
\section{Ordered payoff slopes are necessary for a mixture}
\label{mi18:sec}

In a comparison over finitely many parameters, one maximizing
upper slope can face a convex combination of lower slopes.
Averaging the lower profiles before forming the quadratic
action discards their covariance. We quantify the sign and
size of the covariance that a gap would require.

\subsection{The auxiliary comparison and its hypotheses}
Fix $0<\theta<1$, $h=1-\theta$, $t>0$, $0\le c<1$, $C_0<\infty$ and
$m_1^0,m_2^0>0$. A \emph{comparison datum} consists of the following objects:
\begin{itemize}
\item numbers $m_i\ge m_i^0$, $N_i>0$, $0<\alpha_i\le C_0$,
 $d_i=1/(\alpha_it^2)$, $0<|r|\le c$ and $\epsilon\in[0,1]$, and constants
 $c_i,c'_i,\kappa_i$ $(i=1,2)$;
\item one deterministic profile, the upper profile (superscript $+$);
\item a probability law of profiles, the lower profiles (superscript $-$).
\end{itemize}
A \emph{profile} consists of, for $i=1,2$, a measurable map
$v\mapsto P_i(v)=\left(\begin{smallmatrix}X_i&U_i\\U_i&W_i\end{smallmatrix}\right)(v)$
on $[\theta,1)$ with positive semidefinite values that is nondecreasing in
matrix order, terminal values $X_{i,*}=N_i$, $U_{i,*}=T_i$ and $W_{i,*}$, and
a real number $\eta_i$.

Write $q_i,u_i,w_i$ for the uniform averages of $X_i,U_i,W_i$ over
$[\theta,1)$, and $\langle\cdot\rangle$ for that average. The letter $u_i$ is
reserved for this average in this section. Put
$RF=F_*-\int_\theta^1F$, $\Delta F=F^+-\mathbb EF^-$,
$\bar F=(F^++\mathbb EF^-)/2$, $j=3-i$, $M=\max(1,m_1,m_2)$ and
$k_i=d_i+N_j-hq_j$. The conditions on a comparison datum are:
\begin{enumerate}
\item[(A1)] $m_i\ge M/C_0$, $m_i^2\le X_i(v)\le N_i\le m_i^2+C_0$,
 $0\le W_i(v)\le C_0$, $|\eta_i|\le C_0/M$ and
 $|U_i(v)-m_i^2\eta_i|+|T_i-m_i^2\eta_i|\le C_0$, for every profile and $v$;
\item[(A2)] $\Delta T_i=\Delta\eta_i=\Delta W_{i,*}=0$, $\Delta B(U_i,X_j)=0$,
 $\Delta B(W_i,X_j)+r\Delta B(U_1,U_2)=0$ and $A_i:=\Delta q_i\ge0$;
\item[(A3)] every profile satisfies $k_i\eta_i+r(T_j-hu_j)=c_i$ and
 $(d_i+N_j)T_i+rN_iT_j=c'_i+h\langle U_iX_j+rX_iU_j\rangle$;
\item[(A4)] $\sum_iL_i\{\Delta w_j-(r/h)\Delta(\eta_iRU_j)\}\ge-C_0\epsilon$
 whenever $m_i^2\le L_i\le N_i$.
\end{enumerate}
These are conditions on a finite collection of numbers and monotone matrix
paths; Theorem~\ref{mi18:ord} below is a statement about every datum that
satisfies them.

In the intended application the orbits are finite orbits of pairs
$(x_i,b_i)$ with bounded slacks (Theorem~\ref{rev:orbits}), the strategies
are translated, $x_i=m_i\mathbf1+\widetilde x_i$ with $m_i\ge m_i^0$ and
$\widetilde x_i$ the centered original strategy, the likelihood exponent is
$\sum_i(\ell_i\cdot V_i-\alpha_i\|V_i\|^2/2)$ with letter functions $\ell_i$,
$V_i=tM_ix_j$ (this includes the unshifted negative square, up to
constants, at $\ell_i=b_i/s^2$, $\alpha_i=s^{-2}$), the profiles are the
Gram profiles of $(x_i,\omega_i)$, $\omega_i=\ell_i-\alpha_iV_i$, under the
nested power means of this translated-mean comparison, taken at regular
limits, $\eta_i$ is the mean score divided by $m_i$, and
$\kappa_i=\langle x_i,\ell_i\rangle_{\nu_i}$. The comparison maximizes the
difference between the two limiting pressures minus a price
$\epsilon\sum_i\log(m_i/m_i^0)$ for the changes of the means. For such
profiles the last two items of (A1) follow from the others and from
$W_{i,*}\le C_0$ (Lemma~\ref{cd:elem}), and (A3) is the limit of an exact
finite-size identity (Lemma~\ref{cd:exact}) once two-replica overlaps may
be replaced by products of Gram entries (Hypothesis~(Rep) and
Corollary~\ref{cd:A3}); (A4) follows from a first-order condition at the
maximum under Hypothesis~(Rep) (Proposition~\ref{cd:A4}).
\emph{Hypothesis~(CD)} is the assertion that, if $a_n(r)$ fails to converge, there are
$\theta,t,c,C_0,m_1^0,m_2^0$ and $\delta>0$ such that for every small $\epsilon>0$ the comparison
with price $\epsilon$ yields such a comparison datum, satisfying (A1)--(A4) with these constants and
with the margin $\chi\Delta B(U_1,U_2)\ge\delta$. It is a statement about the existence and
regularity of a maximizing comparison; this text does not prove it.

\subsection{The signed covariance estimate}

Define

\[
 \sigma_X^2=\sum_i\left(\operatorname{Var}_v X_i^+(v)
                  +\operatorname{Var}_{-,v} X_i^-(v)\right),
 \qquad S=\operatorname{Cov}_-(u_1^-,u_2^-),
 \qquad \chi=\operatorname{sgn}(r).
\]
The subscript $v$ denotes a uniform cut on $[\theta,1)$ independent
of the profile draw.

\begin{theorem}\label{mi18:ord}
Let a comparison datum satisfy (A1)--(A4), and let $\sigma_X,\epsilon\le1$. Then
\begin{equation}\label{mi18:estimate}
 \big[\chi\Delta B(U_1,U_2)\big]_+^2
       \le C\{\epsilon+\sigma_X+(\chi S)_+\},
\end{equation}
with $C$ depending only on $\theta,t,c,C_0,m_1^0,m_2^0$. In particular $C$
does not depend on $M$ or on a lower bound for $\alpha_i$ or $|r|$. If
moreover $\chi\Delta B(U_1,U_2)\ge\delta>0$, there are $c_0,c_1,c_2>0$,
depending only on these quantities and $\delta$, such that
$\sigma_X+\epsilon\le c_0$ implies
\begin{equation}\label{mi18:slope}
 \chi S\ge c_1,\qquad
 \chi\operatorname{Cov}_-(Z_1^-,Z_2^-)\ge c_1,
 \qquad Z_i=(1+d_i/N_j)T_i ,
\end{equation}
and $\chi\operatorname{Cov}_-(\Pi_1^-,\Pi_2^-)\ge c_2$, where
$\Pi_i=(\kappa_i-T_i)/\alpha_i$.
\end{theorem}

\begin{proof}
By (A1),
$m_i\asymp M$, $m_i^2\le X_i\le N_i=m_i^2+O(1)$,
$W_i\le C$, $|U_i|\le C M$, $|\eta_i|\le C/M$,
$|r|\le c<1$ and $\alpha_i\le C$. Constants may depend on
$\theta,t,c,C_0,m_1^0,m_2^0$ only. In particular they
do not depend on $M$. By (A2) we have
\[
 A_i=\Delta q_i\ge0,\qquad \Delta T_i=\Delta\eta_i=\Delta W_{i,*}=0,
 \qquad \Delta B(U_i,X_j)=
 \Delta B(W_i,X_j)+r\Delta B(U_1,U_2)=0.
\]
Also $A_i\le C$ (from (A1), since $m_i^2\le q_i\le N_i\le m_i^2+C_0$).
By (A3), every profile satisfies
\begin{align}
 k_i\eta_i+r(T_j-hu_j)&=c_i,\qquad
 k_i=d_i+N_j-hq_j,\label{mi18:root}\\
 (d_i+N_j)T_i+rN_iT_j
 &=c'_i+h\langle U_iX_j+rX_iU_j\rangle,
 \label{mi18:term}
\end{align}
where $c_i,c'_i$ are fixed across the profiles and brackets
are uniform prefix averages.

\paragraph{Uniform variation after centering.}
By (A1),
\[
       |U_i-m_i^2\eta_i|+|T_i-m_i^2\eta_i|\le C
\]
on the prefix. Substituting this in \eqref{mi18:root} gives
$k_i\eta_i+r\theta m_j^2\eta_j=c_i+O(1)$.
Subtract these equations between any two profiles. The change
in $k_i$ is bounded, and the determinant of the coefficient
matrix is at least $(1-c^2)k_1 k_2$ since
$k_i\ge\theta N_j$. Its inverse has norm at most $C/M^2$.
The oscillation of $\eta_i$ is therefore at most $C/M^2$,
and those of $U_i,T_i$ are bounded, even across draws and
powers. In particular $|S|\le C$.

Inside either prefix law the covariance of $X$ with $U$ or
$W$ is $O(\sigma_X)$. On any one profile, positivity of the increments
implies $|U_i(v)-U_i(v')|^2\le C |X_i(v)-X_i(v')|$.
Thus the expected within-profile variance of $U_i$ is $O(\sigma_X)$
on either side of the comparison. Put
\[
       J=S-h^{-1}\operatorname{Cov}_-(T_1^-,T_2^-).
\]
Midpoint expansion now gives
\begin{align}
 \bar q_j\Delta u_i+\bar u_i A_j&=O(\sigma_X), \label{mi18:prod}\\
 \Delta B(U_1,U_2)&=h\{J-\bar u_1\Delta u_2-\bar u_2\Delta u_1\}
                          +O(\sigma_X),\label{mi18:mix}\\
 \bar q_i\Delta w_j+\bar w_j A_i
   +r(\bar u_i\Delta u_j+\bar u_j\Delta u_i)&=rJ+O(\sigma_X).
 \label{mi18:energy}
\end{align}
In \eqref{mi18:mix} the terminal covariance is retained because
the terminal equalities are equalities of expectations.

\paragraph{Transport of the lower covariance.}
Let $q'_i=\mathbb E q_i^-$, $v=(u_i^--\mathbb E u_i^-)_{i=1,2}$
and
$y=(T_i^--\mathbb E T_i^-)_{i=1,2}$.
Define the matrices
\[
 P=\begin{pmatrix}N_2+d_1&rN_1\\ rN_2&N_1+d_2\end{pmatrix},
 \qquad
 Q=\begin{pmatrix}q'_2&r q'_1\\ r q'_2&q'_1\end{pmatrix},
 \qquad G=P^{-1}Q .
\]
Centering \eqref{mi18:term} in the lower law yields
$P y=h Qv+O_{L^2}(M \sigma_X)$. Indeed the omitted
$\langle U_i(X_j-q'_j)\rangle$ terms have this bound by
$|U_i|\le CM$ and Jensen. Row $i$ of $P^{-1}$ has norm at
most $C/(N_j+d_i)$ by the determinant bound. Hence
\begin{equation}\label{mi18:transport}
  y=hGv+e,\qquad
           \|e_i\|_{L^2}\le C M \sigma_X/(N_j+d_i).
\end{equation}
The exact matrix is
\[
 G=\frac{1}{\det P}\begin{pmatrix}
 q'_2(d_2+(1-r^2)N_1)&r d_2 q'_1\\
 r d_1 q'_2&q'_1(d_1+(1-r^2)N_2)
 \end{pmatrix}.
\]
Its diagonal is positive and the off-diagonal entries have
sign $\chi$. Write $g=G_{11}G_{22}+G_{12}G_{21}$.
Then $0\le g\le1$. Indeed for
$a=d_1/N_2$, $b=d_2/N_1$, $w=1-r^2$ this follows from
$q'_i\le N_i$ and
\[
 (ab+a+b+w)^2-(b+w)(a+w)-r^2ab
    =a^2b^2+2ab(a+b)+a^2+b^2+3wab+w(a+b).
\]
Thus
\begin{align}
 \chi J
 &=(1-hg)\chi S
     -h\sum_{i=1}^2 |G_{1i}G_{2i}|\operatorname{Var}_-(u_i^-)
         +O(\sigma_X)\notag\\
 &\le (\chi S)_++O(\sigma_X). \label{mi18:cov}
\end{align}
This one-sided inequality is essential. An absolute covariance
bound would lose the sign constraint.

\paragraph{Translation and cancellation.}
Put $\zeta_i=\eta_i^+$ and $K_i=\mathbb E k_i^-$.
Using the oscillation of $\eta_i$ and $\operatorname{sd}_-q_i^-
\le \sigma_X$, subtraction in \eqref{mi18:root} gives
\[
   r\Delta u_j=-\zeta_i A_j+O(\sigma_X/M^2).
\]
Multiply \eqref{mi18:root} by $\eta_i$ before subtracting to get
\[
 \frac r h\Delta(\eta_i R U_j)
    = \zeta_i^2 A_j+\frac{K_i}{h}\operatorname{Var}_-(\eta_i^-)
            +O(\sigma_X/M^2).
\]
Here the covariance of $k_i^-$ with $(\eta_i^-)^2$ is
$O(\sigma_X/M^3)$, and $\Delta k_i=-h A_j$.
Use (A4) with $L_i=\bar q_i$ and sum
\eqref{mi18:energy}. This gives
\begin{align}
 &\sum_i A_j(\bar w_i-2 \zeta_i\bar u_i+\zeta_i^2\bar q_i)
   +\frac1h\sum_i\bar q_i K_i\operatorname{Var}_-(\eta_i^-)
      \le 2rJ+C(\sigma_X+\epsilon).\label{mi18:master}
\end{align}
Every term on the left is nonnegative. Let
$E=\sigma_X+\epsilon+(\chi S)_+$. Using \eqref{mi18:cov},
the midpoint Gram inequality implies
$A_j|\bar u_i-\zeta_i\bar q_i|\le C M\sqrt E$.
Set $Y_i=\zeta_i\bar q_i A_j$. By \eqref{mi18:prod} and
the formula for $r\Delta u_i$,
\[
      Y_j-rY_i = r A_j(\bar u_i-\zeta_i\bar q_i)+O(\sigma_X).
\]
The inverse of these two equations is uniformly bounded.
Consequently $|Y_i|+|\bar u_i A_j|\le C M\sqrt E$ and
\eqref{mi18:prod} gives $|\Delta u_i|\le C\sqrt E/M$.
Applying \eqref{mi18:cov} in \eqref{mi18:mix} and using
the uniform bound on $E$ proves \eqref{mi18:estimate}.

For the positive margin this first implies
$\chi S\ge c_1>0$ at small $\sigma_X+\epsilon$. Multiply row
$i$ of \eqref{mi18:transport} by $1+d_i/N_j$.
The new error is $O_{L^2}(\sigma_X/M)$ and the new matrix has
bounded entries with diagonals uniformly positive. In fact
the $i$th diagonal lies between
$(1-c^2)q'_j/N_j$ and $1/(1-c^2)$, and
$q'_j/N_j\ge m_j^2/N_j$. In the signed terminal covariance
both variance terms are nonnegative, and the coefficient of
$\chi S$ is now bounded below. This proves \eqref{mi18:slope}
after decreasing the constants. Finally
$\Pi_i=(\kappa_i-T_i)/\alpha_i$.
The factor $1/[\alpha_i(1+d_i/N_j)]=1/[\alpha_i+1/(t^2N_j)]$
is bounded away from zero, which proves the payoff claim.
\end{proof}

\subsection{The hypotheses in the model}
We now show where (A1), (A3) and (A4) come from in the model of the intended
application, and which parts are proved. Fix $0<\theta<1$, powers
$\theta=\beta_0<\beta_1\le\dots\le\beta_L<\beta_{L+1}=1$, a finite set $\Sigma$
of words with a probability $\mu$, a centered Gaussian vector $g$ (the root
input, here the pair of matrices) and independent centered Gaussian vectors
$Y_1,\dots,Y_L$ (inputs at levels $1,\dots,L$). For a function
$H(\sigma;g,Y)$, smooth in $(g,Y)$ with Gaussian domination of all terms
below, put
\[
 F_L=\log\sum_\sigma\mu(\sigma)e^{H},\qquad
 F_{l-1}=\beta_l^{-1}\log\mathbb E_{Y_l}e^{\beta_lF_l}\ (1\le l\le L),\qquad
 \Phi=\theta^{-1}\log\mathbb E_g e^{\theta F_0}.
\]
The \emph{tilted law} $\mathbb P$ draws $g$ with density
$e^{\theta F_0}/\mathbb Ee^{\theta F_0}$, then $Y_l$ given $(g,Y_{<l})$ with
density $e^{\beta_l(F_l-F_{l-1})}$, then $\sigma$ with probability
$\mu(\sigma)e^{H-F_L}$. Write $\mathbb E$ for its expectation and
$\langle f\rangle_l=\mathbb E[f\mid g,Y_1,\dots,Y_l]$ ($l=0,\dots,L$),
$\langle f\rangle_{L+1}=f$; in this subsection $\langle\cdot\rangle_l$ is a
conditional expectation, while $\langle\cdot,\cdot\rangle_{\nu_i}$ is the
inner product of letter functions under the letter frequencies. For site
vectors $f,f'$ on one side ($D$ sites) and $v\in[\beta_l,\beta_{l+1})$ put
\[
 Q_{ff'}(v)=D^{-1}\mathbb E\,\langle f\rangle_l\cdot\langle f'\rangle_l,\qquad
 Q_{ff',*}=D^{-1}\mathbb E\,f\cdot f' .
\]
By the martingale property each Gram matrix $v\mapsto (Q_{ff'}(v))_{f,f'}$
has positive semidefinite increments, including the step to the terminal
value.

\begin{lemma}[Gaussian integration by parts for nested power means]\label{cd:ibp}
Let $g=(g_k)$ have covariance $\Gamma$. For every smooth $f(\sigma;g,Y)$ of
moderate growth,
\[
 \mathbb E[g_kf]=\sum_{k'}\Gamma_{kk'}\Big(\mathbb E[\partial_{k'}f]+\mathbb E[f\,\partial_{k'}H]
   -\sum_{l=0}^{L}(\beta_{l+1}-\beta_l)\,
     \mathbb E\big[\langle f\rangle_l\langle\partial_{k'}H\rangle_l\big]\Big).
\]
\end{lemma}
\begin{proof}
By induction from $l=L$ down, $\partial_{k'}F_l=\langle\partial_{k'}H\rangle_l$:
at $l=L$ this is the derivative of a log sum; if it holds at $l$,
differentiating $F_{l-1}$ under $\mathbb E_{Y_l}$ gives the tilted average of
$\partial_{k'}F_l$ over $Y_l$, which is $\langle\partial_{k'}H\rangle_{l-1}$
by the tower property. The joint density of $(g,Y,\sigma)$ under $\mathbb P$
with respect to the product of the Gaussian law of $g$, the law of $Y$ and
$\mu$ is proportional to
$\exp\{\theta F_0+\sum_{l=1}^L\beta_l(F_l-F_{l-1})+H-F_L\}$, whose
$g_{k'}$-derivative is
$\partial_{k'}H+\sum_{l=0}^L(\beta_l-\beta_{l+1})\partial_{k'}F_l$.
Gaussian integration by parts in $g$ under its own law, followed by
$\mathbb E[f\langle\partial_{k'}H\rangle_l]=\mathbb E[\langle f\rangle_l\langle\partial_{k'}H\rangle_l]$,
gives the claim.
\end{proof}

\paragraph{The model.}
On side $i$ the word is drawn from a finite orbit of letter vectors, the
letter functions are constant on each block, $x_i=m_i\mathbf 1+\widetilde x_i$
with every block sum of $\widetilde x_i$ zero, and
$v_i=\|\widetilde x_i\|_{\nu_i}^2$, $N_i=m_i^2+v_i$. The root input is the pair
$(M_1,M_2)$ with entry variance $1/D$, $\operatorname{Cov}(M_{1,ab},M_{2,ba})=r/D$,
independent pairs; the levels carry inputs independent of the matrices and
of the words' letters except through terms that do not involve the
matrices. The exponent is
$H=H_0(\sigma;Y)+\sum_i(\ell_i\cdot V_i-\alpha_i\|V_i\|^2/2)$, $V_i=tM_ix_j$,
$j=3-i$. Thus $\partial H/\partial M_{i,ab}=t\,\omega_{i,a}x_{j,b}$ with
$\omega_i=\ell_i-\alpha_iV_i$, and the profile $P_i$ is the Gram profile of
$(x_i,\omega_i)$, with $X_i,U_i,W_i$, $T_i=U_{i,*}$,
$z_i=Q_{\mathbf 1\omega_i,*}$, $\eta_i=z_i/m_i$ and
$\kappa_i=\langle x_i,\ell_i\rangle_{\nu_i}$.

\begin{lemma}[Elementary bounds]\label{cd:elem}
For every cut $v$:
$Q_{\mathbf 1\omega_i}(v)=z_i$, $m_i^2\le X_i(v)\le N_i$,
$|U_i(v)-m_i^2\eta_i|\le\sqrt{v_iW_i(v)}$, $|T_i-m_i^2\eta_i|\le\sqrt{v_iW_{i,*}}$ and
$|\eta_i|\le\sqrt{W_{i,*}}/m_i$. Hence, if $W_{i,*}\le C_0$, $v_i\le C_0$ and
$m_i\ge M/C_0$, the last two items of (A1) hold with a constant depending
only on $C_0$.
\end{lemma}
\begin{proof}
$\mathbf 1$ is deterministic, so $\mathbb E[\mathbf 1\cdot\langle\omega_i\rangle_l]
=\mathbb E[\mathbf 1\cdot\omega_i]=Dz_i$. Block sums of $\widetilde x_i$ are
constant (zero) on the orbit, so $\mathbf 1\cdot\langle\widetilde x_i\rangle_l=0$
and $D X_i(v)=m_i^2D+\mathbb E\|\langle\widetilde x_i\rangle_l\|^2\in[m_i^2D,\,m_i^2D+Dv_i]$
by Jensen. Likewise
$DU_i(v)=m_iDz_i+\mathbb E\langle\widetilde x_i\rangle_l\cdot\langle\omega_i\rangle_l$,
and Cauchy--Schwarz bounds the last term by $D\sqrt{v_iW_i(v)}$; the same
holds at the terminal point. Finally $z_i^2\le W_{i,*}$ by Cauchy--Schwarz.
\end{proof}

\begin{lemma}[Exact identities at finite size]\label{cd:exact}
Let $f$ be a letter function on side $i$. Then
\begin{align*}
 \frac{\langle f,\ell_i\rangle_{\nu_i}-Q_{f\omega_i,*}}{\alpha_it^2}
 &=N_jQ_{f\omega_i,*}+r\langle f,x_i\rangle_{\nu_i}T_j\\
 &\quad-\sum_{l=0}^L(\beta_{l+1}-\beta_l)\,D^{-2}\sum_{a,b}\mathbb E\Big[
   \langle f_ax_{j,b}\rangle_l\langle\omega_{i,a}x_{j,b}\rangle_l
   +r\langle f_ax_{j,b}\rangle_l\langle x_{i,a}\omega_{j,b}\rangle_l\Big].
\end{align*}
\end{lemma}
\begin{proof}
$f\cdot V_i=t\sum_{a,b}f_aM_{i,ab}x_{j,b}$ and
$f\cdot V_i=(f\cdot\ell_i-f\cdot\omega_i)/\alpha_i$. Apply
Lemma~\ref{cd:ibp} to $g_k=M_{i,ab}$ and to the word function $f_ax_{j,b}$
(so its $g$-derivative vanishes), with covariance $1/D$ to itself and $r/D$
to $M_{j,ba}$, and $\partial H/\partial M_{j,ba}=t\,\omega_{j,b}x_{i,a}$. The
single-replica terms are
$D^{-2}\mathbb E[(f\cdot\omega_i)(x_j\cdot x_j)]=N_jQ_{f\omega_i,*}$ and
$D^{-2}\mathbb E[(f\cdot x_i)(x_j\cdot\omega_j)]=\langle f,x_i\rangle_{\nu_i}T_j$,
because $x_j\cdot x_j=DN_j$ and $f\cdot x_i=D\langle f,x_i\rangle_{\nu_i}$ are
constant on the orbit. Divide by $Dt^2$.
\end{proof}

\noindent\textbf{Hypothesis (Rep).} Along the sequence that defines the
comparison, (i) for almost every $v\in[\theta,1)$ and for
$f,f'\in\{\mathbf 1,x_i,\omega_i\}$, $g,g'\in\{x_j,\omega_j\}$,
\[
 \mathbb E\Big[D^{-2}\sum_{a,b}\langle f_ag_b\rangle_{l(v)}\langle f'_ag'_b\rangle_{l(v)}\Big]
 -Q_{i,ff'}(v)\,Q_{j,gg'}(v)\longrightarrow0,
\]
with uniformly bounded integrands, and the profiles converge in integral
norm with the terminal value kept separate; here $l(v)$ is the level with
$v\in[\beta_l,\beta_{l+1})$; (ii)
$D^{-1}\mathbf 1\cdot\omega_i-z_i\to0$ in $L^2$ under the tilted law.
Hypothesis~(Rep) is a concentration statement: it replaces two-replica
overlaps by products of Gram entries along the comparison. This text does
not prove it.

\begin{corollary}[(A3) under (Rep)]\label{cd:A3}
Under (Rep), every limiting profile satisfies
\begin{align*}
 k_i\eta_i+r(T_j-hu_j)&=c_i,\qquad k_i=d_i+N_j-hq_j,\qquad
 c_i=\frac{\langle\mathbf 1,\ell_i\rangle_{\nu_i}}{m_i\alpha_it^2},\\
 (d_i+N_j)T_i+rN_iT_j&=c'_i+h\langle U_iX_j+rX_iU_j\rangle,\qquad
 c'_i=\frac{\kappa_i}{\alpha_it^2}.
\end{align*}
\end{corollary}
\begin{proof}
In Lemma~\ref{cd:exact} the weighted sum over levels equals
$\int_\theta^1\cdot\,dv$, since the summand of level $l$ is attached to the cell
$[\beta_l,\beta_{l+1})$ and $\beta_{l+1}-\beta_l$ is the cell length. Take $f=x_i$: by (Rep) the bracket
tends to $X_j(v)U_i(v)+rX_i(v)U_j(v)$, $Q_{x\omega,*}=T_i$ and
$\langle x_i,x_i\rangle_{\nu_i}=N_i$, which is the second identity after
rearrangement. Take $f=\mathbf 1$:
$Q_{\mathbf 1\omega}(v)=z_i$ and $Q_{\mathbf 1x}(v)=m_i$
(Lemma~\ref{cd:elem}), $\langle\mathbf 1,x_i\rangle_{\nu_i}=m_i$, so the
limit is
$(d_i+N_j-hq_j)z_i+rm_i(T_j-hu_j)=\langle\mathbf 1,\ell_i\rangle_{\nu_i}/(\alpha_it^2)$;
divide by $m_i$.
\end{proof}

\begin{lemma}[The translation derivative]\label{cd:der}
Let $G=(D\theta)^{-1}\log\mathbb E e^{\theta F_0}$ be the pressure as a
function of the mean $m_i$, with $\widetilde x_i$ fixed (the term $H_0$ does not depend on $m_i$). Then exactly
\begin{align*}
 \partial_{m_i}G&=-\alpha_jt^2m_i
 +t^2\Big(m_iW_{j,*}+r\,D^{-2}\,\mathbb E\big[(\omega_j\cdot x_j)(\mathbf 1\cdot\omega_i)\big]\Big)\\
 &\quad-t^2\sum_{l}(\beta_{l+1}-\beta_l)\,D^{-2}\sum_{a,b}\mathbb E\Big[
 \langle\omega_{j,b}\rangle_l\langle\omega_{j,b}x_{i,a}\rangle_l
 +r\langle\omega_{j,b}\rangle_l\langle\omega_{i,a}x_{j,b}\rangle_l\Big],
\end{align*}
and under (Rep) the limit is $t^2\{m_i(RW_j-\alpha_j)+rz_iRU_j\}$.
\end{lemma}
\begin{proof}
$\partial_{m_i}H=t\,\omega_j\cdot M_j\mathbf 1$, so
$\partial_{m_i}G=D^{-1}\mathbb E[t\sum_{b,a}\omega_{j,b}M_{j,ba}]$. Apply
Lemma~\ref{cd:ibp} with $f=t\,\omega_{j,b}$, which now depends on $M_j$:
$\partial\omega_{j,b}/\partial M_{j,ba}=-\alpha_jt\,x_{i,a}$ gives the first
term, since $\sum_ax_{i,a}=Dm_i$. The remaining terms are computed as in
Lemma~\ref{cd:exact}, using $\mathbf 1\cdot x_i=Dm_i$. In the limit
$Q_{\mathbf 1x_i}(v)=m_i$ and $Q_{\mathbf 1\omega_i}(v)=z_i$, and the
single-replica product $D^{-2}\mathbb E[(\omega_j\cdot x_j)(\mathbf 1\cdot\omega_i)]$
tends to $T_jz_i$ by part (ii) of (Rep).
\end{proof}

\begin{proposition}[(A4) from a first-order condition]\label{cd:A4}
Assume Hypothesis~(Rep). Suppose the upper profile and the lower law satisfy, for every
$m_i^2\le L_i\le N_i$, the first-order inequality
$\Delta\big(\sum_i(L_i/m_i)\,\partial_{m_i}G\big)\le C_0\epsilon$, where the
derivatives are the limits of Lemma~\ref{cd:der}, and $\Delta W_{j,*}=0$.
Then (A4) holds with $C_0/(t^2h)$ in place of $C_0$.
\end{proposition}
\begin{proof}
By Lemma~\ref{cd:der},
$\sum_i(L_i/m_i)\partial_{m_i}G=t^2\sum_iL_i\{RW_j-\alpha_j+r\eta_iRU_j\}$.
The terms $W_{j,*}$ and $\alpha_j$ cancel in $\Delta$, and
$RW_j=W_{j,*}-hw_j$, so
$\Delta(\cdot)=-t^2h\sum_iL_i\{\Delta w_j-(r/h)\Delta(\eta_iRU_j)\}$.
\end{proof}

\noindent In the comparison the first-order inequality comes from a maximum
of the difference of the two limiting pressures minus
$\epsilon\sum_i\log(m_i/m_i^0)$ over the region $m_i\ge m_i^0$,
$\sqrt{N_i}\le Km_j$: the direction $\dot m_i=L_i/m_i$ is feasible (at an
active constraint $\sqrt{N_i}=Km_j$ one has $L_i/N_i\le1\le L_j/m_j^2$), and
the price derivative is
$\epsilon\sum_iL_i/m_i^2\le\epsilon\sum_iN_i/m_i^2\le C\epsilon$. That a
maximum exists with one upper gradient and one lower mixture serving all
directions is part of Hypothesis~(CD), not proved here.

\subsection{Subgradients carried by finite-size responses}

Throughout, a \emph{nested pressure} of size $D$ is formed as in
Section~\ref{rev:secondary}: independent inputs are integrated in their
order of observation with powers $\theta=\beta_0\le\beta_1\le\dots\le1$,
the word is integrated last at power one, and the result is
$\mathcal P=(D\theta)^{-1}\log\mathbb E\,e^{\theta F_0}$. The
\emph{full tilt} is the law obtained by normalizing at every level.

\begin{lemma}\label{sg:convex}
Let the exponent be $H=H_0+\sum_{c=1}^k p_c\varphi_c$, where $H_0$ and the
$\varphi_c$ do not depend on $p\in\mathbb R^k$, and assume that
$\mathbb E\,e^{\theta F_0}$ is finite for $p$ in an open convex set $U$.
Then $p\mapsto\mathcal P(p)$ is convex on $U$, differentiable, and
$\partial_{p_c}\mathcal P=D^{-1}\mathbb E_{\rm tilt}\varphi_c$.
\end{lemma}

\begin{proof}
$F_L(p)=\log\int e^{H}\,d\nu$ is convex in $p$ by H\"older's inequality.
If $F_l(\cdot)$ is convex in $p$ for every value of the inputs, then for
$0<\beta\le1$ and $0\le\tau\le1$, by convexity and H\"older,
$\mathbb E_l e^{\beta F_l(\tau p+(1-\tau)p')}
\le(\mathbb E_l e^{\beta F_l(p)})^\tau(\mathbb E_l e^{\beta F_l(p')})^{1-\tau}$,
so $F_{l-1}$ is convex; the outer step is the same with $\beta=\theta$.
Differentiation under the integrals is justified by the finite exponential
moments on $U$, and
$\partial_p\beta^{-1}\log\mathbb E e^{\beta F}
=\mathbb E[e^{\beta F}\partial_pF]/\mathbb E e^{\beta F}$ at every level;
composing the levels gives the full tilt.
\end{proof}

\begin{lemma}\label{sg:limit}
Let $\Xi$ be a metric space, $\xi^*\in\Xi$, $B=\{\xi:d(\xi,\xi^*)<\rho_0\}$,
and $U\subset\mathbb R^k$ an open convex neighbourhood of $0$. Let
$F_N:B\times U\to\mathbb R$ be convex in $p$ for each $\xi$, and assume that
$F_N\to F$ uniformly on $B\times U$, with $F$ continuous. Then:
\begin{enumerate}
\item $F(\xi^*,\cdot)$ is convex; write $\partial F^*$ for its
 subdifferential at $0$.
\item If $N_m\to\infty$, $(\xi_m,p_m)\to(\xi^*,0)$ and
 $g_m\in\partial_pF_{N_m}(\xi_m,p_m)$ converge to $g$, then
 $g\in\partial F^*$.
\item For every $\eta>0$ there are $N_0$ and $\rho>0$ such that
 $\partial_pF_N(\xi,p)$ lies in the closed $\eta$-neighbourhood of
 $\partial F^*$ whenever $N\ge N_0$, $d(\xi,\xi^*)<\rho$ and $|p|<\rho$.
\item If $\mu_N$ are probability measures on $\mathbb R^k$, each carried by
 $\bigcup\{\partial_pF_N(\xi,p):d(\xi,\xi^*)<\rho_N,\ |p|<\rho_N\}$ with
 $\rho_N\to0$, then every weak limit of $(\mu_N)$ is carried by
 $\partial F^*$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is clear. (2) For $y\in U$,
$F_{N_m}(\xi_m,y)\ge F_{N_m}(\xi_m,p_m)+g_m\cdot(y-p_m)$. By uniform
convergence and continuity of $F$ both sides converge, giving
$F(\xi^*,y)\ge F(\xi^*,0)+g\cdot y$. (3) Fix $r_0>0$ with
$\{|p|\le3r_0\}\subset U$. For $|p|<r_0$ and a unit vector $e$, convexity
gives $g\cdot e\le(F_N(\xi,p+r_0e)-F_N(\xi,p))/r_0\le2\sup_{B\times U'}|F_N|/r_0$,
$U'=\{|p|\le2r_0\}$, which is bounded for large $N$ (after shrinking $B$: $F$ is
continuous and $U'$ is compact, so $F$ is bounded on
$\{d(\xi,\xi^*)<\rho'\}\times U'$ for some $\rho'>0$; take $\rho\le\rho'$); so the subgradients are
uniformly bounded. If (3) failed, there would be $N_m\to\infty$,
$(\xi_m,p_m)\to(\xi^*,0)$ and subgradients at distance at least $\eta$
from $\partial F^*$; a convergent subsequence contradicts (2).
(4) By (3), for large $N$ the measure $\mu_N$ is carried by the closed
$\eta$-neighbourhood of $\partial F^*$; by the portmanteau theorem so is
every weak limit, for every $\eta>0$, and $\partial F^*$ is closed.
\end{proof}

\begin{lemma}\label{sg:contact}
Let $K\subset\mathbb R^k$ be a product of closed intervals, $x^*\in K$, and
let $G^+,G^-$ be defined on an open neighbourhood $W$ of $x^*$ and
semiconvex there: $G^\pm+c|x|^2$ is convex on $W$ for some $c$. Let $\pi$
be continuously differentiable on $W$, and let $x^*$ maximize
$G^+-G^--\pi$ over $K\cap W$. Let $\partial^*G^-(x^*)$ be the set of limits
of $\nabla G^-(x_n)$ along points $x_n\to x^*$ at which $G^-$ is
differentiable, and let $p^+$ be any subgradient at $x^*$ of the convex
function $G^++c|x-x^*|^2$. Then there are $q_1,\dots,q_{k+1}$ in
$\partial^*G^-(x^*)$ and weights $w_j\ge0$, $\sum_jw_j=1$, with
\[
 p^+-\nabla\pi(x^*)-\sum_jw_jq_j\in N_K(x^*)
 =\{n:\ n\cdot(y-x^*)\le0\ \text{for all }y\in K\}.
\]
\end{lemma}

\begin{proof}
Let $T=\{h:\ x^*+\varepsilon h\in K\ \text{for small }\varepsilon>0\}$, a
closed convex cone. For $h\in T$ and small $\varepsilon>0$, maximality and
the supporting inequality of $G^++c|x-x^*|^2$ give
$\varepsilon p^+\cdot h-c\varepsilon^2|h|^2-\varepsilon\nabla\pi(x^*)\cdot h
+o(\varepsilon)\le G^-(x^*+\varepsilon h)-G^-(x^*)$. Hence
$q^*\cdot h\le(G^-)'(x^*;h)$, $q^*=p^+-\nabla\pi(x^*)$. Apply
\cite[Theorems~23.4 and 25.6]{updRockafellar} to the convex function
$G^-+c|x-x^*|^2$, whose gradient differs from that of $G^-$ by a term
vanishing at $x^*$: the directional derivative exists and equals
$\max\{q\cdot h:q\in A\}$, $A=\operatorname{co}\partial^*G^-(x^*)$, a
compact convex set. Thus $\max_{h\in T,|h|\le1}\min_{q\in A}(q^*-q)\cdot h
\le0$, and by the minimax theorem some $q\in A$ has $(q^*-q)\cdot h\le0$
for all $h\in T$, that is $q^*-q\in N_K(x^*)$. Carath\'eodory's theorem
writes $q$ with $k+1$ points of $\partial^*G^-(x^*)$.
\end{proof}

In a pressure-gap maximization, $G^\pm$ are locally uniform limits of
finite-size pressures along the upper and lower size sequences. If the
finite-size pressures are uniformly semiconvex on $W$, then at every point
of differentiability of $G^-$ its gradient is the limit of the finite-size
gradients there \cite[Theorem~25.7]{updRockafellar}. So each $q_j$ is a
double limit of finite-size responses, and the \emph{lower law} is the
mixture $\sum_jw_j\delta_{q_j}$ of the corresponding limiting profiles.
In a coordinate in which $x^*$ is interior the normal component vanishes;
at a lower face it is nonpositive; at an upper face it is nonnegative.

\subsection{A joint corner of the lower pressure}

In the comparison with only two strategy tests at the root, Gaussian tests
$\sqrt{2l}\,g^\top x_i^0$ of bounded strength $l$, one per side, the
previous result can be stated entirely in terms of the limiting pressure.
There is no need to ask whether a single partial derivative detects the
mixture. We use one of the following two conditions.
\begin{enumerate}
\item[(A5)] There are a convex function $F$ on a neighbourhood of
 $0\in\mathbb R^2$ and a version of the lower law such that every lower
 profile has $(\Pi_1^-,\Pi_2^-)\in\partial F(0)$, where
 $\Pi_i^-=(\kappa_i-T_i^-)/\alpha_i$.
\item[(A5$'$)] In the model of the intended application, write the lower
 subsequential pressure as a function $F(\xi,p)$ of $p=(p_1,p_2)$, the
 coefficients added to $\ell_1,\ell_2$ along $x_1,x_2$, and of the remaining
 parameters $\xi$, including the ordinary reserve $\rho\ge0$, with the
 selected point at $(\xi^*,0)$. The finite-size pressures along the lower
 size sequence converge to $F$ uniformly on a neighbourhood of $(\xi^*,0)$,
 and $F$ is continuous there. The lower law is a weak limit of laws $\mu_N$
 of finite-size profiles at parameter points within distance $\rho_N\to0$ of
 $(\xi^*,0)$.
\end{enumerate}
Condition (A5) is a statement about the abstract datum; (A5$'$) is a
statement of uniform convergence of the finite-size pressures together with
the representation of the lower law as a limit of finite-size laws. Neither
is proved in this text.

\begin{lemma}\label{mi18:A5}
(A5$'$) implies (A5), with $F=F(\xi^*,\cdot)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{sg:convex} the finite-size pressures are convex in $p$, with
gradient $(\Pi_1,\Pi_2)$, the terminal payoff projections
$\Pi_i=D^{-1}\mathbb E\,x_i\cdot V_i=(\kappa_i+p_iN_i-T_i)/\alpha_i$, with
$\kappa_i,\alpha_i$ taken at the parameter point; this needs no
concentration, since $x_i\cdot V_i$ is a single-replica quantity. By
Lemma~\ref{sg:limit}(4), applied to the images of the laws $\mu_N$ under the
map from a profile at a parameter point to $(\Pi_1,\Pi_2)$ with the
parameters of that point, which converges to $(\kappa_i-T_i)/\alpha_i$ as the
points tend to $(\xi^*,0)$, every lower profile has
$(\Pi_1^-,\Pi_2^-)\in\partial F(\xi^*,\cdot)(0)$.
\end{proof}

\begin{corollary}\label{mi18:corner}
Let a comparison datum satisfy (A1)--(A4) with
$\chi\Delta B(U_1,U_2)\ge\delta>0$, and assume (A5) (for instance through
(A5$'$) and Lemma~\ref{mi18:A5}). There are $c_0',c_3>0$, depending only on
the quantities of Theorem~\ref{mi18:ord} and $\delta$, such that
$\sigma_X+\epsilon\le c_0'$ implies that $\partial F(0)$ contains $\Pi,\Pi'$ with
\begin{equation}\label{mi18:both}
 \Pi_1-\Pi'_1\ge c_3,\qquad \chi(\Pi_2-\Pi'_2)\ge c_3 .
\end{equation}
Thus every line in direction $(a,\chi b)$ with $a,b\ge0$, $a+b=1$,
has a jump of at least $c_3$ between its left and right slopes.
\end{corollary}

\begin{proof}
By (A5) the pair $(\Pi_1^-,\Pi_2^-)$ of every lower profile is a point of
$\partial F(0)$. Take independent copies $Z,Z'$ of the rescaled terminal
variables in \eqref{mi18:slope}. The signed mean product of
the differences is at least $2c_1$. By the rescaled form
of \eqref{mi18:transport}, the centered variables have
the form of a bounded vector plus an error of $L^2$ norm
$O(\sigma_X/M)$. The bounded vector has a uniform bound by the
oscillation estimate on $U$. The event where the error difference
has norm greater than one therefore contributes $O(\sigma_X^2)$ to the
absolute mean product, by Markov's inequality and the square
bound. Off this event each difference is uniformly bounded.
Thus for $c_0'\le c_0$ sufficiently small there is a pair with positive
signed product at least $c_1/2$ and with both differences bounded
away from zero. Pass to the payoff slopes by the negative
diagonal factors at the end of the theorem, and interchange the
copies if necessary. This proves \eqref{mi18:both}. The
one-dimensional subgradient inequality gives the last assertion.
\end{proof}

In the intended application $F$ is a lower subsequential limit of the
pressures $(p_1,p_2)\mapsto F(\ell_1+p_1x_1,\ell_2+p_2x_2)$ of the comparison
with two root tests of bounded strength. Neither the bound on the strengths
nor (A5$'$) is proved in this text. A point of differentiability in even one
of those directions would therefore require genuine strategy variation.
Convexity alone does not ensure differentiability at the point selected by
the pressure-gap maximization.
\section{A one-site comparison with no loss of radial mass}
\label{ge18:sec}

We return to the original strategy norm and noise variance. Here
$u_i$ again denotes a tie. Instead of fixing the block size, send
it to infinity after the limit in the number of blocks. A
one-site reduction of a failure can lose a second moment when
a norm multiplier reaches the boundary of integrability.
We can avoid this issue in a necessary condition for failure.
The device is to \emph{increase} the reward of large strategy
coordinates by a small superlinear term. This costs little on a
sphere. At a single site it makes every integrability boundary
inadmissible.

Use $0<\theta<1$, $t^2+s^2=1$, $s,t>0$, $|r|<1$ and the
operator $\mathcal T$ and action $\mathcal H$ of Section~\ref{rev:secondary}. A site on
each side has two rays with Lebesgue measure,
\[
 (J,x,a)=(1,x,0),\quad x>0,\qquad
 (J,x,a)=(0,0,a),\quad a>0 .
\]
For a function $V_i$, zero at the origin, use terminal exponent
\begin{equation}\label{ge18:exponent}
 B_iJ+G_i x^2+V_i(x)+Y_{i,x} x
   -\frac{(u_i-a-Y_{i,w})^2}{2s^2}-\tfrac12\log(2\pi s^2).
\end{equation}
The two Gaussian inputs have cumulative covariance $2y_i$
in the hierarchy with powers $\theta$ to one. Write $\phi_i$
for the resulting log integral with correction
$s^{-2}y_{i,*}^{ww}$, $\mathbb E_i$ for the tilted law,
$\omega_i=(u_i-a-Y_{i,w})/s^2$ and $P_i$ for the raw Gram profile
of $(x,\omega_i)$. Put $W_{i,*}=\mathbb E_i\omega_i^2$ and
\[
 \widehat y_i=y_{i,*}-\int_\theta^1 y_i(v)\,dv,\quad
 d_i=s^2+2\widehat y_i^{ww},\quad S_i=2\widehat y_i^{xw},\quad
 \Lambda_i=-2G_i-2\widehat y_i^{xx}+S_i^2/d_i .
\]

\noindent\textbf{Hypothesis (OS).} There are $0<\theta<1$, $s,t>0$ with
$s^2+t^2=1$, $|r|<1$, a nonempty open interval $I\subset(0,\infty)$,
$\delta_0\in(0,1]$ and $C_1<\infty$ with the following properties.
\begin{enumerate}
\item For every $0<\delta\le\delta_0$, every $V_i=\delta x^{3/2}+f_i$ with
 $f_i$ continuously differentiable, $f_i(0)=0$ and
 $\|f_i\|_\infty+\|xf_i'\|_\infty\le\delta$ $(i=1,2)$, and every $g\in I$,
 there is $H_0$, and for every $H\ge H_0$ there is $L_0(H)$, such that for
 all $L\ge L_0(H)$ the following holds. The one-site system
 \eqref{ge18:exponent}, with the active ray restricted to $(0,L]$ and the
 inactive ray to $(0,H]$, has a solution of \eqref{ge18:site} and of the
 value equation in \eqref{ge18:value}, with zero baseline field. All its
 scalar parameters and terminal entries are bounded by $C_1$, and $C_1$
 depends on none of $\delta,f_i,g,L,H$.
\item On every family of physical field paths and scalar parameters bounded
 by $C_1$, and for fixed caps, the one-site tilted laws depend continuously on
 the path (in the path norm, with terminal values kept separately) and on the
 parameters. The responses $P_i$, the moments $\mathbb E_iJ$,
 $\mathbb E_i\omega_i$, $\mathbb E_ix^2$, and the expectations
 $\mathbb E_i[Y_i\varsigma_i^\top]$, $\varsigma_i=(x,\omega_i)$, are continuous.
 On a general path they are the limits of their finite-grid values.
\end{enumerate}
Part~1 is an existence statement for capped one-site systems with bounds
uniform in the caps; part~2 is a continuity statement for the one-site
responses in the field path. This text proves neither.

Part~1 is what the reduction of a failure of the count limit to a paired
block of growing size gives, when the block measure carries the extra weight
$\sum_{i,l}V_i(x_{i,l})$. On either sphere of radius $\sqrt n$,
\[
       \sum_l x_{i,l}^{3/2}
       \le n^{1/4}\Big(\sum_l x_{i,l}^2\Big)^{3/4}=n
\]
by H\"older's inequality, so this weight moves every normalized block
pressure by at most $4\delta$, uniformly in the block count and in both caps,
since each logarithmic power integration preserves constants and order. That
reduction is not proved in this text. Lemma~\ref{os:cap} and
Lemmas~\ref{os:layer}, \ref{os:ibp}, \ref{os:rays}, \ref{os:single} and
Corollary~\ref{os:radial} below are proved here.

\subsection{Gaussian layers at a fixed site}

Fix a grid $\theta=v_1<\dots<v_K<1$ and one side; drop the index $i$. Let
$y$ be a nondecreasing path of positive semidefinite $2\times2$ matrices,
constant on each $[v_l,v_{l+1})$ ($v_{K+1}=1$), with terminal value $y_*$.
Put $\Delta y_1=y(v_1)$, $\Delta y_l=y(v_l)-y(v_{l-1})$ $(2\le l\le K)$,
$\Delta y_{K+1}=y_*-y(v_K)$, $C_l=2\Delta y_l$, $\beta_l=v_l$ $(l\le K)$,
$\beta_{K+1}=1$, and $\widehat y=\sum_l\beta_l\Delta y_l
=y_*-\int_\theta^1y(v)\,dv$. Let $Z_l\sim\mathcal N(0,C_l)$ be independent and
$Y=(Y_x,Y_w)=\sum_lZ_l$.

\begin{lemma}[One layer at fixed coordinates]\label{os:layer}
Let $Z\sim\mathcal N(0,C)$, $0<\beta\le1$, $\sigma^2>0$ and
$f(Y)=\alpha x^2+xY_x-(c-Y_w-\gamma x)^2/(2\sigma^2)$. Then
\[
 \beta^{-1}\log\mathbb Ee^{\beta f(Y+Z)}
 =\Big(\alpha+\tfrac{\beta C_{xx}}2\Big)x^2+xY_x
 -\frac{(c-Y_w-(\gamma+\beta C_{wx})x)^2}{2(\sigma^2+\beta C_{ww})}
 -\frac1{2\beta}\log\Big(1+\frac{\beta C_{ww}}{\sigma^2}\Big).
\]
Consequently, at fixed $(x,a)$, the nested log integral of
$BJ+Gx^2+V(x)+Y_xx-(u-a-Y_w)^2/(2s^2)$ over the $K+1$ layers equals
\[
 BJ+Gx^2+V(x)+\widehat y^{xx}x^2-\frac{(u-a-Sx)^2}{2d}+c_0,\qquad
 d=s^2+2\widehat y^{ww},\ S=2\widehat y^{xw},
\]
with $0\ge c_0\ge-\operatorname{tr}(y_*)/s^2$. On the active ray this is
$-\Lambda x^2/2+(uS/d)x+V(x)+{\rm const}$ with
$\Lambda=-2G-2\widehat y^{xx}+S^2/d$; on the inactive ray it is
$-(u-a)^2/(2d)+{\rm const}$.
\end{lemma}

\begin{proof}
$\beta f(Y+Z)$ is a quadratic polynomial in $Z$; complete the square. The
composite form follows by induction over the layers, since the form of $f$
is preserved with $\alpha,\gamma,\sigma^2$ increased by $\beta_l C_l^{xx}/2$,
$\beta_lC_l^{wx}$, $\beta_lC_l^{ww}$. The constant is
$-\sum_l(2\beta_l)^{-1}\log(1+\beta_lC_l^{ww}/\sigma_l^2)$ with
$\sigma_l^2\ge s^2$, which lies between
$-\sum_lC_l^{ww}/(2s^2)=-y_*^{ww}/s^2\ge-\operatorname{tr}(y_*)/s^2$ and $0$.
\end{proof}

\subsection{Integration by parts in the field hierarchy}

Let $\mathcal H_*(\sigma,Y)$ be a terminal exponent on a spin space with
reference measure $\mu$, and let $\varsigma=\nabla_Y\mathcal H_*$ (for the
one-site exponent above, $\varsigma=(x,\omega)$ with $\omega=(u-a-Y_w)/s^2$).
Put $F_{K+2}=\mathcal H_*$, $F_{K+1}(Y)=\log\int e^{\mathcal H_*}d\mu$,
$F_{l-1}=\beta_l^{-1}\log\mathbb E_{Z_l}e^{\beta_lF_l}$, and give
$Z_l$ given $Z_{<l}$ the density $\propto e^{\beta_l(F_l-F_{l-1})}$ against
$\mathcal N(0,C_l)$, and $\sigma$ given $Y$ the density
$e^{\mathcal H_*-F_{K+1}}$. Write $\mathbb E$ for this tilted law,
$m_l=\mathbb E[\varsigma\mid Z_{\le l}]$, $Q_l=\mathbb E[m_lm_l^\top]$,
$Q_*=\mathbb E[\varsigma\varsigma^\top]$ and $Q(v)=Q_l$ on $[v_l,v_{l+1})$.
Assume all moments used below are finite (true with compact rays, and under
the exponential moment bounds of Theorem~\ref{ge18:main}).

\begin{lemma}[Field integration by parts]\label{os:ibp}
\begin{enumerate}
\item $\mathbb E[Z_l\mid Z_{<l}]=\beta_lC_lm_{l-1}$ and $\mathbb EY=2\widehat y\,\mathbb E\varsigma$.
\item $\mathbb E[Y\varsigma^\top]=2\big(y_*Q_*-\int_\theta^1y(v)Q(v)\,dv\big)
 +2y_*\,\mathbb E[\nabla_Y\varsigma^\top]$.
 For the one-site exponent, with $B(f,g)=f_*g_*-\int_\theta^1fg$ and
 $Q=\left(\begin{smallmatrix}X&U\\U&W\end{smallmatrix}\right)$,
 \[
 \mathbb E[Y_xx]=2B(y^{xx},X)+2B(y^{xw},U),\qquad
 \mathbb E[Y_w\omega]=2B(y^{wx},U)+2B(y^{ww},W)-2y_*^{ww}/s^2 .
 \]
\item For the one-site exponent, at every $l$,
 \[
 \Big(s^2+\sum_{k>l}\beta_kC_k^{ww}\Big)m_{l,\omega}
 =u-\mathbb E[a\mid Z_{\le l}]-Y_{w,\le l}-\Big(\sum_{k>l}\beta_kC_k^{wx}\Big)m_{l,x}.
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
For a smooth $g$ of moderate growth, Gaussian integration by parts against
$e^{\beta_lF_l}\varphi_{C_l}$ gives
$\mathbb E[Z_lg\mid Z_{<l}]=C_l\,\mathbb E[\nabla_{Z_l}g+\beta_lg\nabla F_l\mid Z_{<l}]$,
and $\nabla_YF_l=m_l$ by induction from $\nabla_YF_{K+1}=\mathbb E[\varsigma\mid Y]$.
With $g=1$ this is (1); summing, $\mathbb EY=\sum_l\beta_lC_l\mathbb E\varsigma
=2\widehat y\,\mathbb E\varsigma$.
For (2) take $g=m_l^\top$. The conditional law of $(Z_{>l},\sigma)$ given
$Z_{\le l}$ has $Y$-log-gradient $\sum_{k=l+1}^{K+2}\beta_k(m_k-m_{k-1})$ with
$m_{K+2}=\varsigma$ and $\beta_{K+2}=1$. Hence
$\nabla m_l=\mathbb E_l[\nabla\varsigma]+\sum_{k>l}\beta_k
(\mathbb E_l[m_km_k^\top]-\mathbb E_l[m_{k-1}m_{k-1}^\top])$, and summation by
parts (using $\beta_{K+1}=\beta_{K+2}=1$) gives
\[
\mathbb E[Z_l\varsigma^\top]=C_l\Big(\mathbb E\nabla\varsigma+Q_*
 -\sum_{k=l}^{K}(\beta_{k+1}-\beta_k)Q_k\Big).
\]
Summing over $l$ with $\sum_{l\le k}C_l=2y(v_k)$ and
$\sum_lC_l=2y_*$ gives (2). For $\varsigma=(x,\omega)$,
$\nabla_Y\varsigma^\top$ has the single entry $\partial_{Y_w}\omega=-1/s^2$.
For (3) take conditional expectations of $s^2\omega=u-a-Y_w$ given
$Z_{\le l}$ and use (1) and the tower property for $k>l$.
\end{proof}

\begin{lemma}[Ray identities]\label{os:rays}
Consider the one-site model of this section on the rays $(0,L]$ and
$(0,H]$ ($L,H\le\infty$), with $V\in C^1$, $V(0)=0$. Let $\ell(x)$ and
$\mathrm d(a)$ be the tilted terminal densities on the two rays and $p=\mathbb EJ$.
If $L,H<\infty$, then
\[
 L\ell(L)=p+2G\,\mathbb Ex^2+\mathbb E[xV'(x)]+\mathbb E[Y_xx],\qquad
 H\mathrm d(H)=1-p+\mathbb E[a\omega],\qquad \ell(0)=e^B\mathrm d(0).
\]
For full rays the same holds with $L\ell(L)=H\mathrm d(H)=0$ when
$\mathbb E e^{\nu(x^2+a^2)}<\infty$ for some $\nu>0$ and $G<0$.
\end{lemma}

\begin{proof}
Given $Y$, integrate $\partial_x(xe^{\mathcal H_*})$ over $(0,L]$ and
$\partial_a(ae^{\mathcal H_*})$ over $(0,H]$; divide by $e^{F_{K+1}}$ and take
the tilted expectation over $Y$. At the common origin the two exponents differ
by $B$. For full rays, the boundary terms tend to zero along a sequence of
endpoints by the moment bound.
\end{proof}

\begin{corollary}[Tie and radial equations]\label{os:radial}
Let both sides use the same grid, $y=\mathcal TP$ including the terminal
entries, $\mathbb E_1J=\mathbb E_2J=p$, $\mathbb E_i\omega_i=0$ and
$\mathbb E_jx^2=1$. Then
$\mathbb E_i[Y_{i,w}\omega_i]=\mathbb E_j[Y_{j,x}x]-t^2/s^2$,
$u_i=\mathbb E_ia+S_i\mathbb E_ix$ and
\[
 2G_j=s^2W_{i,*}-s^{-2}-\mathbb E_j[xV_j'(x)]+L\ell_j(L)+H\mathrm d_i(H),
 \qquad j=3-i .
\]
\end{corollary}

\begin{proof}
By $y=\mathcal TP$: $2y_i^{xx}=t^2W_j$, $2y_i^{xw}=t^2rU_j$,
$2y_i^{ww}=t^2X_j$. Insert into Lemma~\ref{os:ibp}(2) on both sides; $B$ is
symmetric and $X_{j,*}=1$. The tie equation is $s^2\mathbb E\omega_i=0$ with
Lemma~\ref{os:ibp}(1). For the radial equation use
$s^2W_{i,*}=u_i\mathbb E\omega_i-\mathbb E[a\omega_i]-\mathbb E[Y_{i,w}\omega_i]$
and Lemma~\ref{os:rays} on side $i$ (inactive) and side $j$ (active).
\end{proof}

\noindent\emph{Passage to general paths.} The lemmas above are identities on
every finite grid. For a general path they hold whenever the tilted laws and
the expectations involved are limits of their finite-grid versions, which is
part~2 of Hypothesis~(OS).

\begin{lemma}\label{os:single}
Under part~1 of Hypothesis~(OS), each $\phi_i$ is bounded above by a constant
independent of the caps.
\end{lemma}

\begin{proof}
By the value equation,
$\phi_1+\phi_2=g+G_1+G_2+p+\mathcal H(P)+t^2/s^2$. The right side is bounded:
$g\in I$, the scalar parameters are bounded, and $|\mathcal H(P)|$ is
bounded by the terminal entries since the prefix entries are monotone and
dominated by them. Each $\phi_i$ is bounded below by Jensen
($\beta^{-1}\log\mathbb Ee^{\beta F}\ge\mathbb EF$ at every layer) and by
restricting both rays to $[1,2]$, where the exponent is bounded below by
$-C(1+|Y|^2)$. Hence each is bounded above.
\end{proof}

\subsection{The one-site comparison}

\begin{theorem}\label{ge18:main}
Assume Hypothesis~(OS), with its parameters $\theta,s,t,r$, its interval
$I$ and its $\delta_0$. There is $C<\infty$ with the following property.
For every $0<\delta\le\delta_0$ and every $g\in I$, take
$V_i(x)=\delta x^{3/2}$ on both sides. There is a solution of
\begin{align}
 y&=\mathcal TP,\qquad
 \mathbb E_i x^2=1,\qquad \mathbb E_i\omega_i=0,\qquad
 \mathbb E_i J=p\in(0,1),\qquad
 B_1+B_2=\log p,\label{ge18:site}\\
 g&=\sum_i(\phi_i-G_i)-p-\mathcal H(P)-t^2s^{-2},
              \qquad \Lambda_i\ge C^{-1}\delta^2.\label{ge18:value}
\end{align}
All scalar parameters and terminal entries are bounded by $C$.
For each fixed $\delta$ there is $\nu>0$ and a common finite bound
on $\mathbb E_i\exp(\nu(x^2+a^2))$. These are actual one-site
responses, including the initial observation and the terminal
point. There is no extra rank-one term in $P_i$.

The same assertion holds with $V_i(x)=\delta x^{3/2}+f_i(x)$ for
arbitrary continuously differentiable $f_i$ vanishing at zero
with $\|f_i\|_\infty+\|x f_i'(x)\|_\infty\le\delta$. For all
these potentials the tie and radial equations are
\begin{equation}\label{ge18:radial}
 u_i=\mathbb E_i a+S_i\mathbb E_i x,\qquad
 2G_j=s^2W_{i,*}-s^{-2}-\mathbb E_j[x V'_j(x)],
                  \qquad j=3-i .
\end{equation}
In particular the absolute correction to the unperturbed radial
equation is at most $5\delta/2$.
\end{theorem}

\begin{proof}\leavevmode\par
\paragraph{The capped systems.}
Hypothesis~(OS), part~1, gives the capped versions of \eqref{ge18:site} and
the value equality in \eqref{ge18:value}, with zero baseline field and with
bounds uniform in the caps, in its order of caps (slack cap $H$ first, then
coordinate cap $L\ge L_0(H)$).

\paragraph{An interior bound independent of the cutoff.}
The log integral of a fixed active coordinate after the Gaussian
layers, including the scalar terms, is
\[
 C_i-\Lambda_i x^2/2+\ell_i x+V_i(x),
       \qquad \ell_i=u_i S_i/d_i .
\]
For a fixed inactive coordinate it is
$C_i'-(u_i-a)^2/(2d_i)$. These are given by Lemma~\ref{os:layer},
with constants bounded by $\operatorname{tr}(y_*)/s^2$. Indeed a
Gaussian layer at power $\beta$ translates the remaining payoff
by $2\beta\Delta y_i^{wx} x$, increases its variance by
$2\beta\Delta y_i^{ww}$ and contributes
$\beta\Delta y_i^{xx} x^2$ as well as a determinant constant.
The field bounds and $d_i\ge s^2$ control the constants and
$|\ell_i|$ uniformly.

Every $L^\beta$ mean of nonnegative functions for
$0<\beta\le1$ is superadditive (the reverse Minkowski inequality). The integral version follows by
dividing each summand by its own mean and using Jensen with the
weights proportional to those means. Move the active-coordinate
integral outside all these means. Lemma~\ref{os:single}
therefore gives a fixed $K\ge1$ with
\begin{equation}\label{ge18:barrier}
  K\ \ge\ \int_0^L
       \exp\{-\Lambda_i x^2/2-Kx+\delta x^{3/2}\}\,dx .
\end{equation}
Here an individual pressure is bounded above because the sum
is bounded and each is bounded below by retaining a fixed
compact subinterval. Enlarge $K$ to absorb the bounded $f_i$.
Assume $\delta_0\le1$. Set $R=(4K/\delta)^2$ and take $L\ge2R$.
If $\Lambda_i\le K/R$, the exponent on $[R,2R]$ is at least
$2Kx$. This contradicts \eqref{ge18:barrier}. In particular
$\Lambda_i>\delta^2/(16K)$ already on every sufficiently
large finite cutoff.

\paragraph{Passing the full moments.}
At fixed $\delta$ add $\nu_0(x^2+a^2)$ to the terminal exponent,
with $2\nu_0$ smaller than half the smaller of
$\delta^2/(16K)$ and the uniform lower bound on $1/d_i$.
The two fixed-coordinate expressions then have uniformly
negative quadratic tails. To see that the resulting log
integrals are uniformly bounded above, partition each ray
into intervals of length one, extending the last interval.
On each interval the original terminal exponent at an interior
point is bounded by the larger of its endpoint values plus a
fixed constant. This follows from the bounded quadratic
coefficients, convexity of $\delta x^{3/2}$ and boundedness of
$f_i$. The same holds with the added square. At the terminal
draw use subadditivity of the power $\theta$ for the resulting
sum. In the other layers use the triangle inequality at powers
$\beta/\theta\ge1$. This bounds the exponential of $\theta$
times the enlarged log integral by a constant times the sum
of the fixed endpoint exponentials at that power. This sum
converges uniformly. In the original tilted law, lowering each
power to $\theta$ for the change in the log integral now gives
the desired moment bound with $\nu=\theta\nu_0$.

The score has uniformly bounded higher moments as well. For
clarity, on a finite grid the conditional mean of $\omega_i$
at a prefix is
\[
 \frac{u_i-Y_{w,\mathrm{past}}-\mathbb E_{\mathrm{past}}a
       -\sum_{\mathrm{future}}\beta\,2\Delta y_i^{wx}
                     \mathbb E_{\mathrm{past}}x}
      {s^2+\sum_{\mathrm{future}}\beta\,2\Delta y_i^{ww}}
\]
by integration by parts. Its absolute value is bounded by a
constant times $1+|Y_{w,\mathrm{past}}|+
\mathbb E_{\mathrm{past}}(x+a)$. The tilted Gaussian transition
has log density derivative relative to its reference in the
current field equal to $\beta$ times the new conditional means.
For the successive payoff sums $R_l$, integration by parts
against $R_l^{2k-1}$ therefore gives
\[
 \mathbb E|R_l|^{2k}
 \le \mathbb E R_{l-1} R_l^{2k-1}
   +C_k\operatorname{tr}(\Delta y_l)(1+\mathbb E|R_l|^{2k}).
\]
Young's inequality and subdivision at equal powers yield a
uniform bound at every fixed order, since total trace is
bounded. The score formula gives the assertion.

Take a convergent subsequence of the parameters and profiles,
using monotonicity with terminal entries retained separately.
The tail bounds pass the full responses directly. More
explicitly, restricting the terminal rays to fixed large
subintervals costs uniformly little in the tilted probability.
The ratio of the restricted to the original integral is the
nested mean of the retaining indicator in the original tilted
law, hence at least the retaining probability to the power
$1/\theta$. The loss in log integral controls the relative
entropy of the restricted tilted law against the original
by the hierarchical entropy identity. Doubling after a cut
at most doubles this entropy. Total variation and uniform
fourth moments thus give convergence of the mean and Gram
entries uniformly in the cut. For each fixed truncation the
continuity in the Gaussian path is part~2 of Hypothesis~(OS). These facts justify passing to the limit in the
stationary equations and prove \eqref{ge18:site}--\eqref{ge18:value}.

Finally, since $\mathbb E_i\omega_i=0$, the tie identity is
Corollary~\ref{os:radial}. Lemma~\ref{os:rays}, with no boundary terms
since $G_j<0$ and the exponential moments hold, and
Corollary~\ref{os:radial} give \eqref{ge18:radial}. There is no boundary
term at infinity since $\Lambda_j>0$ implies $G_j<0$ by positive
semidefiniteness of $\widehat y_j$. On general paths the identities pass to
the limit by part~2 of Hypothesis~(OS), and the uniform second moments of
$|Y||\varsigma|$ from the paragraph on passing the full moments carry
$\mathbb E[Y\varsigma^\top]$ from the caps to the full rays. The second moment
normalization bounds $\mathbb E_j x^{3/2}\le1$.
\end{proof}

This gives a family of necessary conditions with no missing
mass at fixed $\delta$. It does not show that arbitrary
unperturbed stationary solutions are interior. The price of
the perturbation is controlled in the original block pressures,
and the same open interval must survive for every allowed
choice. To prove convergence it would suffice to rule out
such an interval for one permissible perturbation at each
putative failure, even allowing discontinuous power profiles.

\subsection{Every forecast direction must vary within individual solutions}

For a scalar prefix path write $\operatorname{Var}_v$ for variance
at a uniform power in $[\theta,1)$. The interval in
Theorem~\ref{ge18:main} forces a stronger property than a change
of strategy moments between different stationary solutions.

\begin{theorem}\label{ge18:spread}
Assume Hypothesis~(OS). Fix a permissible $\delta>0$ and the unmodified choice
$V_i(x)=\delta x^{3/2}$ in Theorem~\ref{ge18:main}.
There are a nonempty open subinterval $I'\subset I$ and $\eta>0$
such that the necessary solutions at every $g\in I'$ satisfy
\[
       \min_{i=1,2}\ \min_{\xi\in\mathbb R^2,\ |\xi|=1}
        \operatorname{Var}_v\big(\xi^\top P_i(v)\xi\big)\ \ge\ \eta .
\]
In particular, the bound applies to $X_i=P_{i,xx}$ and
$W_i=P_{i,ww}$. It holds for all solutions obeying
the compact parameter and interior bounds of that theorem,
and persists for all sufficiently small permitted perturbations
$f_i$ in uniform norm. The constants may depend on $\delta$.
\end{theorem}

\begin{proof}\leavevmode\par
\paragraph{What constancy in one direction forces.}
We use the terminal increment at power one explicitly. For one
side let $(h,z)$ denote its cumulative prefix field just before
that increment. Set
\[
  2(y_*-y(1-))=
    \begin{pmatrix}A&S\\ S&d-s^2\end{pmatrix},
          \qquad \alpha=G+A/2
\]
in this proof only. After the terminal integration the mass is
\begin{equation}\label{ge18:mass}
 Z(h,z)=\int_0^\infty\varphi_d(u-z-a)\,da+
 e^B\int_0^\infty e^{\alpha x^2+V(x)+h x}
                    \varphi_d(u-z-Sx)\,dx,
\end{equation}
where $\varphi_d$ is the centered normal density of variance $d$.
The active coefficient $-2\alpha+S^2/d$ is at least $\Lambda_i$.
Indeed $A-S^2/d$ is the minimum of $A+2Sw+dw^2$ in $w$,
and adding the earlier positive semidefinite weighted covariance
can only increase this minimum. Both partial derivatives of
$\log Z$ are the two forecasts. For fixed $z$, the $h$ derivative
is strictly increasing in $h$ by positive conditional variance
of $x$. The $z$ derivative is also nonconstant in $h$.
It equals
\[
                 (u-z-\mathbb E a-S\mathbb E x)/d
\]
in the displayed integral. As $h\to+\infty$, $\mathbb E x$
tends to infinity by exponential tilting on a ray of full support.
The inactive mean contribution $\mathbb E a$ decreases strictly
to zero, since its numerator is constant and the denominator
strictly increasing. More generally, for nonzero $(b,c)$
the directional derivative
$(b-cS/d)\mathbb E x+c(u-z-\mathbb E a)/d$
is nonconstant in $h$, whether or not the first coefficient
vanishes.

We show that constancy of any directional forecast square
on the prefix forces $W_j$ on the opposite side to be constant
there. Approximate the fields by finite grids sampling the right
limits, starting with $y(\theta+)$ and ending with $y(1-)$
at a power tending to one from the left. The separate power-one
increment is included in \eqref{ge18:mass}. The margins remain
strict for sufficiently fine grids. Write $H_l$ for a cumulative
field, $T$ for the last prefix index and $m$ for any unit directional derivative
of $\log Z$. The forecast at a cut $l$ is
$\mathbb E_l m(H_T)$ under the tilted law by iterated
differentiation. Select cuts $l<q$ tending to the left and
right prefix endpoints, respectively, such that both the
field covariances and the forecast squares there converge to
the corresponding one-sided limits. This is possible by the
profile convergence of Theorem~\ref{ge18:main}, first at
interior continuity points and then diagonally.

We record two estimates for these grids. Let $F_k$ be the
remaining log mass after observation $k$. The fixed-coordinate
completion with the remaining weighted covariance and the
unit-interval estimate give
$|F_k|\le C(1+|H_k|^2)$ uniformly. Indeed the quadratic
margin can only improve, linear terms have size $O(1+|H_k|)$
and for the lower bound we can retain a fixed compact interval
and apply Jensen. The path likelihood relative to the original
Gaussian law is the product of transition ratios
$\exp(\beta_k(F_k-F_{k-1}))$. On any subpath with all partial
sums in a fixed ball this product is bounded below by a positive
constant by summation by parts, since the powers are monotone.
Also its log over the whole path has uniformly bounded absolute
first moment under the tilted law. For this use the same summation
by parts and the uniform second moments of both cumulative fields.
For the $x$ field the integration by parts estimate above for
the payoff field applies as well, using the already bounded
payoff moments and Young's inequality for the cross terms.
Thus the path relative entropies are uniformly bounded.

In particular $H_T-H_q\to0$ in tilted probability, since the
original Gaussian variance tends to zero and bounded entropy
transfers events of vanishing probability. All these derivatives in
\eqref{ge18:mass} have at most polynomial growth by the ray
estimates given below. Uniform higher field moments therefore
give $m(H_T)-m(H_q)\to0$ in tilted $L^2$. Conditional projection
gives the same estimate with $m(H_q)$ replaced by
$\mathbb E_q m(H_T)$. If the forecast square is constant over
the limiting prefix, the squared distance between the forecasts
at $q$ and $l$ tends to zero by the martingale identity. Hence
two continuations drawn independently under the tilted law
after $l$ have terminal forecasts whose squared difference
tends to zero in mean.

If $W_j$ changed on this prefix, the limiting Gaussian field
increment on side $i$ after $l$ would have a strictly positive
independent component in $h$ even given $z$. Its variance in $h$
is $t^2\Delta W_j$, and the conditional variance is at least
$(1-r^2)t^2\Delta W_j$ by the Gram increment inequality.
Under the original Gaussian law the two terminal fields converge
jointly to a common initial field plus two independent copies
of this increment. Nonconstancy in $h$ of this derivative
then gives positive probability that the two forecasts differ
by more than some fixed positive amount. Restricting both paths
to a sufficiently large fixed ball keeps this probability
bounded away from zero by the Gaussian martingale maximal bound.
The likelihood lower estimate, applied to the common prefix
and both continuations, gives the same conclusion for the
tilted pair. This is a contradiction.

We need one further property. For fixed $h$, the function
$\partial_z\log Z$ is nonconstant in $z$. Otherwise
\eqref{ge18:mass} would equal $C e^{b(u-z)}$ for constants
$C>0,b\in\mathbb R$. The integral is the Gaussian convolution
of Lebesgue measure on the positive ray plus the image under
$x\mapsto Sx$ of $e^B e^{\alpha x^2+V(x)+hx}\,dx$ on that ray,
evaluated at $u-z$. An exponential convolution would require
this sum of measures to have density
$C\exp(ba-db^2/2)$ on the whole line. Indeed multiply both
measures by $\exp(-a^2/(2d))$ and use uniqueness of the bilateral
Laplace transform of finite measures with every exponential
moment. This is impossible for $S\ge0$ by support. For $S<0$
the positive half of the density would force $b=0$ and $C=1$.
The negative half would then require
$\alpha x^2+\delta x^{3/2}+h x$ constant on the positive ray,
which is impossible.

Now any constant directional forecast square on side $i$ forces
$W_j$ constant. Applied on side $j$ the argument then forces
$W_i$ constant. The same two-continuation argument for
$\partial_z\log Z$ applies to any nonzero later increment
in the payoff field alone by the property just proved.
Thus neither $X_i$ nor $X_j$ can vary. Positivity of every
Gram increment gives constancy of all entries.

\paragraph{The constant profiles have a null set of values.}
For a constant solution the initial payoff variance is positive
on each side since $X_j\ge(\mathbb E_j x)^2>0$.
In fact $W_i>0$. Otherwise $\partial_z\log Z$ would vanish
identically in $z$ at almost every initial $h$, by the independent
component of the payoff field and continuity, contradicting
the preceding property. Indeed, if $W_j=0$ the initial $h$-field on
side $i$ vanishes and $z$ alone varies; otherwise $(h,z)$ has a
nondegenerate Gaussian law. In both cases $\partial_z\log Z\equiv0$
would contradict nonconstancy in $z$.
It follows that the initial covariance matrices are positive
definite since $|r|<1$. The terminal increment is positive
definite as well. Given the fields at the terminal draw,
the active strategy and the inactive slack each vary over their
own intervals with positive probability. Hence the covariance
of $(x,\omega_i)$ there is positive definite. Averaging gives
a strictly positive terminal Gram increment, and applying
$\mathcal T$ preserves strict positivity.

On the open finite-dimensional domain of constant prefix fields
with these strict margins and $\Lambda_i>0$, consider the function
\[
  \sum_i\big(\phi_i((\mathcal T P)_i)-G_i\big)-e^{B_1+B_2}
        -\tfrac12[P,\mathcal T P]-t^2s^{-2}.
\]
Use the scalar parameters and both the prefix and separate
terminal response matrices as variables. The bracket is the
terminal trace pairing minus $1-\theta$ times the prefix trace
pairing. The operator $\mathcal T$ is self-adjoint for it. The function is
smooth. Indeed the only remaining integration after
\eqref{ge18:mass} is the power $\theta$ integration against
a nonsingular Gaussian. On compact subsets every derivative
of the integrand is bounded by $Z^\theta$ times a polynomial
in $|h|+|z|+1$. This follows by differentiating the Gaussian
densities and noting that each conditional ray moment grows
at most polynomially. For the active law, beyond a sufficiently
large constant times $1+|h|+|z|$ the quadratic tail dominates
both the linear and the superlinear terms, and integration on
$[0,1]$ gives a denominator lower bound after removing the
constant exponential factor. The inactive law has the same
property. The Gaussian integral has a locally uniform
exponential moment in $|h|+|z|$ by the strict quadratic margin,
or by a slight inflation of the initial covariance followed by
the unit-interval estimate.

All scalar and field derivatives vanish at a constant solution
by \eqref{ge18:site} and the raw derivative identity
$d\phi_i=[P_i,dy_i]$. Indeed the derivative in $B_i$ is
$\mathbb E_iJ-e^{B_1+B_2}=0$, the derivative in $G_i$ is
$\mathbb E_ix^2-1=0$, the derivative in $u_i$ is $-\mathbb E_i\omega_i=0$,
and the derivative in $P$ vanishes because $\mathcal T$ is self-adjoint
for $[\cdot,\cdot]$ and $d\phi_i=[P_i,dy_i]$. The value is $g$. The finite-dimensional
Morse--Sard theorem therefore gives a null set of such values.
Within the closed bounds of Theorem~\ref{ge18:main} the set
of constant-solution values is compact by monotone profile
compactness (Helly's selection theorem) and the uniform tail estimates. Choose an open
interval with closure inside $I$ and disjoint from that set.
A sequence of solutions on its closure with minimum variance
tending to zero would have a convergent subsequence of solutions
and directions with one constant directional forecast square, hence a constant solution. The same
compactness argument works for perturbations tending uniformly
to zero since the tilted integrals and moments converge by
the uniform tail bounds. This proves the theorem.
\end{proof}

\begin{corollary}\label{ge18:inside}
Assume Hypothesis~(OS). On the interval and under the bounds of Theorem~\ref{ge18:spread}
there are fixed powers $\theta<v_0<v_1<1$ and $c>0$ such that
on each side
\[
   P_i(v_1)-P_i(v_0)\succeq c\,\mathrm{Id}_2,\qquad
   2(y_i(v_1)-y_i(v_0))\succeq (1-|r|)t^2 c\,\mathrm{Id}_2 .
\]
\end{corollary}
\begin{proof}
Choose a common upper bound $M$ for the squared forecast
expectations in every unit direction. Discard equal intervals
at the two ends of the power range, with total normalized
length at most $\eta/(2M^2)$, leaving $[v_0,v_1]$.
The variance of the scalar profile is bounded above by its
mean squared distance to its value at $v_0$. Outside the
retained interval this contributes at most $\eta/2$.
Inside, monotonicity bounds the contribution by the squared
increment. Thus $c=\sqrt{\eta/2}$ works simultaneously for
all directions on both sides. The field inequality follows
from $y=\mathcal TP$ and the Gram increment inequality.
\end{proof}
\section{A sharp angular criterion and noisy observations of the matrices}
\label{no18:sec}

Return to a fixed orbit pair and the pressure
$\bar G_m(\lambda,y)$ of Section~\ref{rev:secondary}.
We use the common-field comparison of Section~\ref{cfl:sec}. A completion of squares can keep the angle to the
fixed strategy throughout the interpolation. This gives an exact
worst-case criterion for the pointwise curvature argument. It
also yields a necessary condition for a gap at arbitrary positive
smoothing. Some observable with positive variance must remain
predictable to mean square error $O(D^{-1})$ even when the
matrices are observed with independent Gaussian noise of fixed
positive variance in the standard coordinates.

\subsection{An angular bound along the comparison}

Use finite orbits of pairs $(x_i,b_i)$, repeated in $m$ blocks, with
$\|x_i\|^2=D$, $x_i\ge0$ and bounded targets $\|b_i\|\le C_b\sqrt D$,
the signal weight $\lambda\in[0,1]$ and the increasing powers
of the common field comparison. Define
\[
 h=1-\theta,\qquad c=t^2(1+|r|),\qquad
 q=\min_{i,\sigma,\tau} D^{-1}(x_i^\sigma)^\top x_i^\tau,\qquad
 \Phi_\theta(q)=\frac{\sqrt{\theta^2+4h(1-q^2)}-\theta}{2}.
\]
For repeated orbits $q$ is determined on a single block. The
parameters here refer to the auxiliary pressure, with
$t^2=1-s^2$ and $|r|<1$.

\begin{theorem}\label{no18:angle}
Let $0<s<1$, $t^2=1-s^2$ and $|r|<1$, and take repeated finite orbits of
pairs $(x_i,b_i)$ with $\|x_i\|^2=n$, $x_i\ge0$ and $\|b_i\|\le C_b\sqrt n$
on each block. If
\begin{equation}\label{no18:condition}
                     c\Phi_\theta(q)<s^2 ,
\end{equation}
the two pressures at full signal and zero external field differ
by at most $C\min(D,D')^{-1/3}$ for $D=mn$, $D'=m'n$. At equality the exponent can
be replaced by $1/4$. The constant
may depend on $C_b,s,\theta,r$ and, in the strict case, the
margin in \eqref{no18:condition}. It is uniform over the
block sizes and orbit cardinalities. The strict test also applies to two
different orbit pairs with the same norm bounds, if \eqref{no18:condition}
holds for both: by Theorem~\ref{cfl:compare} the bound then increases by the
largest difference of their zero-signal pressures over the bounded fields of
Proposition~\ref{cfl:flow}.
\end{theorem}

The orbits of Theorem~\ref{rev:orbits} satisfy the target bound, with
$C_b=\max_i|u_i|+H$ for the slack cap $H$ of that theorem. Theorem~\ref{no18:angle} is a sufficient condition for
convergence of an auxiliary orbit pressure in a range of parameters; it is not
a statement about the count, and it need not hold at the small smoothing
levels that a gap would require. Its proof is given after
Section~\ref{cfl:sec}.

Since $\Phi_\theta(0)=h$ and $\Phi_\theta$ decreases on $[0,1]$, the condition
\eqref{no18:condition} holds for every orbit when $hc<s^2$, and it is weaker when
$q>0$. Write $\rho=\sqrt{2(1-q)}$ for the normalized diameter
$\max_{i,\sigma,\tau}\|x_i^\sigma-x_i^\tau\|/\sqrt D$. Rationalization gives
\[
 \Phi_\theta(q)=\frac{2h(1-q^2)}{\sqrt{\theta^2+4h(1-q^2)}+\theta}
 \le\frac{h(1-q^2)}{\theta}\le\frac{h\rho^2}{\theta},
\]
so \eqref{no18:condition} holds whenever $ch\rho^2<\theta s^2$. For example,
for $s$ small and fixed $\theta>0$ the condition permits $\rho$ of order $s$ with
a sufficiently small prefactor. Since
$\sqrt{\theta^2+4h(1-q^2)}\le\theta+2\sqrt{h(1-q^2)}$, a sufficient condition
uniform as $\theta$ decreases to zero is $c\sqrt{1-q^2}<s^2$.

\paragraph{Notation for the curvature estimate.}
Take a grid of depth $L$ with $\beta_l=\theta+l\Delta$,
$\Delta=h/L$. The Gaussian inputs are the whitened matrix
vector $g$ and the ordinary field normals $z_k$,
$1\le k\le L$. Fix the terminal word $\sigma$ and write
$E_l$ for expectation under the tilted continuation from
the matrix and the fields through level $l$. Let $F_l$ be
the remaining logarithmic power integral. At fixed word the
exponent $H_\sigma$ has the ordinary linear strategy term and
the negative score square. The negative log density
given the word, up to a constant, is
\[
 V_\sigma=\tfrac12\big(\|g\|^2+\textstyle\sum_k\|z_k\|^2\big)
              -H_\sigma+\Delta\sum_{l<L}F_l .
\]
This is the product of the normalized exponential tilts.
The argument below still holds if the signal is generated
from $\sqrt{b}\,g$ plus an arbitrary fixed offset, $0\le b\le1$.
A direction in the inputs has components $a,h_k$. Write
\[
 B_\tau a=\big(t\sqrt{\lambda b}\,M_i(a)x_{3-i}^\tau\big)_{i=1,2},
 \qquad Z_l=\sum_{k\le l}C_k h_k ,
\]
where $M_i$ is the original whitening map with entry variance
$1/D$ and $C_k$ takes the field increment to its payoff
coordinates. In particular $C_k C_k^\top$ acts as the scalar
$y_{k,i}$ on side $i$. Put $y_i=\sum_k y_{k,i}$.
For clarity, in the common field comparison both sizes start at $\lambda=1$ with
cumulative half-covariances $e(l/L)I_2$ and follow \eqref{cfl:ode}. By
Proposition~\ref{cfl:flow} this evolution exists on the entire interval, keeps
positive semidefinite increments and bounded fields, and the total payoff variance
$y_i$ above is $(1-\lambda)t^2+2e$, since the terminal strategy entries are both one.

\begin{lemma}\label{no18:lemma}
For $w\ge n\ge0$ put
\[
 \mathcal R(w,n)=\frac{\sqrt{\theta^2 w^2+4h n(2w-n)}
                               -\theta w}{2}.
\]
Suppose that for some $\mu>0$,
\[
 \mathcal R\big(\lambda b c+\max_i y_i,\,
                      \lambda b c(1-q)\big)\le s^2-\mu .
\]
Then $\nabla^2 V_\sigma\succeq c_0\mu I$ for the matrix
and field inputs together. Also
\[
    \nabla^2 V_\sigma\succeq c_1\mu
                 \Big(I+\Delta\sum_{l<L}G_l\Big),
\]
where $G_l$ is the positive variance part of $\nabla^2 F_l$
extended by zeros. The constants are uniform in the grid,
the fixed offset, dimensions and words, for bounded $y_i$,
fixed $\theta,r$ and $s^2$ in any compact subinterval of $(0,1)$,
with $t^2=1-s^2$.
\end{lemma}

\begin{proof}
Put $f=B_\sigma a$, $w_\tau=(B_\tau-B_\sigma)a$ and
$u_l=f+Z_l$. Define
\[
 d_l=s^2I+\sum_{k>l}\beta_k C_k C_k^\top,\quad
 v_k=h_k+\beta_k C_k^\top d_{k-1}^{-1}u_{k-1},\qquad
 J_k=I+\beta_k C_k^\top d_k^{-1}C_k.
\]
Fix $l<L$ and a direction $d$ in the inputs through level $l$, with matrix
component $a$ and field components $h_k$, $k\le l$. Put
$t_k=-\beta_kC_k^\top d_l^{-1}u_l$ for $k>l$, and translate each future normal
$z_k$ by $\varepsilon t_k$. For one Gaussian layer,
$\mathbb E_{z}e^{\beta\psi(z+\varepsilon t)}
 =\mathbb E_z e^{\beta\psi(z)+\varepsilon t\cdot z-\varepsilon^2|t|^2/2}$.
Hence $\varepsilon\mapsto F_l(\xi+\varepsilon d)$ is the nested power mean of
an integrand with an added term $\varepsilon t_k\cdot z_k/\beta_k$, which is
affine in $\varepsilon$, plus the deterministic term
$-\varepsilon^2\sum_{k>l}|t_k|^2/(2\beta_k)$.
For $\Phi(\varepsilon)=\beta^{-1}\log\mathbb E e^{\beta\psi_\varepsilon}$ one
has $\Phi''=\mathbb E_{\rm tilt}\psi''+\beta\operatorname{Var}_{\rm tilt}\psi'
\ge\mathbb E_{\rm tilt}\psi''$. The same holds for $\log\sum_\tau$, and by
iteration
\[
 \partial_\varepsilon^2F_l\ \ge\ -\sum_{k>l}|t_k|^2/\beta_k
   -s^{-2}\,\mathbb E_l\Big\|u_l+w_\tau+\sum_{k>l}C_kt_k\Big\|^2 .
\]
Here $\sum_{k>l}C_kt_k=-(d_l-s^2)d_l^{-1}u_l$ and
$\sum_{k>l}|t_k|^2/\beta_k=u_l^\top d_l^{-1}(d_l-s^2)d_l^{-1}u_l$.
Substituting gives exactly the lower bound
\[
  -u_l^\top d_l^{-1}u_l
  -2(E_l w_\tau)^\top d_l^{-1}u_l-s^{-2}E_l\|w_\tau\|^2 .
\]
The strategy field enters $V_\sigma$ only through the $F_l$, where it
contributes nonnegative variance terms; these are dropped as well.
Direct multiplication gives
\begin{align*}
 d_l^{-1}u_l&=d_0^{-1}f+\sum_{k\le l}d_k^{-1} C_k v_k,\\
 \sum_k\|h_k\|^2+s^{-2}\|u_L\|^2
         -\Delta\sum_{l<L}u_l^\top d_l^{-1}u_l
   &=\theta f^\top d_0^{-1}f+\sum_k v_k^\top J_k v_k .
\end{align*}
Thus with $A_k=\Delta\sum_{k\le l<L}E_lw_\tau$ the mixed
term involving $v_k$ is $-2 A_k^\top d_k^{-1} C_k v_k$.
Complete the square retaining the full $J_k$. The loss is
\[
 A_k^\top d_k^{-1} C_k J_k^{-1} C_k^\top d_k^{-1}A_k
 =\beta_k^{-1}A_k^\top(d_k^{-1}-d_{k-1}^{-1})A_k .
\]
Denote the scalar values of $d_k$ by $d_{k,i}$. By Jensen
$\|A_{k,i}\|^2\le(1-\beta_k)\Delta\sum_{k\le l<L}
E_l\|w_{\tau,i}\|^2$. After interchanging sums the coefficient
added to each $s^{-2}E_l\|w_{\tau,i}\|^2$, as a multiple of
$E_l\|w_{\tau,i}\|^2$ inside the $\Delta$ sum, is at most
\[
  \sum_k\frac{(1-\beta_k)y_{k,i}}{d_{k-1,i}d_{k,i}}
       \le \frac{\sum_k(1-\beta_k)y_{k,i}}{s^2 d_{0,i}} .
\]
Indeed, with weights $y_{k,i}$ the two sequences $\beta_k$
and $(d_{k-1,i}d_{k,i})^{-1}$ are nondecreasing, so their
weighted covariance is nonnegative. Moreover
$\sum_k\beta_k y_{k,i}/(d_{k-1,i}d_{k,i})
=s^{-2}-d_{0,i}^{-1}$ and $\sum_k\beta_k y_{k,i}=d_{0,i}-s^2$.
These identities bound the sum without $\beta_k$ by
$y_i/(s^2 d_{0,i})$, and subtraction proves the claim,
including zero variance by continuity. Note that
$\sum_k(1-\beta_k)y_{k,i}=y_i+s^2-d_{0,i}$ exactly; this gives the
coefficient $-(s^2+y_i)/(s^2d_{0,i})$ in \eqref{no18:complete}.

It follows that the total quadratic form dominates
\begin{align}
 &\sum_k\left\|J_k^{1/2}v_k-J_k^{-1/2}C_k^\top d_k^{-1}A_k\right\|^2
       +\|a\|^2 \notag\\
 &\quad+\frac{\Delta}{h}\sum_{l<L}E_l\sum_i
 \frac{\|f_i\|^2-h\|(B_\tau a)_i\|^2
                   -h(y_i/s^2)\|w_{\tau,i}\|^2}{d_{0,i}} .
 \label{no18:complete}
\end{align}
Here the expansion of the numerator uses
$\theta\|f_i\|^2-2h f_i^\top w_{\tau,i}-h\|w_{\tau,i}\|^2
=\|f_i\|^2-h\|f_i+w_{\tau,i}\|^2$.

Write $a_i=\sqrt{D/(1+|r|)}\,M_i(a)$, so that
$\sum_i\|a_i\|_{\rm F}^2\le\|a\|^2$ by the matched covariance.
For a row $z$ of $a_i$, set
$F=\sqrt{\lambda b c}\,x_{3-i}^\sigma/\sqrt D$ and
$G=\sqrt{\lambda b c}\,x_{3-i}^\tau/\sqrt D$.
The two row displacements in \eqref{no18:complete} are
$F^\top z,G^\top z$. Introduce one additional scalar coordinate
and the vectors $F'=(F,\sqrt{y_i})$, $G'=(G,\sqrt{y_i})$.
For any scalar $v$ consider the quadratic form
\[
 \|z\|^2+v^2+
       s^{-2}\big((F^\top z+\sqrt{y_i}v)^2
                     -h(G^\top z+\sqrt{y_i}v)^2\big).
\]
The largest eigenvalue of $hG'G'^\top-F'F'^\top$, allowing
a zero eigenvalue, is
$\mathcal R(\lambda b c+y_i,\lambda b c-F^\top G)$
by the trace and determinant on their span.
The function $\mathcal R$ is increasing in each argument
on its stated domain. Indeed
$\mathcal R(\mathcal R+\theta w)=h n(2w-n)$, so
$\theta\mathcal R\le2hn$ and both partial derivatives are
nonnegative away from the origin. By hypothesis the form is
at least $(\mu/s^2)(\|z\|^2+v^2)$. Its minimum over $v$ equals
\[
 \|z\|^2+\frac{(F^\top z)^2-h(G^\top z)^2
                    -h(y_i/s^2)((G-F)^\top z)^2}{s^2+\theta y_i}.
\]
Increasing this denominator to $d_{0,i}$ preserves the lower
bound $(\mu/s^2)\|z\|^2$ since $\mu\le s^2$. Summing over rows
and retaining the unused part of $\|a\|^2$ gives that same
margin times $\|a\|^2$ in \eqref{no18:complete}, in addition
to the displayed squares.

Finally $\sum_k\|C_k\|_{\rm op}^2\le y_1+y_2$,
$\sup_k\|A_k\|\le C\|a\|$, and the first telescoping identity
bounds $\sup_l\|d_l^{-1}u_l\|$ by $C(\|a\|+\|v\|)$.
Consequently $\sum_k\|h_k\|^2$ is bounded by a constant times
$\|a\|^2$ plus the completed squares. This proves the first
bound. The untranslated Hessian is also at least
$\Delta\sum_{l<L}G_l-C I$ since the terminal second derivatives
have bounded operator norms. Taking a convex combination with
weight proportional to $\mu$ on this last bound proves the second.
\end{proof}

\subsection{Fluctuations of the responses along a common field}\label{cfl:sec}

\paragraph{Setting.}
Fix $0<\theta<1$, $h=1-\theta$, $0<s<1$, $t^2=1-s^2$, $|r|<1$,
$\kappa=t^2/2$, and constants $C_b,C_y$. On side $i$ take a finite orbit of
pairs $(x_i,b_i)$ in $\mathbb R^n$ under a subgroup of the coordinate
permutations, with $\|x_i\|^2=n$, $x_i\ge0$ and $\|b_i\|\le C_b\sqrt n$.
Repeat it independently in $m$ blocks, $D=mn$. A draw of all blocks on both
sides is a \emph{word} $\sigma$; $\nu$ is the product law of the words. Use the
experiment and the pressure $\bar G_m(\lambda,y)$ of
Section~\ref{rev:secondary} on the grid $\beta_l=\theta+l\Delta$,
$\Delta=h/L$, $0\le l\le L$, with cumulative fields
$0=y_{i,0}\preceq y_{i,1}\preceq\dots\preceq y_{i,L}=y_{i,*}$, the same at
every site of side $i$; $y_{i,l}$ is the prefix value on the cell
$[\beta_l,\beta_{l+1})$ and $y_{i,L}$ the terminal value.
Write field step $k$ as $H_kz_k$ in all $4D$ field coordinates, $z_k$
standard normal and $H_k$ the symmetric square root of the matrix that repeats
$2(y_{i,k}-y_{i,k-1})$ on the sites of side $i$. Thus $Y_l=\sum_{k\le l}H_kz_k$,
and $C_k=\Pi_wH_k$ in Lemma~\ref{no18:lemma}, with $\Pi_w$ the projection onto
the score coordinates. The inputs are $\zeta=(g,z_1,\dots,z_L)$.

$\mathbb E$, $\operatorname{Var}$, $\operatorname{Cov}$ refer to the full tilted
joint law of $(\zeta,\sigma)$, whose density in $\zeta$ given $\sigma$ is
$\propto e^{-V_\sigma}$ with $V_\sigma$ as in Section~\ref{no18:sec}. Let $E_l$
be the conditional expectation given $\mathcal F_l=\sigma(g,z_1,\dots,z_l)$,
$0\le l\le L$, and $E_{L+1}$ the identity. Put
$S=(x_i,\omega_i)_{i=1,2}\in\mathbb R^{4D}$ and $\bar S_l=E_lS$, a martingale
in $l$ with $\bar S_{L+1}=S$; $\operatorname{Cov}_l$ is the conditional
covariance given $\mathcal F_l$, and $\mathcal R=\sigma(g,\sigma)$.

The fields are \emph{admissible} if $\|y_{i,*}\|\le C_y$ and
$y_{i,l}-y_{i,l-1}\succeq(e/L)I_2$ for $1\le l\le L$, for some $0<e\le1$. Put
\[
 \varepsilon_D=(eD)^{-1/2}+L^{-1/2}.
\]
Below $C,c',c_k$ are positive constants depending only on
$\theta,s,r,C_b,C_y$; in particular not on $n$, the orbits, $m$, $L$, $e$,
$\lambda\in[0,1]$ or the word.
They stay bounded when $s^2$ ranges over a compact subinterval of $(0,1)$,
with $t^2=1-s^2$ and $\theta,r,C_b,C_y$ fixed, since the proofs use $s$ only
through $s^{2}$ and $s^{-2}$, both bounded on such a subinterval, and $t^2\le1$; the proof of Theorem~\ref{no18:angle} uses this
at equality. Differentiation under the integrals and
Gaussian integration by parts are justified at fixed $D$ and $L$ by the
Gaussian tails of each tilted transition, as in Section~\ref{mx8:model}.

\paragraph{Tests.}
For a side $i$ and a symmetric $2\times2$ matrix $a$ with
$\|a\|_{\rm op}\le1$, let $A$ act on $\mathbb R^{4D}$ by $a$ at every site of
side $i$ and by zero on the other side. Let $\mathcal A$ be the six tests with
$a\in\{E_{11},E_{22},\tfrac12(E_{12}+E_{21})\}$ and $i=1,2$. Put
\[
 Q^A_l=D^{-1}\bar S_l^\top A\bar S_l\ (0\le l\le L),\quad
 Q^A_*=D^{-1}S^\top AS,\quad
 \widetilde Q^A_l=D^{-1}\big(2S^\top A\bar S_l-\bar S_l^\top A\bar S_l\big),
\]
\[
 \mathcal E_{\mathcal B}=\sum_{A\in\mathcal A}\Big(
 \mathbb E\operatorname{Var}(Q^A_*\mid\mathcal B)
 +\Delta\sum_{l<L}\mathbb E\operatorname{Var}(Q^A_l\mid\mathcal B)\Big).
\]
The entries of the raw responses of Section~\ref{rev:secondary} are
$\mathbb EQ^A_l$ (prefix) and $\mathbb EQ^A_*$ (terminal). Write $\mathbf Q$
for the random array with these entries, so that $P=\mathbb E\mathbf Q$.

\paragraph{Symmetry.}
The product of the permutation groups over blocks and sides acts on words
transitively. Let it act on the inputs by permuting the sites: rows and columns
of $M_1$ and $M_2$ (each matched pair goes to a matched pair) and the field
normals site by site. The reference Gaussian law, $\nu$ and the exponent are
invariant, hence so are all $F_l$ and the tilted joint law. Therefore
\begin{equation}\label{cfl:sym}
 \mathbb E[f\mid\sigma]=\mathbb Ef\quad\text{for every word }\sigma,
\end{equation}
for every integrable $f(\zeta,\sigma)$ invariant under the action. All of
$Q^A_l,Q^A_*,\widetilde Q^A_l$, $|S|^2$, $|z_k|^2$ and the statistic
$V_{k,A}$ below are invariant.

\begin{lemma}[Second derivatives of the log integrals]\label{cfl:hess}
Shift the cumulative field at all levels by $\varphi\in\mathbb R^{4D}$, and let
$\xi$ be a direction in the inputs of levels at most $l$ (padded by zeros).
Let $T$ be the gradient of the exponent in $(\varphi,\xi)$ at the drawn word,
$\bar T_j=E_jT$. Then $\nabla F_l=E_lT$ and
\[
 \nabla^2F_l=E_l\nabla^2 H+\mathcal C_l,\qquad
 \mathcal C_l=\sum_{j=l+1}^{L+1}\beta_jE_l\big[(\bar T_j-\bar T_{j-1})
 (\bar T_j-\bar T_{j-1})^\top\big]\succeq0,\quad \beta_{L+1}=1 .
\]
In the shift, $\nabla_\varphi H=S$, $\nabla^2_\varphi H=-s^{-2}\Pi_w$; so
$\nabla_\varphi F_l=\bar S_l$ and $\nabla_\varphi^2F_l=\Sigma_l-s^{-2}\Pi_w$
with
\begin{equation}\label{cfl:cov}
 \Sigma_l=\sum_{j>l}\beta_jE_l\big[(\bar S_j-\bar S_{j-1})^{\otimes2}\big],
 \qquad \theta\operatorname{Cov}_l(S)\preceq\Sigma_l\preceq\operatorname{Cov}_l(S).
\end{equation}
The input block of $\mathcal C_l$ is $G_l$ of Lemma~\ref{no18:lemma}. Writing
$\mathcal X_l$ for the mixed block,
\begin{equation}\label{cfl:mixed}
 \partial_\xi\bar S_l=E_l[\partial_\xi S]+\mathcal X_l\xi,\qquad
 (v^\top\mathcal X_l\xi)^2\le(v^\top\Sigma_lv)(\xi^\top G_l\xi)
 \quad(v\in\mathbb R^{4D}),
\end{equation}
and at a fixed word $|\partial_\xi S|\le C|\xi|$ for every input direction.
\end{lemma}

\begin{proof}
For $F_{l-1}=\beta_l^{-1}\log E^{(l)}e^{\beta_lF_l}$, with $E^{(l)}$ the
integral over $z_l$, one has $\nabla F_{l-1}=\widetilde E\nabla F_l$ and
$\nabla^2F_{l-1}=\widetilde E\nabla^2F_l+\beta_l\widetilde{\operatorname{Var}}
(\nabla F_l)$, where $\widetilde E$ is the tilted transition, that is
$E_{l-1}$. At the top, $F_L=\log\int e^H d\nu$ gives the same with $\beta=1$
and the Gibbs average, $E_L$. Induction gives the formula for $\nabla^2F_l$.
Martingale orthogonality gives
$\operatorname{Cov}_l(S)=\sum_{j>l}E_l[(\bar S_j-\bar S_{j-1})^{\otimes2}]$,
and $\theta\le\beta_j\le1$ gives \eqref{cfl:cov}. The mixed block of
$\nabla^2F_l$ is $\partial_\xi\nabla_\varphi F_l=\partial_\xi\bar S_l$, which
is the first identity in \eqref{cfl:mixed}; the inequality is positivity of
$\mathcal C_l$. Finally, at a fixed word,
$\partial_\xi\omega=-s^{-2}(B_\sigma a+Z_L)$ in the notation of
Lemma~\ref{no18:lemma}, and the concatenated map $\xi\mapsto B_\sigma a+Z_L$
has squared norm at most $\lambda c+y_1+y_2\le C$.
\end{proof}

\begin{lemma}[Moments]\label{cfl:mom}
Let the fields be admissible. Then
\begin{enumerate}
\item $\mathbb E\exp(c_2|S|^2)\le e^{CD}$; hence $\mathbb E|S|^{2p}\le C_pD^p$,
 $\mathbb E(E_l|S|^2)^p\le C_pD^p$, and for every fixed polynomial weight
 $\pi$ and large $C'$ the expectation of $\pi(|S|^2/D)$ over the event
 $\{\max(|S|^2,E_l|S|^2)>C'D\}$ is at most $C_\pi e^{-c'D}$;
\item $\mathbb E|z_k|^4\le CD^2$ for every $k$;
\item $\Delta\sum_{l<L}\mathbb E\|\Sigma_l\|_{\rm F}^2\le C(D/e+D^2/L)$;
\item for every word $\sigma$ and every $k$,
 $\mathbb E[|S|^2+|z_k|^2\mid\sigma]\le CD$.
\end{enumerate}
The constant in 1 depends on $C_y$ only through a bound on $y_{i,*}^{xx}$
and is otherwise as above; more precisely $C\le C_0(1+\sum_iy_{i,*}^{xx})$
with $C_0$ depending on a bound for $y_{i,*}^{ww}$.
\end{lemma}

\begin{proof}
1. Let $F'_l$ be the log integrals with $H'=H+c_2|S|^2$,
$c_2\le s^2/4$. Since $|x_i|^2=D$,
$H'\le\sum_i Y_{i,x}\cdot x_i-\frac{s^2}4\sum_i\|\omega_i\|^2+2c_2D$.
Dropping the negative term and raising every power to one,
$F'_0\le\log\mathbb E_{\rm fields}\int e^{\sum_iY_{i,x}\cdot x_i}d\nu+2c_2D
\le D\sum_iy_{i,*}^{xx}+2c_2D$, for every matrix input. By Jensen at every
level, $F_0\ge\mathbb E_{\rm fields}\int H\,d\nu
\ge-(2s^2)^{-1}\mathbb E\sum_i\|b_i-t\sqrt\lambda M_ix_j-Y_{i,w}\|^2$ averaged
over the matrices, which is $\ge-CD$; so
$\log\mathbb E_ge^{\theta F_0}\ge-\theta CD$. Next,
$F'_{l-1}-F_{l-1}=\beta_l^{-1}\log\widetilde E e^{\beta_l(F'_l-F_l)}
\ge\theta^{-1}\log\widetilde Ee^{\theta(F'_l-F_l)}$ since power means increase
with the power (monotonicity of power means) and $\beta_l\ge\theta$. Iterating, and using
$\langle e^{c_2|S|^2}\rangle^\theta\ge\langle e^{\theta c_2|S|^2}\rangle$ for
the Gibbs average,
$\mathbb Ee^{\theta c_2|S|^2}\le\mathbb E_g e^{\theta F'_0}/\mathbb E_ge^{\theta F_0}\le e^{CD}$.
Rename $\theta c_2$ as $c_2$. Conditional Jensen gives the bounds for
$E_l|S|^2$, and Chebyshev's inequality in exponential form gives the bounds on
the large events.

2. In the density $e^{-V_\sigma}$, $\nabla_{z_k}V_\sigma=z_k-H_k
(S-\Delta\sum_{k\le l<L}\bar S_l)$ (the score of $F_l$ in $z_k$ is
$H_k\bar S_l$ for $l\ge k$ and zero for $l<k$). Gaussian integration by parts
against $z_k$ and against $|z_k|^2z_k$ gives, with $d_k=4D$ and
$R_k=H_k(S-\Delta\sum_{l\ge k}\bar S_l)$,
$\mathbb E|z_k|^2=d_k+\mathbb E[z_k\cdot R_k]$ and
$\mathbb E|z_k|^4=(d_k+2)\mathbb E|z_k|^2+\mathbb E[|z_k|^2z_k\cdot R_k]$.
Since $\|H_k\|\le C$ and $\mathbb E|R_k|^4\le CD^2$ by part 1, H\"older's inequality gives
$\mathbb E|z_k|^2\le CD$ and then $\mathbb E|z_k|^4\le CD^2$.

3. Split step $l+1$ (covariance $2A$, $A$ the block matrix of
$y_{l+1}-y_l$, so $A\succeq(e/L)I$) into a continuous Gaussian convolution
$u\in[0,1]$ with covariance rate $2A$ at the fixed power $\beta_{l+1}$. Splitting
at equal powers does not change the law, since
$\beta^{-1}\log E_1e^{\log E_2e^{\beta F}}=\beta^{-1}\log E_1E_2e^{\beta F}$.
Let $F(u)$ be the intermediate log integral, $K(u)=\nabla^2_\varphi F(u)$ and
$\bar S(u)=\nabla_\varphi F(u)$. Under the tilted dynamics $\bar S(u)$ is a
martingale from $\bar S_l$ to $\bar S_{l+1}$ with
$d\bar S=K\,dW$, $d\langle W\rangle=2A\,du$ (Itô's formula; the backward
equation is $\partial_uF=-A:\nabla^2F-\beta_{l+1}\nabla F^\top A\nabla F$), so
\[
 \mathbb E|\bar S_{l+1}-\bar S_l|^2=2\int_0^1\mathbb E\operatorname{tr}(K(u)AK(u))\,du
 \ge\frac{2e}{L}\int_0^1\mathbb E\|K(u)\|_{\rm F}^2du .
\]
Put $\Sigma(u)=K(u)+s^{-2}\Pi_w$; then $\|\Sigma(u)\|_{\rm F}^2\le2\|K(u)\|_{\rm F}^2+CD$.
Applying Lemma~\ref{cfl:hess} to the partial step, with $E_l$ now the tilted
transition from level $l$ to the intermediate point $u$,
$\Sigma_l=E_l\Sigma(u)+R_l(u)$ with $R_l(u)=\beta_{l+1}\operatorname{Cov}_l(\bar S(u))\succeq0$,
$\operatorname{tr}R_l\le E_l|S|^2$ and
$\mathbb E\operatorname{tr}R_l\le\mathbb E|\bar S_{l+1}-\bar S_l|^2$. Hence, using
$\|R_l\|_{\rm F}^2\le(\operatorname{tr}R_l)^2\le E_l|S|^2\operatorname{tr}R_l$
and part 1 on $\{E_l|S|^2>C'D\}$,
\[
 \mathbb E\|\Sigma_l\|_{\rm F}^2\le2\int_0^1\mathbb E\|\Sigma(u)\|_{\rm F}^2du
 +CD\,\mathbb E|\bar S_{l+1}-\bar S_l|^2+Ce^{-c'D}.
\]
Sum with weight $\Delta$ and use $\sum_l\mathbb E|\bar S_{l+1}-\bar S_l|^2\le\mathbb E|S|^2\le CD$:
the first sum is at most $C(D/e+D)$, the second at most $CD^2/L$.

4. Both quantities are invariant; apply \eqref{cfl:sym} and parts 1--2.
\end{proof}

\begin{proposition}[Fluctuations]\label{cfl:root}
Let the fields be admissible.
\begin{enumerate}
\item $\mathcal E_{\mathcal R}\le C\varepsilon_D$.
\item Suppose that for some $0<\gamma\le1$ and every word $\sigma$,
\begin{equation}\label{cfl:metric}
 \operatorname{Var}(f\mid\sigma)\le\gamma^{-1}\,\mathbb E\Big[\nabla f^\top
 \Big(I+\Delta\sum_{l<L}G_l\Big)^{-1}\nabla f\ \Big|\ \sigma\Big]
\end{equation}
for all smooth $f$ of the inputs with polynomial growth. Then
$\mathcal E_{\{\emptyset,\Omega\}}\le C\gamma^{-1/2}\varepsilon_D$.
\item If the hypothesis of Lemma~\ref{no18:lemma} holds with margin $\mu$, then
\eqref{cfl:metric} holds with $\gamma=c_1\mu$ (the variance inequality of Brascamp and Lieb
\cite{updBL}, since $\nabla^2V_\sigma\succeq c_1\mu(I+\Delta\sum_lG_l)$).
\end{enumerate}
\end{proposition}

The idea of conditioning on a transitive terminal spin and averaging a
centered overlap over nearby levels follows \cite[Section~3]{updCHI}. A
related use of the variance inequality of Brascamp and Lieb together with a
symmetry exchanging two blocks, to control a difference of block overlaps, is
in \cite[Section~4]{ho}.

\begin{proof}
\emph{Approximations.} Since $\widetilde Q^A_l-Q^A_l=2D^{-1}(S-\bar S_l)^\top A\bar S_l$,
\eqref{cfl:cov} gives
$E_l|\widetilde Q^A_l-Q^A_l|^2\le4\theta^{-1}D^{-2}|\bar S_l|^2\|\Sigma_l\|_{\rm F}$.
By Cauchy--Schwarz and Lemma~\ref{cfl:mom},
\begin{equation}\label{cfl:qq}
 \Delta\sum_{l<L}\mathbb E|\widetilde Q^A_l-Q^A_l|^2
 \le\frac CD\Big(\Delta\sum_{l<L}\mathbb E\|\Sigma_l\|_{\rm F}^2\Big)^{1/2}
 \le C\varepsilon_D .
\end{equation}
Also $Q^A_l-Q^A_k=D^{-1}(\bar S_l-\bar S_k)^\top A(\bar S_l+\bar S_k)$, so
$\mathbb E|Q^A_l-Q^A_k|^2\le CD^{-1}\mathbb E|\bar S_l-\bar S_k|^2+Ce^{-c'D}$.
Fix $1\le p\le L$ and for $l\ge p-1$ let $\widehat Q_l$ be the average of
$\widetilde Q^A_k$ over $k\in I_l=\{l-p+1,\dots,l\}$. By orthogonality of the
martingale increments, each increment being counted at most $p$ times, and
\eqref{cfl:qq},
\[
 \Delta\sum_{p-1\le l<L}\mathbb E|Q^A_l-\widehat Q_l|^2\le C(\varepsilon_D+p/L),
\]
and the indices $l<p-1$ cost $Cp/L$.

\emph{Gradients.} At a fixed word let $\xi$ be any input direction; only its
part in levels at most $k$ moves $\bar S_k$, and $G_k$ is padded by zeros. By
Lemma~\ref{cfl:hess}, with $v_k=A(S-\bar S_k)$,
$\partial_\xi(D\widetilde Q^A_k)=2(\partial_\xi S)^\top A\bar S_k+2v_k^\top\partial_\xi\bar S_k$
and $|v_k^\top\mathcal X_k\xi|^2\le(v_k^\top\Sigma_kv_k)(\xi^\top G_k\xi)$. Cauchy--Schwarz over the window gives
\[
 \frac{|\partial_\xi\widehat Q_l|^2}{\xi^\top(I+\Delta\sum_{k<L}G_k)\xi}
 \le\frac C{D^2}\Big(|S|^2+\frac1p\sum_{k\in I_l}|\bar S_k|^2
 +\frac1{p^2\Delta}\sum_{k\in I_l}v_k^\top\Sigma_kv_k\Big).
\]
Moreover $E_k[v_k^\top\Sigma_kv_k]=\operatorname{tr}(\Sigma_kA\operatorname{Cov}_k(S)A)
\le\theta^{-1}\|\Sigma_k\|_{\rm F}^2$ by \eqref{cfl:cov}, since
$0\preceq X\preceq Y$ implies $\|X\|_{\rm F}\le\|Y\|_{\rm F}$. Each $k$ lies in
at most $p$ windows. Hence, by Lemma~\ref{cfl:mom},
\begin{equation}\label{cfl:grad}
 \Delta\sum_{p-1\le l<L}\mathbb E\Big[\nabla\widehat Q_l^\top
 \Big(I+\Delta\sum_{k}G_k\Big)^{-1}\nabla\widehat Q_l\Big]
 \le C\Big(\frac1D+\frac Lp\varepsilon_D^2\Big),
\end{equation}
and for the terminal statistic $\nabla Q^A_*=2D^{-1}(\nabla S)^\top AS$, so
the same quantity for $Q^A_*$ is at most $C/D$.

\emph{Part 2.} $\mathbb E[\widehat Q_l\mid\sigma]$ and $\mathbb E[Q^A_*\mid\sigma]$
do not depend on $\sigma$ by \eqref{cfl:sym}, so their variances equal the
averages of their conditional variances, which \eqref{cfl:metric} and
\eqref{cfl:grad} bound. With
$\operatorname{Var}Q^A_l\le2\operatorname{Var}\widehat Q_l+2\mathbb E|Q^A_l-\widehat Q_l|^2$,
\[
 \mathcal E_{\{\emptyset,\Omega\}}\le C\Big(\varepsilon_D+\frac pL
 +\gamma^{-1}\Big(\frac1D+\frac Lp\varepsilon_D^2\Big)\Big).
\]
If $\gamma^{-1/2}\varepsilon_D\ge1$ the claim follows from the bounded second
moments. Otherwise take $p=\lceil L\gamma^{-1/2}\varepsilon_D\rceil\le L$
(note $L\varepsilon_D\ge\sqrt L\ge1$); then $p/L$ and
$\gamma^{-1}(L/p)\varepsilon_D^2$ are at most $2\gamma^{-1/2}\varepsilon_D$, and
$\gamma^{-1}D^{-1}\le\gamma^{-1/2}\varepsilon_D$ because
$\gamma^{-1/2}<\varepsilon_D^{-1}\le(eD)^{1/2}\le D\varepsilon_D$.

\emph{Part 1.} Given $\mathcal R$, the inputs $z=(z_1,\dots,z_L)$ have density
$\propto e^{-V_\sigma(g,\cdot)}$. Take $a=0$ in the proof of
Lemma~\ref{no18:lemma}: then $f=w_\tau=A_k=0$, its hypothesis is not used, and
the completed squares give $\nabla_z^2V_\sigma\succeq c_3I$; the convex
combination with $\nabla^2_zV_\sigma\succeq\Delta\sum_lG_l^{zz}-CI$ gives
$\nabla_z^2V_\sigma\succeq c_4(I+\Delta\sum_lG_l^{zz})$. By the variance inequality of Brascamp and Lieb,
\eqref{cfl:metric} holds given $\mathcal R$ for functions of $z$, with
$\gamma=c_4$ and the field block of the matrix. Repeat the argument with
derivatives in $z$ only and conditional variances given $\mathcal R$ (no
symmetry is needed).
\end{proof}

\begin{lemma}[Derivatives of the pressure]\label{cfl:der}
For admissible fields:
\begin{enumerate}
\item $d_y\bar G_m=[P,dy]$ (raw convention, terminal value $y_{*}=y_L$,
 prefix value $y_l$ on the cell $l$).
\item With $D_{1,l}=D^{-1}E_l[\omega_1x_2^\top]$ and $D_{2,l}=D^{-1}E_l[x_1\omega_2^\top]$
 (indexed by a site of side 1 and a site of side 2),
\[
 \partial_\lambda\bar G_m=\kappa\Big\{\mathbb E\big[W_{1,*}+W_{2,*}+2rU_{1,*}U_{2,*}\big]
 -\Delta\sum_{l<L}\mathbb E\big(\|D_{1,l}\|_{\rm F}^2+\|D_{2,l}\|_{\rm F}^2
 +2rD_{1,l}:D_{2,l}\big)\Big\},
\]
 where $W_{i,*}=Q^{A}_*$ with $a=E_{22}$, $U_{i,*}$ with $a=\frac12(E_{12}+E_{21})$, both on side $i$.
\item At $(\lambda,y)=(1,0)$, with $t^2=1-s^2$ and $s^2$ in a compact subinterval
 $J$ of $(0,1)$, $|d\bar G_m/d(s^2)|\le C_J$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. A Gaussian vector of covariance $\Gamma$ satisfies (Gaussian integration by parts)
$d\,\mathbb Ef=\frac12\mathbb E[\nabla^2f:d\Gamma]$. Varying the increment
$\delta_k=y_{k}-y_{k-1}$ (covariance $2\delta_k$ per site) changes $F_{k-1}$
by $\widetilde E[\nabla^2F_k+\beta_k\nabla F_k\nabla F_k^\top]:d\delta_k$,
with $\nabla$ the per-site shift, and this change propagates to
$(D\theta)^{-1}\log\mathbb Ee^{\theta F_0}$ as $D^{-1}\mathbb E[\cdot]$. By
Lemma~\ref{cfl:hess} and orthogonality,
$\mathbb E[\Sigma_k+\beta_k\bar S_k\bar S_k^\top]
=\mathbb ESS^\top-\Delta\sum_{j=k}^{L-1}\mathbb E\bar S_j\bar S_j^\top$
(the sum telescopes because $\beta_{j+1}-\beta_j=\Delta$ for $j<L$ and
$\beta_{L+1}=\beta_L$). The term $-s^{-2}\Pi_w$ cancels against the derivative
of $s^{-2}\sum_iy_{i,*}^{ww}$. Summation by parts from increments to cumulative
values, with $y_0=0$, gives $[P,dy]$.

2. With entry variance $\lambda/D$ and correlation $r$ for matched pairs, the
same rule gives $\partial_\lambda=(2D^2)^{-1}\mathbb E_{\rm tilt}[\theta\Delta_rF_0
+\theta^2|\nabla F_0|_r^2]/\theta$ in the matrix inputs, where $\Delta_r$ and
$|\cdot|_r$ use the matched covariance. Expanding $F_0$ as in
Lemma~\ref{cfl:hess} and telescoping as in part 1,
$\partial_\lambda(D\theta)^{-1}\log\mathbb Ee^{\theta F_0}
=(2D^2)^{-1}\{\mathbb E\Delta_rH+\mathbb E|\nabla H|_r^2
-\Delta\sum_{l<L}\mathbb E|E_l\nabla H|_r^2\}$. Here
$\nabla_{M_1}H=t\,\omega_1x_2^\top$, $\nabla_{M_2}H=t\,\omega_2x_1^\top$,
$\Delta_rH=-2t^2D^2/s^2$ (the mixed second derivative vanishes and
$\|x_j\|^2=D$), and
$|\nabla H|_r^2=t^2(\|\omega_1\|^2D+D\|\omega_2\|^2+2r(\omega_1\!\cdot\!x_1)(\omega_2\!\cdot\!x_2))$.
The term $-t^2/s^2$ cancels the derivative of $s^{-2}\lambda t^2$.

3. Write the pressure at $(1,0)$ as $\Phi(s^2,\tau)+\tau/s^2$ with signal
variance $\tau$ and residual variance $s^2$. At fixed $\tau$,
$\partial_{s^2}H=\frac12\sum_i\|\omega_i\|^2$, so
$\partial_{s^2}\Phi=(2D)^{-1}\mathbb E|\Pi_wS|^2\in[0,C]$. At fixed $s^2$,
$\partial_\tau\Phi$ is the bracket of part 2 divided by two, minus $s^{-2}$,
bounded by $C(1+D^{-1}\mathbb E|S|^2)$ because $|D_{i,l}|^2$ and $|U_{i,*}|$ are
controlled by $W$ and $X=1$. Lemma~\ref{cfl:mom} (with constants uniform for
$s^2\in J$) bounds both, and $d/ds^2=\partial_{s^2}-\partial_\tau$.
\end{proof}

\begin{lemma}[Signal derivative and the quadratic form]\label{cfl:flowder}
For admissible fields,
\[
 \partial_\lambda\bar G_m=\mathcal H(P)+\mathbb E\,\mathcal H\big(\mathbb E[\mathbf Q\mid\mathcal R]-P\big)
 +O(\varepsilon_D),
\]
and under \eqref{cfl:metric}, $\partial_\lambda\bar G_m=\mathcal H(P)+O(\gamma^{-1/2}\varepsilon_D)$.
\end{lemma}

\begin{proof}
$E_l[\omega_1x_2^\top]=E_l\omega_1(E_lx_2)^\top+\operatorname{Cov}_l(\omega_1,x_2)$, and
$D^{-2}\|\operatorname{Cov}_l(\omega_1,x_2)\|_{\rm F}^2\le\theta^{-2}D^{-2}\|\Sigma_l\|_{\rm F}^2$
has integrated mean $C\varepsilon_D^2$ by Lemma~\ref{cfl:mom}; likewise for
$D_{2,l}$. The products of conditional means have bounded integrated mean
square, so replacing $D_{i,l}$ by them costs $O(\varepsilon_D)$ in
Lemma~\ref{cfl:der}.2. After the replacement the prefix part equals
$-\kappa\Delta\sum_l\mathbb E\{W_{1,l}X_{2,l}+X_{1,l}W_{2,l}+2rU_{1,l}U_{2,l}\}$,
the prefix part of $\mathbb E\mathcal H(\mathbf Q)$, and the terminal part is
exactly that of $\mathbb E\mathcal H(\mathbf Q)$ since $X_{i,*}=1$. Expand
$\mathbb E\mathcal H(\mathbf Q)=\mathcal H(P)+\mathbb E\mathcal H(\mathbb E[\mathbf Q\mid\mathcal R]-P)
+\mathbb E\mathcal H(\mathbf Q-\mathbb E[\mathbf Q\mid\mathcal R])$ (mixed terms
vanish by orthogonality). Since $|B(f,g)|\le\frac12(f_*^2+g_*^2)+\frac12\int(f^2+g^2)$,
\begin{equation}\label{cfl:Hbound}
 |\mathbb E\mathcal H(\mathbf Q-\mathbb E[\mathbf Q\mid\mathcal B])|\le C\mathcal E_{\mathcal B},\qquad
 |\mathbb E\mathcal H(\mathbb E[\mathbf Q\mid\mathcal B]-P)|\le C\mathcal E_{\{\emptyset,\Omega\}},
\end{equation}
and Proposition~\ref{cfl:root} concludes.
\end{proof}

\begin{proposition}[The common-field evolution]\label{cfl:flow}
Fix two multiplicities $m,m'$ of the same orbits (sizes $D,D'$), $L\ge1$ and
$0<e\le1$. Start at $u=1-\lambda=0$ with $y_{i,l}=e(l/L)I_2$ on both sizes, and
let
\begin{equation}\label{cfl:ode}
 \frac{dy_l}{du}=\tfrac12\mathcal T(P_l+P'_l)\quad(1\le l<L),\qquad
 \frac{dy_L}{du}=\tfrac12\mathcal T(P_*+P'_*),\qquad y_0=0,
\end{equation}
with $P,P'$ the raw responses of the two sizes at $(1-u,y)$ ($P_l$ on the
prefix cell $l$, $P_*$ at the terminal point). A solution exists on
$[0,1]$. Along it the increments satisfy $y_{i,l}-y_{i,l-1}\succeq(e/L)I_2$,
$y^{ww}_{i,*}=e+\kappa u$, and $\|y_{i,*}\|\le C$ with $C$ depending only on
$\theta,s,r,C_b$. The same holds if the initial path carries in addition fixed
positive semidefinite atoms of total size at most $eI_2$.
\end{proposition}

\begin{proof}
At fixed $D,D',L$ the responses are continuous in $(u,y)$ on the set of
admissible paths by Gaussian integration, so Peano's theorem gives a local
solution. Increments of raw responses are positive semidefinite
($P_l-P_{l-1}$ is the expected Gram matrix of $\bar S_l-\bar S_{l-1}$, and
$P_*-P_{L-1}\succeq0$ likewise), and $\mathcal T$ maps positive semidefinite
pairs to positive semidefinite pairs since $\kappa^2(XW-r^2U^2)\ge0$; so the
increments never decrease. At the terminal point $X_*=1$, hence
$dy^{ww}_{i,*}/du=\kappa$. For $\eta=\sum_iy^{xx}_{i,*}$, Lemma~\ref{cfl:mom}.1
(whose constant is at most $C_0(1+\eta)$ while $y^{ww}_*\le1+\kappa$) gives
$\sum_iW_{i,*}\le C(1+\eta)$ for both sizes, so $d\eta/du\le C(1+\eta)$ and
Gronwall's inequality bounds $\eta$; all $y_l\preceq y_*$ are then bounded and
the solution continues to $u=1$.
\end{proof}

\begin{theorem}[Comparison of two sizes]\label{cfl:compare}
In the setting of Proposition~\ref{cfl:flow}, suppose \eqref{cfl:metric} holds
with a constant $\gamma\in(0,1]$ for both sizes, every word and every $u\in[0,1]$.
Then
\[
 |\bar G_m(1,0)-\bar G_{m'}(1,0)|\le C\big(e+\gamma^{-1/2}(\varepsilon_D+\varepsilon_{D'})+L^{-1}\big).
\]
If instead the two sizes carry different orbit pairs (each as in the setting),
add $\sup\{|\bar f(y)-\bar f'(y)|:\|y\|\le C\}$, the largest difference of the
two zero-signal pressures over bounded fields.
\end{theorem}

\begin{proof}
Along \eqref{cfl:ode}, $\frac d{du}\bar G_m=-\partial_\lambda\bar G_m+[P,\dot y]$
by Lemma~\ref{cfl:der}. The operator $\mathcal T$ is self-adjoint for
$[\cdot,\cdot]$, so $[P-P',\mathcal T(P+P')/2]=\mathcal H(P)-\mathcal H(P')$;
the cell $l=0$, where $\dot y_0=0$, contributes $O(L^{-1})$. By
Lemma~\ref{cfl:flowder},
$|\frac d{du}(\bar G_m-\bar G_{m'})|\le C(\gamma^{-1/2}(\varepsilon_D+\varepsilon_{D'})+L^{-1})$.
At $u=1$ there is no signal, and both systems factor into the same isolated
blocks with the same fields, so the pressures agree (or differ by the stated
supremum). At $u=0$, removing the initial fields changes each pressure by at
most $Ce$, by Lemma~\ref{cfl:der}.1 and the bounded responses.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{no18:angle}]
\emph{Strict case.} Let $\mu_0=s^2-c\Phi_\theta(q)>0$. Along \eqref{cfl:ode}
at full matrix weight $b=1$, $y_i=2y^{ww}_{i,*}=(1-\lambda)t^2+2e$ and
$\lambda c+y_i\le c+2e$, since $c\ge t^2$. As $\mathcal R$ increases in each
argument, $\mathcal R(c,c(1-q))=c\Phi_\theta(q)$ and
$\partial_w\mathcal R\le2hn/(\theta w)\le2h/\theta$, the hypothesis of
Lemma~\ref{no18:lemma} holds with $\mu=\mu_0/2$ once $4he/\theta\le\mu_0/2$.
By Proposition~\ref{cfl:root}.3 and Theorem~\ref{cfl:compare} with
$d=\min(D,D')$, $L\ge d$ and $e=e_0d^{-1/3}$, the difference is at most
$C(\mu_0)\big(e+(ed)^{-1/2}+d^{-1/2}\big)=O(d^{-1/3})$.

\emph{Equality.} Let $u\in(0,u_0]$ with $u_0$ small, and replace $s^2,t^2$ by
$s^2+u,t^2-u$ with $r,\theta$ fixed. Then $c$ decreases by $(1+|r|)u$, so
$c\Phi_\theta(q)\le(s^2+u)-u$. With $e=\theta u/(8h)$ the hypothesis of
Lemma~\ref{no18:lemma} holds with $\mu=u/2$, so \eqref{cfl:metric} holds with
$\gamma=c_1u/2$; all other constants are uniform for $u\le u_0$. By
Theorem~\ref{cfl:compare} with $L\ge d$, the shifted pressures of the two sizes
differ by at most
\[
 C\big(u+u^{-1/2}((ud)^{-1/2}+d^{-1/2})\big)\le C\big(u+u^{-1}d^{-1/2}\big).
\]
By Lemma~\ref{cfl:der}.3 the shift changes each pressure by at most $Cu$. Take
$u=d^{-1/4}$ (for $d\ge u_0^{-4}$; smaller $d$ only change the constant, as the
pressures are bounded). The difference is $O(d^{-1/4})$.
\end{proof}

\begin{proposition}\label{no18:sharp}
If $0\le q<1$ and $c\Phi_\theta(q)>s^2$, there are orbits
with this $q$ for which the conditional input density at full
signal and zero field has a negative direction in the Hessian
of its negative logarithm. At equality the infimum of the
smallest Hessian eigenvalue can be zero.
\end{proposition}
\begin{proof}
On each side use the two permutations of $(a_0,b_0)$ with
$a_0>b_0\ge0$, $a_0^2+b_0^2=2$, $a_0b_0=q$. Use zero targets.
Let $u,v$ be these strategies divided by $\sqrt2$. In dimension
two choose a sequence of matrix pairs annihilating $v$ and
sending $u$ to vectors growing linearly in norm. This is
feasible since $|r|<1$. The Gibbs law concentrates on the pair
$(v,v)$ in unit coordinates. The positive covariance part of
the Hessian tends to zero because the excluded probabilities
decay exponentially in the squared matrix size while the
gradients grow at most linearly. Condition on the word
corresponding to $(u,u)$. For the unit top eigenvector $z$ of
$hvv^\top-uu^\top$, vary the two unwhitened matrices along
$zz^\top$ and $\operatorname{sgn}(r)zz^\top$, using sign $+1$
if $r=0$. This pair lies in the top matched covariance space.
Normalize the whitened direction to length one. The limiting
quadratic form there is $1-c\Phi_\theta(q)/s^2$ by the
fixed-word Hessian formula. At equality the lower bound zero
follows also directly from the single-step formula.
\end{proof}

This is sharpness of a uniform curvature comparison. The example
uses unlikely values of the matrices and gives no lower bound
on pressure oscillation.

\subsection{A statistic with conditional variance under a gap}\label{cfl:gap}

Add to the initial path fixed atoms: let $K\ge2$, $L\ge2K$ divisible by $K$,
$k_j=1+jL/K$ $(0\le j<K)$, $k_K=L$, and add $\frac e{K+1}I_2$ to the increment
at each level $k_j$, $0\le j\le K$. Then $H_kH_k^\top\succeq a_0I$ at these
levels, with $a_0=2e/(K+1)$, along \eqref{cfl:ode}. For $k=k_j$ and
$A\in\mathcal A$ put
\[
 V_{k,A}=D^{-1}S^\top AH_k^{-1}z_k,\qquad
 T_{k,A}=Q^A_*-D^{-1}s^{-2}\operatorname{tr}(A\Pi_w)-\Delta\sum_{k\le l<L}Q^A_l .
\]

\begin{lemma}\label{cfl:ibp}
For admissible fields with $H_kH_k^\top\succeq a_0I$,
$\mathbb E|V_{k,A}-T_{k,A}|^2\le C_{a_0}(\varepsilon_D^{1/2}+D^{-1/2})$.
\end{lemma}

\begin{proof}
At a fixed word, integrate $z_k$ by parts in $e^{-V_\sigma}$, using
$\nabla_{z_k}V_\sigma=z_k-H_k(S-\Delta\sum_{k\le l<L}\bar S_l)$ and
$\operatorname{div}_{z_k}(H_k^{-1}AS)=-s^{-2}\operatorname{tr}(A\Pi_w)$. For a
test function $f$,
\[
 \mathbb E[fV_{k,A}]=\mathbb E\Big[f\Big(Q^A_*-\frac{\operatorname{tr}(A\Pi_w)}{s^2D}
 -\frac\Delta D\sum_{k\le l<L}S^\top A\bar S_l\Big)\Big]
 +\frac1D\mathbb E\big[(H_k^{-1}AS)\cdot\nabla_{z_k}f\big].
\]
The bracket differs from $T_{k,A}$ by
$\frac12\Delta\sum_l(\widetilde Q^A_l-Q^A_l)$, of $L^2$ norm
$C\varepsilon_D^{1/2}$ by \eqref{cfl:qq}. Take $f=V_{k,A}-T_{k,A}$, whose
second moment is at most $C_{a_0}$ by Lemma~\ref{cfl:mom}.1--2. In the gradient
term, $\nabla_{z_k}V_{k,A}$ and $\nabla_{z_k}Q^A_*$ cost $C_{a_0}/D$, and
$\nabla_{z_k}Q^A_l=2D^{-1}(\mathcal K_lH_k)^\top A\bar S_l$ with
$\mathcal K_l=\Sigma_l-s^{-2}\Pi_w$ costs at most
$C_{a_0}D^{-2}\Delta\sum_l\mathbb E[|S||\bar S_l|(\|\Sigma_l\|_{\rm F}+C)]\le C_{a_0}(\varepsilon_D+D^{-1})$.
\end{proof}

\begin{lemma}\label{cfl:grid}
For admissible fields carrying the atoms,
\[
 \sum_{A\in\mathcal A}\Big(\operatorname{Var}Q^A_*+\Delta\sum_{l<L}\operatorname{Var}Q^A_l\Big)
 \le\frac CK+CK^2\max_{j,A}\operatorname{Var}V_{k_j,A}
 +C_{a_0}K^2(\varepsilon_D^{1/2}+D^{-1/2})+\frac CL,
\]
with $C$ independent of $e$, $K$ and the atoms.
\end{lemma}

\begin{proof}
On each cell $[k_j,k_{j+1})$ replace $Q^A_l$ by its cell average $\bar Q_j$.
By the bound on $Q^A_l-Q^A_k$ in the proof of Proposition~\ref{cfl:root},
orthogonality and $\Delta|{\rm cell}|\le h/K$, the integrated squared error is
at most $C/K$; the index $l=0$ costs $C/L$. Since
$T_{k_{j+1},A}-T_{k_j,A}=\Delta\sum_{l\in{\rm cell}}Q^A_l$ and
$\Delta|{\rm cell}|\ge h/(2K)$,
$\Delta|{\rm cell}|\operatorname{Var}\bar Q_j\le(8K/h)\max_j\operatorname{Var}T_{k_j,A}$;
and $T_{L,A}=Q^A_*-{\rm const}$. Finally
$\operatorname{Var}T\le2\operatorname{Var}V+2\mathbb E|V-T|^2$ and
Lemma~\ref{cfl:ibp}.
\end{proof}

\begin{theorem}[A statistic with conditional variance]\label{cfl:separate}
Consider a sequence of pairs of systems, each as in the setting with the same
$\theta,s,r,C_b$ and sizes $D,D'\to\infty$ (the two may carry different orbits).
Assume that the zero-signal pressures of the two systems differ by $o(1)$
uniformly over fields with $\|y\|\le C_*$, where $C_*$ is the bound of
Proposition~\ref{cfl:flow}, and that
$|\bar G(1,0)-\bar G'(1,0)|\ge\delta>0$. Then there are $e>0$, $K$, $p>0$ and
$\eta>0$, depending only on $\delta,\theta,s,r,C_b$, with the following
property. Run \eqref{cfl:ode} with the initial path $e(l/L)I_2$ plus the atoms
above and depths $L=L(D,D')\to\infty$ with $K\mid L$. For every large pair
there are a set $U\subset[\eta,1-\eta]$ of length at least $\eta$, one of the
two systems, a level $k=k_j$ and a test $A\in\mathcal A$ such that for every
$u\in U$ (signal weight $\lambda=1-u$) and every word $\sigma$,
\[
 \operatorname{Var}(V_{k,A}\mid\sigma)\ge p,\qquad
 H_kH_k^\top\succeq a_0I,\qquad
 \mathbb E\big[|S|^2+|z_k|^2\,\big|\,\sigma\big]\le CD .
\]
\end{theorem}

\begin{proof}
By Lemmas~\ref{cfl:der} and \ref{cfl:flowder} (first form) and the proof of
Theorem~\ref{cfl:compare},
$\frac d{du}(\bar G-\bar G')=-\Psi(u)+\Psi'(u)+O(\varepsilon_D+\varepsilon_{D'}+L^{-1})$
with $\Psi=\mathbb E\mathcal H(\mathbb E[\mathbf Q\mid\mathcal R]-P)$. The
endpoint $u=1$ contributes $o(1)$ by hypothesis, and removing the initial
fields and atoms costs at most $C_1e$. Fix $e=\min(1,\delta/(8C_1))$. Then
$\int_0^1(|\Psi|+|\Psi'|)\,du\ge\delta/2$ for large pairs. By
\eqref{cfl:Hbound}, $|\Psi|+|\Psi'|\le C_2\Lambda$, where $\Lambda(u)$ is the
larger of the left sides of Lemma~\ref{cfl:grid} for the two systems, and
$|\Psi|+|\Psi'|\le C_3$. With $\eta_0=\delta/(16C_3)$, the set of
$u\in[\eta_0,1-\eta_0]$ where $\Lambda(u)\ge\delta/(8C_2)$ has length at least
$\delta/(8C_3)$. Choose $K\ge16C_2C_4/\delta$, with $C_4$ the constant of
Lemma~\ref{cfl:grid}. For large pairs the last two terms of that lemma are below
$\delta/(32C_2)$, so on this set
$\max_{j,A}\operatorname{Var}V_{k_j,A}\ge\delta/(32C_2C_4K^2)=:p$ for one of the
two systems. There are $2(K+1)|\mathcal A|$ choices of (system, $j$, $A$), so
one choice works on a set of length at least $\eta:=\min\big(\eta_0,
\delta/(8C_3\cdot2(K+1)|\mathcal A|)\big)$; measurability in $u$ follows from
continuity of the evolution. Finally $V_{k,A}$, $|S|^2$ and $|z_k|^2$ are
invariant, so \eqref{cfl:sym} turns the unconditional statements into
statements for every word, and Lemma~\ref{cfl:mom}.4 gives the moment bound.
\end{proof}

\subsection{An observation with independent Gaussian noise}
\label{no18:noise}

Assume the hypotheses of Theorem~\ref{cfl:separate}. It gives, at the selected
system and every signal weight of the set $U$, a statistic
$V=D^{-1}S^\top AH_k^{-1}z_k$, $S=(x_i,\omega_i)_{i=1,2}$, with $A\in\mathcal A$,
$z_k$ the standard normals at an atom and $H_k$ its field loading,
$H_kH_k^\top\succeq a_0I$, such that $\operatorname{Var}(V\mid\sigma)\ge p$ and
$\mathbb E[\|S\|^2+\|z_k\|^2\mid\sigma]\le CD$ for every word $\sigma$. The
atoms add at most $e$ to the field bound in Lemma~\ref{no18:lemma}, which does
not affect the small-noise conclusion below. Thus $V$ is a polynomial of degree
at most two in the inputs at a fixed word. The gap $\delta$ in the hypotheses
of Theorem~\ref{cfl:separate} is assumed in Theorem~\ref{no18:noisy}, not
proved: that theorem is a necessary condition for such a gap.

\begin{theorem}\label{no18:noisy}
Assume the hypotheses of Theorem~\ref{cfl:separate}. At every signal weight of
the set $U$ of Theorem~\ref{cfl:separate}, at the selected system, there is a fixed $b_0>0$, independent of
the dimensions and word, with the following property. Given
the tilted experiment sample a fresh independent standard
Gaussian $Z$ of matrix input dimension and observe
\[
              Y=\sqrt{1-b}\,g+\sqrt b\, Z,\qquad 0<b\le b_0.
\]
Writing $m_\sigma(Y)=\mathbb E[V\mid\sigma,Y]$, one has
\begin{align*}
 \mathbb E[(V-m_\sigma(Y))^2\mid\sigma]&\le C/D,\\
 \operatorname{Var}(m_\sigma(Y)\mid\sigma)&\ge p-C/D,\\
 \mathbb E[\|\nabla m_\sigma(Y)\|^2\mid\sigma]&\le C/(bD).
\end{align*}
In particular for any fixed such $b$ the Poincar\'e constant
of the conditional law of $Y$ given $\sigma$ is at least
$c_bD$ at large dimensions, with $c_b>0$. One may use any
larger $b<1$ for which the margin of Lemma~\ref{no18:lemma}
is uniformly positive with this value of $b$.
\end{theorem}
\begin{proof}
Under the untilted Gaussian reference conditioned on $Y$,
$g=\sqrt{1-b}\,Y+\sqrt b\,g'$ with $g'$ standard normal,
independent of the remaining inputs. Under the tilt at fixed
$\sigma,Y$, the change of density is the same function of
$g,z_1,\ldots,z_L$ as before the observation. Lemma~\ref{no18:lemma}
therefore applies to the free inputs with exactly this value
of $b$. As $b$ decreases to zero its second argument tends
uniformly to zero while the first remains bounded. Hence choose
a common $b_0$ with margin $s^2/2$.
By the variance inequality of Brascamp and Lieb \cite{updBL},
\[
 \operatorname{Var}(V\mid\sigma,Y)
 \le C D^{-2}\mathbb E[\|S\|^2+\|z_k\|^2\mid\sigma,Y].
\]
Indeed the input derivative of $S$ at fixed word has bounded
operator norm and the inverse atom loading is bounded.
After averaging over $Y$ the two squared norms have conditional
expectations $O(D)$ by Theorem~\ref{cfl:separate}. This proves the first inequality. The
second is total variance.

Differentiating the observation kernel in $Y$ gives
$\nabla m_\sigma(Y)=\sqrt{1-b}\operatorname{Cov}(V,g\mid
\sigma,Y)/b$. This differentiation is justified by Gaussian
decay of the kernel and the conditional second moments.
The conditional covariance of $g$ has operator norm at most
$Cb$ by the same curvature bound applied to arbitrary unit
projections of $\sqrt b\,g'$. Cauchy--Schwarz and the first
inequality give the gradient estimate. Testing the Poincar\'e
inequality on $m_\sigma$ proves the claim, using cutoffs if
needed.
\end{proof}

The last theorem places the obstruction in a marginal law of
the noisy matrices alone. Uniformly sublinear Poincar\'e
constants there would suffice to rule it out. The conditional
curvature of the remaining inputs gives no such bound on this
marginal in the general regime.

\section{Replacing the matrix by negatively correlated copies}
\label{fi18:sec}

We give a comparison with no regularity hypotheses on any overlap.
It transfers the entire matrix variance to finitely many copies of the
game integrated at power one. The transfer has an explicit nonnegative
error involving differences of two matrix gradients. A single
infinitesimal transfer has zero first-order error in every finite
dimension. We quantify the dimension dependence of the endpoint
separately from the error of these transfers.

\subsection{Setup and results}

Use the repeated finite orbit pressure, without its deterministic
correction. Write $D=mn$, let $\nu$ be the one-block law of the two
words and use standard coordinates $w$ for the two matched Gaussian
matrices. Thus $M_1(w),M_2(w)^\top$ are obtained by the same linear
whitening of each standard pair followed by division by $\sqrt D$.
Their matched correlation is $r$ with $|r|<1$. Put
\[
 Z_D(w)=\int \exp\!\left(-\frac1{2s^2}
      \sum_i\|b_i-tM_i(w)x_{3-i}\|^2\right)d\nu^{\otimes m},
 \qquad \|x_i\|^2=D.
\]
For a positive semidefinite $k$ by $k$ matrix $C$ with diagonal at
most one, let $G_1,\ldots,G_k$ be centered Gaussian vectors with
cross covariances $C_{ab} I$. Let $g$ be an independent standard
Gaussian vector. Define
\begin{align*}
 f_{D,C}(w)&=\log\mathbb E_G\prod_{a=1}^k Z_D(w+G_a),\\
 F_D(\lambda,C)&=\frac1{D\theta}\log\mathbb E_g
        \exp\left\{\frac\theta k f_{D,C}(\sqrt\lambda g)\right\},
                  \qquad 0<\theta<1 .
\end{align*}
The pressure of interest is $F_D(1,[0])$, with one copy initially.
No limit of a nonintegral number of copies is used.

Let $J_k$ have every entry one. For $0\le h\le\lambda$ define
\begin{equation}\label{fi18:move}
 C[h]=\begin{pmatrix}
 C+h J_k&-(1-\beta)hJ_k\\
 -(1-\beta)hJ_k&C+hJ_k
 \end{pmatrix},\qquad \beta=\theta/k .
\end{equation}
The matrix is positive semidefinite by construction. We only use
moves preserving the diagonal bound. Beginning with $\lambda=1$,
$C=[0]$, perform the move $(\lambda,C)\mapsto(\lambda-h,C[h])$
for each successive part of a partition of one into $l$ positive
lengths. Denote the final matrix by $C_{\rm end}$ and write $k_{\rm end}=2^l$.

\begin{theorem}\label{fi18:main}
There is an explicitly defined finite variational value $\mathcal V_k(C)$
such that uniformly for all the indicated covariances and $1\le k\le m$,
\begin{equation}\label{fi18:bound}
 |F_D(0,C)-\mathcal V_k(C)|
       \le A (k/m)\log(2m/k) .
\end{equation}
The constant depends only on the fixed model data (including $n$,
$s$, $t$, $r$ and the orbits). For every move
the difference
\[
  R_D(\lambda,C,h)=F_D(\lambda-h,C[h])-F_D(\lambda,C)
\]
is nonnegative, given by \eqref{fi18:cost} below and $O_{D,k}(h^2)$
at fixed dimension and copy count.

If the two pressure sequences at the starting point have a positive
gap of at least $g_0$, then for every common sequence of partitions
with $k_{\rm end}/m_{\min}\to0$,
\begin{equation}\label{fi18:sum}
 \sum_{\rm moves}(R_{D_-}-R_{D_+})\ge g_0-o(1),
 \qquad m_{\min}=\min(D_+,D_-)/n .
\end{equation}
In particular some move must have $R_{D_-}/h\ge g_0-o(1)$.
\end{theorem}

For example we can divide one into equally spaced parts with
$l=\lfloor\frac12\log_2 m_{\min}\rfloor$. Then the mesh tends
to zero. The lower dimension sequence in \eqref{fi18:sum}
refers to the smaller pressure, regardless of which dimension is
larger. The deterministic correction omitted at the start has no
effect on its gap.

\subsection{Exact two-copy transfer}

For one move suppress $D,C$ in $f=f_{D,C}$ and put
\[
  f_v(w)=\beta^{-1}\log\mathbb E_g e^{\beta f(w+\sqrt v\,g)}.
\]
For $0\le u\le h$ set $w=\sqrt{\lambda-h}\,g$ and let $Y_1,Y_2$
be centered Gaussian increments independent of $w$, with variances
$uI$ and cross covariance $-(1-\beta)uI$. Put
\[
  L_u(w)=\log\mathbb E_Y\exp\{ f_{h-u}(w+Y_1)+f_{h-u}(w+Y_2)\}.
\]
Let $\mathbb E_u$ first reweight $w$ by $\exp(\beta L_u(w)/2)$,
then conditionally reweight the two increments by the exponential
in $L_u$, using probability normalizations. Write
$p_a=\nabla f_{h-u}(w+Y_a)$.

\begin{lemma}\label{fi18:costlemma}
The exact cost is
\begin{equation}\label{fi18:cost}
 R_D(\lambda,C,h)=\frac{1-\beta}{4kD}\int_0^h
                     \mathbb E_u\|p_1-p_2\|^2\,du .
\end{equation}
\end{lemma}
\begin{proof}
The function $(D\theta)^{-1}\log\mathbb E_w e^{\beta L_u(w)/2}$
has the two specified endpoint values by independent Gaussian
convolution and \eqref{fi18:move}. Differentiate in $u$. At
fixed $w$, the variance derivatives in the two increments give
half the two Laplacians of $f_{h-u}$ plus half the sum of squared
gradients. Their covariance derivative gives $-(1-\beta)p_1\cdot p_2$.
The two time derivatives subtract half the Laplacians and
$\beta/2$ times the sum of squared gradients, since
$2\partial_v f_v=\Delta f_v+\beta\|\nabla f_v\|^2$.
The remaining term is $(1-\beta)\|p_1-p_2\|^2/2$. Multiplication
by $\beta/(2D\theta)$ and integration prove the formula.

At fixed $D,k$, Gaussian completion expresses $e^f$ as a finite
mixture of exponentials of nonpositive quadratics with bounded
coefficients, bounded uniformly over the allowed $C$. Thus $f$ has
at most quadratic growth in absolute value and its first two
derivatives have polynomial growth. The same derivative bounds
hold after convolution at power $\beta$. Indeed the conditional
tilt of the standard input has density bounded by
$\exp(A_{D,k}(1+\|w\|^2))$ against its Gaussian reference by Jensen,
so its moments grow at most polynomially, by integrating the
tail beyond a large multiple of $1+\|w\|$. All unnormalized
exponentials are at most one, and the analogous Jensen lower
bound holds at each step. This justifies differentiation and also
bounds all fixed moments of the original standard inputs under
the displayed nested tilt, uniformly for $u\le h\le1$. The mean
value bound on the gradient times $\|Y_1-Y_2\|$ now gives
$\mathbb E_u\|p_1-p_2\|^2=O_{D,k}(u)$, as claimed.
\end{proof}

\subsection{A finite endpoint with growing copy count}

Here is the variational formula. Use a probability law $\pi_i$ on
$k$ one-block words on side $i$, and let $\nu_i$ be its one-copy
prior before repetition (the uniform orbit law). In the real
Hilbert space $\mathcal E_i=L^2(\pi_i\otimes{\rm Unif}\{1,\ldots,n\})$
write $x_{i,a},b_{i,a}$ for the strategy and target functions in
copy $a$. Put
\[
 Q_i=(\langle x_{i,a},x_{i,b}\rangle)_{a,b=1}^k,\qquad
 A_i=s^2 I_k+t^2(C\circ Q_j),\qquad j=3-i ,
\]
where $\circ$ denotes entrywise multiplication. Let $L=C^{1/2}$.
Use pairs of linear maps $Y_{1,c},Y_{2,c}$ from $\mathcal E_2$ to
$\mathcal E_1$ for $1\le c\le k$ and write
$\|Y\|^2=\sum_{i,c}\|Y_{i,c}\|_{\rm HS}^2$. Applying a fixed
square root of $\left(\begin{smallmatrix}1&r\\r&1\end{smallmatrix}\right)$
to the pair of maps gives $\widetilde Y_{1,c},\widetilde Y_{2,c}$.
Define the linear operator $B$ by
\[
 (BY)_{1,a}=t\sum_c L_{ac}\widetilde Y_{1,c}x_{2,a},
 \qquad
 (BY)_{2,a}=t\sum_c L_{ac}\widetilde Y_{2,c}^{\,*}x_{1,a}.
\]
The output norm sums over sides and copies. With $b$ the target
array, set
\begin{align}
 E(\pi_1,\pi_2)&=
   \frac1{2k}\min_Y\{\|Y\|^2+s^{-2}\|b-BY\|^2\},\label{fi18:reg}\\
 P(\pi_1,\pi_2)&=-\frac1{2k}\sum_i\log\det(A_i/s^2)-E(\pi_1,\pi_2),
 \notag\\
 \mathcal V_k(C)&=\sup_{\pi_1,\pi_2}
   \left\{P(\pi_1,\pi_2)-
        \frac1{kn}\sum_i D_{\rm KL}(\pi_i\Vert\nu_i^{\otimes k})\right\}.
 \label{fi18:V}
\end{align}

\paragraph{Reduction to empirical Gram matrices.}
The minimum in \eqref{fi18:reg} can be restricted to maps
between the spans of the $2k$ functions on each side. Orthogonal
projection at both ends contracts the Hilbert--Schmidt norm and
projects the residual onto the corresponding span. Therefore
$P$ depends only on the two $2k$ by $2k$ Gram matrices, and one
can use their positive square roots as column representatives
in $\mathbb R^{2k}$. This also shows continuity, including at
singular Grams.

For an actual array of words let $\hat\pi_i$ be its empirical
law of block tuples. Embed each side's functions in Euclidean
site space by evaluation divided by $\sqrt D$. These vectors
have exactly the Gram matrices for $\hat\pi_i$. In these
coordinates the joint Gaussian vector of the $2k$ matrix
outputs before the penalty has covariance $BB^*$, using the
maps on the full site spaces. This follows from the entry
variance $1/D$ and the definition of $B$. Each diagonal side block
of $s^2 I+BB^*$ is $A_i\otimes I_D$. Its off-diagonal block in
positions $(a,b)$ is $r t^2 C_{ab}x_{1,b}x_{2,a}^\top$, with
the displayed site vectors normalized. This block between sides
has rank at most $k^2$. After whitening by the diagonal blocks
its operator norm is at most $|r|$, since using $r=1$ gives a
positive semidefinite full covariance with the same diagonal.
The determinant thus differs in logarithm from the product of
the diagonal determinants by at most $k^2|\log(1-r^2)|$.

The actual unnormalized targets are $\sqrt D\,b$. Gaussian
completion and minimization in \eqref{fi18:reg} give the same
quadratic penalty per site per copy, since the minimum equals
$\langle b,(s^2 I+BB^*)^{-1}b\rangle/(2k)$.
It follows uniformly that
\begin{equation}\label{fi18:emp}
 \left|F_D(0,C)-\frac1{kD}\log\mathbb E
      e^{kD P(\hat\pi_1,\hat\pi_2)}\right|
 \le \frac{k|\log(1-r^2)|}{2D}.
\end{equation}
In this display the expectation uses the original product priors on
both sides. As $D=mn$, the entropy coefficient in the per-site
variational formula is $1/(kn)$ for a relative entropy per block.

\paragraph{Lower estimate by sampling the maps.}
Use independent block tuples with laws $\pi_i$ on each side
as a trial in the entropy inequality (the Gibbs variational
inequality) for \eqref{fi18:emp}.
The entropy cost per site is
$\sum_i D_{\rm KL}(\pi_i\Vert\nu_i^{\otimes k})/(kn)$.
Concavity of log determinant gives the required lower bound on
the negative determinant terms. For the minimum penalty,
let $Y$ be an optimizer for the chosen laws. Write each map as
an integral kernel with the input probability measure, so its
squared Hilbert--Schmidt norm is the mean square of the kernel.
Use the same kernel on the two empirical spaces. Its expected
squared norm is unchanged by independence of the two sides.

Condition on the output side's sampled words. For each $a$ the
fitted output at any site is the average of $m$ independent
block contributions from the opposite side. It is unbiased at
that site. By Jensen over the $n$ sites of one input block,
its conditional variance, averaged over the output sites and
their law, is at most
\[
  \frac{t^2\|x_j\|_\infty^2}{m}
       \sum_c\|\widetilde Y_{i,c}\|_{\rm HS}^2 ,
\]
using $\sum_c L_{ac}^2\le1$. The same computation uses the
transposed kernels on side two. The optimizer has
$\|Y\|^2\le s^{-2}\|b\|^2\le A k$ by comparison with zero.
Thus the expected empirical penalty exceeds the population
minimum by at most $Ak/m$ in the upper direction. This gives
the lower estimate in \eqref{fi18:bound}.

\paragraph{Upper estimate by a covering in operator norm.}
Put $\rho=k/m\le1$. The possible Gram matrices have size $2k$
and trace at most $Ak$. Each can be covered in operator norm
at radius $\rho^2$ using at most
$\exp(Ak^2\log(2/\rho))$ balls. Here are details that avoid a
logarithmic loss in the copy count. Separate the spectral part
on $[0,1]$ and the parts on $(2^{j-1},2^j]$ for $j\ge1$.
For $j\ge0$ the part has rank at most $\lfloor Ak2^{-j}\rfloor$
after increasing $A$, so is $V_j V_j^\top$ with that many columns
and $\|V_j\|_{\rm op}\le 2^{j/2}$. Approximate $V_j$ at operator
radius $2^{-j/2}\rho^2 2^{-j-3}$ inside this ball. A maximal
separated set, bounded by comparing volumes of disjoint balls
of half that radius in the same norm, has log cardinality at most
$A k^2 2^{-j}(1+j+\log(1/\rho))$. The product error for the
spectral part is at most $\rho^2 2^{-j-2}$. Summation over $j$
proves the covering estimate.

Assign each pair of Grams to a pair of covering balls. Within
these balls any two Grams differ by at most $2\rho^2$ and their
positive square roots by at most $\sqrt{2}\rho$ in operator norm.
The latter bound follows by order preservation of square root,
comparing in both directions after adding a scalar identity.
Order preservation itself follows by integrating
$H(H+uI)^{-1}$ against $du/(\pi\sqrt u)$ for $H\succeq0$.
In the column realization, the change of $b$ has norm at most
$A\sqrt{k}\rho$. The change of $B$ in operator norm is at most
$A\rho$. To see this for the first side, let $V$ collect the
changes of the strategy columns on side two. For each output
coordinate the map sending the corresponding rows of the
$\widetilde Y_{1,c}$ to the array of changes over $a$ has row
Gram $t^2 C\circ(V^\top V)$. It has operator norm squared at
most $t^2\|V\|_{\rm op}^2$ since the positive map $H\mapsto C\circ H$ (Schur product theorem)
sends $I$ to a diagonal matrix bounded by $I$. The second side
uses the same argument on columns. Applying the bounded
whitening proves the claim. Testing each minimum with the other
optimizer, whose norm and residual norm are $O(\sqrt{k})$,
bounds the oscillation of $E$ by $A\rho$. The determinant terms
vary by at most $A\rho^2$ by the same positive map estimate and
$A_i\succeq s^2 I$. Constants may increase from line to line.

For a cell of positive probability condition the two prior arrays
on belonging to it. The relative entropy of this conditioning
is minus the log probability of the cell. By entropy
subadditivity and convexity it is at least
$m\sum_i D_{\rm KL}(\bar\pi_i\Vert\nu_i^{\otimes k})$, where
$\bar\pi_i$ is the conditional expectation of $\hat\pi_i$.
The Gram entries for these mean laws lie in the same covering
balls by linearity and convexity. Its contribution to the expectation
in \eqref{fi18:emp} is therefore bounded by
$\exp(kD(\mathcal V_k(C)+A\rho))$. Summing over the cells proves
the upper estimate. Finally, telescope the costs in
\eqref{fi18:cost} and apply \eqref{fi18:bound} at the identical
endpoint for both sizes. This proves Theorem~\ref{fi18:main}.

\paragraph{Why the derivative at zero is insufficient.}
The estimate $O_{D,k}(h^2)$ in Lemma~\ref{fi18:costlemma} is not
uniform in dimension or copy count. The identity gives a concrete
alternative target. It would suffice to find partitions satisfying
the growth condition in Theorem~\ref{fi18:main} on which the two
sums of costs approach one another. Even a common positive total
cost is allowed. The endpoint formula alone does not prove that
the costs agree.

\subsection{An example with a positive total cost at vanishing mesh}

Even a deterministic pair of strategy words can accumulate a nonzero
cost. Use singleton orbits with $x_i=\mathbf 1$, $b_i=0$, and $r=0$.
Then
\[
 F_D(1,[0])=-\theta^{-1}\log(1+\theta a),\qquad
 F_D(0,C)=-k^{-1}\log\det(I_k+a C),\qquad a=t^2/s^2 .
\]
Indeed each of the $2D$ independent scalar outputs has variance
$t^2$ at the start and covariance $t^2 C$ across copies at the end.

For equal lengths $1/l$ the row sum of $C$ after $j$ steps is
$\theta j/l$, by \eqref{fi18:move}. At step $j$ the constant
direction on the two child groups with opposite signs acquires
eigenvalue
\[
        \lambda_j=\theta(j-1)/l+(2^j-\theta)/l .
\]
The older eigenvectors orthogonal to each child constant vector
are unchanged, with multiplicities doubled. Thus
\[
 2^{-l}\log\det(I+a C_{\rm end})=
   2^{-l}\log(1+a\theta)+
       \sum_{j=1}^l2^{-j}\log(1+a\lambda_j)\longrightarrow0 .
\]
For each fixed $j$ the summand tends to zero and it is bounded
by a constant times $2^{-j}(1+j)$. The convergence is slow: the
terms with $2^j\le l$ contribute about $a/l$ each, so the sum is of
order $(\log l)/l$.
Consequently the sum of costs tends to
$\theta^{-1}\log(1+\theta a)>0$ for $t>0$, identically across
dimensions. In particular a proof based on the vanishing of
the separate sums for all finite orbits would fail.

\section{A comparison using only strongly log-concave matrix laws}
\label{pd18:sec}

A comparison that varies the matrix power over a terminal interval of negative powers can concentrate its control in a short interval. A
different choice of powers gives an exact integral without this
time singularity. It uses the squared prediction error of the
matrix gradient after adding independent noise. The matrices
are the only variables in the prediction problem. In particular,
we do not condition the matrix law on a terminal word.

\subsection{Reaching power zero at fixed orbits}

Use Sections~\ref{rev:dim} and~\ref{rev:secondary}. For fixed repeated
orbits, $D=mn$, let $w\in\mathbb R^{2D^2}$ be the standard
normal coordinates generating the two matched matrices, with
variance $1/D$ per entry and correlation $r$ at matched entries.
Put
\[
 B_\sigma w=t(M_1(w)x_2,M_2(w)x_1),\quad
 H_\sigma(w)=-\frac{\|b_\sigma-B_\sigma w\|^2}{2s^2},\qquad
 Z_D(w)=\int e^{H_\sigma(w)}\,d\nu(\sigma),
\]
where $b_\sigma=(b_1,b_2)$ and $\nu$ is the product orbit
probability. For standard Gaussian $G$ write
\[
 \mathcal L_D(a)=\frac{1}{Da}\log\mathbb E Z_D(G)^a,\qquad
 \mathcal L_D(0)=\frac1D\mathbb E\log Z_D(G).
\]
Only the powers where the integral is finite are used.

\begin{lemma}\label{pd18:zero}
Assume the reductions of Section~\ref{bal9:sec} and
Theorem~\ref{rev:orbits}. If $D^{-1}\mathbb E\log N_D(r_0)$ fails to
converge at some $|r_0|<1$, then there are a block size $n$, a pair of
block orbits, $s,t>0$ with $s^2+t^2=1$ and a signal correlation $|r|<1$
with $t^2r=r_0$ such that $m\mapsto\mathcal L_{mn}(0)$ has positive
oscillation.
\end{lemma}
\begin{proof}
Fix an interior correlation of failure and two subsequences on
which the count means are separated. First choose a small
positive power $a_0$, then fix the smoothing $s$ as in Section~\ref{rev:dim}. The two sizes remain separated, with a uniform
positive margin, for the conditional count pressures at
\emph{every} fixed $0<a\le a_0$. Indeed for the conditional
expected count $Y_D$,
\[
 D^{-1}\mathbb E\log N_D
 \le D^{-1}\mathbb E\log Y_D
 \le (Da)^{-1}\log\mathbb E Y_D^a
 \le (Da_0)^{-1}\log\mathbb E Y_D^{a_0}.
\]
Use the upper bound on the low subsequence, choosing $a_0$ by
\cite[Corollary~5.2]{concentration}, which applies because
$\liminf_D D^{-1}\mathbb E\log N_D(r_0)>0$ by
\cite[Theorem~1]{payoff}, and then $s$ by
\cite[equation~(69)]{payoff} (both with the game dimension $D$ in
place of $n$), and the first bound on the high one. The tie and support cutoffs,
with a support cutoff at most the $d_0$ of Lemma~\ref{bal9:grid}, which does not
depend on the power, can be fixed for all these powers by the cutoff argument in
Section~\ref{rev:dim},
since the small supports have a deterministic exponential
bound and the large ties an exponentially small first moment.

At each fixed $a$ use Section~\ref{bal9:sec} and the proof of Theorem~\ref{rev:orbits}. Choose all errors less than a prescribed small
fraction of the common margin. We detail the control of the
selected letters, since the block size and slack cutoff may
depend on $a$. Along a high subsequence take a maximizing term
in the finite maximum of balanced orbit summands in the proof
of Section~\ref{rev:secondary}. Pass to a subsequence with the same term. That term
with its original constants retained has pressure at least $-1$
there, taking the errors sufficiently small. It retains a
fixed positive gap $g$ over the low subsequence since each term
is bounded by the maximum. The rounding to multiples of the
two block sizes uses Corollary~\ref{bal9:osc}, and the adjacent
estimate used in Section~\ref{rev:secondary}. Dropping the term's deterministic pressure
shift preserves this gap.

Write $c=t^2(1+|r|)$, so $\|B_\sigma\|^2\le c$. The selected
summand, before dropping its constants, has first moment at
most
\begin{equation}\label{pd18:mass}
    \exp\{C D-\|b_\sigma\|^2/[4(s^2+c)]\}
\end{equation}
with $C$ independent of $a$ and of the sizes chosen in the
reduction. Indeed a fixed word contributes at most
$\exp(-\|b_\sigma\|^2/[2(s^2+c)])$ after integration in $G$,
by Gaussian completion. Retain half this bound, constant on
the selected orbit. Sum the other half over all words with
the original prior weights. In the finite discretization of
Section~\ref{rev:secondary} each representative can be taken within the original cell
of diameter at most the square root of its block length.
Consequently the squared norm of the representative target
is at least half the original squared norm minus $2D$.
The remaining integral against unnormalized slack measure
is bounded by a product of one-dimensional Gaussian integrals
on the inactive rays, at most $e^{CD}$. Support multiplicities,
Gaussian normalizations and the factors $k(\pi/2)^{k-1}$ per
block are at most exponential with a fixed rate. The spherical
direction laws have mass one. Restricting to a balanced
summand only reduces this upper bound. This proves
\eqref{pd18:mass} and also explains the importance of retaining
the original prior weights here. By monotonicity of the power
mean, $\|b_\sigma\|^2/D\le C'$ for the selected orbits uniformly
in $a$.

For these orbits Jensen gives $\mathbb E\log Z_D\ge-C''D$
and $Z_D\le1$. Under the tilt by $Z_D^z$, $0\le z\le a_0$,
the expected squared operator norms of the two matrices are
uniformly bounded by the Gaussian net estimate and the
density bound $e^{C''a_0D}$. Hence the tilted expectation of
$\|\nabla\log Z_D\|^2$ is at most $C D$ by the fixed-word
gradient formula. The Gaussian logarithmic Sobolev inequality now gives
$0\le \mathcal L_D'(z)\le C$ for $0<z\le a_0$. For completeness, the
entropy identity in the proof below gives the same upper
bound by conditional Jensen, with unit Gaussian variance.
Choose $a$ so small that $2Ca<g$. The corresponding fixed
orbits have the asserted gap at zero.
\end{proof}

\subsection{The integral of prediction errors}

For $\tau\ge0$ set $f_\tau(w)=\log\mathbb E Z_D(w+\sqrt\tau G)$.
For $0<\lambda\le1$ use
\[
 \tau=1-\lambda,\qquad \alpha=-\tau/\lambda,
 \qquad
 p_D(\lambda)=\frac{1}{D\alpha}
       \log\mathbb E\exp\{\alpha f_\tau(\sqrt\lambda G)\},
\]
with the continuous convention $p_D(1)=\mathcal L_D(0)$. Let $W$ on
the matrix space have density proportional to
\begin{equation}\label{pd18:tilt}
     \exp\!\left[-\lambda^{-1}
         \left(\tfrac12\|w\|^2+\tau f_\tau(w)\right)\right].
\end{equation}
For $0<u<1$ observe
$Y_u=\sqrt u W+\sqrt{\lambda(1-u)}\,G'$ with independent
standard normal $G'$. Define
\begin{equation}\label{pd18:cost}
 E_D(\lambda,u)=\frac{1}{2D\lambda}
   \mathbb E\big\|\nabla f_\tau(W)
        -\mathbb E[\nabla f_\tau(W)\mid Y_u]\big\|^2.
\end{equation}

\begin{theorem}\label{pd18:bridge}
Let $s,t>0$ with $s^2+t^2=1$, as in Lemma~\ref{pd18:zero}, and
write $c=t^2(1+|r|)$, so that $\|B_\sigma\|^2\le c$ for every word.
The negative log density in \eqref{pd18:tilt} has Hessian
at least $s^2 I/[\lambda(s^2+c)]$. The same holds conditionally
on $Y_u$, with an additional $uI/[\lambda(1-u)]$. For fixed
model data the costs in \eqref{pd18:cost} are uniformly bounded
independently of $D,\lambda,u$. With
\[
 p_D(0)=\frac1D\min_w\left\{f_1(w)+\tfrac12\|w\|^2\right\}
\]
one has exactly
\begin{align}
 \mathcal L_D(0)&=p_D(0)-\int_0^1\int_0^1 E_D(\lambda,u)\,du\,d\lambda,
       \label{pd18:identity}\\
 p_D(0)&=p_n(0)+(1/n-1/D)\log(1-r^2t^4)/2 .
       \label{pd18:end}
\end{align}
Consequently failure of the count limit forces two size sequences
and constants $b,\delta>0$ such that for every sufficiently
late pair
\[
 \big|\{(\lambda,u)\in[b,1-b]^2:
             E_{D_-}(\lambda,u)-E_{D_+}(\lambda,u)\ge\delta\}\big|
                  \ge\delta ,
\]
where the outside bars denote area. In particular, convergence
of these prediction errors almost everywhere on the open
square for every fixed orbit pair and all admissible $s,t,r$
suffices for the count limit.
\end{theorem}

\begin{proof}
Put $C_\sigma=B_\sigma B_\sigma^\top$ and
$A_\sigma=s^2I+\tau C_\sigma$. Gaussian integration gives
$f_\tau=\log\int e^{h_\sigma}d\nu$ with
\[
 h_\sigma=-\tfrac12(b_\sigma-B_\sigma w)^\top A_\sigma^{-1}
       (b_\sigma-B_\sigma w)-\tfrac12\log\det(A_\sigma/s^2).
\]
The Hessian $K=\nabla^2 f_\tau$ is the conditional average of
$-B_\sigma^\top A_\sigma^{-1}B_\sigma$ plus the positive
covariance of the gradients of $h_\sigma$. Thus
$K\succeq-cI/(s^2+\tau c)$, giving both curvature claims and
finiteness of the integrals. This also yields
$\lim_{\lambda\downarrow0}p_D(\lambda)=p_D(0)$ at each
fixed size by the elementary Laplace bound. Indeed the strongly
convex costs in \eqref{pd18:tilt} converge locally uniformly,
have a common quadratic lower bound up to a constant at fixed
$D$, and their minimizers stay bounded. Integrate the quadratic
upper bound on the density and use any small ball around a
limiting minimizer for the opposite bound.

For \eqref{pd18:end}, the unique minimizer at zero is invariant
under independent block orbit actions and under block
permutations on the two sides. Write it as $m$ by $m$ identical
tiles $w_0/\sqrt m$ for a one-block invariant array $w_0$.
Conversely each such array lifts to a feasible point, of squared norm
$m\|w_0\|^2$. Since $w$ is invariant under the product of the block orbit
groups and the block permutations, and this group acts transitively on
the words while preserving $\nu$ and the Gaussian law, $h_\sigma(w)$
does not depend on $\sigma$. Hence $f_1(w)=h_{\sigma_0}(w)$ for a
repeated word $\sigma_0$, and the residual quadratic is $m$ times its
one-block value: the output is then also
repeated, and the two matched off-diagonal covariance blocks
are $rt^2 x_1x_2^\top/D$ and its transpose. The covariance
on repeated vectors is the one-block covariance under the
isometric identification. The determinant term uses
$\det(A_\sigma/s^2)=s^{-4D}(1-r^2t^4)$ at $\tau=1$.
This proves \eqref{pd18:end}.

\paragraph{Derivative and entropy.}
Differentiate on $0<\lambda<1$. The heat identity is
$2\partial_\tau f_\tau=\Delta f_\tau+\|\nabla f_\tau\|^2$.
The two Laplacians from the outer Gaussian variance and
the inner heat cancel. With $P$ the law of $W$ and
$\gamma_\lambda=\mathcal N(0,\lambda I)$, the result is
\[
 p_D'(\lambda)=-\frac{\mathbb E\|\nabla f_\tau(W)\|^2}{2D\lambda}
      +\frac{D_{\rm KL}(P\Vert\gamma_\lambda)}
                   {D\lambda^2\alpha^2}.
\]
All differentiations on compact subintervals follow from
the preceding Gaussian bounds and the polynomial growth of
the finite log-sum derivatives. The same bounds give continuity
at $\lambda=1$ by the zero-power convention.

The Gaussian entropy identity (the entropy of a Brownian
endpoint tilt as half the integrated squared drift) is
\[
 D_{\rm KL}(P\Vert\gamma_\lambda)
   =\frac{\alpha^2\lambda}{2}\int_0^1
   \mathbb E\big\|\mathbb E[\nabla f_\tau(W)\mid Y_u]\big\|^2\,du .
\]
Indeed start Brownian motion at zero, ending at time $\lambda$,
and tilt by $dP/d\gamma_\lambda$ of its endpoint. The density
process $Z_l$ is its conditional expectation through time $l$
under the reference. Its spatial gradient divided by $Z_l$
is the tilted conditional expectation of $\alpha\nabla f_\tau$
at the endpoint by Gaussian convolution. It\^o's formula for
$Z_l\log Z_l$ gives half the tilted squared norm of this
quantity as the entropy rate. Localization is justified by
conditional Jensen, finite endpoint entropy and finite tilted
squared gradient. In detail, the positive parts of stopped
$Z_l\log Z_l$ are bounded by the conditional expectations of
the integrable terminal positive part, while the negative
parts are bounded by $1/e$. At $l=\lambda u$ the Brownian
position divided by $\sqrt u$ is precisely the observation
in \eqref{pd18:cost} in joint law with the endpoint, since
the bridge conditional on the endpoint is unchanged.
Combining the two formulas gives
$p_D'(\lambda)=-\int_0^1 E_D(\lambda,u)\,du$.

\paragraph{Uniform estimates.}
Let $\mu=\mathbb E W$. For every unit vector $v$,
$v^\top(W-\mu)$ is subgaussian with variance proxy
$\lambda(s^2+c)/s^2$. In fact the linear exponential tilts
have the same lower curvature bound, so their variances
obey this bound by the convex variance inequality
(the variance inequality of Brascamp and Lieb \cite{updBL}).
Integrate the second derivative of the log moment generating
function twice. The same variance inequality applies here
despite the unbounded domain and polynomially growing
derivatives. For example, to justify it by approximation, for
a smooth potential $V$ with $\nabla^2V\succeq aI>0$ take
the supremum of the tangent affine functions to
$V-a\|w\|^2/2$ on the ball of radius $R$, convolve with a
smooth probability kernel of radius $1/R$, and restore
$a\|w\|^2/2$. These potentials have bounded Hessians at
each fixed $R$, converge locally with two derivatives and
have uniform quadratic lower bounds by the tangent at zero.
Apply the variance inequality first to compactly supported
smooth functions, then pass to the limit and approximate
functions of polynomial growth by smooth cutoffs.

Using fixed-radius nets on the unit sphere in $2D$ coordinates,
$\|B_\sigma\|\le\sqrt c$, and the at most $e^{CD}$ words,
we obtain $\mathbb E\sup_\sigma\|B_\sigma(W-\mu)\|^2\le C D$.
The first derivative identity for the density gives
$\mu=-\tau\mathbb E\nabla f_\tau(W)$. Separating $\mu$
in the fixed-word gradients gives
\[
 \|\mu\|\le\frac{\tau c}{s^2+\tau c}\|\mu\|+C\sqrt D .
\]
The coefficient is uniformly below one. The fixed-word
formulas, rank at most $2D$ of each direct Hessian, and the
covariance decomposition therefore yield
\[
 \mathbb E\|\nabla f_\tau(W)\|^2+
         \mathbb E\operatorname{tr}|K(W)|\le C D.
\]
This bounds \eqref{pd18:cost} when $\lambda\ge1/2$.
When $\lambda<1/2$ apply the convex variance inequality
componentwise to $\nabla f_\tau(W)$ under \eqref{pd18:tilt}.
Conditioning on the observation can only reduce the expected
squared error. Hence
\[
 E_D(\lambda,u)\le\frac1{2D}\mathbb E\operatorname{tr}
          \left[K^2(I+\tau K)^{-1}\right]\le C.
\]
For positive eigenvalues use $k^2/(1+\tau k)\le2k$,
and for negative ones use the uniform lower eigenvalue
and denominator bounds. This proves the uniform estimate
and justifies integration through zero in \eqref{pd18:identity}.

Finally take the separated pair from Lemma~\ref{pd18:zero}.
The explicit endpoint difference vanishes. By the uniform
bound, removing sufficiently small boundary strips costs
less than half the remaining gap in the integral. The area
assertion follows by splitting at a sufficiently small fixed
positive threshold. Dominated convergence proves the last
claim.
\end{proof}

This comparison leaves no need to control a negative-power
interval of vanishing length. It still requires a limit for
a matrix prediction error. The strong convexity is for the
unconditional matrix density in \eqref{pd18:tilt}, and does
not imply the conditional-on-word convexity used in Section~\ref{no18:sec}.
\section{Where the power response must persist}\label{upd:field}

Two effects can contribute to the second derivative in
Theorem~\ref{rev:single}. At a fixed size the law of the
Gaussian variables and of the sampled configuration changes with
the power. Maximization can also change the weights on different
sizes. We separate the two effects. For arbitrarily slow drift
we can choose one sequence of dimensions for the entire probe box.

Return to Sections~\ref{bl9:sec} and~\ref{mo:sec}. Write $s_0$
for the smoothing deviation, reserving $s_i$ for jump powers.
Retain a fixed compact block, fixed $\theta$ and the oscillation
in the proof of Theorem~\ref{rev:single}. Use the product law
on analytic coefficients in Section~\ref{mo:sec}. In the first
experiment $P=E$ at zero quadratic penalty, with $z$ drawn
independently from normalized Lebesgue measure on a bounded
interval of strict interior contact. In the second experiment
$P=H$ is fixed before drawing the coefficients and there is
no slope variable. Write $\pi$ for the respective probability.

\subsection{Selecting a single sequence during slow drift}\label{upd:one}
For this subsection assume that every scale limit is convex in $c$ on $[0,\infty)$, with $U(0,y)=0$,
throughout the chosen neighborhood. Let $J$ be the interval of Corollary~\ref{dr:uniform}, with midpoint
$\bar v$, and let $S$ and $I$ be the upper and lower limits of $G_m$ at the center, so that
$I<\inf J\le\sup J<S$. Put
$\epsilon_0=\tfrac12\min\{\operatorname{dist}(\bar v,\partial J),\,S-\sup J,\,\inf J-I\}$ and, by the uniform field
modulus, shrink the product box so that $\sup_m\operatorname{osc}_{\mathcal P}G_m<\epsilon_0$. Choose
$l_k\to\infty$ and later $r_k$ with $G_{l_k}>\sup J+\epsilon_0/2$ and $G_{r_k}<\inf J-\epsilon_0/2$ on the
whole box.

\begin{lemma}[A common sequence of dimensions]\label{upd:last}
There are deterministic $m_k$ and a single continuous $H$ taking values in $J$ such that $G_{m_k}$ and $\max_{m_k\le m\le2m_k}G_m$ both converge uniformly to $H$. The associated scale limit satisfies $U(c,y)=cH(y)$ for every $c>0$.
\end{lemma}
\begin{proof}
Take the last $m_k\in[l_k,r_k]$ with $\int G_{m_k}\,d\pi\ge \bar v$. The adjacent bound $O(1/m)$ of Section~\ref{bl9:sec} implies convergence of this average to $\bar v$. Extract a locally uniform scale limit centered at $m_k$, along a subsequence of $k$, which we relabel. Convexity and $U(0,y)=0$ make $U(c,y)/c$ nondecreasing. If $r_k/m_k$ had a bounded subsequence, a limiting ratio would contradict the low margin after integration. Thus $r_k/m_k\to\infty$. For every $c>1$ the last-crossing choice gives
$\int U(c,y)/c\,d\pi\le \bar v=\int U(1,y)\,d\pi$.
By order, continuity and full support, the two integrands agree everywhere. Convexity forces equality also for $0<c<1$, since $0,1,2$ are collinear on the graph. Set $H=U(1,\cdot)$. Its range lies in $J$ by the variation bound. Uniform convergence on $[1,2]$ gives the interval-maxima assertion.
\end{proof}
The contact argument of Theorem~\ref{dr:slow} now applies to this fixed $H$. At a differentiability point $y$, maximize $U(c,\tilde y)-cH(y)-(c-3/2)^2$ over $[1,2]$. At $y$ the unique maximizer is $3/2$. The derivative there in $\tilde y$ is $3/2$ times the derivative of $H$. Thus the same stationary value and gradient observations hold without making the defining size sequence depend on $y$.
The last part of that proof therefore gives \eqref{dr:pin}
and the version of Theorem~\ref{dr:unit} with $\rho=1$ for this $H$.

\subsection{Choosing probes for both experiments}\label{upd:finite}
We choose the probe neighborhood \emph{before} testing which scale alternative holds. Fix $\kappa\ge 32/\theta^2$. Take a small analytic box satisfying
\begin{equation}\label{upd:ramp}
 0<b'\le2,\qquad Y'\succeq\kappa Y,\qquad
 0\prec Y\preceq (s_0^2/4)I .
\end{equation}
For example use $Y(x)=\epsilon e^{2\kappa(x-1)} I$ on both sides and an affine $b$. Take $\epsilon$ small enough to preserve the pressure gap, a separate strict terminal increment and then a sufficiently small box. The derivative has a strictly positive minimum. The analytic extension of the finiteness and critical-value arguments is Corollary~\ref{st18:analytic}. All inequalities can be made strict on an open neighborhood
of the compact box. For a chord violation in this box, recenter
there and shrink the neighborhood to retain strict interior
contact. Otherwise use the preceding lemma after restricting
the box. The center can be chosen arbitrarily close to zero
in the field modulus, since the starting oscillation concerns
the smoothed block pressure with no added probe.

\subsection{Power derivatives at a fixed dimension}
At fixed $D=mn$ start with the Gaussian signal $g$ and draw independent Gaussian field increments $B_l z_l$, $1\le l\le L$, in the reference law. The $z_l$ are standard normals and $B_lB_l^\top=2[\Delta Y_l]$, with brackets denoting site repetition. Keep the grid fixed under differentiation. With
$0=x_1<\cdots<x_{L-1}=1$ use
\[
 Y_0=0,\quad
 (Y_l,\beta_l,\psi_l)=(Y(x_l),b(x_l),\psi(x_l))\quad(1\le l<L),
 \qquad (Y_L,\beta_L,\psi_L)=(y_*,1,0).
\]
Thus $\beta_1=\theta$, $\beta_{L-1}=\beta_L=1$, and
$\psi_1=\psi_{L-1}=\psi_L=0$. The terminal margin is a separate
draw. Here $L$ counts draws. The quadratic penalty in
Section~\ref{mo:sec} remains zero.
For clarity, if $\xi$ is the cumulative field with strategy and score coordinates $(\xi_x,\xi_w)$, the terminal exponent up to a deterministic constant is
\[
 H_\sigma=\xi_x\cdot x_\sigma
 -\frac{\|d_\sigma-t\,M(g)x_\sigma-\xi_w\|^2}{2s_0^2} .
\]
Here $d_\sigma$ stacks ties minus slacks, $x_\sigma$ stacks strategies and $M(g)$ applies the two signal matrices to opposing strategies. The subscript on $x_\sigma$ distinguishes a vector from the probe coordinate $x$. Write $F_L=\log\int e^{H_\sigma}d\mu(\sigma)$ with the fixed compact prior in Section~\ref{mx8:model}, and set
\[
 F_{l-1}=\beta_l^{-1}\log\mathbb E_l^0 e^{\beta_l F_l},\qquad
 p_m=(D\theta)^{-1}\log\mathbb E_g^0 e^{\theta F_0}.
\]
Superscript $0$ means reference integration in that draw. Keep all constants per site identical to those in $G_m$, including any fixed terminal $xx$ correction from Section~\ref{mx8:model}, absorbed into $F_L$. A shift in the pressure would also shift the supporting slope.
Use the joint tilted law with root weight $e^{\theta(F_0-Dp_m)}$, step weights $e^{\beta_l(F_l-F_{l-1})}$ and terminal Gibbs draw. Let $\mathcal F_l$ contain the signal and fields through level $l$.
Put $\Delta F_l=F_l-F_{l-1}$, $v_l=\psi_l/\beta_l$ and
\[
 S_\psi=\sum_l v_l\Delta F_l,\qquad
 N_l=\mathbb E[S_\psi\mid\mathcal F_l],\qquad
 T_m(\psi)=D^{-1}\operatorname{Var}\big(\mathbb E[S_\psi\mid g,\sigma]\big).
\]
Here $\sigma$ specifies strategies and slacks, without the fields.

\begin{lemma}[A second derivative in the power]\label{upd:identity}
With derivatives in $b$ holding the covariance grid fixed,
\begin{align}
 D\,\partial_\psi p_m&=\mathbb E S_\psi,\notag\\
 D\,\partial^2_\psi p_m
 &=\theta\operatorname{Var} N_0+\sum_l\beta_l\mathbb E (N_l-N_{l-1})^2
                       -2\sum_l v_l^2\mathbb E\Delta F_l .\label{upd:entropy}
\end{align}
In particular $(p_m)_{\psi\psi}\le D^{-1}\operatorname{Var} S_\psi$.
\end{lemma}
\begin{proof}
Write $\dot F_l=\partial_\psi F_l$. Differentiating the recursion gives
$\dot F_{l-1}=\mathbb E[\dot F_l+v_l\Delta F_l\mid\mathcal F_{l-1}]$.
Since $\dot F_L=0$, $N_l=\dot F_l+\sum_{j\le l}v_j\Delta F_j$.
The logarithmic derivative of the step density is $\beta_l\Delta N_l$. Differentiate once more. The density derivative contributes $\beta_l\mathbb E[(\Delta N_l)^2\mid\mathcal F_{l-1}]$. The explicit terms from $\dot v_l=-v_l^2$ and $v_l\Delta\dot F_l$ each contribute $-v_l^2\mathbb E[\Delta F_l\mid\mathcal F_{l-1}]$. The root derivative adds $\theta\operatorname{Var} N_0$. Summing proves \eqref{upd:entropy}. The mean of $\beta_l\Delta F_l$ is a conditional relative entropy averaged over the prefix. Orthogonality of innovations proves the upper bound. Differentiation at fixed size follows from the Gaussian tail and polynomial moment bounds of Section~\ref{mx8:model}.
\end{proof}

\subsection{Conditioning on the signal and the sampled configuration}
Let $m_l$ now denote the spatial gradient of $F_l$ in the cumulative field, as in Section~\ref{mx8:model}, using the subscript $l$ only for levels. It is the conditional mean of the terminal strategy and score vector. Thus it is a martingale. Write $Q_l$ for the pair of expected sums of its site outer products on each side divided by $D$. Set $Q_0=0$ as a convention for the increment formula. Here $Q_L$ uses the outer products of $m_L$, without the terminal correction used in \eqref{mx8:y}. Its coefficient is zero. Put $W_l=Y_l:Q_l$.

\begin{theorem}[Conditional field bound]\label{upd:basic}
At every size and grid in \eqref{upd:ramp},
\begin{equation}\label{upd:variance}
 (p_m)_{\psi\psi}\le T_m(\psi)+4\sum_{l=1}^L v_l^2(W_l-W_{l-1}) .
\end{equation}
\end{theorem}
\begin{proof}
Given $(g,\sigma)$ the negative log density of the standard normals $z$, up to a constant, is
\[
 \tfrac12\|z\|^2-H_\sigma+\sum_{l=1}^{L-1}(\beta_{l+1}-\beta_l)F_l .
\]
The terminal exponent $H_\sigma$ has a linear strategy term and negative squared score residuals with variance $s_0^2$. At each level the field Hessian of $F_l$ is bounded below by $-s_0^{-2}I$ by conditional averaging and positive covariance terms. The loading up to $l$ has squared operator norm $2\|[Y_l]\|$. The coefficients $\beta_{l+1}-\beta_l$ are nonnegative since $b'>0$. Thus the displayed potential has Hessian at least $\tfrac{1+\theta}{2}I\succeq I/2$ by \eqref{upd:ramp}. The terminal margin is absent from the negative terms. The variance inequality of Brascamp and Lieb \cite{updBL} gives
$\mathbb E\operatorname{Var}(S_\psi\mid g,\sigma)\le2\mathbb E\|\nabla_z S_\psi\|^2$.

At fixed standard coordinates, direct differentiation gives
\[
 \nabla_{z_j} S_\psi=B_j^\top\left(v_jm_j+
                         \sum_{l>j}v_l(m_l-m_{l-1})\right).
\]
The cross terms in the expected squared norm are zero by martingale orthogonality, taken in the full tilted law \emph{after} applying the conditional inequality. The first square sums to $2D\sum v_l^2\Delta Y_l:Q_l$. The other squares sum to $2D\sum_{l>1}v_l^2Y_{l-1}:(Q_l-Q_{l-1})$. Their sum telescopes to $2D\sum_l v_l^2\Delta W_l$. Total variance and Lemma~\ref{upd:identity} prove \eqref{upd:variance}.
\end{proof}
This is an estimate on the actual Gaussian fields. It allows any sign changes in the test, any mesh and any number of blocks. The strictly positive smoothing may be arbitrarily small. Only the auxiliary probe is made smaller as needed. The variance $T_m$ still includes both the random matrix and the sample selected under its tilted law.

\subsection{The limiting response in the two experiments}
At a good point use the localized polynomials $\psi_j$ of
Theorem~\ref{dr:unit} with values $\omega_i=a_i/g_i$ at $x_i$.
They have bounded sup norm, satisfy the endpoint and jet
conditions and vanish in the limit off the jumps. In the
notation of Section~\ref{mo:sec},
\begin{equation}\label{upd:test}
 \lim_j P_{\psi_j\psi_j}=\rho\mathcal A,\qquad
 \lim_j E_{z\psi_j}=-c\quad\text{in the first experiment}.
\end{equation}
The first equality follows from $K G^{-1}a=\rho a$.
For the second, differentiate the last observation in
\eqref{mo:obs} with respect to $z$ while holding the polynomial
fixed. The continuous terms tend to zero. The jump term tends
to $-c\sum_i \omega_i g_i s_{i,z}=-c$ by \eqref{mo:motion}.
The continuous term in \eqref{dr:proj} for a fixed direction
leaves both limits unchanged.

Fix a finite set $\mathcal F$ of rational-coefficient polynomials, zero at both ends, of sup norm at most one, including the zero polynomial. For nonnegative statistics $R_k(\psi)$ define
\[
 \mathcal B(R)=\lim_{\delta\downarrow0}\ 
 \sup_{\mathcal F:\ \max_{\psi\in\mathcal F}\int\psi^2\le\delta}
 \liminf_{k\to\infty}\int\max_{\psi\in\mathcal F} R_k(\psi)\,d\pi .
\]
All integrals of tests alone are on the unit interval with Lebesgue measure. Localizing before averaging permits the location of the jump to depend on the parameter. Each list is fixed through the dimension limit.

\paragraph{Approximants.}
In the first experiment let $M_k$ be the sequence defining
the selected scale limit $U$. Sum over $m$ with
$A\le\rho_m=m/M_k\le B$ and set
\[
 P_k=\gamma_k^{-1}\log\sum_m\exp\{\gamma_k\rho_m(p_m-z)\},
 \qquad
 C_k(\psi)=\gamma_k\operatorname{Var}_{w}\big(\rho_m(p_m)_\psi\big),
\]
where $w$ are the normalized exponential weights and $\gamma_k>0$ with $\log(2+M_k)/\gamma_k\to0$.
In the second experiment take $P_k=p_{m_k}$, $\rho_{m_k}=1$ and $C_k=0$. Use grids $\Gamma_k$ with $\operatorname{mesh}(\Gamma_k)\to0$. By Lemma~\ref{upd:grid} below the grid
pressures differ from $G_m$ by $o(1)$ uniformly in $m$ and in the probe box. These choices give uniform convergence to $P$. The finite estimates are valid on every such grid.

\begin{lemma}[Grid comparison]\label{upd:grid}
Fix the block and the compact probe box of \eqref{upd:ramp}. For a grid
$\Gamma:\ 0=x_1<\cdots<x_{L-1}=1$ write $p_m^\Gamma(Y,b,y_*)$ for the pressure $p_m$
of Section~\ref{upd:field} on this grid, with all per-site constants as in $G_m$, and put
$\operatorname{mesh}_b(\Gamma)=\max_{l}\,(b(x_{l+1})-b(x_l))$. There is a constant $C$,
independent of $m$, of $\Gamma$ and of the probe in the box, such that
\[
  \bigl|p_m^\Gamma(Y,b,y_*)-G_m(y)\bigr|
  \le C\,\operatorname{mesh}_b(\Gamma)\,\operatorname{Tr}\bigl(Y(1)-Y(0)\bigr),
  \qquad y\Bigl(\tfrac{b(x)-\theta}{1-\theta}\Bigr)=Y(x).
\]
In particular $\sup_{m}\sup_{\text{box}}|p_m^{\Gamma_k}-G_m|\to0$ for any grids with
$\operatorname{mesh}(\Gamma_k)\to0$, since $\operatorname{mesh}_b\le2\operatorname{mesh}$ by $b'\le2$.
\end{lemma}

\begin{proof}
\emph{(i) Field derivative on a grid.} Let $\beta_1\le\cdots\le\beta_L=1$ be the powers and
$Y_1\preceq\cdots\preceq Y_L$ the cumulative covariances, $Y_0=0$. By the Gaussian heat equation,
$\partial F_{l-1}/\partial(2[\Delta Y_l])=\tfrac12\mathbb E_l[\nabla^2F_l+\beta_l\nabla F_l\nabla F_l^\top]$
under the tilt of level $l$. The Hessian recursion
$\nabla^2F_{l-1}=\mathbb E_l\nabla^2F_l+\beta_l\operatorname{Var}_l(\nabla F_l)$ and
$\mathbb E\nabla^2F_L=\mathbb E[pp^\top]-\mathbb E[m_Lm_L^\top]-s_0^{-2}[E_{22}]$ give, after
summation by parts and passage to cumulative coordinates,
\[
 \frac{\partial p_m}{\partial Y_l}=-(\beta_{l+1}-\beta_l)\,Q_l\quad(1\le l\le L-1),\qquad
 \frac{\partial p_m}{\partial Y_L}=Q_*,
\]
with $Q_l$ as in Section~\ref{upd:field} and $Q_*$ the corrected terminal matrix of \eqref{mx8:y}.
This is the grid form of \eqref{mx8:y}. By Lemma~\ref{mx8:energy} and $\|x\|^2=n$ per block,
$\|Q_l\|_{\rm op}\le C_E$ for all $m$, all grids and all probes in the box.

\emph{(ii) Refinement.} A grid point with zero increment does not change the pressure. Hence, for a
refinement $R\supseteq\Gamma$, $p_m^\Gamma(Y)=p_m^R(Y^\Gamma)$, where $Y^\Gamma(x_r)=Y(x_l)$ for
$x_r\in[x_l,x_{l+1})$; the terminal value is unchanged.

\emph{(iii) Comparison.} The segment $(1-t)Y^\Gamma+tY$ on $R$ is nondecreasing, so (i) applies along it:
\[
 |p_m^R(Y)-p_m^R(Y^\Gamma)|\le C_E\sum_{r}(\beta_{r+1}-\beta_r)\operatorname{Tr}\bigl(Y(x_r)-Y^\Gamma(x_r)\bigr)
 \le C_E\operatorname{mesh}_b(\Gamma)\operatorname{Tr}(Y(1)-Y(0)),
\]
because $0\preceq Y(x_r)-Y^\Gamma(x_r)\preceq Y(x_{l+1})-Y(x_l)$ on each cell of $\Gamma$ and the weights
in a cell add up to at most $\beta_{l+1}-\beta_l$. Applying this to $\Gamma$ and to a second grid $\Gamma'$
with a common refinement gives
$|p_m^\Gamma-p_m^{\Gamma'}|\le C_E(\operatorname{mesh}_b\Gamma+\operatorname{mesh}_b\Gamma')\operatorname{Tr}(Y(1)-Y(0))$.

\emph{(iv) Depth limit.} Take for $\Gamma'$ the grids with $b(x'_l)=\theta+(1-\theta)l/L'$. They are the
depth-$L'$ discretizations of Section~\ref{mx8:model} up to the placement of the initial atom $Y(0)$
(at power $\theta$ here, at $\theta+(1-\theta)/L'$ there) and of $Y(1)$, which by (i) changes the pressure by
at most $C_E(1-\theta)L'^{-1}\operatorname{Tr}Y(1)$. Let $L'\to\infty$ and use the definition of $G_m$
(Theorem~\ref{mx8:fixedth}).
\end{proof}

\begin{theorem}[Two necessary sources of response]\label{upd:main}
If $a_n(r)$ fails to converge at some correlation $r\in[-1,1]$, then
there are a fixed block, probes satisfying \eqref{upd:ramp} and
one of the two experiments just described for which the
corresponding conclusion below holds.
\begin{enumerate}
\item At an interior scale maximum, $\mathcal B(C)>0$. Changes in the weights on different sizes must contribute a positive amount.
\item In the slow case, $\mathcal B(T)>0$, where $R_k=T_{m_k}$ is computed on grids $\Gamma_k$ with $\operatorname{mesh}(\Gamma_k)\to0$ along the single sequence of Section~\ref{upd:one}; any such grids may be used. Fluctuations of the fields given the signal and terminal configuration cannot account for the required eigenvalue.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Passage through the parameters.}
On a fixed finite coefficient slice the second derivative measures of $P_k$ converge distributionally to those of $P$. The common semiconvex lower bound on that slice follows from Section~\ref{mo:sec}, also for the smooth maximum by its positive covariance term. Equivalently for the power directions one can use the entropy bound in \eqref{upd:entropy} and the uniform total entropy per site. Thus the Hessians have locally bounded variation as measures by testing their corrected nonnegative traces, and their absolutely continuous densities in the limit are the Alexandrov second derivatives. This is a weak measure argument. It makes no pointwise claim about convergence of Hessians.

We spell out the integration step. For a finite list of signed densities $f_{k,i}$ with locally weak measure limits and nonnegative $R_{k,i}\ge f_{k,i}$, the lower limit of the integral of $\max_i R_{k,i}$ bounds the integral of the maximum of zero and the absolutely continuous limit densities. Indeed test by nonnegative continuous compactly supported weights summing to at most one. Remove a common null set carrying the singular parts
from a measurable maximizing partition. Approximate the
resulting indicators in the sum of Lebesgue measure and
the limiting total variations on compact sets. Approximate first by disjoint compact subsets and then by continuous weights with disjoint supports. Exhaust the open slice. Condition on all other coefficients and use Fatou. This also covers finite lists of linear combinations of the Hessian entries, of either sign.

\emph{First experiment.}
For each real $q$, differentiation of the exponential weights gives
\[
 2q(P_k)_{z\psi}-q^2(P_k)_{zz}\le C_k(\psi).
\]
Indeed these two derivatives are $-\gamma_k\operatorname{Cov}_w(\rho_m,\rho_m(p_m)_\psi)$ and $\gamma_k\operatorname{Var}_w(\rho_m)$. Apply the preceding integration step, allowing any finite list of rational $q$ per test. Exhaust the countable rational pairs. At a good point take the localizations in \eqref{upd:test} divided by a common $\Lambda$ large enough to give sup norm below $1/2$. Approximate each by rational coefficients in its finite slice, retaining the endpoint constraints. Their squared integrals tend to zero and $E_{z\psi}\to-c/\Lambda$. These approximations need only
preserve the values of the indicated derivatives to within
$o(1)$, which is possible by continuity on each fixed finite
slice. In particular one need not impose rational data at
irrational jump locations. Since $0<E_{zz}=-c_z<\infty$ by Theorem~\ref{mo:main}, the pointwise supremum over tests and $q$ is at least $c^2/(\Lambda^2 E_{zz})>0$ at every tolerance. Monotone convergence for the finite lists and Fatou as $\delta\downarrow0$ prove the first conclusion.

\emph{Second experiment.}
For fixed $\psi$ the last term in \eqref{upd:variance} converges almost everywhere to
\[
                 4\int_0^1(\psi/b)^2\,d(Y:M).
\]
Indeed the increasing expected profiles have uniform trace bounds by Section~\ref{mx8:model}. First derivatives in each fixed polynomial field direction converge by the common semiconvexity and the two secant bounds at differentiability points. The prefix derivative is minus the pairing with the expected profile against increments of $b$, by Section~\ref{mx8:model}. Monotone subsequential limits exist by Helly's selection theorem. Hence every subsequential monotone limit is $M$ almost everywhere by polynomial density and $b'>0$. The grid sum has the asserted limit by partial summation. The fixed tests vanish at both endpoints. Uniform boundedness permits integration. The signed-density argument now bounds the inner lower limit for $T$ below by the integral of the maximum of
$H_{\psi\psi}-4\int(\psi/b)^2\,d(Y:M)$ over the finite list.

Use the same localizations divided by $\Lambda$ in this second case. By dominated convergence against the Stieltjes measure, the last error tends to
\[
 \frac4{\Lambda^2}\sum_i\frac{\omega_i^2}{s_i^2}Y(x_i):\Delta M_i
 \le \frac{8}{\kappa\theta^2 \Lambda^2}\mathcal A
 \le \frac{\mathcal A}{4\Lambda^2}.
\]
Here $s_i=b(x_i)$ and $\omega_i=a_i/g_i$. The limiting Hessian is $\mathcal A/\Lambda^2$. Thus at each such point the countable supremum leaves at least $3\mathcal A/(4\Lambda^2)>0$. Rational approximation and exhaustion work as above. The bound is positive on a set of positive measure, which proves the second assertion.
\end{proof}

\subsection{The estimates still needed}\label{upd:gap}

Theorem~\ref{upd:main} separates two upper bounds one could
try to prove. For the scale maximum the missing estimate is
$\mathcal B(C)=0$. In the slow case it is $\mathcal B(T)=0$.
The former concerns changes in the weights on sizes. The latter
concerns the conditional means given the matrix and the sampled
configuration. Neither follows from boundedness in the tolerance
$\delta$.

In the first case, even a bounded integral of $\gamma_k\operatorname{Var}_w(\rho_m)$ only bounds the squared mixed derivative relative to $C_k(\psi)$. It does not force that term to decay. 

In the second, a direct application of conditional Jensen and energy gives an estimate of order $D$ times the squared integrated test size for the normalized variance, plus a field noise term. To see the loss, on a draw of constant power split the Gaussian increment continuously. Under its exponential tilt the continuation satisfies
$dF=\beta\nabla F^\top [dY]\nabla F+dZ$,
with martingale bracket $d[Z]=2\nabla F^\top [dY]\nabla F$. This follows by the Gaussian heat equation and It\^o's formula. Use grid norms weighted by lengths of the $x$ intervals, and omit the zero-test end draws. The fourth-moment energy bound of Lemma~\ref{mx8:energy} gives $O(D^2\|\psi\|_{1,\mathrm{grid}}^2)$ for the second moment of the integrated drift and $O(D\|\psi\|_{2,\mathrm{grid}}^2)$ for the noise. The factor $D$ left after normalization of the drift prevents using this estimate in the required order.
\section{Matrix prediction and a local test on the orbits}\label{upd:matrix}

Use the finite orbits of Section~\ref{rev:secondary}, with $D=mn$,
$s,t>0$, $s^2+t^2=1$ and signal correlation $|r|<1$. The
payoff correlation is $t^2r$. We first examine how much of the
gradient in Section~\ref{pd18:sec} can be recovered from a noisy
observation. We then compare two priors on the same finite alphabets.
The latter comparison detects a possible failure of convergence by
the frequency of a single event in a draw from the modified law.

\subsection{What the matrix comparisons require}

The costs in \eqref{fi18:sum} must be compared across sizes.
The singleton example of Section~\ref{fi18:sec} gives a total cost
tending to $\theta^{-1}\log(1+\theta t^2/s^2)>0$ on equal partitions
of length $1/l$, even if $2^l=o(m)$. The two sums there agree
exactly. The first-order cancellation in Lemma~\ref{fi18:costlemma}
alone gives no estimate on their difference for general orbits.

For the prediction error in \eqref{pd18:cost}, the endpoint
difference in \eqref{pd18:end} tends to zero at fixed orbit data.
Suppose the difference of the integrals of $E_{D_-}$ and $E_{D_+}$,
ordered as in Theorem~\ref{pd18:bridge}, exceeds $d>0$. If
$0\le E_D\le K$, deleting boundary strips of total area below
$d/(4K)$ leaves a signed integral greater than $3d/4$.
Consequently the difference is at least $d/2$ on a set of area
at least $d/(4K)$ in the remaining square. This set may depend
on both sizes. An estimate comparing neighboring sizes would
still have to control the accumulated change over arbitrarily
long intervals.

\subsection{A gradient component missed by noisy observations}

The following admissible orbit family shows a limitation of
the conditional curvature bound in Theorem~\ref{pd18:bridge}.
Here we vary $n$ through multiples of four and take $r=0$.
Both strategies equal $\sqrt{2}$ on the first half of each block
and zero elsewhere. Let $b_0$ vanish on the first half and equal
$-1$ on the second. Let $d$ vanish on the first half and equal
$+1,-1$ on the last two quarters, respectively. On side one
use the uniform orbit $b_0\pm d$ generated by interchanging
those quarters. On side two take the singleton target $b_0$.
Both ties are zero, the targets vanish on the strategy supports,
and all inactive slacks are nonnegative. Each squared strategy
norm is $n$.

The strategies are fixed, so we may project each row of the
standard normal input matrix along the opposing unit strategy.
These projections are independent standard normals across rows
and sides. The integration defining $f_\tau$ separates over
blocks. Within a block on side one use the scalar coordinate
$w$ in direction $d/\|d\|$ of the projected outputs, before
multiplication by $t$. Since $b_0\cdot d=0$ and $\|d\|^2=n/2$,
Gaussian integration and averaging the two signs give, up
to an additive constant, the summand of $f_\tau$ given by
\[
 F(w)=-qw^2/2+\log\cosh V,\qquad
 V=a\sqrt n\,w,\qquad
 q=t^2/h,\quad a=t/(\sqrt{2}\,h),\quad h=s^2+\tau t^2 .
\]
All other coordinates separate from this one in both the tilt
and the observation. Fix $0<\lambda<1$, $\tau=1-\lambda$ and
$\alpha=-\tau/\lambda$. By \eqref{pd18:tilt} the density of
$V$ is proportional to
\[
 e^{-(1-\tau q)V^2/(2\lambda a^2 n)}(\cosh V)^{-\tau/\lambda}.
\]
The negative log density in $w$ has second derivative at least
$(1-\tau q)/\lambda=s^2/(\lambda h)$, increased by
$u/[\lambda(1-u)]$ after observing
$Y=\sqrt u\,w+\sqrt{\lambda(1-u)}\,G$ with $G$ independent
standard normal.

At fixed $\lambda$, dominated convergence gives convergence
of all fixed moments of $V$ to those for the density proportional
to $(\cosh V)^{-\tau/\lambda}$. Integration by parts against
$\tanh V$ gives
\[
 \mathbb E\tanh^2 V
 =\lambda-\frac{1-\tau q}{a^2 n}\mathbb E[V\tanh V]
 \le\lambda,\qquad
 \mathbb E\tanh^2 V\longrightarrow\lambda .
\]
Thus for $g=F'(w)=-qw+a\sqrt n\tanh V$,
\[
 \frac{\mathbb E g^2}{n}\to a^2\lambda,\qquad
 \frac{\mathbb E F''}{n}\to a^2\tau,\qquad
 \frac{\mathbb E(F''+\alpha g^2)}{n}\to0 .
\]
Indeed $\mathbb E(F''+\alpha g^2)=\mathbb E(wg)/\lambda$.
This cancellation can conceal a squared gradient of order $n$.

For fixed $0<u<1$ we have
$\mathbb E|\mathbb E[g\mid Y]|^2/n\to0$.
To see this, symmetry and Pinsker's inequality applied to
the conditional and marginal laws of $V$ give
$\mathbb E|\mathbb E[\tanh V\mid Y]|^2\le 2I(V;Y)$.
Comparing the conditional observation law to its pure noise
law bounds $2I(V;Y)$ by
$u\,\mathbb E w^2/[\lambda(1-u)]=O(1/n)$.
The $m$ coordinates together therefore contribute
\[
 \frac{\mathbb E|g-\mathbb E[g\mid Y]|^2}{2n\lambda}
 \longrightarrow \frac{a^2}{2}
\]
to $E_D(\lambda,u)$, while their error at $u=1$ is zero.
Integration by parts against $w$ gives
$(1-\tau q)\mathbb E w^2\le\lambda$, since
$w\tanh V\ge0$. Together with $\mathbb E\tanh^2 V\le\lambda$
this bounds the displayed contribution uniformly in $n,\lambda,u$
for fixed $s,t$. Its integral over the open square tends to
\[
 \int_0^1\frac{t^2}{4(s^2+(1-\lambda)t^2)^2}\,d\lambda
 =\frac{t^2}{4s^2}.
\]
Thus the curvature estimate permits a failure of uniform
approximation by noisy prediction as $u$ increases to one
and the block size varies. For each fixed $n$ the example
factors over the $m$ blocks and gives identical normalized
errors at every repetition count.

\subsection{Removing the constraints within each block}

Fix $n$ again. Denote the two one-block orbits of pairs
$(x_i,b_i)$ by $O_i$; these are orbits with bounded slacks, as in
Theorem~\ref{rev:orbits}. Let $\mu$ draw the four vectors
independently from the respective projections of the uniform
orbit laws. Each projection is uniform on its image by
transitivity and equivariance. Let $A$ be the event that
$(x_i,b_i)\in O_i$ for both $i$. Then $\pi_A=\mu(A)>0$ and
$\mu(\cdot\mid A)$ is the original product of the two orbit
laws. Write $A_j$ for this event in block $j$. With the
matched Gaussian matrices of Section~\ref{pd18:sec}, put
\begin{align*}
 H_r&=-\frac1{2s^2}\sum_{i=1}^2\|b_i-tM_i x_{3-i}\|^2,
 &L&=\frac1m\sum_{j=1}^m\mathbf1_{A_j^c},\\
 Z_m(r,h)&=\int\exp(H_r-hmL)\,d\mu^{\otimes m},
 &P_m(r,h)&=\frac1D\mathbb E\log Z_m(r,h).
\end{align*}
Here $h\ge0$ is a penalty per incompatible block. Write
$\langle\cdot\rangle_{m,r,h}$ for the normalized integral at
fixed matrices and put
$v_m(r,h)=\mathbb E\langle\mathbf1_{A_1^c}\rangle_{m,r,h}$.
At infinite penalty only compatible draws remain, so
$P_m(r,\infty)=\mathcal L_D(0)+n^{-1}\log\pi_A$.

\begin{proposition}[Separation of local probabilities]\label{upd:local}
Assume the inputs of Lemma~\ref{pd18:zero}, and suppose the count means
fail to converge. Take the orbit data and the signal correlation $r_*$
given by Lemma~\ref{pd18:zero}. The zero-penalty pressure $P_m(r,0)$ does
not depend on $r$, and at least one of the following holds.
\begin{enumerate}
\item[\textup{(a)}] For $i=1$ or $i=2$ the one-sided pressure
\[
 Q_{i,m}=\frac1D\,\mathbb E\log\int
   \exp\Big(-\frac{\|b_i-tM_ix_{3-i}\|^2}{2s^2}\Big)\,d\mu^{\otimes m}
\]
has positive oscillation as $m\to\infty$.
\item[\textup{(b)}] There are two sequences $m_k,m'_k\to\infty$, an open
interval $R\subset(-1,1)$ containing $r_*$ and a bounded open interval
$I\subset(0,\infty)$ such that, for some $\eta>0$ and all sufficiently
large $k$,
\[
 \inf_{(r,h)\in R\times I}
 \big(v_{m_k}(r,h)-v_{m'_k}(r,h)\big)\ge\eta .
\]
In fact there are $0<d_-<d_+<1$ and $c,C>0$, depending on $n$, the
orbit data and the chosen margins, such that for all sufficiently
large $k$,
\begin{equation}\label{upd:localtails}
 \sup_{(r,h)\in R\times I}
 \left(
 \mathbb E\langle\mathbf1_{\{L\le d_+\}}\rangle_{m_k,r,h}
 +\mathbb E\langle\mathbf1_{\{L\ge d_-\}}\rangle_{m'_k,r,h}
 \right)
 \le C e^{-c n\min(m_k,m'_k)} .
\end{equation}
\end{enumerate}
In particular \textup{(b)} holds whenever $P_m(r_*,0)$ converges. The
probabilities refer to one Gibbs draw at preassigned parameters. No joint
coupling of draws across the rectangle is required.
\end{proposition}

\begin{proof}
Choose the fixed orbits and signal correlation $r_*$ of
Lemma~\ref{pd18:zero}. We initially suppress $r_*$.

\paragraph{Zero penalty.}
At $h=0$ the integral factors into one part on $(b_1,x_2)$ and another
on $(b_2,x_1)$, with exactly the independent projected laws. The
expected logarithm is a sum even for dependent matrices, and each part
involves only one matrix, so $P_m(r,0)=Q_{1,m}+Q_{2,m}$ does not depend
on $r$. Put $F_m=P_m(r_*,0)-P_m(r_*,\infty)\ge0$. By
Lemma~\ref{pd18:zero}, $P_m(r_*,\infty)=\mathcal L_D(0)+n^{-1}\log\pi_A$
has positive oscillation. If $P_m(r_*,0)$ has positive oscillation, so
does $Q_{1,m}$ or $Q_{2,m}$, which is \textup{(a)}. Otherwise
$P_m(r_*,0)$ converges and $F_m$ has positive oscillation. We assume
this from now on and prove \textup{(b)}.

\paragraph{Approach to infinite penalty.}
For a set $T$ of blocks let $U_T$ be the integral of $e^{H_{r_*}}$
with the indicators of $A_j$ imposed outside $T$, without
renormalization. For some $\alpha\in(0,1/2)$ and $C$, depending on
$n$, $s$, $t$, $r_*$ and the orbit data but not on $m$ or $T$, we claim
\begin{equation}\label{upd:delete}
 \mathbb E(U_T/U_\varnothing)^\alpha\le e^{C n|T|}.
\end{equation}
The empty set is immediate. Let $S$ be the sites in $T$,
$d=|S|>0$ and $J=S^c$. Keep the two old submatrices on
$J\times J$ at their original scaling. Write $B$ for their
larger operator norm and $u_i=b_{i,J}-tM_{i,JJ}x_{3-i,J}$.
The stacked vector $u$ satisfies $\|u\|^2\le CD(1+B^2)$.
Use the compatible prior on the old blocks to form the old
partition function and Gibbs law, taking the partition function
to be one when $J$ is empty. Then
\[
 \frac{U_T}{U_\varnothing}=\pi_A^{-|T|}\frac{A'}{B'},
 \qquad
 Z=s^{-2}u\cdot V-\frac{\|V\|^2+\|b_S-W\|^2}{2s^2},
\]
where $A',B'$ are averages of $e^Z$ over the old Gibbs law
and the new blocks with their free and compatible priors,
respectively. Here $b_S$ stacks the targets on $S$ and
\[
 V_i=tM_{i,JS}x_{3-i,S},\qquad
 W_i=t(M_ix_{3-i})_S .
\]
For fixed words, conditional on the old matrices, the remaining
matched pairs are independent of the old entries. Each $V_i$
has covariance $t^2d I/D$ and each $W_i$ has covariance $t^2 I$
by the fixed block norms, also under the free prior. Thus
the stacked covariance of $(V,W)$ has trace $O(d)$ and bounded
operator norm by Cauchy--Schwarz, allowing matched correlations.
The linear term in $Z$ has variance at most $Cd(1+B^2)$ and
$\|b_S\|^2\le Cd$.

Dropping the negative squares gives
$\mathbb E[A'\mid\mathrm{old}]\le e^{Cd(1+B^2)}$.
For $(B')^{-2\alpha}$ use convexity inside the Gibbs average.
Cauchy--Schwarz separates the linear term from the positive
squares. For a centered Gaussian vector with the indicated
covariance bounds, the log moment of any fixed multiple of
$\alpha$ times its squared norm is $O(\alpha d)$ as $\alpha\downarrow0$,
by diagonalizing the covariance and using
$-\log(1-z)\le2z$ for $0\le z\le1/2$. Bounding the target
shift by $\|b_S-W\|^2\le2\|b_S\|^2+2\|W\|^2$ therefore gives
\[
 \mathbb E[(B')^{-2\alpha}\mid\mathrm{old}]
 \le e^{C\alpha d(1+B^2)}
\]
for all sufficiently small $\alpha$. Conditional Cauchy--Schwarz
and concavity at power $2\alpha$ give the same type of bound
for $(A'/B')^\alpha$. The net estimate
$\Pr(B>z)\le e^{-cDz^2}$ for large $z$ absorbs this factor
after decreasing $\alpha$, since $d\le D$. Restoring
$\pi_A^{-\alpha|T|}$ proves \eqref{upd:delete}.

Grouping configurations by the set of violations gives
$U_\varnothing\le Z_m(h)\le\sum_T e^{-h|T|}U_T$.
Subadditivity at power $\alpha$ and Jensen's inequality yield
\[
 0\le P_m(h)-P_m(\infty)
 \le \frac1{\alpha n}\log(1+e^{Cn-\alpha h}).
\]
By symmetry under simultaneous block permutations,
$P'_m(h)=-v_m(h)/n$ and $\mathbb E\langle L\rangle=v_m(h)$.
Convexity makes $v_m$ nonincreasing. Choose two sequences $m_k,m'_k$ with $F_{m_k}-F_{m'_k}\ge g>0$ for all
$k$. Since $F_m=n^{-1}\int_0^\infty v_m(h)\,dh$ and, by the last display,
$n^{-1}\int_H^\infty v_m\,dh=P_m(H)-P_m(\infty)
\le(\alpha n)^{-1}\log(1+e^{Cn-\alpha H})$ uniformly in $m$, there is a
fixed $H>0$ with $\int_0^H(v_{m_k}-v_{m'_k})\,dh\ge ng/2$ for all $k$. Extract simultaneous monotone subsequential
limits (Helly's selection theorem) at their continuity points. Bounded convergence gives a
common continuity point in $(0,H)$ at which the first limit
strictly exceeds the second.

\paragraph{A rectangle of parameters.}
Choose $0<h_1<h_2<h_3<h_4$ close to this point, with
$h_2,h_3$ on opposite sides of it. The negative secants of
$nP_m$ on $[h_1,h_2]$ and $[h_3,h_4]$ converge along the two
sequences to averages of the limiting frequencies. Take the
endpoints close enough that the right average of the first
sequence exceeds the left average of the second. Choose
$d_-,d_+$ strictly between these averages, in that order.
These margins persist uniformly in a small interval $R$
about $r_*$. Indeed, on a compact interior interval write
$M_1=G_1$, $M_2=rG_1^\top+\sqrt{1-r^2}\,G_2$ for independent
input matrices with entry variance $1/D$. The fixed norms give
\[
 D^{-1}\sup_{\rm words}|H_r-H_{r'}|
 \le C|r-r'|(1+\|G_1\|_{\rm op}^2+\|G_2\|_{\rm op}^2).
\]
The right side has expectation at most $C'|r-r'|$.

At each fixed $r\in R$ the four endpoint log integrals divided
by $D$ differ from their means by at most any fixed tolerance
with probability $1-O(e^{-cD})$, uniformly in $r$. Indeed on
a fixed large operator norm ball in the two inputs these
functions are $C/\sqrt D$-Lipschitz in standard normal
coordinates by Cauchy--Schwarz. Project onto this convex ball
in Euclidean norm and apply Gaussian concentration. The norm
tail and the quadratic bound for the unprojected functions
make the change in the means exponentially small.
Since $n$ is fixed, the random negative secants of
$m^{-1}\log Z_m$ retain the margins, say $\epsilon>0$,
except with exponentially small probability. For
$h\in I=(h_2,h_3)$ convexity then gives, writing $Z(h)=Z_m(r,h)$,
\begin{align*}
 \frac{\log Z(h)-\log Z(h_4)}{m(h_4-h)}
 &\ge d_++\epsilon &&\text{at }m_k,\\
 \frac{\log Z(h_1)-\log Z(h)}{m(h-h_1)}
 &\le d_--\epsilon &&\text{at }m'_k .
\end{align*}
Since $\langle e^{zmL}\rangle_h=Z(h-z)/Z(h)$, exponential
Markov bounds with $z=h-h_4$ for the first sequence and
$z=h-h_1$ for the second give conditional error at most
$\exp[-\epsilon m\min(h_4-h_3,h_2-h_1)]$. Averaging gives
\eqref{upd:localtails}. The claim for $v_m$ follows from
$0\le L\le1$ and $\mathbb E\langle L\rangle=v_m$, for example
with $\eta=(d_+-d_-)/2$.
\end{proof}

For each required orbit pair it would now suffice to prove
convergence of $v_m(r,h)$ on a dense set of interior correlations
and positive finite penalties, together with convergence of the two
one-sided pressures $Q_{1,m}$ and $Q_{2,m}$. At positive penalty the two
matrix integrals generally cease to factor. Transitivity within
a compatibility class does not determine its posterior mass.
Estimate~\eqref{upd:delete} controls the cost of imposing the
constraints but leaves the comparison of those masses at
different repetition counts open.
\section{Existence of the limit and identification of its value}\label{sec:outlook}

\paragraph{Scope of the exact law.}
At $r=-1$ the game is zero sum, so the product structure of the two convex optimal-strategy sets and generic finiteness give $N_n=1$ almost surely. On an interval to the right of that point, \cite[Theorem~2]{payoff} identifies the exponent and the selected support. \cite[Theorem~103]{payoff} gives more than localization of the maximum. For instance moving from $p_1$ to $p_1+x\epsilon^2$ adds $(x-4x^2/3)\epsilon^3+O_M(\epsilon^4)$ to the normalized log count in the dimension limit. The quadratic term is a loss on either side of the optimum. The interval is existential because several exclusions proceed by contradiction as $\epsilon\to0$.

\paragraph{Comparing arbitrarily distant dimensions.}
For fixed $|r|<1$, \cite[Theorem~18]{payoff} and boundedness show that convergence in probability to a constant is equivalent to convergence of $a_n(r)$. The quantitative comparison \cite[equation~(1)]{payoff} reduces the latter problem to an integrated negative part. A vanishing bound on a dense set of correlations would suffice: by \cite[Corollary~8.1]{concentration}, convergence of $a_n$ on a dense subset of $(-1,1)$ is equivalent to uniform convergence on $[-1,1]$. At fixed positive smoothing \cite[Theorem~31]{payoff} gives a direct result in the high-noise range. At smaller noise it would suffice to prove \cite[equation~(61)]{payoff} along a sequence of smoothing levels decreasing to zero, with the cutoffs chosen as in \cite[Corollary~29]{payoff}. \cite[Section~14.9]{payoff} gives a weaker test involving only two multipliers and allowing exceptional interpolation parameters. The obstruction at the end of \cite[Section~13]{payoff} concerns a pointwise sign. An estimate after averaging remains possible.

\paragraph{What the interior identification gives.}
Our text at correlation $-9/20$ determines the ordinary rate at
$r_0=-9/20$, with computer assistance and under the inputs and
arithmetic hypotheses stated there \cite[Theorem~1.1]{exact}.
In particular the gap from the mean exponent at that correlation
is $\beta(r_0)-S>0$, with $S$ the stationary value of \cite[Theorem~1.1]{exact}, by \cite[Theorem~1]{payoff}. The more precise
upper estimate comes from matching the two-copy lower estimate
with a comparison on the full space of tower laws
\cite[Theorems~2.1 and~5.4]{exact}.
\cite[Theorem~14.1]{exact}, also computer assisted, proves that
identification persists on an open interval about $r_0$, without
estimating its endpoints.
The branch on $[-3/5,1]$ is locally unique as a solution of
the stationary equations. Extending the count formula over that
segment would require the global comparisons at other parameters.

\paragraph{The common-payoff endpoint.}
At $r=1$ the computer-assisted upper bound $.3608$ of \cite[Theorem~70]{payoff} lies strictly below the exponent of the mean. The average variance estimate in \cite[Corollary~78]{payoff} allows an exceptional set of dimensions. \cite[Corollary~79]{payoff} gives a restriction on the variation of $a_n(1)$ around such dimensions. The full-range estimate of \cite[Theorem~1.1 and Section~7.5]{concentration}, with the lower bound of \cite[Theorem~1]{payoff}, gives $\operatorname{Var}L_n(1)\le C/n$ without exceptional sizes. The remaining question is whether $a_n(1)$ converges.

It would suffice at this endpoint to prove convergence of the Ces\`aro means of $a_n=a_n(1)$. Indeed, if these averages converge to $a$, both neighboring averages $\bar a_\pm(n,h)$ with $h=\lfloor\delta n\rfloor$ converge to $a$ for fixed $0<\delta<1/2$. The one-sided addition estimate \cite[equation~(31)]{payoff}, which holds for $n/2\le m<n$ and also at $r=1$, with floor parameter $\gamma>0$, gives
\[
 \bar a_-(n,h)-\gamma-C_\gamma\delta-o(1)
 \le a_n\le
 \bar a_+(n,h)+\gamma+C_\gamma\delta+o(1).
\]
Let $\delta$ decrease to zero before $\gamma$. This proves $a_n\to a$ under the stated assumption. More generally, by \cite[Corollary~8.1]{concentration}, pointwise convergence of $a_n$ on a dense subset of $(-1,1)$ would give uniform convergence on $[-1,1]$ to a continuous limit. Indeed a finite net with centers in the dense set and uniform equicontinuity make the functions uniformly Cauchy. Summable deviations then give the almost sure conclusion along each prescribed converging sequence of correlations.

\paragraph{Sampling questions.}
In the critical window $n(1+r_n)\to2z>0$, \cite[Theorem~11]{payoff} determines the mean, leaving the multiplicity distribution open. Even where the one-equilibrium empirical law is known, a second sample drawn from the same game raises a distinct question. The weights in the two-copy argument change the law of the pair. Thus its overlap distribution need not be the one seen by two independent uniform draws within a game.

\subsection{A common test for both kinds of nonconvergence}

In the first experiment of Theorem~\ref{rev:single}, varying
the slope gives $\sum_i a_i s_{i,z}=1$. In the second, a
power variation gives $\sum_i a_i s_{i,\psi}=0$. In both
cases Theorem~\ref{dr:unit} forces a unit eigenvalue and a
specified eigenvector. The density term in \eqref{dr:proj} at
fixed slope vanishes on localization. To exclude both cases it
would suffice to show that the mixed power derivatives in the
fixed directions $x^{j+1}(1-x)$ have no interior atom almost
everywhere. Section~\ref{rev:localized} formulates this test by
squaring cell masses before averaging over parameters.

\paragraph{The Gaussian contribution.}
For the probes of \eqref{upd:ramp} in slow drift, the bound
in Theorem~\ref{upd:basic} allows the fluctuations of the fields
given the matrix and configuration to supply at most one quarter
of the required response in the localized area direction.
Theorem~\ref{upd:main} isolates the two outstanding estimates.
They are decay of the weighted variance of the power derivatives
across sizes in the first experiment and decay of the variance of
the conditional means in the second.

\paragraph{Other comparisons.}
Theorem~\ref{mi18:ord} is proved for every comparison datum satisfying
(A1)--(A4); under Hypothesis~(CD), that a failure of convergence yields
such data for every small price, with constants and a positive margin
independent of the price, it restricts the mixtures that can
persist with little variation in strategy norms. Under Hypothesis~(OS),
Theorem~\ref{ge18:spread} requires variation within individual solutions
of a perturbed one-site problem. The two laws have different definitions
and cannot be combined without a further argument.
For finite orbits with bounded targets, the angular condition of
Theorem~\ref{no18:angle}, which is proved here, ensures convergence of the
orbit pressures. It need not hold at the small smoothing levels required by a
possible gap; there Theorems~\ref{cfl:separate} and~\ref{no18:noisy} show
that a gap forces a statistic of the inputs, with conditional variance bounded
below at every word, that stays predictable from the matrices observed with
independent Gaussian noise.

For the matrix comparisons one still needs to control the
accumulated gradient costs in Theorem~\ref{fi18:main} or prove
convergence of the integrated prediction errors in
Theorem~\ref{pd18:bridge}. In Section~\ref{upd:matrix} a noisy
observation misses a positive amount of gradient energy as
block size grows. This example factors at fixed block size.
By Proposition~\ref{upd:local}, a failure would instead force
either positive oscillation of one of the two one-sided pressures
at zero penalty, or different probabilities for one local event at
a finite penalty along two sequences of repetition counts.

A difficulty with applying the vector spin glass estimates
of \cite[Sections~3 and~4]{ho} and \cite[Proposition~3.1]{updCHI} is
the dependence on the disorder. In Section~\ref{pd18:sec} the
potential of the matrix conditional on a word at power zero
has Hessian
\[
 I+s^{-2}B_\sigma^\top B_\sigma+\nabla^2\log Z_D.
\]
The negative part in the last term involves an average over
other words. The first two terms need not dominate the available
lower bound at small $s$. The positive curvature in
Theorem~\ref{pd18:bridge} concerns a different conditional law.

\paragraph{Conclusion.}
The concentration statement holds over the full range
\cite[Theorem~1.1]{concentration}.
The rate is identified, under the hypotheses stated there, near
zero sum \cite[Theorem~2]{payoff}, near independence conditionally
on hypothesis (H) of \cite{payoff} and with computer assistance
\cite[Theorem~3]{payoff}, and at $r_0=-9/20$ and on an open interval
about it with computer assistance \cite[Theorems~1.1 and~14.1]{exact}.
Sections~\ref{dr:sec}, \ref{rev:localized} and~\ref{fi18:sec}--\ref{upd:matrix} give necessary conditions
for a failure of convergence; none of them is a limit theorem. The existence of a limit of
$a_n(r)$ at every correlation remains open. Even a proof of
that existence would leave a further question of whether the
stationary branch or another variational law gives the value
where the global comparisons are unavailable.
\section{How this work was carried out}\label{sec:howdone}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, \mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the AI systems were used to derive and check the proofs, to write the test programs and to draft the text. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, \mbox{Claude Fable~5.2}, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} No statement of this text is computer assisted, and none proves that $a_n(r)$ converges: from Section~\ref{bal9:sec} on, every statement is a reduction, an identity, an estimate, a condition that a failure of convergence must satisfy, or (Theorem~\ref{no18:angle} and Proposition~\ref{no18:sharp}) a statement about an auxiliary orbit pressure. Statement numbers of \cite{payoff} are those of its version~1.3, numbers of \cite{concentration} those of its version~1.1. \emph{Proved here given public statements:} Lemma~\ref{bal9:grid}, given Theorem~1, Propositions~25 and~27 and the derivation of equation~(71) in the proof of Theorem~33 of \cite{payoff}; Corollary~\ref{rev:power}, given Theorems~1 and~6 of \cite{payoff} and Theorem~1.2 and Corollaries~5.2 and~7.8 of \cite{concentration}; Corollary~\ref{rev:cluster}, given Theorems~1.1 and~1.2 and Proposition~6.1 of \cite{concentration}. All these public statements are proved there without computer assistance. \emph{Proved here, for the fixed parameters stated in each:} Theorem~\ref{bal9:th} and Corollary~\ref{bal9:osc}, given Lemma~\ref{bal9:grid}, and the deduction of Section~\ref{rev:powertransfer}, given Corollary~\ref{rev:cluster}, \cite[Corollary~8.1]{concentration} and equations~(44) and~(69) of \cite{payoff}; Lemmas~\ref{mx8:energy} and~\ref{sg8:path} and Theorem~\ref{mx8:cavity}, the last two at differentiability points of the limiting pressure and along sequences with $n,m,L\to\infty$; Theorem~\ref{mx8:fixedth}, Theorem~\ref{bl9:main}, Lemmas~\ref{bl9:cubic} and~\ref{bl9:weights}, Theorem~\ref{reg9:th}, Lemma~\ref{reg9:hess} and Proposition~\ref{reg9:speed}, at a fixed block size; Lemma~\ref{trace:probe}, Theorem~\ref{trace:thm}, Propositions~\ref{rev:smoothprop} and~\ref{rev:ident} and Corollary~\ref{trace:mobile}, under the hypotheses of Theorem~\ref{trace:thm}; Theorem~\ref{small:fourth}, Theorem~\ref{st18:main}, Corollary~\ref{st18:count}, Lemma~\ref{st18:kernel}, Corollary~\ref{st18:analytic}, Theorem~\ref{mo:main} and Corollary~\ref{mo:curv}; Lemma~\ref{dr:continuity}, Corollaries~\ref{dr:uniform} and~\ref{dr:testthm}, Theorems~\ref{dr:slow} and~\ref{dr:unit} and Theorem~\ref{rev:single}; Theorem~\ref{fi18:main} and Lemma~\ref{fi18:costlemma}; Lemma~\ref{pd18:zero}, given the reductions it names, and Theorem~\ref{pd18:bridge}, with the Brascamp--Lieb inequality \cite{updBL}; Lemmas~\ref{upd:last}, \ref{upd:identity} and~\ref{upd:grid} and Theorems~\ref{upd:basic} and~\ref{upd:main}; Proposition~\ref{upd:local}, a dichotomy, given the inputs of Lemma~\ref{pd18:zero}. \emph{Sections~\ref{rev:secondary} to~\ref{no18:sec}:} proved here: Lemma~\ref{os:cap} and Theorem~\ref{rev:orbits} (given Sections~\ref{bal9:sec} to~\ref{mx8:fixed}); Lemma~\ref{rev:tensorbound}, for any tensor comparison; Theorem~\ref{mi18:ord}, for every comparison datum satisfying (A1)--(A4); Lemmas~\ref{cd:ibp}, \ref{cd:elem}, \ref{cd:exact} and~\ref{cd:der} (the limit in Lemma~\ref{cd:der} under (Rep)), Lemmas~\ref{sg:convex}, \ref{sg:limit}, \ref{sg:contact} and~\ref{mi18:A5}; Lemmas~\ref{os:layer}, \ref{os:ibp} and~\ref{os:rays} and Corollary~\ref{os:radial}; Theorem~\ref{no18:angle}, Lemma~\ref{no18:lemma}, Proposition~\ref{no18:sharp}, Lemmas~\ref{cfl:hess}, \ref{cfl:mom}, \ref{cfl:der}, \ref{cfl:flowder}, \ref{cfl:ibp} and~\ref{cfl:grid}, Propositions~\ref{cfl:root} and~\ref{cfl:flow} and Theorems~\ref{cfl:compare} and~\ref{cfl:separate}, for finite orbits with bounded targets, with the Brascamp--Lieb inequality; Theorem~\ref{no18:noisy}, under the gap assumed in Theorem~\ref{cfl:separate}. \emph{Proved here under a named hypothesis:} Corollary~\ref{cd:A3}, under Hypothesis~(Rep); Proposition~\ref{cd:A4}, under Hypothesis~(Rep) and the first-order inequality it states; Corollary~\ref{mi18:corner}, under (A1)--(A4) with a positive margin and (A5), which follows from (A5$'$); Lemma~\ref{os:single}, under part~1 of Hypothesis~(OS); Theorems~\ref{ge18:main} and~\ref{ge18:spread} and Corollary~\ref{ge18:inside}, under Hypothesis~(OS). The use of Theorem~\ref{mi18:ord} and Corollary~\ref{mi18:corner} for the count rests on Hypothesis~(CD), and that of Lemma~\ref{rev:tensorbound} on Hypothesis~(TC).

\textbf{Limits:} The payoffs are Gaussian, with one correlation within each cell and independence across cells. The existence of the limit of $a_n(r)$ is not proved at any correlation where it was not known before; the text gives necessary conditions for a failure and reductions of the question, not a proof or a disproof of convergence. From Section~\ref{mx8:model} on the power $\theta$, the smoothing $s$, the signal correlation and the cutoffs (with a small support cutoff $d\le d_0$, Lemma~\ref{bal9:grid}) are fixed, and from Section~\ref{mx8:fixed} on also the block size $n$; the constants depend on them and, where stated, on the probe and on the stationary path; the statements about probes hold for almost every probe of the stated product laws, with any countable set of exceptional times chosen before the probe. The proofs of Theorem~\ref{st18:main}, Corollary~\ref{st18:analytic}, Theorem~\ref{mo:main} and Corollary~\ref{mo:curv} contain analytic estimates that are given in condensed form rather than as separate lemmas: the decay of the tilted densities and their derivatives and the lower bound on $u/\rho_u$ in Section~\ref{st18:sec}, the analytic dependence on the state on a complex ball, the passage from the conjugated $L^2$ bound to the weighted supremum norm in Lemma~\ref{st18:kernel}, the Lipschitz bound of the response in the intermediate covariance up to singular increments, the semiconvexity bound \eqref{mo:hess} with a constant independent of the polynomial degree, the identification \eqref{mo:obs}, the measurability of the profile map, and the analytic-probe forms of Theorem~\ref{trace:thm} and Corollary~\ref{trace:mobile}. Several differentiations under the integral and passages to the limit in the pressures of Section~\ref{mx8:model} are justified at the level of the argument, by moment bounds and cutoffs. The proofs have not been checked by a proof assistant.
The following hypotheses are not proved in this text; each is stated in full where it is first used. Hypothesis~(TC) (Section~\ref{rev:secondary}): a failure of the count limit produces a tensor comparison. Hypothesis~(CD) (Section~\ref{mi18:sec}): a failure produces, for every small price, a comparison datum satisfying (A1)--(A4) with a positive margin, with constants independent of the price. Conditions (A1)--(A4), (A5) and (A5$'$) (Section~\ref{mi18:sec}): conditions on that datum and on the convergence of the finite-size pressures. Hypothesis~(Rep) (Section~\ref{mi18:sec}): replacement of two-replica overlaps by products of Gram entries, convergence of the profiles, and concentration of the mean score. Hypothesis~(OS) (Section~\ref{ge18:sec}): existence of capped one-site systems with bounds uniform in the caps, and continuity of their responses in the field path.

{\sloppy\textbf{Programs and saved outputs:} No statement of this text is computer assisted. Among the results of the public texts that are cited, the identification at correlation $-9/20$ \cite{exact} and the bound at identical payoffs \cite[Theorem~70]{payoff} are computer assisted there, and the hypothesis (H) of \cite[Theorem~3]{payoff} consists of computer-assisted results of \cite{gaussian}; no proof in this text uses them. The repository at \url{\repourl} contains, in the folder \texttt{code}, 46 Python programs that test finite identities used in the proofs, the examples of the text and some identities and inequalities on small models: exact rational or symbolic checks, floating-point checks with stated tolerances, quadrature diagnostics and one Monte Carlo test. Each program names in its header the statements it tests and what it does not check; the outputs of the reference run are in \texttt{code/outputs}, and \texttt{replay.sh} reruns the programs and compares. A passing run is evidence that the algebra is right in these finite cases; no program establishes a limit across dimensions or proves a statement of the text. No program tests Proposition~\ref{rev:smoothprop}, the strict-case exponent of Theorem~\ref{no18:angle} or Lemma~\ref{upd:last}.\par}
\clearpage
\begingroup
\small
\phantomsection

\endgroup
\end{document}